\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=25mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathrsfs}

\usepackage{graphicx,booktabs,longtable,array,calc,adjustbox}
\usepackage{fancyvrb,fvextra}
\DefineVerbatimEnvironment{verbatim}{Verbatim}{breaklines=true,fontsize=\small}
\usepackage{enumitem,needspace,etoolbox,titlesec}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[font=small,labelfont=bf,labelsep=period,justification=raggedright,singlelinecheck=false]{caption}
\setlist{itemsep=2pt,topsep=4pt}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,unicode=true]{hyperref}
\usepackage{bookmark,xcolor}
\usepackage{fancyhdr}
\AtBeginEnvironment{longtable}{\small}
\allowdisplaybreaks[2]
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\1}{\mathbf 1}

\title{Arithmetic Structure of Monotone Rauzy Ball Parameters: Universal Ordering Cones, Exact Language Lifting and Cycle Rigidity}
\author{Chunqing Liu \and Chuyu Liu}
\date{4 January 2027}
\hypersetup{pdftitle={Arithmetic Structure of Monotone Rauzy Ball Parameters: Universal Ordering Cones, Exact Language Lifting and Cycle Rigidity},pdfauthor={Chunqing Liu and Chuyu Liu}}
\numberwithin{equation}{section}
\newcounter{journalstatement}[section]
\renewcommand{\thejournalstatement}{\thesection.\arabic{journalstatement}}

\newif\ifJournalAfterHeading
\newcommand{\JournalStatement}[3]{%
  \ifJournalAfterHeading\JournalAfterHeadingfalse\else\par\addvspace{.55\baselineskip}\needspace{2.6\baselineskip}\fi%
  \noindent\refstepcounter{journalstatement}\label{thm:#2}%
  \textbf{#1~\thejournalstatement}%
  \if\relax\detokenize{#3}\relax\else\space{\normalfont(#3)}\fi
  \textbf{.}\enspace\ignorespaces}
\newcommand{\JournalProof}[1]{\par\smallskip\noindent\textit{#1}\enspace\ignorespaces}

\newcounter{journaldata}

\titleformat{\section}{\normalfont\large\bfseries}{\thesection.}{.6em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection.}{.6em}{}
\titleformat{\subsubsection}{\normalfont\normalsize\itshape}{\thesubsubsection.}{.6em}{}
\titlespacing*{\section}{0pt}{3.1ex plus .6ex minus .3ex}{1.05ex}
\titlespacing*{\subsection}{0pt}{2.25ex plus .45ex minus .25ex}{.7ex}
\titlespacing*{\subsubsection}{0pt}{1.8ex plus .4ex minus .2ex}{.5ex}
\begin{document}
\begin{center}
\vspace*{2mm}{\LARGE\bfseries Arithmetic Structure of Monotone Rauzy Ball Parameters\par}
\vspace{1.2ex}{\large Universal Ordering Cones, Exact Language Lifting and Cycle Rigidity\par}
\vspace{2.8ex}{\large Chunqing Liu \enspace and \enspace Chuyu Liu\par}
\vspace{1.2ex}{\small 4 January 2027\par}
\end{center}
\thispagestyle{plain}

\begin{abstract}When does an ordering of the coefficient gaps force a monotone Rauzy prefix tile to be an intrinsic closed ball? For \(m\) positive gaps, we show that exactly \(\lceil m/2\rceil\) of the \(m!\) weak ordering cones, including their equality faces, consist entirely of ball parameters: the natural order and the orderings obtained from it by one adjacent exchange at an even position. This classification concerns whole cones, not every point of the ball locus. To distinguish points within one ordering, we study periodic carry words for the original integer parameters. On two domains their existence reduces to explicit arithmetic tests. A separate extension theorem preserves the entire periodic language when a sufficiently dominated monotone tail is appended. It gives full-dimensional families with no obstruction, with a unique primitive cycle of length sixteen, or with an interleaved Fibonacci language. We also determine the exact total densities in orders six and seven and the even Hilbert series of mixed ternary windows. The general pointwise formula and the total densities in higher orders remain open.\end{abstract}
\begingroup\small\noindent\emph{Keywords.} Rauzy tiles; intrinsic ballness; periodic carry languages; ordering cones; exact counting; mixed ternary moments.

\par\endgroup\section{Introduction}\label{sec-introduction}

Can the topology of a monotone Rauzy tile be read from the relative sizes of its substitution gaps? The recognition theorem of \cite{LiuLiu2027Recognition} translates intrinsic ballness into the absence of a periodic obstruction: a signed word whose carries satisfy a strict lexicographic test at every position. We ask which rankings alone rule out all such words, and what information is lost when a ranking does not suffice. Our first main result classifies the rankings. Our second identifies a way of increasing the order that preserves not merely ballness, but every periodic word, with its phase and period.

Throughout, the substitution is \begin{equation}\label{eq:Intro.1}
\sigma(i)=1^{b_i}(i+1)\ (i<n),\qquad \sigma(n)=1,
\qquad b_1\ge\cdots\ge b_n=1,
\end{equation} Put \(m=n-1\) and \(g_j=b_j-b_{j+1}\). The tile is defined from all finite prefixes of the fixed word; throughout, a ball means a space homeomorphic to a closed \(m\)-ball. Unless stated otherwise, the main results assume \(g_j>0\). The original carry test includes both endpoint terms and the full reverse lexicographic comparison, even on equality faces.

\subsection{Universal rankings and exact language lifting}\label{01-introduction-sub-1}

For a permutation \(\pi\) of \([m]\), consider the positive integer points satisfying \(g_{\pi_1}\ge\cdots\ge g_{\pi_m}\). Every point in this weak ordering cone is a ball parameter precisely when \(\pi\) is the identity or differs from it by one adjacent exchange at an even position. In particular, equality faces are included. If \(\mathcal U_m\) denotes the union of all such cones, its total-gap density is
\phantomsection\label{loc:eq:Intro.3}\[
\operatorname{dens}(\mathcal U_m)=\frac{\lceil m/2\rceil}{m!}.
\]
In every other ranking we construct a strict integer point with a dangerous word of period at most \(2m-2\). The gap bound is polynomial in \(m\) (Section~\ref{sec-05-universal-orders}). A short witness somewhere in a ranking need not exist at every dangerous point in that ranking.

Now fix a positive integer head \(h\) of length \(k\), and append a tail \(t_1\ge\cdots\ge t_r>0\) of total weight \(T\). Its influence can be measured against the least signed-sum margin of the head, \(\kappa(h)=\min_{0\ne c\in\{-1,0,1\}^k}|c\cdot h|\). If \(\kappa(h)>0\), the extended gaps are positive integers, and \(Q\kappa(h)\ge T+3\), then
\phantomsection\label{loc:eq:Intro.6}\[
\mathcal L_{\rm raw}(Qh,t)=\mathcal L_{\rm hom}(h).
\]
The equality is word for word, not only an equivalence between the existence of cycles. Its proof forces both signs to occur in every head window of any original word: the full lexicographic test rules out a missing sign. The signed-sum margin then shows that the tail cannot change the resulting homogeneous comparison. A finite common-core criterion also covers some nongeneric affine heads.

The distinction between a ranking and its individual parameters is visible already with five gaps. Both \(x=(13,15,7,1,11)\) and \(y=(11,22,6,2,10)\) satisfy \(g_2>g_1>g_5>g_3>g_4\). Yet at the integer points \(4x\) and \(4y\) the shortest original dangerous words have periods five and sixteen, respectively (Section~\ref{08-extrema-sub-16}). Lifting gives full-dimensional families with three different complete languages: the empty language and the rotations and repetitions of one primitive sixteen-cycle in every order \(n\ge6\), and a Fibonacci product language in every order \(n\ge5\). The first two families have the same strict ranking.

\subsection{Pointwise tests, walls and exact counts}\label{01-introduction-sub-2}

On the doubling-tail domain \(g_d\ge\sum_{j>2d}g_j\) for every \(d\), the existence of any original dangerous word forces an alternating pulse. The resulting arithmetic test uses \(O(n\log n)\) additions and subtractions (Section~\ref{sec-03-tail}). On the union of the single-adjacent-exchange cones, every dangerous word is itself alternating: ballness is equivalent to \(\sum_{j=1}^m(-1)^jg_j\le2\mathbf1_{\{m\ {\rm even}\}}\) (Section~\ref{sec-04-single-swap}). Neither domain contains the other.

Outside these domains, checking only pulses can miss an obstruction. In the strict five-gap ranking \(21534\), the shortest homogeneous period can be \(2\), \(5\), \(16\), or infinity (no cycle). The classification includes the equality walls; original legality on those walls must be tested separately. In the rigid sixteen-cycle branch of the original language the unique minimum of the total gap is \(77\), attained at \((16,34,8,4,15)\) (Section~\ref{sec-11-original-core}). In the Fibonacci family the number of distinguished-origin words of length \(2k\) is \(2L_k^2\), where \(L_k\) is the Lucas number; odd lengths do not occur. What is specific to the present construction is not the Lucas count but its realization as the \emph{entire} original carry language in every order \(n\ge5\) (Section~\ref{sec-13-fibonacci}).

Two other limits on recognition take different forms. Across orders, a prescribed word may require an arbitrarily deep lexicographic comparison, even for pairs of directions with the same strict ranking (Section~\ref{sec-15-walls}); the two parameters need not differ in ballness. Within a single five-gap ranking, a seven-edge moment identity rules out all cubic potentials on a particular open safe cone while a quartic potential suffices there. For general mixed ternary windows, the Hilbert series gives the sharp interpolation degree \(2m-4\) for all even functions. It does not assert that Rauzy graphs require that degree (Sections~\ref{sec-10-quartic} and~\ref{sec-16-hilbert}).

Under the total-gap cutoff, the full six- and seven-letter densities are
\phantomsection\label{loc:eq:Intro.15}\[
\delta_6=\frac{2801039}{26956800},\qquad
\delta_7=\frac{123763808163587}{3020008569177600}.
\]
These are global densities, not the conditional masses within the five-gap ranking or the contributions of the lifted families.

\subsection{Relation to earlier work}\label{01-introduction-sub-4}

Rauzy's original Tribonacci construction \cite{Rauzy1982} is the point of departure. Contact and boundary graphs are classical tools in Rauzy topology \cite{Thuswaldner2006,SiegelThuswaldner2009,BertheSiegelThuswaldner2010}; Loridant's cubic classification \cite{Loridant2016} is an especially relevant low-dimensional precedent. Other arithmetic topological criteria concern different geometric models. Deng, Liu and Ngai \cite[Theorem 1.6]{DengLiuNgai2022} characterize tame balls for a family with triangular expanding matrices and rectangular digit sets, whereas Thuswaldner and Zhang \cite[Theorems 1.1 and 1.5]{ThuswaldnerZhang2024} obtain three-balls and a neighbour-based cell structure for certain integral self-affine tiles with collinear digits. Neither result supplies the original prefix language for the contracting Pisot substitution considered here.

The earlier studies of individual classical orders distinguished the closed-three-ball Tetranacci tile, the non-ball Pentanacci tile and the non-spherical Hexanacci boundary \cite{LiuLiu2026Tetranacci,LiuLiu2026Pentanacci,LiuLiu2026Hexanacci}. The subsequent classical classification \cite[Theorems 1.1 and 1.2]{LiuLiu2026Nbonacci} gives the exact ball and boundary-sphere orders, with a local two-address separation in the negative range. Its all-one coefficient vector has zero gaps, so it provides a boundary case of the monotone parameter space, not a classification on the positive-gap interior. In contrast, the quartic monotone classification \cite[Theorems 1.1 and 1.2]{LiuLiu2026Quartic} already determines intrinsic ballness and boundary-sphere topology for every allowed order-four coefficient triple, and proves the fourteen-neighbour cell structure on its specified positive region, excluding the two small diagonal anchors from that structural assertion.

The all-order arithmetic recognition theorem \cite[Theorem 1]{LiuLiu2027Recognition} reconciles these low-order cases with the signed carry language and supplies our geometric interface. It already proves the finite marked-graph criterion, seven-valued signed signature, ray stability from scale three, rational counting and density existence, ordinary nonincreasing safety, and the individual alternating-word threshold. These are background here. The new questions concern structural exhaustion of entire ordinary ordering cones, closed arithmetic criteria on pointwise domains, exact full-language lifting, new enumerative formulas, and the wall and moment theorems.

We use standard results on convex alternatives, lattice enumeration and symbolic dynamics \cite{BoydVandenberghe2004,Woods2015,LindMarcus1995}. The order-six and order-seven density evaluations use affine classifications whose necessity was tested with Z3 and whose sufficiency was tested by integer emptiness with ISL (Appendix~\ref{sec-J-historical-completeness}); no independently checked solver proof object is available for those steps. The subsequent volume calculations use rational identities and determinants. The intermediate inputs and verification records of these computer-assisted calculations are retained by the authors rather than deposited with this manuscript; the mathematical tests are described in Appendix~\ref{sec-K-reproduction}.

Sections~\ref{sec-03-tail} and~\ref{sec-04-single-swap} establish the pointwise safety statements used in the proof of the ranking classification in Section~\ref{sec-05-universal-orders}. The five-gap phase diagram in Section~\ref{sec-09-phase} gives a concrete model for the lifting theorem of Section~\ref{sec-12-lifting}. Sections~\ref{sec-15-walls} and~\ref{sec-16-hilbert} examine the limits of fixed-depth and bounded-degree obstructions. Sections~\ref{sec-18-density-global}--\ref{sec-20-density-phase} distinguish global densities from counts within a prescribed phase.

\section{Original carry languages and the geometric interface}\label{sec-model}

\subsection{The tile and its parameters}\label{02-model-sub-1}

Let \(n\ge2\), let the substitution be \eqref{eq:Intro.1}, and let \(M\) be its incidence matrix. Write \(\pi\) for projection along the expanding eigenline onto the contracting invariant space. If \(\ell(w)\) is the population vector of a finite word and \(u\) is the fixed word starting in \(1\), our object is \phantomsection\label{loc:eq:Model.1}\[
K_b=\overline{\{\pi\ell(w):w\text{ is a finite prefix of }u\}}.
\] The empty prefix is included. The dimension is \(m=n-1\), and \phantomsection\label{loc:eq:Model.2}\[
g_j=b_j-b_{j+1},\qquad b_k=1+\sum_{j=k}^{m}g_j,
\qquad b_n=1.
\] Positive gaps imply strictly decreasing coefficients, even if some gaps themselves are equal. Nonnegative gaps are allowed only in statements that explicitly include them.

\subsection{Full original legality}\label{02-model-sub-2}

For a periodic ternary word \(D\), with indices on the periodic integer line, set \begin{equation}\label{eq:Model.3}
\Delta_i=D_{i-1}+D_{i+n}-(b_1+1)D_i+
\sum_{j=1}^{m}g_jD_{i+j},\qquad
r_i=(\Delta_i)_+,\quad s_i=(-\Delta_i)_+.
\end{equation} The word is \textbf{original-admissible}, or original dangerous, if every consecutive \(n\)-window contains both signs and, for \(d=r,s\), every phase satisfies \begin{equation}\label{eq:Model.4}
(d_i,d_{i-1},\ldots,d_{i-n+1})<_{\rm lex}(b_1,b_2,\ldots,b_n).
\end{equation} Equality of all \(n\) digits is forbidden. Short periods are wrapped when checking these blocks. The resulting periodic language is \(\mathcal L_{\rm raw}(g)\). The endpoint terms in \eqref{eq:Model.3} and full strict comparisons in \eqref{eq:Model.4} remain part of the definition on every wall.

\JournalStatement{Theorem}{Model.1}{published intrinsic recognition, \cite[Theorem 1]{LiuLiu2027Recognition}} For \(n\ge5\), \(K_b\) is intrinsically a closed \((n-1)\)-ball if and only if \(\mathcal L_{\rm raw}(g)\) is empty. A nonempty language gives a genuine nonmanifold point of the original tile. For all \(n\ge2\), the exact statement is \begin{equation}\label{eq:Model.5}
K_b\cong\overline B^{\,n-1}\quad\Longleftrightarrow\quad
b\in\{(1,1,1,1),(2,2,2,1)\}
\ \text{or}\ \mathcal L_{\rm raw}(g)=\varnothing.
\end{equation} The corresponding exceptional gap vectors are \((0,0,0)\) and \((0,0,1)\); neither occurs in our positive-gap main theorems. In the published finite test, it is enough to check periods at most \phantomsection\label{loc:eq:Model.6}\[
P_n=5\cdot3^{n+1}-(16n+52)2^{n-1}+14n+9.
\] This formulation incorporates the established low-order results. Order two is an interval; the order-three criterion is \(2b_2-b_1\le3\) \cite{Loridant2016,LiuLiu2027Recognition}. In order four, write \(b=(a_1,a_2,a_3,1)\). The intrinsic ball and boundary-sphere criteria of \cite[Theorem 1.1]{LiuLiu2026Quartic} are the three simultaneous inequalities and alternatives
\(\max(a_1-a_2,a_2-a_3)>a_3-3\), \(2a_2-a_1<2a_3\), and \(a_1=a_2\) or \(a_2>a_3\).
The two diagonal anchors \((a_1,a_2,a_3)=(1,1,1),(2,2,2)\) are balls, but the separate fourteen-neighbour conclusion of \cite[Theorem 1.2]{LiuLiu2026Quartic} applies only to its stated positive region. Comparison with the full carry predicate gives exactly the exceptional vectors of \eqref{eq:Model.5}; see \cite[Theorem 1]{LiuLiu2027Recognition}. The classical case \(b=(1,\ldots,1)\), equivalently \(g=0\), is independently classified in \cite[Theorems 1.1 and 1.2]{LiuLiu2026Nbonacci}: both the original closed-ball and boundary-sphere properties hold exactly at \(n=2,3,4\), and the marked point in each larger order has no manifold-with-boundary chart in the tile. These are previous results on the indicated objects. The geometric recognition is used by reference; we do not infer ambient ballness or a general boundary-sphere classification from it.

\subsection{Homogeneous margins and integer corrections}\label{02-model-sub-3}

Put \phantomsection\label{loc:eq:Model.7}\[
G=\sum_{j=1}^{m}g_j,\quad S_i=\sum_{j=1}^{m}g_jD_{i+j},
\quad M_i=D_iS_i,\quad E_i=D_i(D_{i-1}+D_{i+n}).
\] At every nonzero center, \(D_i\Delta_i=E_i-G-2+M_i\le0\), and hence \phantomsection\label{loc:eq:Model.8}\[
{b_1-|\Delta_i|=M_i+E_i-1.}
\] Original legality implies \(M_i\ge1-E_i\ge-1\). This is only a necessary first-digit condition: saturation can force rejection at a later digit or a strict reset after a sign change.

For positive real gaps, the \textbf{strict homogeneous language} \(\mathcal L_{\rm hom}(g)\) consists of mixed periodic words with \begin{equation}\label{eq:Model.9}
M_i>0\quad\text{at every nonzero center},
\end{equation} and both signs in every \(m\)-window. With positive gaps, the strict margins themselves imply the window condition: take the last occurrence of a missing sign before a contrary block. The finite window graph has \phantomsection\label{loc:eq:Model.10}\[
3^m-2^{m+1}+1
\] mixed states. An edge shifts one symbol and tests \eqref{eq:Model.9} at the departing center; a zero center imposes no homogeneous inequality. Simultaneous sign reversal acts freely on vertices.

A generic vector avoids every nonzero ternary signed-sum hyperplane. This is stronger than strict ordering: a strict ordering may contain signed-sum walls. We distinguish homogeneous strict inequalities, original integer inequalities, and the latter's lexicographic boundary behavior.

\subsection{Counting conventions}\label{02-model-sub-4}

For \(\mathcal A\subseteq\mathbb Z_{>0}^m\), set \phantomsection\label{loc:eq:Model.11}\[
F_{\mathcal A}(x)=\sum_{g\in\mathcal A}x^{|g|},\qquad |g|=\sum_jg_j.
\] Its total-gap density, when it exists, is the limit of its count with \(|g|\le N\) divided by \(\binom Nm\), the count of all positive gap vectors under the same cutoff. Allowing zero gaps changes only a lower-dimensional contribution at fixed order. Weighted and maximum-gap cutoffs are named separately. Density conditional on one ranking is different from the global ball density \(\delta_n\).

A distinguished-origin word of length \(p\) may have smaller least period. Primitive words and primitive cyclic classes are counted separately, with division by the primitive period stated explicitly. We use \(\beta_m\) for the safe contribution of the single-exchange domain, \(\gamma_m=1/m!\) for the ordinary nonincreasing cone, and \(\mathcal E_m,\mathcal J_m\) for the tail-sum and single-exchange domains. Other domains are defined when used.

\section{Exact pulse extraction on a doubling-tail domain}\label{sec-03-tail}

\subsection{The domain and its homogeneous rigidity}\label{03-tail-sub-1}

Put \(m=n-1\). For positive real gaps define \phantomsection\label{loc:eq:T.1}\[
U_d=\sum_{j=2d+1}^mg_j,\qquad
\mathcal E_m=\{g>0:g_d\ge U_d\ (1\le d\le m)\},\qquad
L_q=\sum_{k=1}^{\lfloor m/q\rfloor}(-1)^kg_{kq}.
\] Write \(S_i=\sum_{j=1}^mg_jD_{i+j}\). Homogeneous danger means mixed \(m\)-windows and \(D_iS_i>0\) at each nonzero center. The \(q\)-spaced alternating word is \(A_i^{(q)}=(-1)^{i/q}\) when \(q\mid i\), and zero otherwise. Its primitive period is \(2q\).

Choose the minimum positive opposite-sign distance \(q\), over all phases and both orientations, and normalize \(D_0=1,D_q=-1\). Minimality gives \phantomsection\label{loc:eq:T.2}\[
D_j=0\ (1\le j<q),\qquad D_j\le0\ (q\le j<2q).
\] There is no positive symbol in \(1,\ldots,2q-1\), so mixed \(\ell\)-windows imply \(2q\le\ell\). If \(2q\le m\) and \(D_{2q}\le0\), then \(S_0\le-g_q+U_q\). If \(D_{2q}=1\), all symbols strictly between \(q\) and \(2q\) vanish, and \((q,2q)\) is a new minimum opposite pair.

\JournalStatement{Theorem}{T.1}{homogeneous rigidity} On \(\mathcal E_m\), every homogeneous dangerous word is, up to translation and global sign, \(A^{(q)}\) for some \(2q\le m\). Hence \phantomsection\label{loc:eq:T.3}\[
\text{homogeneous safety}\iff
L_q\le0\quad(1\le q\le\lfloor m/2\rfloor).
\]

\JournalProof{Proof.} The window condition gives \(2q\le m\). A failed extension \(D_{2q}\le0\) would give \(S_0\le-g_q+U_q\le0\), contrary to danger. Thus \(D_{2q}=1\) and the intervening symbols vanish. Repeat at \((q,2q)\) after reversing signs, and continue. This determines the entire forward word as \(A^{(q)}\). Periodicity extends the identity backwards by a sufficiently large common multiple of the two periods. Conversely, \(A^{(q)}\) has mixed \(m\)-windows and normalized nonzero-center sum \(L_q\), so it is dangerous exactly when \(L_q>0\). \qed

No genericity is used, and all domain and phase equality walls are included.

\subsection{Original reads and a unit-margin theorem}\label{03-tail-sub-2}

For positive integer gaps put \(a=b_1=1+\sum_jg_j\) and \(b_h=1+\sum_{j=h}^mg_j\). The original read is \[
\Delta_i=D_{i-1}+D_{i+n}-(a+1)D_i+S_i.
\] It requires mixed \(n\)-windows and strict reverse-lex bounds for both digit streams. Its first digit gives \(|\Delta_i|\le a\), hence \begin{equation}\label{eq:T.4}
\sigma(D_{i-1}+D_{i+n}+S_i)\ge1
\quad\text{when }D_i=\sigma\ne0.
\end{equation} Define \begin{equation}\label{eq:T.5}
\mathcal E_m^{[1]}=
\{g\in\mathbb Z_{>0}^m:g_d\ge1+U_d\ (1\le d\le m)\}.
\end{equation} Rows with an empty tail merely require positivity.

\JournalStatement{Theorem}{T.2}{unit-margin rigidity} Every original dangerous word on \(\mathcal E_m^{[1]}\) is a \(q\)-spaced alternating word, up to translation and global sign, for some \(2q\le m\).

\JournalProof{Proof.} Initially \(2q\le n\). If \(2q=n\), then \(S_0\le-g_q\le-1\); \eqref{eq:T.4} forces \(D_{-1}=D_n=1\) and \(S_0=-1\). The pair \((q,n)\) is another minimum opposite pair. At its negative center, the normalized weighted sum is again at most \(-g_q\le-1\), its normalized predecessor is nonpositive, and its normalized far endpoint is at most one. Their total is at most zero, contrary to \eqref{eq:T.4}. Thus \(2q\le m\). This endpoint argument uses only positive gaps.

If \(D_{2q}\le0\), then \(S_0\le-g_q+U_q\le-1\). Both endpoints are at most one, so \eqref{eq:T.4} forces equality throughout: \[
D_{-1}=D_n=1,\quad S_0=-1,\quad g_q=U_q+1.
\] Positive gaps make every discarded loss zero. Thus \(D_j=0\) for \(q<j\le2q\), and \(D_j=1\) for \(2q<j\le m\). Together with \(D_n=1\), all entries \(q+1,\ldots,n\) are nonnegative. Minimality forbids negative symbols in \(n+1,\ldots,n+q-1\). At the negative center \(q\), every weighted future entry is therefore nonnegative, and \(D_n=1\) contributes \(g_{n-q}\ge1\). The predecessor is nonnegative and the far endpoint at least \(-1\), so \(D_{q-1}+D_{n+q}+S_q\ge0\), contrary to \eqref{eq:T.4}. Thus \(D_{2q}=1\); iteration and periodicity give the claimed word. \qed

Only the mixed \(n\)-window and first-digit conditions were used. All equalities in \eqref{eq:T.5} remain included.

\Needspace{5.2\baselineskip}
\subsection{The exact original pulse threshold}\label{03-tail-sub-3}
\JournalAfterHeadingtrue\JournalStatement{Lemma}{T.3}{} For any positive integer gap vector and \(1\le q\le\lfloor m/2\rfloor\), \(A^{(q)}\) is original dangerous if and only if \begin{equation}\label{eq:T.6}
L_q\ge c_{n,q},\qquad
c_{n,q}=1+\mathbf1_{q=1}-\mathbf1_{2q\mid n}
+\mathbf1_{n\equiv q\pmod{2q}}.
\end{equation}

\JournalProof{Proof.} Every \(m\)-window is mixed. At a nonzero center \(D_i=\sigma\), \[
\sigma\Delta_i=-(a+1)+L_q-\mathbf1_{q=1}
+\mathbf1_{2q\mid n}-\mathbf1_{n\equiv q\pmod{2q}}.
\] This is negative because \(L_q\le\sum_jg_j-2g_q\le a-3\), and the endpoint contribution is at most one. The first-digit bound is therefore exactly \eqref{eq:T.6}. At a zero center, its future \(m\) entries contain both signs, giving \(|S_i|\le\sum_jg_j-2\). The endpoints add at most two, so \(|\Delta_i|\le a-1\).

If \eqref{eq:T.6} is strict, all first digits are strict. At equality, normalize a nonzero center by \(D_0=1\). Its carry is \(-a\). If \(q=1\), the preceding center has opposite sign, so the next digit in the same stream is zero, below \(b_2\). If \(q\ge2\), then \(D_{-1}=D_1=0,D_0=1\), and \[
\Delta_{-1}=D_{-2}+D_{n-1}+g_1+
\sum_{j=2}^mg_jD_{j-1}.
\] The \(g_2\) term vanishes, whence \phantomsection\label{loc:eq:T.7}\[
-\Delta_{-1}\le2-g_1+\sum_{j=3}^mg_j
\le\sum_{j=2}^mg_j=b_2-1.
\] The last inequality uses \(g_1+g_2\ge2\). Thus equality resets strictly at the second digit. Global sign reversal treats a negative center. \qed

Theorem~\ref{thm:T.2} and Lemma~\ref{thm:T.3} already give the exact original criterion \(L_q\le c_{n,q}-1\) on \(\mathcal E_m^{[1]}\). The next argument removes the unit margins for existence, although full word purity then fails on genuine boundary families.

\subsection{Raw extraction: adjacent pairs and saturation}\label{03-tail-sub-4}

Let \(g\in\mathcal E_m\cap\mathbb Z_{>0}^m\). The endpoint exclusion in Theorem~\ref{thm:T.2} again gives \(2q\le m\). If \(q=1\), normalize \(D_0=1,D_1=-1\). If \(D_2=-1\), the tail condition gives \(S_0\le-g_2\le-1\). Equality forced by \eqref{eq:T.4} implies \[
D_{-1}=D_n=1,\quad S_0=-1,\quad
g_2=1,\quad g_1=U_1,\quad D_j=1\ (3\le j\le m).
\] At the negative center 1, its weighted sum is \(-g_1+\sum_{j=2}^mg_j=1\); the predecessor is one and the far endpoint at least \(-1\), contradicting \eqref{eq:T.4}. If \(D_2=0\), then \(S_0\le0\), so \(D_{-1}+D_n\ge1\), hence \(D_n\ge0\). The nonnegative loss \(g_1-U_1+\sum_{j=3}^mg_j(1-D_j)\) is at most one. No tail entry can be negative, since that would cost at least two. All weighted future entries at the negative center 1 are nonnegative; its predecessor is one and its far endpoint at least \(-1\), again contradicting \eqref{eq:T.4}. Thus \(D_2=1\), and iteration forces alternation. Nonpure words must have \(q\ge2\).

For \(q\ge2\), suppose a normalized minimum pair fails to extend: \(D_0=1,D_q=-1,D_{2q}\le0\). Define the nonnegative integer losses \[
\delta=g_q-U_q,\qquad
R=-\sum_{j=q+1}^{2q}g_jD_j+
\sum_{j=2q+1}^mg_j(1-D_j).
\] Then \(S_0=-\delta-R\), so \begin{equation}\label{eq:T.8}
\delta+R\le D_{-1}+D_n-1\le1.
\end{equation} Exactly two configurations survive the first-digit tests at 0 and \(q\):

\begin{itemize}
\tightlist
\item
  \textbf{Type A:} \(\delta=R=0\), \(D_{-1}=1,D_n=0\); \(D_j=0\) for \(q<j\le2q\), and \(D_j=1\) for \(2q<j\le m\).
\item
  \textbf{Type B:} \(\delta=0,R=1\), \(D_{-1}=D_n=1\); \(g_{q+1}=1,D_{q+1}=-1\), \(D_j=0\) for \(q+1<j\le2q\), and \(D_j=1\) for \(2q<j\le m\).
\end{itemize}

Here is the exhaustion argument. If \(\delta+R=0\), every loss vanishes. Were \(D_n=1\), all entries \(q+1,\ldots,n\) would be nonnegative, and minimality would prohibit negatives through \(n+q-1\). The negative center \(q\) would have weighted future sum at least \(g_{n-q}\ge1\), predecessor zero, and far endpoint at least \(-1\), a contradiction. Hence \(D_n=0,D_{-1}=1\), giving A. If \(\delta+R=1\), both endpoints in \eqref{eq:T.8} equal one. The choice \(\delta=1,R=0\) has the same contradiction. When \(\delta=0,R=1\), exactly one loss has weight one. A zero tail entry again gives a nonnegative-future contradiction, while a negative tail entry costs at least two. Thus there is one extra minus at \(q<r\le2q\), with \(g_r=1\). Since \(g_q=U_q\ge1\), the tail is nonempty and \(D_{2q+1}=1\). Minimality gives \(2q+1-r\ge q\), so \(r=q+1\), exactly B. Both types require \(m\ge2q+1\).

\subsection{Exclusion of type B}\label{03-tail-sub-5}

If \(m\ge2q+2\), all of \(D_{2q+1},D_{2q+2},D_{2q+3}\) are positive; the last is either a tail entry or \(D_n=1\). The pair \((q+1,2q+1)\) has minimum opposite distance \(q\). A negative extension at \(3q+1\) is impossible, because its distance from the positive entry \(2q+2\) would be \(q-1\). The new pair therefore also fails to extend. After sign reversal, its relative entries at \(q+1,q+2\) are both opposite to the first center. Since \(q+2\le2q\), A permits neither and B permits only the first. This is a contradiction.

If \(m=2q+1\), then \(\Delta_0=-a\), while direct expansion gives \[
\Delta_{-1}=D_{-2}+1-(a+1)+g_1-g_{q+1}-g_{q+2}.
\] As \(g_{q+1}=1\) and \(b_2=a-g_1\), \phantomsection\label{loc:eq:T.9}\[
-\Delta_{-1}-b_2=1+g_{q+2}-D_{-2}\ge1.
\] After the first digit equals \(a\), the second exceeds \(b_2\). Thus full original legality excludes type B entirely.

\subsection{Type A and the decisive third digit}\label{03-tail-sub-6}

In type A, \(q+1,\ldots,2q\) are zero and \(2q+1,\ldots,m\) positive. The positive entry \(D_m\) forbids negative symbols in \(m+1,\ldots,m+q-1\). At the negative center \(q\), only its last weighted future entry \(m+q\) can still be negative, so \begin{equation}\label{eq:T.10}
S_q\ge\sum_{j=q+1}^{m-q}g_j-g_m.
\end{equation} Its predecessor is zero and far endpoint at least \(-1\); \eqref{eq:T.4} thus requires \(S_q\le0\). If \(m\ge2q+3\), the row at \(q+1\) gives \(g_{q+1}\ge\sum_{j=2q+3}^mg_j\ge g_m\), and the sum in \eqref{eq:T.10} also includes \(g_{q+2}\ge1\). This contradicts \(S_q\le0\).

If \(m=2q+1\), again \(\Delta_0=-a\), and \[
\Delta_{-1}=D_{-2}+1-(a+1)+g_1-g_{q+1}.
\] The necessary second-digit inequality forces \(D_{-2}\ge g_{q+1}\), hence \(D_{-2}=1,g_{q+1}=1\). The second digit now equals \(b_2\). Since \(D_{n-2}=D_{2q}=0\), \phantomsection\label{loc:eq:T.11}\[
\Delta_{-2}=D_{-3}-(a+1)+g_1+g_2-g_{q+2},\qquad
-\Delta_{-2}-b_3=1+g_{q+2}-D_{-3}\ge1.
\] This is a strict third-digit violation.

Only \(m=2q+2\) remains, and \eqref{eq:T.10} forces \begin{equation}\label{eq:T.12}
g_m\ge g_{q+1}+g_{q+2}.
\end{equation} Put \(s=q+1\ge3\). Then \(m=2s,n=2s+1\), and \(L_s=g_{2s}-g_s\ge g_{q+2}\ge1=c_{n,s}\). Lemma~\ref{thm:T.3} supplies a fully legal \(s\)-spaced pulse.

\Needspace{5.2\baselineskip}
\subsection{The original pointwise criterion}\label{03-tail-sub-7}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{T.4}{raw doubled-tail extraction} For every \(m\ge1\) and \(g\in\mathcal E_m\cap\mathbb Z_{>0}^m\), \begin{equation}\label{eq:T.13}
\text{an original dangerous word exists}
\iff
\exists\,1\le q\le\lfloor m/2\rfloor:\ L_q\ge c_{n,q}.
\end{equation} Consequently the original intrinsic ball criterion is \begin{equation}\label{eq:T.14}
{L_q\le
\mathbf1_{q=1}-\mathbf1_{2q\mid n}
+\mathbf1_{n\equiv q\pmod{2q}}
\quad(1\le q\le\lfloor m/2\rfloor).}
\end{equation}

\JournalProof{Proof.} The reverse direction in \eqref{eq:T.13} is Lemma~\ref{thm:T.3}. For the forward direction, choose a minimum opposite pair. The preceding argument gives \(2q\le m\), and \(q=1\) forces alternation. For \(q\ge2\), if every successive minimum pair extends, iteration and periodicity give \(A^{(q)}\). Otherwise a failed extension occurs, and the exhaustive A/B analysis supplies a pulse of spacing \(q+1\). This proves \eqref{eq:T.13}. Integer complementation gives \eqref{eq:T.14}, and the published recognition theorem supplies ballity. Positive gaps exclude its exceptional zero-gap vectors. \qed

Every nonpure original word has \(q\ge2\), \(m=2q+2\), and a translated, sign-normalized type-A failure. Thus necessarily \(g_q=U_q\) and \eqref{eq:T.12} hold. Nonpure behavior is possible only in odd orders \(n=2q+3\ge7\), and still forces a pulse of longest permissible spacing \((n-1)/2\). These conditions are necessary, not a claimed standalone sufficient criterion for nonpure-word existence.

For strictly decreasing coefficients \(b_1>\cdots>b_n=1\), the domain has the equivalent form \phantomsection\label{loc:eq:T.15}\[
b_d+1\ge b_{d+1}+b_{2d+1}
\quad(1\le d\le\lfloor(n-1)/2\rfloor),
\qquad
L_q=\sum_{k=1}^{\lfloor(n-1)/q\rfloor}
(-1)^k(b_{kq}-b_{kq+1}).
\] After computing the gaps, at most \(\lfloor(n-1)/2\rfloor\) phase comparisons and \(O(n\log n)\) arithmetic additions suffice. This is an arithmetic-operation count, not a bit-complexity claim. Outside the stated domain this criterion makes no classification.

\subsection{Bounded prefix tests for existence}\label{03-tail-sub-8}

Call a periodic ternary word \(k\)-prefix feasible if every \(n\)-window is mixed and for both \(\varepsilon=\pm1\) and every phase, \phantomsection\label{loc:eq:T.16}\[
(\max(0,\varepsilon\Delta_i),\ldots,
\max(0,\varepsilon\Delta_{i-k+1}))
\le_{\mathrm{lex}}(b_1,\ldots,b_k).
\] This comparison is nonstrict, even for \(k=n\), and is an auxiliary predicate.

\JournalStatement{Corollary}{T.5}{} On the positive integer \(\mathcal E_m\), an original dangerous word exists if and only if a \(\min(3,n)\)-prefix-feasible word exists.

\JournalProof{Proof.} A legal word passes every shorter nonstrict prefix test. Conversely, the extraction proof uses only the mixed window, first digits, the second digit for type B with \(m=2q+1\), and the third digit for type A with \(m=2q+1\). The latter cases have \(q\ge2,n\ge6\), so the needed prefixes exist. That proof produces a pulse whose full strict legality follows from Lemma~\ref{thm:T.3}. The initial prefix-feasible word need not itself be legal. \qed

\JournalStatement{Corollary}{T.6}{} If \(n\) is odd, existence is equivalent to existence of a mixed-window periodic word with \(|\Delta_i|\le b_1\) at every phase.

\JournalProof{Proof.} Now \(m\) is even. Both branches requiring a later digit have \(m=2q+1\), so they are absent. Every remaining step uses first digits and constructs a fully legal pulse. \qed

For even order, first digits can give a false positive. At \(n=6\), \phantomsection\label{loc:eq:T.17}\[
g=(5,1,1,1,1),\quad b=(10,5,4,3,2,1),\quad
D=(1,0,-1,-1,0,1),\quad
\Delta=(-10,-3,7,10,3,-7).
\] This parameter lies in \(\mathcal E_5\), all six-windows are mixed, and all first digits pass. But the reversed negative prefix at phase zero is \((10,7)>(10,5)\). Also \(L_1=-5<c_{6,1}=1\) and \(L_2=0<c_{6,2}=2\), so Theorem~\ref{thm:T.4} proves that no fully legal word exists at this parameter. No optimality claim for the three-digit bound is made.

\Needspace{5.2\baselineskip}
\subsection{Arbitrary one-defect spacing}\label{03-tail-sub-9}
\JournalAfterHeadingtrue\JournalStatement{Corollary}{T.7}{} For \(1\le s\le\lfloor m/2\rfloor\), let \phantomsection\label{loc:eq:T.18}\[
\mathcal D_{m,s}=
\left\{g\in\mathbb Z_{>0}^m:
g_s\ge\sum_{j=2s+1}^mg_j,\quad
g_d\ge\sum_{j=2d}^mg_j\ (d\ne s)\right\}.
\] Every original dangerous word on this domain is \(s\)-spaced alternating. Hence safety is exactly \(L_s\le c_{n,s}-1\).

\JournalProof{Proof.} A nonpure word would have minimum gap \(r\ge2\), \(m=2r+2\), and \(g_r=U_r\). An unrelaxed row \(r\) includes the positive \(g_{2r}\), so necessarily \(s=r\). But row \(r+1\) is unrelaxed and gives \(g_{r+1}\ge g_m\), contradicting \(g_m\ge g_{r+1}+g_{r+2}\). Thus every dangerous word is pure. For spacing \(r\ne s\), the unrelaxed row gives \(L_r\le0\). The exact threshold is positive except when \(2r\mid n\). In that case \(m\ge4r-1\), and the same row gives \(L_r\le-2g_{3r}<0\): \(g_{3r}\) appears negatively in the phase and also in the tail subtracted by the row. Hence no such spacing is dangerous. Lemma~\ref{thm:T.3} gives the remaining exact criterion. \qed

\Needspace{5.2\baselineskip}
\subsection{Nonpure original words in every odd order at least seven}\label{03-tail-sub-10}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{T.8}{} For every odd \(n\ge7\), there is a positive integer parameter in \(\mathcal E_{n-1}\) with a nonpure original dangerous word. The same word remains legal under every positive integer scaling.

\JournalProof{Proof.} Fix \(Q\ge3\), \(m=2Q,n=2Q+1\). Set \(g_{2Q}=3\), \(g_d=1\) for \(Q\le d<2Q\), and define backwards \phantomsection\label{loc:eq:T.19}\[
g_d=\sum_{j=2d+1}^{2Q}g_j\quad(d<Q).
\] All gaps are positive, and \(g\in\mathcal E_m\). In particular, \(g_{Q-1}=4\), \(g_Q=g_{Q+1}=g_{2Q-1}=1\), \(g_{2Q}=3\); also \(g_1\ge6\) and \(b_2>2\). In period \(p=2Q\), set \[
D_1=-1,\qquad D_{Q+1}=D_{Q+2}=1,
\] and all other entries zero. Two pluses and one minus per period preclude any spaced alternating representation, including rotations, sign changes, or repetitions. Every \(n=p+1\) window is mixed.

Since \(n\equiv1\pmod p\), the weighted sums at these three centers are \(-1,g_1+2,0\), and the endpoint sums are \(0,1,1\). Thus \phantomsection\label{loc:eq:T.20}\[
\Delta_1=a,\qquad
\Delta_{Q+1}=-(b_2-2),\qquad
\Delta_{Q+2}=-a.
\] At every zero center, the next \(m=p\) symbols include both signs, so \(|S_i|\le a-3\), and \(|\Delta_i|\le a-1\). Only positions 1 and \(Q+2\) saturate. The positive equality at 1 resets because \(\Delta_0=1+\mathbf1_{Q=3}-g_1\le0\). The negative equality at \(Q+2\) resets at the preceding negative digit \(b_2-2<b_2\). Therefore both full reversed digit streams are legal.

The regular \(Q\)-spaced pulse also exists: \(L_Q=2\), while \(c_{n,Q}=1\). Its nonzero digits have magnitude \(a-1\), and the zero centers are strict by the same full-period estimate. The nonpure word has minimum opposite distance \(q=Q-1\), hence \(m=2q+2\) and \(g_m\ge g_{q+1}+g_{q+2}\), exactly the extraction pattern.

For scaling, let \(a_t=1+t\sum_jg_j\), \(b_{2,t}=a_t-tg_1\). The three nonzero-center differences become \phantomsection\label{loc:eq:T.21}\[
a_t+1-t,\qquad -(b_{2,t}-2t),\qquad -a_t.
\] Zero-center magnitudes are at most \(a_t-1-2(t-1)\). At \(t=1\), the first equality resets as above; at \(t\ge2\) it is already strict. The last equality always resets at \(b_{2,t}-2t<b_{2,t}\). This proves legality for every integer \(t\ge1\). \qed

The smallest instance is \phantomsection\label{loc:eq:T.22}\[
\begin{gathered}g=(6,4,1,1,1,3),\quad b=(17,11,7,6,5,4,1),\\
D=(0,-1,0,0,1,1),\quad\Delta=(-4,17,3,10,-9,-17).\end{gathered}
\] The two saturated digits 17 reset at 0 and 9, both below \(b_2=11\). Its E-slacks are \((0,0,1,1,1,3)\), its minimum opposite gap is two, and the extracted spacing is three, with \(L_3=2\ge1\). The weighted sum at its last plus is zero. Thus this is a genuine signed-sum wall example, consistent with the generic scaling theorem.

\section{Complete original rigidity under one adjacent exchange}\label{sec-04-single-swap}

\subsection{Main theorem and scope}\label{04-single-swap-sub-1}

Let \(m=n-1\ge1\), let \(g_j\) be positive integers, and put \[
b_j=1+\sum_{r=j}^m g_r\quad(1\le j\le m),\qquad b_n=1,\quad a=b_1.
\] Let \(C_0\) be the cone \(g_1\ge\cdots\ge g_m\ge1\). For \(1\le e\le m-1\), let \(C_e\) be the cone \[
g_1\ge\cdots\ge g_{e-1}\ge g_{e+1}\ge g_e
\ge g_{e+2}\ge\cdots\ge g_m\ge1.
\] All weak equalities are included. Define \[
\mathcal J_m=\bigcup_{e=0}^{m-1} C_e,\qquad
T(g)=\sum_{j=1}^m(-1)^j g_j.
\]

Use the original carry, including both endpoint terms: \begin{equation}\label{eq:J.1}
\Delta_i=D_{i-1}+D_{i+n}-(a+1)D_i+\sum_{j=1}^m g_jD_{i+j}.
\end{equation} Literal admissibility means that every backward length-\(n\) block in both streams \(\Delta^+\) and \((-\Delta)^+\) is strictly lexicographically below \(b=(b_1,\ldots,b_n)\).

\Needspace{6\baselineskip}

\JournalStatement{Theorem}{J.1}{complete single-swap rigidity} For every \(g\in\mathcal J_m\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every mixed-sign periodic ternary word satisfying these full original backward lex bounds has least period two and is strictly alternating.
\item
  Such a word exists exactly when \begin{equation}\label{eq:J.2}
T(g)\ge 2-(-1)^n.
\end{equation}
\item
  Under the published periodic-word recognition theorem, the original intrinsic ball criterion on \(\mathcal J_m\) is therefore \begin{equation}\label{eq:J.3}
{\text{ball}\iff T(g)\le1-(-1)^n
         =2\,\mathbf1_{\{n\text{ odd}\}}.}
\end{equation}
\end{enumerate}

The periodic-word rigidity itself requires no sign-window assumption. The alternating witness in \eqref{eq:J.2} satisfies every length-\(n\) sign-window condition automatically. This is an exact classification on the stated union, not a claim about the entire parameter space, ambient balls, boundaries, or a classification of all rank cones.

\Needspace{5.2\baselineskip}
\subsection{A one-inversion Abel lemma}\label{04-single-swap-sub-2}
\JournalAfterHeadingtrue\JournalStatement{Lemma}{J.2}{} Let \(d_j\in\{-1,0,1\}\) have nonnegative prefix sums \(Q_r=\sum_{j=1}^r d_j\). Suppose the nonnegative weights satisfy \[
w_1\ge\cdots\ge w_{q-1}\ge w_{q+1}\ge w_q
\ge w_{q+2}\ge\cdots\ge w_s.
\] If \(\sum_jw_jd_j<0\), then \begin{equation}\label{eq:J.4}
Q_{q-1}=0,\qquad d_q=1,\qquad d_{q+1}=-1.
\end{equation} Indeed, Abel summation in the weight order obtained by swapping \(q,q+1\) expresses the sum as a nonnegative linear combination of ordered prefix sums. All are ordinary \(Q_r\ge0\), except \(Q_{q-1}+d_{q+1}\). Its negativity forces \(Q_{q-1}=0,d_{q+1}=-1\), using integrality. Then \(Q_{q+1}=d_q-1\ge0\) forces \(d_q=1\). The argument includes \(q=1\), with \(Q_0=0\). \qed

\Needspace{5.2\baselineskip}
\subsection{The original lex propagation lemma}\label{04-single-swap-sub-3}
\JournalAfterHeadingtrue\JournalStatement{Lemma}{J.3}{} Fix \(g\in C_e\) for \(1\le e\le m-1\), and set \(L=e+1\). Suppose \(D_i=-1\) and every future partial sum \[
Q_r=\sum_{j=1}^rD_{i+j}
\] is nonnegative. If \(D\) is literally admissible, there exists \(0\le h<e\) such that \begin{equation}\label{eq:J.5}
D_i=D_{i-1}=\cdots=D_{i-h}=-1,
\end{equation} \begin{equation}\label{eq:J.6}
Q_{e-h-1}=0,\qquad D_{i+e-h}=1,\qquad D_{i+e-h+1}=-1.
\end{equation} In particular, \(t=i+L-h\) is a future negative arrival at the same cumulative height as \(i\), and it is preceded by \(+1\).

\JournalProof{Proof.} Under the backward run \eqref{eq:J.5}, exact expansion of \eqref{eq:J.1} gives \begin{equation}\label{eq:J.7}
\Delta_{i-h}=b_{h+1}+1+D_{i-h-1}+R_h,\qquad
R_h=\sum_{r=1}^{m-h}g_{h+r}D_{i+r}+D_{i+n-h}.
\end{equation} The weights of \(R_h\) are \((g_{h+1},\ldots,g_m,1)\). For \(h\ge e\) they are nonincreasing and ordinary Abel summation gives \(R_h\ge0\). For \(h<e\), their sole possible inversion is at \(q=e-h,q+1\).

Read the positive digit block backward from \(i\). As long as \(R_h\ge0\), equation \eqref{eq:J.7} gives \(\Delta_{i-h}\ge b_{h+1}>0\). All earlier digits have equalled their bounds, so admissibility forces equality. Equality implies \(D_{i-h-1}=-1\) and \(R_h=0\), continuing the induction. If this happened through \(h=m\), the full length-\(n\) block would equal its bound, violating strict lex admissibility. Thus a first negative \(R_h\) occurs, necessarily with \(h<e\). Applying \eqref{eq:J.4} to it gives \eqref{eq:J.6}.

This uses the first negative residual, not the first strictly smaller digit, and hence retains every saturated endpoint. \qed

For \(g\in C_0\), all the residuals in \eqref{eq:J.7} are nonnegative. After a possible global sign reversal, choose a negative arrival at a minimum of the forward cumulative path, as in the next argument. Its future partial sums are nonnegative, so the same induction forces a forbidden full equality block. This excludes every mixed-sign word and recovers the published nonincreasing-gap safety statement directly from the original digit language.

\subsection{The period total must vanish}\label{04-single-swap-sub-4}

Reverse all signs, if necessary, so that the sum \(M\) of one period is nonnegative. This only exchanges the two digit streams. Rotate to put a negative entry first. The forward infinite cumulative path has a negative minimum. If \(M>0\), this minimum is visited only finitely many times. Choose its last negative arrival \(i\). All future partial sums from \(i\) are nonnegative, so \eqref{eq:J.6} produces a later negative arrival at the same minimum, a contradiction.

This uses the forward path, not a bounded two-sided cumulative path with positive drift. Hence \(M=0\).

\subsection{Finite minimum sets and unit excursions}\label{04-single-swap-sub-5}

Normalize the periodic cumulative heights \(P_i\) to minimum zero. Index modulo the word period and define \[
N=\{i:P_i=0,\ D_i=-1\},\qquad
\mathcal P=\{i\in N:D_{i-1}=1\}.
\] The set \(N\) is nonempty. By \eqref{eq:J.5}-\eqref{eq:J.6}, every \(i\in N\) maps to \begin{equation}\label{eq:J.8}
i+L-h\in\mathcal P
\quad\text{for some }0\le h<e.
\end{equation} Thus \(\mathcal P\ne\varnothing\). For \(i\in\mathcal P\), the preceding entry is positive, so the backward negative run \eqref{eq:J.5} forces \(h=0\). Hence \(\mathcal P+L\subseteq\mathcal P\); finite bijective translation implies \begin{equation}\label{eq:J.9}
\mathcal P+L=\mathcal P.
\end{equation} For any \(i\in N\), \eqref{eq:J.8}-\eqref{eq:J.9} imply \(i-h\in\mathcal P\). But the backward run gives \(P_{i-h}=P_i+h=h\), whereas membership in \(\mathcal P\) gives height zero. Therefore \(h=0\), and \begin{equation}\label{eq:J.10}
N=\mathcal P,\qquad N+L=N.
\end{equation}

Every negative arrival at the minimum is preceded by a positive entry. Every genuine excursion above the minimum therefore has length exactly two: its last two steps are \(+1,-1\), and two steps before its end the height is already zero. A longer excursion would have returned earlier. Thus every nonzero excursion is \(+1,-1\), heights lie in \(\{0,1\}\), and zeros can occur only at height zero. In particular, \begin{equation}\label{eq:J.11}
D_i=-1\iff i\in N,\qquad D_i=1\iff i+1\in N.
\end{equation}

\subsection{Mirroring forces strict period two}\label{04-single-swap-sub-6}

For \(i\in N\), \(p=i-1\) is a positive arrival at global maximum one. Apply the same original propagation lemma to \(-D\) at \(p\). The original preceding entry cannot be \(+1\), since consecutive positive entries are impossible for a binary height path. Hence the mirrored backward run again has \(h=0\), yielding \[
D_{p+e}=-1,\qquad D_{p+e+1}=1.
\] By \eqref{eq:J.11}, \(i+L-2\in N\). Equation \eqref{eq:J.10} now gives \(i-2\in N\), and finite translation implies \begin{equation}\label{eq:J.12}
N-2=N.
\end{equation}

If the word period is odd, translation by two has a single orbit and \eqref{eq:J.12} would make \(N\) all indices, impossible. If the word period is even, it has exactly two parity orbits. The nonempty \(N\) contains a full orbit. It cannot contain both because every member of \(N\) is preceded by a positive entry. Thus \(N\) is exactly one parity class. Equation \eqref{eq:J.11} makes \(D\) strictly alternating, with least period two.

For even \(e\), \(L\) is odd, and \(N+L=N\) is incompatible with a single parity class. Such cones are therefore wholly safe. For odd \(e\), the only remaining candidate is the alternating word.

\subsection{Exact original test of the alternating word}\label{04-single-swap-sub-7}

Let \(D\) alternate, so \(D_{i-1}=-D_i\), \(D_{i+n}=(-1)^nD_i\), and \(\sum_jg_jD_{i+j}=T(g)D_i\). The original carry is \phantomsection\label{loc:eq:J.13}\[
\Delta_i=-dD_i,\qquad d=a+2-(-1)^n-T(g).
\] Since \(T(g)\le\sum g_j=a-1\), \(d\ge3-(-1)^n>0\). The relevant digit blocks alternate \(d,0,d,0,\ldots\). They are strictly lexicographically below \(b\) exactly when \(d\le a\): if \(d=a\), the second digit is zero and \(b_2\ge1\), so strictness holds. Thus the exact danger condition is \(T(g)\ge2-(-1)^n\), proving \eqref{eq:J.2}-\eqref{eq:J.3}. In particular, the integer endpoint is included on the unsafe side exactly as stated; no homogeneous approximation is used.

\subsection{Exact generating function on the proved union}\label{04-single-swap-sub-8}

Let \(G_0(z)=z^m/\prod_{j=1}^m(1-z^j)\), and write sorted positive gaps as \(h_j=1+\sum_{k=j}^m u_k\), \(u_k\ge0\). Swapping positions \(e,e+1\) gives \(C_e\). Its strict part outside \(C_0\) has \(u_e\ge1\), contributing \(z^eG_0(z)\). These strict parts are pairwise disjoint.

For odd \(e\), direct substitution gives \[
T=u_e-\sum_{\substack{k\le m\\k\text{ odd},\,k\ne e}}u_k
-\mathbf1_{\{m\text{ odd}\}}.
\] Put \(c=1\) for odd \(m\), and \(c=2\) for even \(m\). The unsafe part is exactly \[
u_e\ge\sum_{\substack{k\le m\\k\text{ odd},\,k\ne e}}u_k+c+1.
\] Its generating function is \phantomsection\label{loc:eq:J.14}\[
H_e(z)=
\frac{z^{m+e(c+1)}}{
(1-z^e)
\prod_{\substack{k\le m\\k\text{ even}}}(1-z^k)
\prod_{\substack{k\le m\\k\text{ odd},\,k\ne e}}(1-z^{k+e})}.
\] Every even \(e\) cone is safe. Therefore the exact generating function for distinct safe vectors in \(\mathcal J_m\) is \begin{equation}\label{eq:J.15}
{
G_{\mathcal J_m,\mathrm{safe}}(z)=
(1+z+\cdots+z^{m-1})G_0(z)
-\sum_{\substack{1\le e\le m-1\\e\text{ odd}}}H_e(z).}
\end{equation} The number at \(b_1=N\) is its coefficient of \(z^{N-1}\); the number at \(b_1\le N\) is the coefficient of \(z^{N-1}\) after division by \(1-z\).

\subsection{Closed density formula and conditional asymptotics}\label{04-single-swap-sub-9}

Relative to all nonnegative gap directions, each rank cone has volume \(1/m!\). For odd \(e\), the relative unsafe fraction inside its cone is \[
\rho_e=\prod_{\substack{k\le m\\k\text{ odd},\,k\ne e}}\frac{k}{k+e}.
\] Hence the exact contribution of the safe part of \(\mathcal J_m\) is \phantomsection\label{loc:eq:J.16}\[
\beta_m=\frac{m-\sum_{e\text{ odd},\,e<m}\rho_e}{m!}.
\] This simplifies to \[
{\beta_1=1,\qquad\beta_2=\frac12,}
\] \begin{equation}\label{eq:J.17}
{\beta_{2r}=
\frac{1-(\binom{2r}{r}-2)/(4^r(r-1))}{(2r-1)!}\quad(r\ge2),}
\end{equation} \begin{equation}\label{eq:J.18}
{\beta_{2r+1}=
\frac{1-(\binom{2r}{r}-1)/(r4^r)}{(2r)!}\quad(r\ge1).}
\end{equation} For a direct telescoping proof, put \(R=\lceil m/2\rceil\), \(s=(e+1)/2\), and \(t=\lfloor m/2\rfloor\). Then \[
\rho_e=\frac{2(1/2)_R}{(s)_R},\qquad
\sum_{s=1}^{t}\frac1{(s)_R}
=\frac1{R-1}\left(\frac1{(R-1)!}-\frac1{(t+1)_{R-1}}\right)
\] for \(R>1\); the two smallest dimensions are immediate. Here \((x)_k=x(x+1)\cdots(x+k-1)\).

The density of the whole ball locus therefore satisfies \(\delta_{m+1}\ge\beta_m\). Equations \eqref{eq:J.17}-\eqref{eq:J.18} are exact for the stated proved family; they are not asserted equal to the full ball density.

The whole domain \(\mathcal J_m\) has mass \(m/m!=1/(m-1)!\). Its conditional safe proportion is therefore \phantomsection\label{loc:eq:J.19}\[
p_m=(m-1)!\beta_m,\qquad
1-p_m\sim\sqrt{\frac8\pi}\,m^{-3/2}.
\] Indeed \(\binom{2r}{r}/4^r\sim(\pi r)^{-1/2}\), and the denominators in the two parity formulas are \(r-1\) and \(r\); the subtracted constants are exponentially negligible. This is a conditional limit inside \(\mathcal J_m\), whose absolute mass still decays factorially.

All denominator exponents in \eqref{eq:J.15} are at most \(2m-1\). Thus the cumulative count is eventually a quasipolynomial of degree \(m\), with period dividing \(\operatorname{lcm}(1,\ldots,2m-1)\) and leading coefficient \(\beta_m/m!\). The least common multiple of the actual denominator exponents gives a possibly smaller sufficient period.

\subsection{Even-swap subfamily and limitation}\label{04-single-swap-sub-10}

The subfamily \(C_0\cup C_2\cup C_4\cup\cdots\) is wholly safe and has \[
G(z)=\frac{z^m(1+z^2+\cdots+z^{2\lfloor(m-1)/2\rfloor})}
{\prod_{j=1}^m(1-z^j)},\qquad
\text{density}=\frac{\lceil m/2\rceil}{m!}.
\] Two swaps cannot simply be combined. The explicit vector \(g=(53,52,51,22,50,10,21)\), of rank order \((1,2,3,5,4,7,6)\), admits \(D=(-1,1,-1,1,0)\) with \(b_1=260\) and original carries \((253,-224,245,-255,-19)\). All carry magnitudes are below \(b_1\), so it is a genuine full-lex dangerous word. The proof does not use or assert convexity of the complete ball locus.

\section{Classification of universally safe ordinary order cones}\label{sec-05-universal-orders}

\subsection{Main theorem}\label{05-universal-orders-sub-1}

Let \(m=n-1\ge1\), and let \(\pi\) be a permutation of \(1,\ldots,m\). Its ordinary weak rank cone is \[
C_\pi=\{g\in\mathbb Z_{\ge1}^m:
              g_{\pi_1}\ge\cdots\ge g_{\pi_m}\}.
\] Call this cone universally safe if \textbf{every} one of its positive integer points has no complete original dangerous periodic word.

\JournalStatement{Theorem}{U.1}{universal order cones} The following are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(C_\pi\) is universally safe.
\item
  \(\pi\) is the natural order, or the natural order with exactly one adjacent swap at an even position \(e\), \(2\le e\le m-1\).
\end{enumerate}

Every other permutation has an explicit counterexample with all of the following quantitative properties:

\begin{itemize}
\tightlist
\item
  its gap vector is a positive integer point in the \textbf{strict interior} of \(C_\pi\);
\item
  a displayed dangerous word has a supplied period \(p\le2m-2\);
\item
  every original carry digit has magnitude strictly below the first coefficient \(b_1\), so the full original lex inequalities are verified at their first digit;
\item
  writing \(\tau_m=m(m+1)/2\), every gap is at most \begin{equation}\label{eq:U.1}
R_m^{\mathrm{ord}}=(\tau_m+4)(2m+3)+m.
\end{equation}
\end{itemize}

In particular the bad point has gaps \(O(m^3)\), and \(b_1\le1+mR_m^{\mathrm{ord}}=O(m^4)\). There are exactly \(\lceil m/2\rceil\) universally safe ordinary rankings. Their proportion among the \(m!\) rankings, and the simplex mass of their whole-cone union, are both \begin{equation}\label{eq:U.2}
{\frac{\lceil m/2\rceil}{m!}}.
\end{equation}

The unsafe conclusion is existential: it constructs one unsafe point of each other rank cone. It does not say every point of that cone is unsafe, or bound the shortest dangerous period at every unsafe parameter. The intrinsic-ball interpretation uses the published recognition equivalence. The safe direction follows from the complete original single-exchange theorem in Section \hyperref[sec-04-single-swap]{Complete original rigidity under one adjacent exchange}. The necessity proof below constructs strict counterexamples in every remaining order cone.

\subsection{Kernels, constant baselines, and original certificates}\label{05-universal-orders-sub-2}

For a rank prefix \(A=\{\pi_1,\ldots,\pi_k\}\), write \[
K_A(D)_i=\sum_{j\in A}D_{i+j},\qquad
 \omega_A(i)=D_iK_A(D)_i\quad(D_i\ne0).
\] A vector \(g=\mathbf1+\lambda\mathbf1_A+\mu\mathbf1_J\), with \(\lambda,\mu\ge0\) and nested rank prefixes \(A\subseteq J\), is weakly ordered by \(\pi\). Omitting a coefficient permits a single-prefix construction.

If the nonzero signs alternate cyclically, normalize cumulative heights to \(H_i\in\{0,1\}\), with \(D_i=H_i-H_{i-1}\). At a nonzero center, \begin{equation}\label{eq:U.3}
D_i\sum_{j=1}^rD_{i+j}
 =D_i(H_{i+r}-H_i)\in\{-1,0\}
 \quad(r\ge0).
\end{equation} For an arbitrary ternary word the same expression has absolute value at most \(r\). Thus a kernel margin of one can be protected against the constant baseline by weight two in the binary-height case, or by weight \(m+1\) in the general case.

All our base points have integer margins at least one. Set \begin{equation}\label{eq:U.4}
r_{\pi_k}=m-k+1,\qquad
 \widehat g=(\tau_m+4)g+r.
\end{equation} Then \(\widehat g_{\pi_1}>\cdots>\widehat g_{\pi_m}\), and every new signed margin is at least four, since the perturbation changes a signed margin by at most \(\sum r_j=\tau_m\).

Put \(a=1+\sum\widehat g_j\), \(n=m+1\), and \phantomsection\label{loc:eq:U.5}\[
\Delta_i=D_{i-1}+D_{i+n}-(a+1)D_i+
                    \sum_{j=1}^m\widehat g_jD_{i+j}.
\] Every constructed word has both signs in every \(m\)-window. At a nonzero center \(\sigma=D_i\), the signed weighted sum therefore lies between 4 and \(\sum\widehat g_j-2=a-3\). It follows that \[
-(a-1)\le\sigma\Delta_i\le-2.
\] At a zero center the weighted sum has magnitude at most \(\sum\widehat g_j-2\), so the two endpoints still leave \(|\Delta_i|\le a-1\). Hence every digit magnitude is strictly below \(a\). This proves the complete original predicate, including both endpoint terms and every backward lex block.

\subsection{A first-jump prefix: all cases except one resonance}\label{05-universal-orders-sub-3}

Suppose a rank prefix is \begin{equation}\label{eq:U.6}
A=\{1,\ldots,k-1,j\},\qquad k<j\le m,\quad h=j-k.
\end{equation} If \(h=1\) and \(j\) is even, or if \(h\ge2\) and \(j\ne2h+1\), this prefix forces a strict raw unsafe point.

Choose \(s\ge1\) with \begin{equation}\label{eq:U.7}
s(h+1)\le j\le2sh,
\end{equation} and \(a_1,\ldots,a_s\in[1,h]\cap\mathbb Z\) with \(\sum a_i=j-sh\). Put alternating nonzero signs around a period-\(j\) circle, with successive opposite gaps \[
a_1,h,a_2,h,\ldots,a_s,h.
\] Every gap is at most \(h\), and every two adjacent gaps sum to more than \(h\). Thus the previous \(h\) positions contain exactly one nonzero symbol, of opposite sign, at every nonzero center.

The period total is zero. Since the residues omitted from \eqref{eq:U.6} are exactly \(k,\ldots,j-1\), periodicity gives \phantomsection\label{loc:eq:U.8}\[
K_A(D)_i=-\sum_{r=1}^hD_{i-r}=D_i.
\] So all kernel margins are exactly one. The vector \(g=\mathbf1+2\mathbf1_A\) has all margins at least one by \eqref{eq:U.3}, in every ambient \(m\ge j\). Its period is at most \(m\), so every \(m\)-window contains both signs. Apply \eqref{eq:U.4}.

For \(h=1\), \eqref{eq:U.7} is possible exactly for even \(j\). For \(h\ge2\), the integer intervals \([s(h+1),2sh]\) cover every \(j\ge h+1\) except \(j=2h+1\): the only gap is between the first two intervals, and from the second onward the next lower endpoint exceeds the preceding upper endpoint by at most one.

Thus the only unexcluded first-jump shapes are an even adjacent swap (\(h=1,\ j\) odd) and the resonant prefix \begin{equation}\label{eq:U.9}
A=\{1,\ldots,h,P\},\qquad P=2h+1,\quad h\ge2.
\end{equation}

\subsection{Every resonant prefix is defeated by its next rank entry}\label{05-universal-orders-sub-4}

The prefix \eqref{eq:U.9} has size \(h+1<P\le m\), so it always has a next rank entry \(q\). Put \(J=A\cup\{q\}\). We treat every possible \(q\).

\subsubsection{\texorpdfstring{The middle range \(h+2\le q\le2h\)}{The middle range h+2\textbackslash le q\textbackslash le2h}}\label{05-universal-orders-sub-5}

Let \(r=P-q\), so \(1\le r\le h-1\). In period \(P\), put plus signs at \(0,r\), a minus sign at \(r+1\), and zeros elsewhere. At these three centers, in order, the margins of \(A\) are \[
(1,0,1).
\] Adding \(q\) adds the symbol at backward distance \(r\). It contributes one at the second positive center, zero at the first, and minus one at the negative center only when \(r=1\). Thus the margins of \(J\) are \[
(1,1,0)\quad(r=1),\qquad (1,1,1)\quad(r>1).
\] The sum of the two kernels has all margins at least one.

This word has period total one, so we do not use the binary-height baseline bound. Instead take \phantomsection\label{loc:eq:U.10}\[
g=\mathbf1+(m+1)(\mathbf1_A+\mathbf1_J).
\] The constant kernel changes a signed margin by at most \(m\), leaving margin at least one. The supplied period \(P\le m\) guarantees both signs in every \(m\)-window. Apply \eqref{eq:U.4}.

\subsubsection{\texorpdfstring{The next entry is \(q=h+1\)}{The next entry is q=h+1}}\label{05-universal-orders-sub-6}

If \(h\) is odd, then \(h\ge3\) and \[
J=\{1,\ldots,h+1,P\}
\] is itself a first-jump prefix of the preceding first-jump construction, with \(k'=h+2\), \(j'=P\), \(h'=h-1\ge2\), and \(j'\ne2h'+1\). The existing one-prefix construction applies.

If \(h\) is even, use the period-\(P\) word \[
D=(1,-1,\ldots,1,-1,0)
\] with \(2h\) alternating nonzero entries. If the next zero from a nonzero center is at distance \(z\), the margin of \(A\) is zero for \(z\le h\) and one for \(z>h\). The added symbol at distance \(h+1\) has normalized value \(1,0,-1\) according as \(z<h+1,\ z=h+1,\ z>h+1\). Consequently \[
\omega_A(i)+\omega_J(i)=
 \begin{cases}2,&z=h+1,\\1,&z\ne h+1.\end{cases}
\] Take \(g=\mathbf1+2(\mathbf1_A+\mathbf1_J)\), use \eqref{eq:U.3}, and apply \eqref{eq:U.4}. Again \(P\le m\) gives the sign-window condition.

\subsubsection{\texorpdfstring{The next entry is \(q>P\)}{The next entry is q\textgreater P}}\label{05-universal-orders-sub-7}

Use a two-spike word of period \(q\), with plus at zero and minus at \(d\), where \phantomsection\label{loc:eq:U.11}\[
d=\begin{cases}
 h+2,&q=3h+2,\\
 h+1,&q\ne3h+2.
 \end{cases}
\] Both \(d\) and \(q-d\) lie outside \(J=A\cup\{q\}\). Indeed \(h+1\notin A\), and the only way \(q-h-1\ge h+1\) could belong to \(A\) is \(q-h-1=P\), namely \(q=3h+2\). In that case the replacement parts are \(h+2\) and \(2h\), both strictly between \(h\) and \(P\).

The kernel \(J\) has residue-zero weight one and zero weight at both opposite residues. Both pulse margins are therefore exactly one. A two-spike word has binary cumulative height, so \(g=\mathbf1+2\mathbf1_J\) has margins at least one by \eqref{eq:U.3}. Since \(q\le m\), every \(m\)-window contains both signs. Apply \eqref{eq:U.4}.

This completes every successor case. There is no remaining central resonance or exceptional ambient order.

\subsection{An even adjacent swap must be closed immediately}\label{05-universal-orders-sub-8}

Write \(E_e=\{1,\ldots,e-1,e+1\}\), with \(e\ge2\) even. Suppose \(E_e\) is a rank prefix and the next rank entry is not \(e\). It must be some \(j>e+1\). Put \(J=E_e\cup\{j\}\). Every such successor gives a strict raw obstruction.

\subsubsection{The two-spike range}\label{05-universal-orders-sub-9}

If \(j\ge2e\) and \(j\ne2e+1\), use period \(j\) and opposite gaps \(e,j-e\). Both are absent from \(J\): the index \(e\) is missing, and the only exceptional value \(j-e=e+1\) was excluded. The kernel \(J\) therefore gives both nonzero-center margins one. Use \(g=\mathbf1+2\mathbf1_J\), \eqref{eq:U.3}, and \eqref{eq:U.4}. Its period \(j\le m\) supplies both signs in every \(m\)-window.

\subsubsection{\texorpdfstring{An even successor \(e+2\le j\le2e-2\)}{An even successor e+2\textbackslash le j\textbackslash le2e-2}}\label{05-universal-orders-sub-10}

This range is empty for \(e=2\). Otherwise let \[
U=(1,-1,\ldots,1,0)
\] have length \(e\), with \(e-1\) alternating nonzero entries, and take \(D=(U,-U)\), of supplied period \(2e\). It has binary height, and its same-sign return distances are at most three, hence at most \(m\).

Using its antiperiod \(e\), the \(E_e\)-kernel margin is \[
\omega_{E_e}(i)=-D_iD_{i+1}.
\] This is one at every internal nonzero center and zero at the last nonzero center of each half. At either last center, the even shift \(j\in[e+2,2e-2]\) lands on a symbol of the same sign. Thus \(J\) has margin one at the two endpoints. At every internal center its margin is at least \(1-1=0\).

Consequently \(g=\mathbf1+2\mathbf1_{E_e}+2\mathbf1_J\) has all margins at least one by \eqref{eq:U.3}. Apply \eqref{eq:U.4}. Here \(2e\le2m-4\).

\subsubsection{\texorpdfstring{An odd successor \(e+3\le j\le2e+1\)}{An odd successor e+3\textbackslash le j\textbackslash le2e+1}}\label{05-universal-orders-sub-11}

Let \(h=j-e\), an odd integer in \([3,e+1]\). In period \(j\), place plus signs at \(0,h-1\), a minus sign at \(h\), and zeros elsewhere. Its total is one. The omitted residues of \(J\), read backwards, are \(\{1,\ldots,h-2,h\}\), so \phantomsection\label{loc:eq:U.12}\[
K_J(D)_i=1-\sum_{r=1}^{h-2}D_{i-r}-D_{i-h}.
\] The negative center and the positive center \(h-1\) both have margin one. The positive center zero also has margin one unless \(h=e+1\), when its margin is zero. These claims follow directly from the three support positions: the negative center sees the two positives at backward distances \(1,h\); at \(h-1\), the other positive lies at the omitted distance \(h-1\).

In the sole zero-margin case, the future word from center zero has a positive entry at distance \(e\), a negative entry at distance \(e+1\), and the next positive at the full period. All its future partial sums are nonnegative, and each full period adds one. Since \(m\ge j\), the constant kernel has a strictly positive sum there.

Take \(g=\mathbf1+(m+1)\mathbf1_J\). The other kernel margins are one, while the constant term has magnitude at most \(m\), so every total margin is at least one. The period is at most \(m\). Apply \eqref{eq:U.4}.

The three subcases cover every \(j>e+1\). Thus an even adjacent exchange can occur in a universally safe ranking only if its missing entry \(e\) comes immediately next.

\subsection{Two closed even exchanges are impossible}\label{05-universal-orders-sub-12}

Suppose two rank prefixes satisfy \[
A_e=E_e,\quad A_f=E_f,\qquad2\le e<f\le m-1,\quad e,f\text{ even}.
\] Take \begin{equation}\label{eq:U.13}
g=\mathbf1+2\mathbf1_{E_e}+6\mathbf1_{E_f}.
\end{equation} Let the length-\(f\) half-word contain \(f-e+1\) alternating nonzero entries, starting and ending positive, followed by \(e-1\) zeros. Append its negative half. The supplied period is \(2f\).

The word has binary height and antiperiod \(f\). The \(E_f\) margin is one at internal nonzero centers and zero at the two last nonzero centers of the halves. At those two centers, the \(E_e\) margin is one: the next \(e-1\) entries vanish and the entry at distance \(e+1\) has the center's sign. Everywhere else the \(E_e\) margin is at least \(-2\), by \eqref{eq:U.3} plus one individual symbol.

Thus \eqref{eq:U.13} has margin at least \(-1+2=1\) at the endpoints, and at least \(-1-4+6=1\) internally. Its same-sign return distances are at most \(e+1<f+1\le m\), proving the sign-window requirement. Apply \eqref{eq:U.4}. The supplied period obeys \(2f\le2m-2\).

The displayed word itself has least period \(2f\): its two maximal zero runs can only be fixed or exchanged by a period shift, and shifting by \(f\) negates the nonzero symbols. This does not assert that no other shorter dangerous word exists at the constructed parameter.

\subsection{The deterministic scan proves the full classification}\label{05-universal-orders-sub-13}

Scan the permutation from left to right. The induction invariant is that the entries already consumed form exactly the set \(\{1,\ldots,k-1\}\). Previously consumed blocks may be fixed positions or \textbf{closed} adjacent exchanges; a closed exchange changes their order but not this set.

If \(\pi_k=k\), consume it. Otherwise \(j=\pi_k>k\), and the current rank prefix is exactly \[
\{1,\ldots,k-1,j\}.
\] The first-jump construction produces an obstruction except for an even adjacent exchange or a resonant prefix. The resonant-prefix analysis excludes every resonant prefix using the next rank entry. Hence a universally safe ranking must have \(k\) even and \(\pi_k=k+1\).

The unfinished-exchange analysis then forces \(\pi_{k+1}=k\). Consume this closed pair and continue at \(k+2\), restoring the invariant. If two such pairs occur, their rank-prefix sets are \(E_e,E_f\): all earlier complete pairs leave the earlier prefix sets unchanged. The two-exchange construction gives an obstruction.

Thus at most one closed even exchange can occur, and no other deviation is possible. This proves necessity. The original single-exchange theorem proves sufficiency for the natural order and each single even exchange, including every weak equality face.

The case \(m=1\) has only the natural permutation, so there is no bad ranking. For \(m=2\), the only bad permutation is \((2,1)\); the first-jump construction uses the alternating period-two word. For example, its strictified point is \(g=(8,23)\), with \(b=(32,24,1)\) and carries \((-20,20)\). It satisfies the same period and coordinate bounds.

\subsection{Uniform size of the certificates}\label{05-universal-orders-sub-14}

Every base construction has the form \[
g=\mathbf1+\lambda\mathbf1_A+\mu\mathbf1_J
\] for at most two nested rank prefixes. The relevant base-coordinate maxima and periods are:

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Construction & Maximum base coordinate & Supplied period \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
First jump or two-spike word & \(3\) & at most \(m\) \\
Resonant middle successor & \(2m+3\) & \(2h+1\le m\) \\
Resonant even-\(h\) chain & \(5\) & \(2h+1\le m\) \\
Unfinished even successor & \(5\) & \(2e\le2m-4\) \\
Unfinished odd successor & \(m+2\) & at most \(m\) \\
Two even exchanges & \(9\) & \(2f\le2m-2\) \\
\end{longtable}
\endgroup

The last case requires \(m\ge5\), so \(9\le2m+3\) there. The odd-\(h\) resonant successor reduces to the first row. Thus every bad ranking has a base vector bounded by \(2m+3\), and \eqref{eq:U.4} proves \eqref{eq:U.1}.

The constructions can be made deterministic. In \eqref{eq:U.7} take \(s=\lceil j/(2h)\rceil\) and write \(j-sh\) as a sum of \(s\) integers in \([1,h]\), as the inequalities in that case permit. Reading the permutation from the left selects the first applicable obstruction; the preceding construction then gives its word and a strictly ordered integer vector.

The estimate concerns an obstruction to \emph{universal safety of a ranking}. It neither decides the safety of every parameter in a bad rank cone, nor gives a uniform short-period theorem for every unsafe parameter.

\subsection{Consequences and exact certificates}\label{05-universal-orders-sub-15}

The whole-cone safe family is maximal among unions of complete universally safe ordinary rank cones. Its exact integer generating function remains \[
\frac{z^m(1+z^2+\cdots+z^{2\lfloor(m-1)/2\rfloor})}
      {\prod_{j=1}^m(1-z^j)}.
\] The new classification establishes that no further complete ordinary ranking can be added. The full ball locus also contains safe portions of other rank cones; its complete parameter density is not asserted to equal \eqref{eq:U.2}.

For \(1\le m\le7\), every permutation also admits direct verification of the classification: in each unsafe case one substitutes the constructed word into the original carry inequalities, checks its period and strict ranking, and checks \eqref{eq:U.1}.

No exhaustive original raw graph is needed: an explicitly displayed word that passes the independent original word predicate is a complete counterexample certificate. The finite certificates verify the formulas in these dimensions; the all-order statement follows from the constructions and permutation argument above.

\section{Superincreasing priorities and additive deletion}\label{sec-06-priority}

\subsection{The priority regime}\label{06-priority-sub-1}

This section classifies homogeneous safety throughout each strictly superincreasing cone. It supplies an original integer classification with fixed clearance, but does not classify arbitrary positive weights.

Let \(\pi\) be a permutation of \(\{1,\ldots,m\}\), and let \(r(j)\) be the position of \(j\) in \(\pi\). Define \phantomsection\label{loc:eq:P.1}\[
\mathcal S_\pi=\left\{g>0:
g_{\pi_k}>\sum_{\ell>k}g_{\pi_\ell}\quad(1\le k\le m)\right\}.
\] Every nonzero signed sum has the sign of its first nonzero summand in priority order. Hence the homogeneous condition \begin{equation}\label{eq:P.2}
D_i\sum_{j=1}^mg_jD_{i+j}>0\quad(D_i\ne0)
\end{equation} means that the first nonzero future symbol in priority order has the same sign as its center. A homogeneous dangerous word also has both signs in every \(m\)-window.

Define modular cover, abbreviated MC, by requiring that the indices preceding each \(j\) represent every nonzero residue modulo \(j\), up to sign. Define the additive-pair condition, abbreviated AP, by \begin{equation}\label{eq:P.3}
r(a+b)>\min\{r(a),r(b)\}
\quad(a,b\ge1,\ a+b\le m).
\end{equation} Equivalently, for \(1\le d<j\), at least one of \(d,j-d\) precedes \(j\). It suffices to test \(d\le\lfloor j/2\rfloor\). On \(\mathcal S_\pi\), this is equivalent to \phantomsection\label{loc:eq:P.4}\[
g_{a+b}<\max\{g_a,g_b\}\quad(a,b\ge1,\ a+b\le m).
\]

\subsection{Modular cover and additive deletion}\label{06-priority-sub-2}

A subset \(U\subseteq\{1,\ldots,m\}\) is truncated-additively closed if \(x,y\in U\) and \(x+y\le m\) imply \(x+y\in U\); equal summands are allowed.

\JournalStatement{Lemma}{P.1}{} MC and AP are equivalent. They also hold exactly when deleting entries in order \(\pi\) always deletes an element that is not the sum of two still-present elements.

\JournalProof{Proof.} AP implies MC: either the earlier \(d\) represents \(d\) modulo \(j\), or the earlier \(j-d\) represents \(-d\). Conversely, assume MC. Before a deletion of \(j\), let \(U\) be the remaining set. Initially \(U=\{1,\ldots,m\}\) is truncated-additively closed. Suppose inductively that it is closed and that \(j=x+y\) for \(x,y\in U\). Then \(0<x,y<j\). Every positive representative at most \(m\) of \(x\) or \(-x\) modulo \(j\) is respectively \(x+kj\) or \(y+kj\), \(k\ge0\). Closure places all these representatives in \(U\), contradicting MC because none has yet been deleted. Therefore \(j\) is indecomposable. Removing it preserves closure: the only possible new failure would have sum \(j\). Induction proves the deletion rule, which says precisely that \(d,j-d\) cannot both remain when \(j\) is deleted. This is AP. \qed

Adding zero and all integers greater than \(m\) to any such \(U\) gives a numerical semigroup. Only elementary additive closure is used here.

\Needspace{5.2\baselineskip}
\subsection{The first-failure pulse}\label{06-priority-sub-3}
\JournalAfterHeadingtrue\JournalStatement{Lemma}{P.2}{} If AP fails, let \(j\) be its first failing entry in priority order. Choose \(1\le d<j\) such that both \(d,j-d\) occur after \(j\). The \(j\)-periodic word with \(1\) at residue zero, \(-1\) at residue \(d\), and zeros elsewhere is homogeneous dangerous throughout \(\mathcal S_\pi\).

\JournalProof{Proof.} Before the first failure, the undeleted set is truncated-additively closed and contains \(j,d,j-d\). Thus all positive representatives at most \(m\) of residues \(0,d,-d\) remain: these are positive multiples of \(j\), \(d+kj\), and \(j-d+kj\). Every lag preceding \(j\) therefore hits zero from either nonzero center. Lag \(j\) hits the same sign and is the first nonzero lag at both centers, proving \eqref{eq:P.2}. Since \(j\le m\), every \(m\)-window contains both signs. \qed

The first failure is selected in priority order; no graph search or unknown period bound enters this construction.

\subsection{Preferred-successor graphs}\label{06-priority-sub-4}

Let \(S\subset\mathbb Z\) be periodic of period \(P\), with some support point in \(\{x+1,\ldots,x+m\}\) for every \(x\in S\). Set \begin{equation}\label{eq:P.5}
F(x)=x+j(x),\qquad
j(x)=\text{the first lag in }\pi\text{ with }x+j(x)\in S.
\end{equation} This gives a finite functional graph modulo \(P\). The positive integer lag is retained even when it exceeds \(P\), so the lifted map moves right.

\JournalStatement{Lemma}{P.3}{} A homogeneous dangerous word exists in \(\mathcal S_\pi\) if and only if some graph \eqref{eq:P.5} has at least two distinct directed cycles.

\JournalProof{Proof.} For a dangerous word, \(F\) preserves sign. Each nonempty finite sign class therefore contains a cycle. Conversely, retain just two distinct cycles \(A,B\). Their targets remain, and deleting other vertices cannot introduce an earlier-priority target, so their selected edges are unchanged. Color the cycles with opposite signs. Each cycle has chronological support gaps at most \(m\). This is immediate if \(P\le m\); if \(P>m\), a larger gap would leave its left endpoint without a vertex of its own cycle in the next \(m\) positions, contradicting its selected cycle edge. Thus every \(m\)-window sees both cycles. The selected edges preserve the assigned signs, proving \eqref{eq:P.2}. \qed

\Needspace{5.2\baselineskip}
\subsection{Crossing-edge descent}\label{06-priority-sub-5}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{P.4}{} If \(\pi\) satisfies AP, every graph \eqref{eq:P.5} has at most one directed cycle.

\JournalProof{Proof.} Suppose two cycles \(A,B\) exist. Lift their vertex sets to disjoint periodic subsets \(\widetilde A,\widetilde B\subset\mathbb Z\), each preserved by \(F\), whose steps are positive and at most \(m\). Call an edge of one set crossing if its open interval contains a point of the other set. A crossing edge exists: a lifted orbit in \(\widetilde A\) eventually passes a chosen later point of \(\widetilde B\) and cannot land on it.

Choose a crossing edge of smallest rank among both cycles. Interchanging their names if necessary, write \(c=F(a)=a+j\), with \(a,c\in\widetilde A\), and put \(r=r(j)\). The finite set \(T=\widetilde B\cap(a,c)\) is nonempty. For \(b=a+d\in T\), lag \(d\) is available at \(a\); selection of \(j\) forces \(r(d)>r\). Applying AP to \(j=d+(j-d)\), then considering the available target \(c\) from \(b\), yields \phantomsection\label{loc:eq:P.6}\[
r(j-d)<r,\qquad r(j(b))\le r(j-d)<r.
\] The endpoint \(F(b)\in\widetilde B\) cannot equal \(c\). If \(F(b)>c\), its edge crosses \(c\) and has smaller rank, contradicting the choice. Therefore \(b<F(b)<c\). The map \(F\) thus strictly increases every element of the finite nonempty set \(T\) while mapping it into itself, impossible at its largest element. \qed

All intervals are in the integer lift. This includes multiple windings, lags exceeding \(P\), and cycles with different lengths or winding numbers.

\Needspace{5.2\baselineskip}
\subsection{The complete priority criterion}\label{06-priority-sub-6}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{P.5}{} For every \(m\) and \(\pi\), the following are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\pi\) satisfies MC.
\item
  \(\pi\) satisfies AP.
\item
  Every periodic preferred-successor graph has at most one cycle.
\item
  No homogeneous dangerous word exists anywhere in \(\mathcal S_\pi\).
\item
  No homogeneous dangerous two-support pulse exists anywhere in \(\mathcal S_\pi\).
\end{enumerate}

When these fail, the single pulse supplied by Lemma~\ref{thm:P.2} has period at most \(m\) and works throughout \(\mathcal S_\pi\).

\JournalProof{Proof.} Lemma~\ref{thm:P.1} gives \(1\iff2\); Theorem~\ref{thm:P.4} gives \(2\Rightarrow3\); Lemma~\ref{thm:P.3} gives \(3\iff4\); \(4\Rightarrow5\) is immediate; and Lemma~\ref{thm:P.2} gives the contrapositive of \(5\Rightarrow2\). \qed

Thus the graph-free arithmetic test in this regime is \phantomsection\label{loc:eq:P.7}\[
g_j<\min_{1\le d\le\lfloor j/2\rfloor}\max\{g_d,g_{j-d}\}
\quad(2\le j\le m).
\] The strict superincreasing hypothesis cannot be removed. For example, \(g=(13,11,3,9)\) has priority \((1,2,4,3)\) satisfying AP, but \(T(g)=4\ge3\) makes the original alternating word dangerous at \(n=5\). This point is outside \(\mathcal S_\pi\), although it lies in the first-row-relaxed tail domain.

\subsection{Original integer safety with clearance two}\label{06-priority-sub-7}

The necessary first-digit bound for an original dangerous word is \begin{equation}\label{eq:P.8}
|\Delta_i|\le b_1,\qquad
\Delta_i=D_{i-1}+D_{i+m+1}-(b_1+1)D_i+
\sum_{j=1}^mg_jD_{i+j}.
\end{equation} Such a word has both signs in every \((m+1)\)-window.

\JournalStatement{Corollary}{P.6}{} If \(\pi\) satisfies AP and \begin{equation}\label{eq:P.9}
g_{\pi_k}\ge2+\sum_{\ell>k}g_{\pi_\ell}\quad(1\le k\le m),
\end{equation} then the original tile is intrinsically a closed \(m\)-ball.

\JournalProof{Proof.} At any nonzero center, the \((m+1)\)-window supplies a nonzero future symbol within \(m\) steps, so the preferred successor is defined. If its sign is opposite, \eqref{eq:P.9} gives \(D_i\sum_jg_jD_{i+j}\le-2\), hence \(D_i\Delta_i\le2-(b_1+1)-2=-b_1-1\), contrary to \eqref{eq:P.8}. Every preferred edge preserves sign, giving distinct positive and negative cycles, contrary to Theorem~\ref{thm:P.4}. No original dangerous word exists, and the published recognition theorem applies. \qed

Let \(A_m\) count the AP priorities, with \(A_0=1\). Their strict cones are disjoint, each of normalized mass \(2^{-m(m-1)/2}\). Thus \begin{equation}\label{eq:P.10}
\operatorname{mass}(\text{safe superincreasing cones})
=A_m2^{-m(m-1)/2},\qquad
\text{conditional safe fraction}=\frac{A_m}{m!}.
\end{equation} The integer union \eqref{eq:P.9} has generating function \begin{equation}\label{eq:P.11}
\frac{A_mz^{\,2(2^m-1)}}{\prod_{k=0}^{m-1}(1-z^{2^k})}.
\end{equation} For the proof, write \(x_k=g_{\pi_k}\) and \(u_k=x_k-\sum_{\ell>k}x_\ell\). This unimodular triangular map gives \(\sum_jg_j=\sum_{k=1}^m2^{k-1}u_k\). The exponential integral is \(\prod_k2^{-(k-1)}\). For \eqref{eq:P.9}, substitute \(u_k=2+v_k\), \(v_k\ge0\), and sum geometric series. Distinct priorities cannot share a strictly superincreasing vector, so these sums have no overlap. Cumulative counts follow by division by \(1-z\) and extraction of \(z^{N-1}\).

\Needspace{5.2\baselineskip}
\subsection{Exact original classification with clearance three}\label{06-priority-sub-8}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{P.7}{} Suppose that for some \(\pi\), \begin{equation}\label{eq:P.12}
e_k:=g_{\pi_k}-\sum_{\ell>k}g_{\pi_\ell}\ge3
\quad(1\le k\le m).
\end{equation} Then the original tile is intrinsically a closed \(m\)-ball if and only if \(\pi\) satisfies AP. If AP fails, the pulse of Lemma~\ref{thm:P.2} is fully originally admissible. A common scaling factor or divisibility by three is not required.

\JournalProof{Proof.} Every nonzero signed sum has absolute value at least three, and each gap is at least three. Write \(G=\sum_jg_j\), so \(b_1=G+1\). Consider a word with both signs in every \((m+1)\)-window. At a nonzero center \(D_i=s\), its future \(m\) positions contain the opposite sign. Consequently \(\Delta_i\) has sign \(-s\), and \phantomsection\label{loc:eq:P.13}\[
|\Delta_i|-b_1
=1-s(D_{i-1}+D_{i+m+1})-
s\sum_{j=1}^mg_jD_{i+j}.
\] The last signed sum is nonzero. If negative, it is at most \(-3\), so the right side is at least two and the first digit fails. If positive, it is at least three, so the right side is nonpositive. Equality is possible only when that sum is three and both endpoint symbols are \(-s\). In this case the preceding center has sign \(-s\), so its carry has the opposite sign from \(\Delta_i\). The next backward digit in the current stream is zero, strictly below \(b_2\).

At a zero center, the future \(m\) positions contain both signs. Since each weight is at least three, \(\left|\sum_jg_jD_{i+j}\right|\le G-6\), and \(|\Delta_i|\le G-4<b_1\). These phasewise statements show that full original admissibility is equivalent to positivity in \eqref{eq:P.2}. This positivity also forces each sign to recur within \(m\) steps; periodicity then gives both signs in every \(m\)-window. We therefore obtain exactly the homogeneous criterion. Theorem~\ref{thm:P.5} proves the arithmetic equivalence, and the published bridge gives the intrinsic conclusion. The two order-four exceptional vectors have zero gaps and lie outside \eqref{eq:P.12}. \qed

The safe portion and the entire domain \eqref{eq:P.12} respectively have series \phantomsection\label{loc:eq:P.14}\[
\frac{A_mz^{\,3(2^m-1)}}{\prod_{k=0}^{m-1}(1-z^{2^k})},
\qquad
\frac{m!\,z^{\,3(2^m-1)}}{\prod_{k=0}^{m-1}(1-z^{2^k})}.
\] Use the same triangular coordinates with \(e_k=3+v_k\). Thus the exact safe fraction is \(A_m/m!\) at every nonempty exact height and every nonempty cutoff \(b_1\le N\). The first nonempty height is \(b_1=3(2^m-1)+1\). The full-parameter asymptotic contribution remains \eqref{eq:P.10}. Counts and exact overlaps with the tail domains are developed in Appendix \hyperref[sec-D-priority-counts]{D}.

\section{Prefix alternatives and bounded simultaneous realizations}\label{sec-07-prefix-duality}

\subsection{Definitions}\label{07-prefix-duality-sub-1}

Fix \(m\ge2\), a permutation \(\pi\) of \(1,\ldots,m\), and a periodic ternary word \(D=(D_i)_{i\in\mathbb Z/p\mathbb Z}\). Assume every \(m\)-window contains both signs. If this fails, the failing window itself is a combinatorial certificate against homogeneous danger.

For \(g>0\), the homogeneous word inequalities are \phantomsection\label{loc:eq:X.1}\[
M_i(g):=D_i\sum_{j=1}^m g_jD_{i+j}>0
 \qquad(i\in I:=\{i:D_i\ne0\}).
\] Write the sorting-difference coordinates as \[
u_k=g_{\pi_k}-g_{\pi_{k+1}}\quad(k<m),\qquad u_m=g_{\pi_m},
\] or equivalently \phantomsection\label{loc:eq:X.2}\[
g_{\pi_j}=\sum_{k=j}^m u_k.
\] Weak positive sorting means \(u_1,\ldots,u_{m-1}\ge0,\ u_m>0\). Strict positive sorting means every \(u_k>0\).

The integer prefix-response matrix is \phantomsection\label{loc:eq:X.3}\[
{B_{ik}=D_i\sum_{r=1}^{k}D_{i+\pi_r},\qquad i\in I,\ 1\le k\le m.}
\] Its entry counts agreement minus disagreement at the first \(k\) lags in the prescribed priority order, and satisfies \(|B_{ik}|\le k\). Summation by layers gives the exact identity \begin{equation}\label{eq:X.4}
M_i(g)=\sum_{k=1}^m B_{ik}u_k.
\end{equation}

\Needspace{12\baselineskip}
\Needspace{5.2\baselineskip}
\subsection{Exact combinatorial alternative}\label{07-prefix-duality-sub-2}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{X.1}{} The following are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(D\) is homogeneous-dangerous for some weakly sorted positive \(g\) in order \(\pi\).
\item
  It is homogeneous-dangerous for some strictly sorted positive \(g\) in that same order.
\item
  There exists \(u\ge0\) with \(Bu>0\).
\item
  There is no nonzero \(\lambda\ge0\) satisfying \begin{equation}\label{eq:X.5}
\lambda^\mathsf T B\le0
  \quad\text{coordinatewise}.
\end{equation}
\end{enumerate}

If no realization exists, the obstruction \(\lambda\) can be taken to have \textbf{positive integer weights on at most \(m\) word centers}.

\JournalProof{Proof.} Equation \eqref{eq:X.4} proves the direct coordinate implications. If \(Bu>0\) for \(u\ge0\), then \(B(u+\varepsilon\mathbf1)>0\) for sufficiently small \(\varepsilon>0\). This gives strict sorting and positive gaps, proving that weak and strict realizability coincide.

The alternatives (3)-(4) are the standard homogeneous theorem of alternatives applied to \(Bu>0,u\ge0\). Equivalently apply Gordan's alternative to the strictly positive system with stacked matrix \([B;I_m]\): its dual is \(B^\mathsf T\lambda+v=0\), \(\lambda,v\ge0\), and \(\lambda\ne0\). Their incompatibility is also immediate from \[
0<\lambda^\mathsf TBu\le0.
\]

For the support bound, normalize any nonzero \(u\ge0\) to the simplex \(\Delta^{m-1}\). Each row defines the convex set \[
C_i=\{u\in\Delta^{m-1}:B_i u>0\}.
\] If their intersection is empty, Helly's theorem in affine dimension \(m-1\) gives an empty subfamily of at most \(m\) sets. Apply the same alternative to just those rows. Because all entries are integers, a rational nonnegative dual point exists; clearing denominators gives positive integer weights on its support. \qed

The certificate \eqref{eq:X.5} is purely combinatorial. It is a multiset of at most \(m\) cyclic centers such that, at \textbf{every priority prefix}, their weighted agreement count is at most their weighted disagreement count. Every nonnegative layer combination then fails to make all those centers positive. This conclusion does not depend on the word's period.

The classical theorem of alternatives and Helly's theorem give the reduction to a parameter-free combinatorial certificate for realizability of a specified word in an ordering cone.

\subsection{Sparse layers and an explicit elementary integer bound}\label{07-prefix-duality-sub-3}

Put \[
\mathfrak D_m=\left\lfloor\sqrt{m^m}\right\rfloor,\qquad
 T_m=\frac{m(m+1)}2,\qquad \mathfrak H_m=m\mathfrak D_m.
\]

\JournalStatement{Theorem}{X.2}{} Whenever Theorem~\ref{thm:X.1} is feasible:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  There is an integer layer vector \(v\ge0\) with \begin{equation}\label{eq:X.6}
Bv\ge\mathbf1,\qquad
  |\operatorname{supp}v|\le\min(m,|I|),
  \qquad \max_j g_j(v)\le\mathfrak D_m.
\end{equation} In particular every layer difference \(v_j\le\mathfrak D_m\).
\item
  There is a strictly sorted positive integer gap vector \(g^\ast\) with \begin{equation}\label{eq:X.7}
{\max_jg_j^\ast\le\mathfrak D_m,\qquad
  M_i(g^\ast)\ge1,\qquad \sum_jg_j^\ast\le \mathfrak H_m.}
\end{equation}
\end{enumerate}

All bounds are independent of the period \(p\).

\JournalProof{Proof of the sparse assertion.} Scale a feasible vector so that \(Bu\ge\mathbf1\), and minimize \(\sum_kku_k=\sum_jg_j\) over \(u\ge0\). An optimal basic feasible point exists because its nonempty bounded objective sublevel sets are compact. If it has \(s\) positive layer coordinates, at least \(s\) independent word constraints are active. Thus \(s\le\min(m,|I|)\).

Now express this same vertex in the original gap coordinates. Its active constraints are word margins at least one, weak sorting differences at least zero, and the final sorted gap at least zero. An independent active square system has coefficients in \(\{-1,0,1\}\) and right-hand side in \(\{0,1\}\). If its determinant magnitude is \(q>0\), Cramer's rule makes \(qg\) integral. Each coordinate is the determinant of a matrix still having entries in \(\{-1,0,1\}\). Hadamard's inequality gives \[
|(qg)_j|\le m^{m/2}.
\] Weak positivity and sorting remain valid; hence \(qg\) has entries between zero and \(\mathfrak D_m\). The corresponding layer vector \(v=qu\) has the same support, margins at least \(q\ge1\), and each difference is at most \(\max_j(qg)_j\). This proves \eqref{eq:X.6}.

\JournalProof{Proof of the strict assertion.} Theorem~\ref{thm:X.1} gives a strictly sorted positive real realization. Scale it until all word margins, all sorting differences, and its smallest gap are at least one. Minimize \(\sum_jg_j\) over these closed constraints. At an optimal vertex, select \(m\) independent active rows. Again all coefficients are in \(\{-1,0,1\}\), now with right-hand side all ones. The same Cramer/Hadamard argument gives an integer point whose coordinates are at most \(\mathfrak D_m\) and whose margins and sorting differences are at least one. This proves \eqref{eq:X.7}. \qed

There is also a direct transformation from any sparse certificate to a strict one, without a second LP: \begin{equation}\label{eq:X.8}
u^\sharp=(T_m+1)v+\mathbf1.
\end{equation} Indeed \(|(B\mathbf1)_i|\le T_m\), so \(Bu^\sharp\ge\mathbf1\). The strict point in \eqref{eq:X.8} need not achieve the smaller bound \eqref{eq:X.7}. A strict ordering itself is not a sparse difference vector: all its differences must be positive.

\textbf{Integer bound for the dual.} The dual in Theorem~\ref{thm:X.1} can also be chosen with every nonzero integer weight at most \(\mathfrak D_m\). After the Helly reduction, use at most \(m\) word rows in the original gap coordinates and adjoin the \(m\) sorting-difference rows. Gordan's alternative gives a nonnegative dependence among these rows. Choose an inclusion-minimal positive dependence. If its support has size \(s\), its rank is \(s-1\), so \(s\le m+1\). Otherwise a second independent relation would let one move to the boundary and remove a supported row. The relation is given by maximal minors of a matrix with entries \(\{-1,0,1\}\); its integer weights therefore have magnitude at most \((s-1)^{(s-1)/2}\le m^{m/2}\). At least one word row occurs, since the sorting-difference rows are independent. Keeping its word weights gives \eqref{eq:X.5}, supported on at most \(m\) centers and bounded by \(\mathfrak D_m\).

The same results apply to a finite family of words by stacking their prefix matrices. Incompatibility of the family has a dual supported on at most \(m\) centers drawn from the whole family.

\subsection{Small generic representatives preserve the entire homogeneous graph}\label{07-prefix-duality-sub-4}

The bounded-witness argument is not restricted to one word.

\JournalStatement{Theorem}{X.3}{} If \(x>0\) lies on no nonzero signed-subset-sum hyperplane, there is an integer vector \(h\) such that \begin{equation}\label{eq:X.9}
{1\le h_j\le\mathfrak D_m,\qquad
 \operatorname{sign}(a\cdot h)=\operatorname{sign}(a\cdot x)
 \quad\text{for every }0\ne a\in\{-1,0,1\}^m.}
\end{equation} In particular \(h\) has the same strict sorting and the same complete homogeneous graph, hence the same periodic-word language and minimum period.

\JournalProof{Proof.} For every signed vector \(a\), orient its inequality by the sign of \(a\cdot x\) and impose \[
\operatorname{sign}(a\cdot x)\,a\cdot y\ge1.
\] A sufficiently large multiple of \(x\) satisfies all these finitely many constraints. The coordinate-unit inequalities imply \(y_j\ge1\). Minimize \(\sum_jy_j\) and apply the same active-vertex Cramer/Hadamard argument. It gives an integer solution bounded by \(\mathfrak D_m\). Every graph edge depends on just such a signed convolution; its sign is preserved. Pairwise ordering differences are included among these forms. \qed

Since a nonempty strict word-realization cone is open, it contains a point off the finite union of these hyperplanes. Thus every realizable word admits a \textbf{generic} strict integer witness satisfying the same bound \eqref{eq:X.7}. This existence proof uses a potentially exponential family of inequalities; the small coordinate bound does not imply a polynomial-time algorithm.

An explicit generic witness is also supplied by the closed construction \phantomsection\label{loc:eq:X.10}\[
h_j=4\cdot3^m g_j^\ast+3^{m-j}.
\] Its perturbation preserves the strict sorting and margins, and the usual largest balanced-ternary digit argument proves genericity. This construction is larger than \eqref{eq:X.9}, but avoids enumerating every chamber inequality. The bounded chamber representative in \eqref{eq:X.9} gives the stronger coordinate bound.

\subsection{Original full-lex realization and quantitative openness}\label{07-prefix-duality-sub-5}

Let \(h\) be a positive integer homogeneous witness. At \(G=4h\), every nonzero-center margin is at least 4. Write \(A=\sum_jG_j\), \(a=A+1\), \(n=m+1\). At a nonzero center \(\sigma=D_i\), both signs in the future \(m\)-window imply \[
4\le \sigma\sum_jG_jD_{i+j}\le A-2.
\] Using the exact original endpoints yields \[
-A\le\sigma\Delta_i\le-2.
\] At a zero center, \(|\Delta_i|\le(A-2)+2=A\). Every first digit is therefore strictly below \(a=A+1\), proving every complete reversed lexicographic bound.

Combining this with Theorem~\ref{thm:X.2} gives the period-independent literal bound \begin{equation}\label{eq:X.11}
{\max_jG_j\le4\mathfrak D_m,\qquad
        \sum_jG_j\le4m\mathfrak D_m.}
\end{equation}

\textbf{Complete language preservation.} If \(h\) is generic, the full original periodic-word language at \(4h\) equals the homogeneous language at \(h\), in every period. One implication was just proved. For the other, a literal word has both signs in every \(n\)-window. If an \(m\)-window omitted, for example, the plus sign, its two neighboring \(n\)-windows would force a plus immediately before and after it. At the preceding plus center its signed convolution for \(h\) is at most \(-h_{\min}\le-1\), violating the necessary original first-digit inequality after multiplication by four. Thus every \(m\)-window contains both signs. At a nonzero center the same necessary inequality is \[
4M_i(h)+D_i(D_{i-1}+D_{i+n})\ge1.
\] The endpoint term is at most two, so the integer \(M_i(h)\ge0\). Genericity excludes zero, hence all margins are positive. This proves the converse.

Consequently Theorem~\ref{thm:X.3} also preserves the whole language and all its minimum periods in the full original model after a fixed dilation. This is distinct from the sparse local-word certificate, which need not preserve other cycles.

The sharper original-to-homogeneous bridge in Section \hyperref[sec-11-original-core]{Marked original graphs and a rigid sixteen-cycle language} reduces the dilation from four to three, including the first-digit saturation case. Consequently the bounds in \eqref{eq:X.11} improve to \phantomsection\label{loc:eq:X.12}\[
\max_jG_j\le3\mathfrak D_m,\qquad \sum_jG_j\le3m\mathfrak D_m.
\] For a generic head the entire language is already preserved at this scale. The factor-four argument above remains a direct first-digit-strict construction.

Finally, a strict witness \(g^\ast\) of height \(H\le \mathfrak H_m=m\mathfrak D_m\) and margins at least one gives the box \[
\left\|x-\frac{g^\ast}{2H}\right\|_\infty<\frac1{4mH}.
\] It is positive, strictly sorted, homogeneous-dangerous for the fixed word, and lies inside \(\sum_jx_j<1\). Relative to the full positive simplex, its volume gives \phantomsection\label{loc:eq:X.13}\[
{\operatorname{mass}(\text{word-and-order cone})
        \ge\frac{m!}{(2m\mathfrak H_m)^m}>0.}
\] This crude lower bound is uniform in the period. A realizable homogeneous word is never confined to a lower-dimensional sorting face.

The results do not claim that a homogeneous word is already literal at its unscaled small integer point, nor that a homogeneous dual alone excludes every possible unscaled raw wall phenomenon.

\subsection{Rational certificates for the two alternatives}\label{07-prefix-duality-sub-6}

\begin{itemize}
\tightlist
\item
  A primal certificate proves that the specified word exists in that sorting cone. It does not identify the shortest period of the complete graph.
\item
  A dual certificate excludes the specified word, or a jointly specified family, throughout the homogeneous sorting cone.
\item
  To prove a minimum period, all other cycles must be excluded. The companion same-order examples provide separate complete-graph certificates for this.
\item
  For fixed \(m\), the homogeneous graph has at most \(3^m-2^{m+1}+1\) two-sign states, so its minimum cycle period is bounded. Unbounded minimum period cannot occur while keeping one fixed finite permutation and dimension; a dimension-growing claim must say so.
\end{itemize}

Floating-point optimization may suggest rational coefficients. Only the resulting rational equalities, inequalities and explicit integer words are used in either alternative.

\section{Extremal returns and complex languages in matching orders}\label{sec-08-extrema}

\subsection{Scope and definitions}\label{08-extrema-sub-1}

This section derives structural restrictions from the original carry and full backward lexicographic bounds. The homogeneous version is stated separately. Necessary structural restrictions are not asserted to decide every parameter, and a primitive witness is not asserted to be a shortest witness.

Let \(m=n-1\), \(g_j\in\mathbb Z_{\ge1}\), \(b_j=1+\sum_{r=j}^m g_r\), \(b_n=1\), and \(a=b_1\). The original carry is \begin{equation}\label{eq:M.1}
\Delta_i=D_{i-1}+D_{i+n}-(a+1)D_i+\sum_{j=1}^m g_jD_{i+j}.
\end{equation} Literal admissibility requires every backward length-\(n\) block in both \(\Delta^+\) and \((-\Delta)^+\) to be strictly lexicographically below \(b\). Words are periodic, ternary, and contain both signs. No sign-window assumption is needed for the theorems.

Define \begin{equation}\label{eq:M.2}
\mathcal B_m=\{g_j\ge1:g_i\ge g_j\text{ whenever }j\ge i+2\},\qquad
E=\{e:g_e<g_{e+1}\}.
\end{equation} The indices in \(E\) are pairwise nonadjacent. When \(E\ne\varnothing\), put \(\Lambda=\{e+1:e\in E\}\) and \(L=\max\Lambda\).

\subsection{One cone describes all matching orders}\label{08-extrema-sub-2}

The cone \(\mathcal B_m\) is precisely the union of the weak rank cones obtained by any number of disjoint adjacent transpositions of the natural order. Every such permutation respects index pairs separated by at least two. Conversely, two adjacent strict rises would contradict \eqref{eq:M.2}; swapping all strict rises sorts the vector, with cross-pair comparisons supplied by \eqref{eq:M.2}. All ties are included.

The nonnegative version of this cone is generated by \phantomsection\label{loc:eq:M.3}\[
P_k=\mathbf1_{\{1,\ldots,k\}}\ (1\le k\le m),\qquad
K_e=\mathbf1_{\{1,\ldots,e-1,e+1\}}\ (1\le e<m).
\] Indeed, an upper level set whose largest index is \(s\) contains every index at most \(s-2\); it is either \(P_s\) or \(K_{s-1}\). Every generator itself satisfies \eqref{eq:M.2}. This is convexity of a parameter order cone, not a claim about convexity of the ball locus.

\subsection{Complete original residual-return lemma}\label{08-extrema-sub-3}

Suppose \(D_i=-1\) and all future sums \(Q_r=\sum_{j=1}^rD_{i+j}\) are nonnegative. Literal admissibility forces some \(e\in E\), \(0\le h<e\), with \begin{equation}\label{eq:M.4}
D_i=D_{i-1}=\cdots=D_{i-h}=-1,\qquad
Q_{e-h-1}=0,\quad D_{i+e-h}=1,\quad D_{i+e-h+1}=-1.
\end{equation} Thus a negative arrival at the same height occurs at \(i+e+1-h\), preceded by a positive step.

Under the backward negative run, exact expansion of \eqref{eq:M.1} gives \begin{equation}\label{eq:M.5}
\Delta_{i-h}=b_{h+1}+1+D_{i-h-1}+R_h,\qquad
R_h=\sum_{r=1}^{m-h}g_{h+r}D_{i+r}+D_{i+n-h}.
\end{equation} The residual weights are \((g_{h+1},\ldots,g_m,1)\). Their sorted prefixes are ordinary prefixes, except at \(e-h\) for \(e\in E,e>h\), where the prefix is \(Q_{e-h-1}+D_{i+e-h+1}\). As long as \(R_h\ge0\), the digit in \eqref{eq:M.5} is at least \(b_{h+1}>0\). All previous digits have equalled their bounds, so the full lex inequality forces equality, hence \(D_{i-h-1}=-1\) and \(R_h=0\). Continuing through \(h=m\) would make the whole block equal its bound. Therefore a first negative residual occurs.

Abel summation in the sorted weight order expresses this residual as a nonnegative combination of sorted-prefix sums. Some exceptional prefix must be negative. Its ordinary part is a nonnegative integer and its last entry is at least \(-1\); hence the ordinary part is zero and the last entry is \(-1\). The complete ordinary prefix remains nonnegative, so the intervening entry is \(+1\). This proves \eqref{eq:M.4}. The argument uses the first negative residual, not the first smaller digit, and includes all original endpoint and saturation cases. When \(E\) is empty, no mixed-sign literal word is possible.

\Needspace{5.2\baselineskip}
\subsection{Zero mean in every order}\label{08-extrema-sub-4}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{M.1}{} Every mixed-sign literally admissible periodic word for \(g\in\mathcal B_m\) has period sum zero.

Reverse signs to make its period sum \(M\ge0\); this exchanges the two digit streams. Rotate to begin with a negative entry. The forward infinite cumulative path has a negative minimum. If \(M>0\), this minimum occurs only finitely often. At its last negative arrival all future sums are nonnegative, so \eqref{eq:M.4} produces a later negative arrival at the same minimum, contradiction. This uses a forward path, not a bounded two-sided cumulative path with drift.

\subsection{Bottom and top pulse return sets}\label{08-extrema-sub-5}

Normalize the now periodic heights \(P_i\) to minimum zero and maximum \(H\). Define, modulo the word period \(p\), \[
N=\{i:P_i=0,\ D_i=-1\},\quad
\mathcal P=\{i\in N:D_{i-1}=1\},
\] \phantomsection\label{loc:eq:M.6}\[
M=\{i:P_i=H,\ D_i=1\},\quad
\mathcal Q=\{i\in M:D_{i-1}=-1\}.
\] Both \(N,M\) are nonempty. The residual-return relation \eqref{eq:M.4} sends every \(i\in N\) to \(i+e+1-h\in\mathcal P\), proving \(\mathcal P\ne\varnothing\). For \(i\in\mathcal P\), its positive predecessor forces \(h=0\). Therefore \begin{equation}\label{eq:M.7}
\forall i\in\mathcal P\ \exists\ell\in\Lambda:
i+\ell\in\mathcal P.
\end{equation} Sign reversal gives the corresponding statement for \(\mathcal Q\), also nonempty. These are bottom \((+,-)\) and top \((-,+)\) pulse arrivals. The quantifier is existential. With several swaps, \eqref{eq:M.7} does not imply invariance under each fixed \(\ell\).

\Needspace{5.2\baselineskip}
\subsection{Uniform window, height, and run restrictions}\label{08-extrema-sub-6}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{M.2}{} Consecutive bottom pulse arrivals, and separately consecutive top pulse arrivals, are separated by at most \(L\) on the periodically extended integer line. Consequently every length-\(L\) window contains both signs, and no zero run is longer than \(L-2\).

Indeed, the next arrival cannot occur after the particular future arrival provided by \eqref{eq:M.7}, at distance at most \(L\). Every length-\(L\) window thus contains a bottom negative arrival and a top positive arrival.

\JournalStatement{Theorem}{M.3}{} If the cumulative height width \(H\ge2\), then \[
2H+4\le L.
\] In all cases, \begin{equation}\label{eq:M.8}
{H\le\max\left(1,\left\lfloor\frac{L-4}{2}\right\rfloor\right).}
\end{equation} Choose a top pulse \(q\), and its surrounding consecutive bottom pulses \(u<q<v\). Then \(v-u\le L\). The top pulse gives \(P_{q-2}=P_q=H\). Because \(H\ge2\), \(q-2\ge u\); unit step sizes then give \(q-u\ge H+2\). The bottom pulse gives \(P_{v-2}=P_v=0\), yielding \(v-q\ge H+2\). Adding proves \eqref{eq:M.8}. This proof needs neither primitivity nor \(L<p\). No optimality is claimed.

A consecutive run of either sign has length at most \(H\). More generally, a segment without negative entries has at most \(H\) positive entries, and conversely. These follow immediately from the height range.

\textbf{Binary-height corollary.} If all actual swap positions are at most six, then \(L\le7\) and every dangerous word has \(H=1\). Its nonzero signs alternate, with zero plateaus allowed on both levels. An arbitrarily long monotone parameter tail does not change this conclusion.

\subsection{Closed return paths and the winding factor}\label{08-extrema-sub-7}

Choose one edge from \eqref{eq:M.7} at every bottom pulse. This finite functional graph has a directed cycle; its positive lifted edge lengths satisfy \phantomsection\label{loc:eq:M.9}\[
\ell_1+\cdots+\ell_k=q\,p,\qquad \ell_j\in\Lambda,\quad q\in\mathbb Z_{\ge1}.
\] The top graph has the same property. Each pulse set has at most \(p/2\) members, so a simple chosen cycle gives \(q\le\lfloor L/2\rfloor\). Thus a positive multiple of \(p\) is in the semigroup generated by \(\Lambda\). It is not justified to remove \(q\), claim that \(p\) itself lies in that semigroup, or claim \(\gcd\Lambda\mid p\). For example, a single swap with return length four can admit period two. For a single swap the stronger single-exchange fixed-translation argument applies; with several swaps the existential return graph is the valid general result.

\subsection{Homogeneous version and dimension compression}\label{08-extrema-sub-8}

The same structural conclusions hold for nonnegative matching-order weights and the strict homogeneous conditions \[
D_i\sum_jg_jD_{i+j}>0\quad(D_i\ne0).
\] At a negative minimum the Abel expansion directly gives \eqref{eq:M.4} with \(h=0\). The zero-mean, pulse, and height proofs then apply. This is separate from the original proof, whose residuals include both offsets and endpoint weight.

For a fixed balanced period-\(p\) word, strict homogeneous realizability somewhere in the all-order matching family reduces to the \(2p-1\) responses \[
P_1,\ldots,P_{p-1},K_1,\ldots,K_p.
\] All prefix and exceptional-prefix responses reduce modulo \(p\), and \(P_0\) has zero response. Conversely these generators fit in dimension \(m=p+1\). A rational strict realization can be scaled and perturbed by all ones to make positive integer gaps; scaling to center margin at least four makes all original digit magnitudes strictly below \(b_1\). Thus such a strict homogeneous word has a literal realization at order \(n\le p+2\). This does not identify arbitrary raw saturation cases with homogeneous feasibility.

\subsection{An explicit family of unbounded height and primitive period}\label{08-extrema-sub-9}

Consider the following explicit family. For \(k\ge1\), put \(p=m=4k+6\) and \begin{equation}\label{eq:M.10}
D_k=(-1,0)^k\,(-1,1,-1)\,(1,0)^k\,(1,-1,1).
\end{equation} It has sum zero, height width \(k+1\), and least period \(p\). At every nonzero center, \phantomsection\label{loc:eq:M.11}\[
D_i(D_{i+2}-D_{i-1})\in\{1,2\}.
\] Take \[
g^{(0)}=K_1+K_{p-1}=(1,2,1,\ldots,1,0,1).
\] For a balanced period-\(p\) word, \phantomsection\label{loc:eq:M.12}\[
\sum_{j=1}^{p}g_j^{(0)}D_{i+j}=D_{i+2}-D_{i-1}.
\] Its order uses exactly the two disjoint swaps \(E=\{1,p-1\}\).

Let \(\pi=(2,1,3,\ldots,p-2,p,p-1)\), define \(h_{\pi_j}=m-j+1\), and put \phantomsection\label{loc:eq:M.13}\[
A=\frac{m(m+1)}2,\qquad g=(A+4)g^{(0)}+h.
\] This vector is positive and strictly ordered by \(\pi\). Every nonzero homogeneous margin is at least four, because the staircase perturbation has absolute contribution at most \(A\). For a nonzero center, the original carry therefore has magnitude below \(a=b_1\). For a zero center, the future \(m=p\) entries contain both signs and every gap is at least one. The weighted sum has magnitude at most \(\sum g_j-2\); adding the two endpoints still leaves magnitude at most \(\sum g_j=a-1\). Thus every original lex inequality is strict at its first digit.

For primitivity, the zero-spacing cycle in \eqref{eq:M.10} has exactly two gaps of length five and all other gaps of length two. The zero indicator has least period \(p/2=2k+3\); this follows because any repetition must repeat the two five-gaps, which are equally separated. But shifting \(D_k\) by \(p/2\) reverses every sign. Thus \(D_k\) itself has least period \(p\).

The width \(k+1\) and primitive witness period \(4k+6\) are unbounded, while the number of swaps remains two and the maximum rank displacement remains one. The largest swap position grows, consistently with \eqref{eq:M.8}. This does not prove an unbounded shortest dangerous period: these parameters also admit the alternating period-two word.

\subsection{A small strict counterexample to height one}\label{08-extrema-sub-10}

For the period-ten word \[
(-1,0,-1,1,-1,1,0,1,-1,1),
\] take \[
g=(109,210,108,107,106,105,104,103,1,102).
\] Its strict order is \((2,1,3,4,5,6,7,8,10,9)\), its first bound is \(1056\), and the original carries are \[
(855,201,965,-855,966,-855,-201,-965,855,-966).
\] Every magnitude is below \(1056\), so the complete original word condition holds. The cumulative height width is two. Thus height one fails for this family even in a strict-order parameter interior, rather than only on tied faces.

\subsection{The zero-mean statement does not extend to arbitrary ranks}\label{08-extrema-sub-11}

The strict vector \(g=(2,1,20)\) has rank order \((3,1,2)\), outside \(\mathcal B_3\). The word \(D=(1,1,-1)\) has period sum one and is literally admissible: \(b_1=24\), and its original carries are \[
(-4,-6,10).
\] All magnitudes are below \(24\), so the complete original word condition holds. Thus zero mean is a genuine structural consequence of the matching-order restriction. It cannot be asserted for a general gap permutation.

\subsection{Two first-return loops give a Catalan family of primitive orbits}\label{08-extrema-sub-12}

Consider a directed graph whose states are length-\(m\) symbol windows and whose edges shift the window by one position. Suppose two directed paths \(A,B\) begin and end at the same state \(v\), have no internal visit to \(v\), and have different first edges. Let their lengths be \(a,b\).

\JournalStatement{Theorem}{M.4}{two first-return loops} For every \(k\ge0\), the graph contains at least \begin{equation}\label{eq:M.14}
{\quad C_k=\frac1{k+1}\binom{2k}{k}\quad}
\end{equation} different primitive cyclic symbol words of length \begin{equation}\label{eq:M.15}
ak+b(k+1).
\end{equation} Cyclic words are identified under rotation, but not under sign reversal. The theorem counts a particular family inside the graph; it need not count all primitive orbits of that length.

\subsubsection{Proof}\label{08-extrema-sub-13}

Concatenate \(k\) copies of \(A\) and \(k+1\) copies of \(B\) in any order. The first edge of \(A\) occurs exactly \(k\) times in the closed walk: neither loop revisits \(v\) internally, and the first edge of \(B\) differs. Likewise the first edge of \(B\) occurs exactly \(k+1\) times.

If the resulting symbol word were a repetition of a shorter cyclic word, every state-window edge count would be divisible by the repetition number. That number divides both \(k\) and \(k+1\), hence equals one. Every word in the family is therefore primitive, including the case \(k=0\).

There are \(\binom{2k+1}{k}\) labelled block orders. A cyclic shift between two such words must map \(v\) to \(v\), hence align loop boundaries. Because the two first edges distinguish the loops, the block sequence is then determined. Every binary block necklace has exactly \(2k+1\) rotations: its two block counts are coprime. Dividing gives \[
\frac1{2k+1}\binom{2k+1}{k}
=\frac1{k+1}\binom{2k}{k}=C_k.
\] Thus the displayed family has exactly \(C_k\) cyclic classes, proving the lower bound for the whole graph. No assertion about the shortest dangerous cycle follows from this argument.

\subsection{A small fixed positive gap vector realizing the whole family}\label{08-extrema-sub-14}

Take \(m=10\), \(n=11\), and the single fixed vector \begin{equation}\label{eq:M.16}
{g_*=(17,26,16,15,14,13,12,11,1,10).}
\end{equation} Its strict rank order is \[
\pi=(2,1,3,4,5,6,7,8,10,9);
\] there are exactly two disjoint adjacent swaps. Its original coefficient vector is \[
b=(136,119,93,77,62,48,35,23,12,11,1).
\]

Use the blocks \begin{equation}\label{eq:M.17}
\begin{aligned}
A&=0^4\,(-1,1)^3\,(-1)\,0^4\,(1,-1)^3\,(1),
       &&|A|=22,\\
B&=0^4\,(-1,1)^3,&&|B|=10 .
\end{aligned}
\end{equation} Both start at the common length-ten state \[
v=(0,0,0,0,-1,1,-1,1,-1,1).
\] Their first shifted states differ in the appended symbol, which is \(-1\) for \(A\) and \(0\) for \(B\). Neither loop revisits \(v\) internally. These statements can be checked from the displayed blocks alone.

For every edge \(u\to w\) on the two loops with \(u_0\ne0\), direct integer substitution gives \begin{equation}\label{eq:M.18}
u_0\sum_{j=1}^{10}g_{*,j}w_{j-1}\ge4.
\end{equation} Every state contains both signs. Reading the two displayed loops gives 32 transitions in all; at the twenty nonzero centers, substituting the successive windows into \eqref{eq:M.18} gives the asserted lower bound.

To see directly that the original predicate follows, write \(T=\sum g_{*,j}=135\), \(a=T+1=136\). At a nonzero center, its signed weighted sum lies in \([4,T-2]\). The two endpoint terms have signed sum between \(-2\) and \(2\); hence \[
-(a-1)\le D_i\Delta_i\le-2 .
\] At a zero center both signs occur in its future window, so the weighted sum has magnitude at most \(T-2\). The endpoints give \(|\Delta_i|\le T=a-1\). Every digit is therefore strictly below the first bound \(a\), uniformly over all possible loop concatenations. The two complete backward lex streams are strictly admissible.

Combining \eqref{eq:M.14}--\eqref{eq:M.18} proves the fixed-parameter statement: \begin{equation}\label{eq:M.19}
{\#\mathcal P_{32k+10}(g_*)\ge C_k\quad(k\ge0).}
\end{equation} Here \(\mathcal P_p(g_*)\) is the set of primitive original dangerous cyclic classes of length \(p\) at the single parameter \(g_*\). All these words have cumulative height width one. Even binary-height control therefore cannot bound primitive witness lengths. The alternating period-two word also passes at \(g_*\); its homogeneous signed margin is 15. The shortest dangerous period here is two. Equation \eqref{eq:M.19} describes the richness of the dangerous language, not a lower bound for the length of its shortest witness.

The Catalan estimate also implies exponential periodic-orbit growth. The elementary inequality \[
C_k\ge \frac{4^k}{(k+1)(2k+1)}
\] follows by comparing the largest binomial coefficient with the sum of all \(2k+1\) coefficients of \((1+1)^{2k}\). Therefore the limsup of the logarithmic primitive-orbit count per symbol is at least \(\log 2/16\). No asymptotic counting theorem is needed for this bound.

The finite strict edge inequalities persist on an open homogeneous parameter cone around \(g_*\). Sufficient scaling makes the same entire family original-admissible at its integer points. This persistence uses finitely many edge inequalities and hence is simultaneous for all \(k\).

\subsection{How the fixed example comes from the rank kernels}\label{08-extrema-sub-15}

Let \(K_e=\mathbf1_{\{1,\ldots,e-1,e+1\}}\), and let \[
h=(9,10,8,7,6,5,4,3,1,2)
\] be the strict staircase in the displayed rank order. Then \[
g_*=8(K_1+K_9)+h .
\] The same two exceptional prefix kernels that appear in the matching cone decomposition thus support a branching recurrent language. This connects the prefix criterion, the matching-order extremum theorem, and the explicit exponential family in the same positive-gap model.

\subsection{Two minimum periods in the same strict ranking}\label{08-extrema-sub-16}

Use the homogeneous signed-word and original complete-word models defined above. The dimension is \(m=5\), and the strict gap ranking is \[
\pi=(2,1,5,3,4),\qquad g_2>g_1>g_5>g_3>g_4>0.
\] The two integer points \[
x=(13,15,7,1,11),\qquad y=(11,22,6,2,10)
\] have complete homogeneous minimum dangerous periods \(5\) and \(16\), respectively. In the original complete-word model the points \[
4x=(52,60,28,4,44),\qquad 4y=(44,88,24,8,40)
\] have the same respective minimum periods. These statements concern all cycles of the complete graphs, not just the displayed witness words.

The two points give an exact same-ranking separation. Complete-graph certificates establish their minima, and a two-center dual excludes simultaneous occurrence of the selected words.

This is not an unbounded minimum-period theorem in a fixed dimension. Nor does it conflict with the universal-order theorem's existence of a short obstruction somewhere in every universally unsafe ranking cone. Those are different quantifiers over parameters.

\subsection{Exact complete-graph certificates}\label{08-extrema-sub-17}

The two homogeneous graphs and the two original graphs have the following sizes and cyclic components.

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2222}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Point and model
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
States
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Edges
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Cyclic block sizes
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Minimum period
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(x\), homogeneous & 180 & 306 & \(5,5\) & 5 \\
\(y\), homogeneous & 180 & 306 & \(16\) & 16 \\
\(4x\), original complete-word & 6292 & 8106 & \(5,5\) & 5 \\
\(4y\), original complete-word & 6292 & 8328 & \(16\) & 16 \\
\end{longtable}
\endgroup

The verification has two independent parts. An explicitly supplied cycle of length \(P\) proves the upper bound. For the lower bound, every state has an integer block label, nondecreasing along every directed edge. Thus a cycle stays within one label block. A block without a cyclic record must be a singleton without a loop.

For each start state \(s\) in a recorded block, the certificate gives integer labels \(d_s(v)\) satisfying \[
d_s(s)=0,\quad 0\le d_s(v)\le P-1,\quad
 d_s(w)\le d_s(v)+1\ \text{on every internal edge }v\to w,
\] and \[
d_s(v)\ge P-1\quad\text{on every edge }v\to s.
\] If a cycle of length \(\ell\) starts at \(s\) and returns from \(v\), these inequalities give \(P-1\le d_s(v)\le\ell-1\). Hence \(\ell\ge P\).

For each of the four finite graphs, we computed its strongly connected components and checked the displayed distance inequalities. To repeat the check, topologically number the condensation graph and take distances from each start state within its component, truncating at the stated bound. Evaluating the original predicate on the exhibited word gives the upper bound in the two original graphs. Neither original parameter admits a pure alternating pulse, by the exhaustive pulse criterion.

\subsection{Stability inside the same strict ranking}\label{08-extrema-sub-18}

At both \(x\) and \(y\), \[
\min_{0\ne a\in\{-1,0,1\}^5}|a\cdot g|=1.
\] Consequently an open coordinate box of radius \(1/10\) preserves the sign of every such form: the change is less than \(5/10\). The strict ranking and positivity also persist. Since the entire homogeneous graph is determined by these signs, its complete language and its minimum dangerous period persist throughout each box.

For the corresponding boxes of radius \(1/10\) around \(4x\) and \(4y\), every nonzero signed convolution has magnitude greater than \(7/2\) and the smallest gap exceeds \(39/10\). The same first-digit argument as in the duality proof shows that the original periodic-word language equals the corresponding homogeneous language throughout these boxes, under the real-parameter extension of the inequalities. In particular the integer points above have a strict margin; they are not equality wall artifacts. The statement does not assert that all transient edges of the larger original graph remain identical.

\subsection{A two-center incompatibility proof}\label{08-extrema-sub-19}

Take the selected words, indexed from zero, \[
W_5=(-1,1,-1,1,0)
\] and \[
W_{16}=(1,-1,0,0,1,1,-1,1,-1,1,0,0,-1,-1,1,-1).
\] They occur at \(x\) and \(y\), respectively, up to the harmless cyclic and sign symmetries already represented in the graph certificates. Write \(g=(a,b,c,d,e)\). At center \(3\) of \(W_5\), homogeneous danger requires \[
e-b+c-d>0.
\] At center \(7\) of \(W_{16}\), it requires \[
-a+b-e>0.
\] Their sum is \(c-a-d>0\). This is impossible even in the weak positive ranking cone, since \(a\ge c\) and \(d>0\).

Equivalently, in the sorting-difference coordinates for \(\pi\), the sum of the two selected prefix-response rows is \[
(0,-1,-1,0,-1).
\] Thus the two positive integer dual weights \((1,1)\) exclude joint homogeneous realization throughout the ranking cone. Each word has an open realization region individually. The obstruction shows that a strict ranking can contain genuinely different, incompatible dangerous word regimes, not merely different examples of the same word.

The dual is a homogeneous conclusion. It is not used to exclude unscaled original-model equality phenomena.

\section{A complete homogeneous phase diagram in five gaps}\label{sec-09-phase}

\subsection{Coordinates and the predicate}\label{09-phase-sub-1}

Assume

\[
g_2>g_1>g_5>g_3>g_4>0.
\]

Use the independent positive coordinates

\[
a=g_2-g_1,\quad b=g_1-g_5,\quad c=g_5-g_3,\quad
d=g_3-g_4,\quad e=g_4.
\]

Thus

\begin{equation}\label{eq:PH.1}
g=(b+c+d+e,\ a+b+c+d+e,\ d+e,\ e,\ c+d+e).
\end{equation}

A mixed periodic ternary word is a periodic sequence with values in \(\{-1,0,1\}\), containing both signs. Its homogeneous margin at a nonzero center is

\[
M_i=D_i\sum_{j=1}^5g_jD_{i+j}.
\]

Call the word homogeneous admissible when every such margin is positive. Every five-symbol window of an admissible word contains both signs. Indeed, at every occurrence of either sign, positivity requires another occurrence of that same sign among the next five positions. Consequently successive occurrences of either sign have gaps at most five.

The 180-state graph has one vertex for every mixed five-symbol word; append one symbol and shift. An edge is enabled when the old first symbol is zero, or when the corresponding margin is positive. Its directed cycles are exactly the homogeneous admissible periodic words, with repetitions allowed.

\subsection{Complete theorem}\label{09-phase-sub-2}

Define four open conditions:

\begin{equation}\label{eq:PH.2}
\begin{aligned}
\mathsf A &: a>c+2d+e,\\
\mathsf B &: d>a+b,\\
\mathsf C &: b<e<c\quad\text{and}\quad a<c+d+e,\\
\mathsf D &: b<e<c\quad\text{and}\quad c+d+e<a<c+2d+e.
\end{aligned}
\end{equation}

\JournalStatement{Theorem}{PH.1}{} A homogeneous admissible mixed periodic word exists if and only if at least one of the four conditions in \eqref{eq:PH.2} holds. This equivalence includes every signed-subset-sum wall inside the strict order cone; no genericity assumption is imposed.

One fixed witness suffices for each condition:

\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule\noalign{}
Condition & Fixed word & Primitive period \\
\midrule\noalign{}

A & \((-1,1)\) & 2 \\
B & \((-1,0,1,-1,1)\) & 5 \\
C & \((-1,-1,1,0,0)\) & 5 \\
D & \((-1,-1,1,-1,1,-1,0,0,1,1,-1,1,-1,1,0,0)\) & 16 \\
\bottomrule
\end{tabular}\end{center}

This theorem concerns existence. It does not assert that all admissible words throughout A, B, or C are repetitions of the displayed witness. The stronger complete-language assertion on D is separately certified by the cyclic-core proof below.

\subsubsection{Sufficiency by complete margin lists}\label{09-phase-sub-3}

The distinct nonzero-center margins of the four words are:

\begin{equation}\label{eq:PH.3}
\begin{array}{c|l}
\mathsf A & a-c-2d-e\\
\mathsf B & d-a-b,\ d-b,\ a+c,\ a+c+d\\
\mathsf C & c+d+e-a,\ e-b,\ c-e\\
\mathsf D & c+2d+e-a,\ e-b,\ c-e,\ a-c-d-e,\ a-d-e,\ a-d.
\end{array}
\end{equation}

Under the indicated conditions all these margins are strictly positive. Both signs occur in every five-window of each word; substitution in \eqref{eq:PH.1} gives the margins in \eqref{eq:PH.3} and exhibits a directed cycle.

\Needspace{12\baselineskip}
\subsubsection{The complement is covered by four safe cones}\label{09-phase-sub-4}

Put

\begin{equation}\label{eq:PH.4}
\begin{aligned}
S_1&=\{a\le c+2d+e,\ d\le a+b,\ e\le b\},\\
S_2&=\{a\le c+2d+e,\ d\le a+b,\ c\le e\},\\
H_1&=\{a=c+d+e\},\\
H_2&=\{a=c+2d+e\}.
\end{aligned}
\end{equation}

All four are intersected with \(a,b,c,d,e>0\). The complement of \eqref{eq:PH.2} is exactly \(S_1\cup S_2\cup H_1\cup H_2\). To check this, first exclude A and B. If either \(e\le b\) or \(c\le e\), the point belongs to \(S_1\) or \(S_2\). Otherwise \(b<e<c\). The only possibilities remaining after excluding C and D are \(a=c+d+e\) and \(a=c+2d+e\). Conversely each of the four sets makes every relevant dangerous condition fail. In particular \(H_1\) and \(H_2\) are safe on their entire positive domains, not merely on the portions with \(b<e<c\).

\subsubsection{Four common potentials prove safety on the whole continuum}\label{09-phase-sub-5}

For each region in \eqref{eq:PH.4}, a single finite graph contains every parameter's enabled edges in that region. The following finite exact certificate proves that each common graph is acyclic:

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Region
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
States
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Remaining edges
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Excluded distinct forms
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Maximum potential
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(S_1\) & 180 & 338 & 71 & 9 \\
\(S_2\) & 180 & 344 & 68 & 8 \\
\(H_1\) & 180 & 318 & 81 & 13 \\
\(H_2\) & 180 & 320 & 80 & 13 \\
\end{longtable}
\endgroup

Here is the precise form of the certificate. Write \(u=(a,b,c,d,e)\). Every nonzero-center edge margin is an integral linear form \(r\cdot u\). The inequalities of the region have the form \(f_j\cdot u\ge0\), and its equations have the form \(h_k\cdot u=0\). For each excluded form the certificate gives exact rational numbers

\begin{equation}\label{eq:PH.5}
\lambda_j\ge0,\qquad \mu_k\in\mathbb Q,
\qquad -r=\sum_j\lambda_j f_j+\sum_k\mu_k h_k.
\end{equation}

Thus the corresponding margin is nonpositive everywhere in the region and cannot be a homogeneous edge. After removing only these certified edges, the certificate provides an integer function \(V\) on all 180 states with

\begin{equation}\label{eq:PH.6}
V(s)>V(t)\quad\text{on every remaining edge }s\to t.
\end{equation}

Summation around a directed cycle would contradict \eqref{eq:PH.6}. This proves necessity in Theorem~\ref{thm:PH.1} throughout each indicated region, including its real points. The finite exact computation checked the multipliers in \eqref{eq:PH.5} and all 180 potential values in \eqref{eq:PH.6} for each region.

To repeat the computation, enumerate the mixed-state transitions, solve the rational coefficient equations \eqref{eq:PH.5} for each tested exclusion, and topologically rank the retained graph. Comparing coefficients and checking the integer rank on every retained edge verifies the results without numerical optimization.

\textbf{Finite-horizon consequence.} For every homogeneous safe parameter in this order cone, every directed path in its graph has at most 13 edges. The stronger bounds 9 and 8 hold on \(S_1\) and \(S_2\). These are uniform bounds on admissible finite paths for safe parameters, not bounds on periods of dangerous parameters.

Section \hyperref[sec-10-quartic]{Sharp common quartic potentials} supplies degree-four polynomial versions of these common state potentials, and proves that degree three cannot suffice on a nonempty open part of \(S_1\). Those are separate strengthened certificates; they are not needed for Theorem~\ref{thm:PH.1} as stated here.

\subsection{Minimum period and full language on D}\label{09-phase-sub-6}

Two further comparisons of finite graphs settle the least period outside the alternating phase and identify the entire language on D. The common-graph computations, using these same exact edge tests, give the following results:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On \(a\le c+2d+e\), a 350-edge common graph has no cycle of length 1, 2, 3, or 4. Thus every danger outside A has minimum period at least 5.
\item
  On D, a 310-edge common upper graph and a 302-edge common lower graph have the same unique cyclic component: one simple 16-cycle. Its word is the displayed D word. All its edges are present for every parameter in D.
\end{enumerate}

Combined with Theorem~\ref{thm:PH.1}, these give the exact minimum-period classification

\begin{equation}\label{eq:PH.7}
p_{\min}(g)=
\begin{cases}
2,&\mathsf A,\\
5,&\mathsf B\text{ or }\mathsf C,\\
16,&\mathsf D,\\
\infty,&S_1\cup S_2\cup H_1\cup H_2.
\end{cases}
\end{equation}

A is disjoint from B, C, and D; D is disjoint from B and C; B and C can overlap. The first line therefore creates no priority ambiguity. On D, every homogeneous admissible periodic word is a rotation and repetition of the primitive 16-word. Its negative is already its rotation by eight.

Formula \eqref{eq:PH.7} and the full-language assertion use the two additional exact period-rigidity certificates identified above.

\subsection{Exact transition along a fixed-order segment}\label{09-phase-sub-7}

Consider

\begin{equation}\label{eq:PH.8}
g(t)=(13-2t,\ 15+7t,\ 7-t,\ 1+t,\ 11-t),\qquad0\le t\le1.
\end{equation}

Its strict order is 21534 throughout, and its independent coordinates are

\[
(a,b,c,d,e)=(2+9t,\ 2-t,\ 4,\ 6-2t,\ 1+t).
\]

The relevant forms reduce to

\[
\begin{aligned}
a-c-2d-e&=-15+12t<0,\\
d-a-b&=2-10t,\\
e-b&=-1+2t,\\
c-e&=3-t>0,\\
a-c-d-e&=-9+10t.
\end{aligned}
\]

Consequently

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}llr@{}}
\toprule\noalign{}
Segment portion & Homogeneous status & Minimum period \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0\le t<1/5\) & B & 5 \\
\(1/5\le t\le1/2\) & safe & infinity \\
\(1/2<t<9/10\) & C & 5 \\
\(t=9/10\) & safe \(H_1\) wall & infinity \\
\(9/10<t\le1\) & D & 16 \\
\end{longtable}
\endgroup

For the segment above, Figure~\ref{fig:segment-period} records the homogeneous minimum period, including its values at the endpoints.
\begin{figure}[!htbp]
\centering
\includegraphics[width=.84\linewidth]{figures/segment-period.pdf}
\caption{Homogeneous minimum period along the segment. An infinite value means that there is no dangerous periodic word. Filled points include the endpoint; open points exclude it.}\label{fig:segment-period}
\end{figure}

This is a complete continuum statement, not interpolation from two sample endpoints. A second exact check enumerates all nontrivial signed forms \(r\cdot g(t)\), with \(r\in\{-1,0,1\}^5\). Its complete breakpoint list, including the segment endpoints, is

\[
0,\frac1{10},\frac15,\frac29,\frac13,\frac4{11},
\frac38,\frac12,\frac23,\frac8{11},\frac9{10},1.
\]

These breakpoints and their complementary open intervals form 23 cells. On each cell the signs defining the 180-state graph are constant. Its least period is the shortest directed return length, or infinity if there is no return; the additional signed walls are included even when crossing them does not change safety.

\subsection{Original carries: an exact five-word computation}\label{09-phase-sub-8}

For positive integer gaps let

\[
B=1+\sum_{j=1}^5g_j=1+a+2b+3c+4d+5e,
\]

and let the original coefficient vector be \(\beta=(B,B-g_1,B-g_1-g_2,\ldots,1)\). The original carry is

\begin{equation}\label{eq:PH.9}
\Delta_i=D_{i-1}+D_{i+6}-(B+1)D_i+\sum_{j=1}^5g_jD_{i+j}.
\end{equation}

Original admissibility requires every reversed length-six block of the positive and negative parts of \(\Delta\) to be strictly lexicographically less than \(\beta\), and every six-window of D to contain both signs.

For \(W_C=(-1,-1,1,0,0)\), direct substitution in \eqref{eq:PH.9} gives

\phantomsection\label{loc:eq:PH.10}\[
\begin{aligned}
\Delta_0&=B+a-c-d-e,\\
\Delta_1&=B+1+b-e,\\
\Delta_2&=-B-2+c-e,\\
\Delta_3&=1-a-b-c-2d-e,\\
\Delta_4&=-1-a-2b-2c-d-e.
\end{aligned}
\]

Their signs are, respectively, \(+,+,-,-,-\) throughout the positive strict-order integer domain. Every first digit has magnitude at most B only if \(a\le c+d+e\), \(e\ge b+1\), and \(c\ge e+2\). The middle possibility \(e=b+1\) is impossible: it makes \(\Delta_1=B\), and the next reversed positive digit satisfies

\[
\Delta_0-(B-g_1)=a+b>0,
\]

so that block fails the lexicographic bound. Hence \(e\ge b+2\).

Conversely, when

\begin{equation}\label{eq:PH.11}
{e\ge b+2,\qquad c\ge e+2,\qquad a\le c+d+e,}
\end{equation}

the only possibly saturated first digits are \(\Delta_0=B\) and \(-\Delta_2=B\). In each case the next reversed digit of the same sign is zero, hence strictly below \(B-g_1\). The other first digits are strictly below B in magnitude: in particular

\[
B-|\Delta_3|=2+b+2c+2d+4e>0,\qquad
B-|\Delta_4|=c+3d+4e>0.
\]

Thus \eqref{eq:PH.11} is a necessary and sufficient condition for this particular word to be original admissible. This derivation uses the literal carry formula, including its second-digit saturation behavior.

The analytic small-period exclusion in Lemma~\ref{thm:OC.4} proves that these original five-words have minimum period five whenever the period-two condition fails. That condition is \(a\ge c+2d+e+1\), and it fails throughout the wall \(H_1\).

\subsection{Independent original-language rigidity on both walls}\label{09-phase-sub-9}

Homogeneous safety on \(H_1\) need not imply original safety. The discrepancy can be determined directly from the original inequalities, independently of the affine region classification.

\JournalStatement{Lemma}{PH.2}{weak margins after scaling} Let h be any positive integer five-gap vector and let \(q\ge2\) be an integer. If D is original admissible for \(g=qh\), then every nonzero-center homogeneous margin with h is nonnegative, and every five-window of D contains both signs.

For the first assertion, put \(E_i=D_i(D_{i-1}+D_{i+6})\in\{-2,-1,0,1,2\}\). At a nonzero center,

\[
D_i\Delta_i=-(B+1)+qM_i(h)+E_i.
\]

If \(M_i(h)<0\), its integrality gives \(qM_i(h)\le-2\), forcing \(D_i\Delta_i\le-B-1\), contrary to the first-digit bound. For the five-window assertion, suppose a five-window lacks a sign. Its immediately preceding center must have that sign, because the corresponding six-window contains both; the five-window contains the opposite sign as well. The preceding center's margin is then strictly negative, a contradiction.

When \(M_i(h)=0\), the first-digit bound additionally requires

\begin{equation}\label{eq:PH.12}
{E_i=D_i(D_{i-1}+D_{i+6})\ge1.}
\end{equation}

For either \(H_1\) or \(H_2\), the Farkas identity \eqref{eq:PH.5} has only the five coordinate inequalities and one equation. If any coordinate weight is positive, it certifies a strictly negative margin at every positive wall parameter. If all coordinate weights are zero, the margin is identically zero on the wall, so \eqref{eq:PH.12} applies. All other margins may be allowed without restriction to produce a common upper graph for original words.

Use seven-symbol states whose every five-window is mixed. There are 1268 such states. Appending a symbol supplies the eight symbols needed to test the margin at position 1 and both endpoint terms in \eqref{eq:PH.12}. Exact certificates give the following common graphs:

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2222}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Wall
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
States
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Edges
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Cyclic components
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Maximum component potential
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(H_1\) & 1268 & 2018 & two simple 5-cycles, \(W_C\) and its negative & 13 \\
\(H_2\) & 1268 & 2036 & none & 15 \\
\end{longtable}
\endgroup

There is a nonincreasing integer potential. Equality is possible only on the listed five-cycle edges; every other retained edge decreases the potential strictly. In the finite calculation, rational Farkas identities certify the excluded edges and integer rank comparisons certify the retained graph. Both checks use the stated wall equations.

\JournalStatement{Theorem}{PH.3}{scaled original walls} Let h have positive integer strict order 21534, and let \(q\ge2\) be an integer.

\begin{itemize}
\tightlist
\item
  If \(h\) lies on \(H_2\), there is no original admissible mixed word for \(qh\).
\item
  If \(h\) lies on \(H_1\), every original admissible mixed word for \(qh\) is a signed rotation and repetition of \(W_C\). Such a word exists exactly when \(b<e<c\) in the difference coordinates of \(h\). Its minimum period is 5.
\end{itemize}

The first statement and the language restriction follow from the common graphs. For \(H_1\), condition \eqref{eq:PH.11} applied to \(qh\) becomes \(q(e-b)\ge2\) and \(q(c-e)\ge2\). For positive integer differences and \(q\ge2\), these are equivalent to \(b<e<c\). This proves the remaining necessity and sufficiency.

\subsubsection{Removing the scaling assumption entirely}\label{09-phase-sub-10}

There is also an independent larger certificate for the entire unscaled integer walls. Parameterize \(H_1\) by arbitrary integers \(b,c,d,e\ge1\), with \(a=c+d+e\); parameterize \(H_2\) in the same way with \(a=c+2d+e\). Their gap matrices, on the columns \((b,c,d,e)\), are

\[
G_{H_1}=\begin{pmatrix}
1&1&1&1\\1&2&2&2\\0&0&1&1\\0&0&0&1\\0&1&1&1
\end{pmatrix},\qquad
G_{H_2}=\begin{pmatrix}
1&1&1&1\\1&2&3&2\\0&0&1&1\\0&0&0&1\\0&1&1&1
\end{pmatrix}.
\]

Use the original 6292-state carry graph, retaining the full matching mark. Every transition is one of three kinds: zero carry; a signed integer digit between one and the current coefficient minus one; or equality to that coefficient before the last matching position. Every kind is specified by two affine non-strict inequalities after writing each of \(b,c,d,e\) as one plus a nonnegative residual. For a rejected kind, an exact rational nonnegative combination of the two inequalities has a negative constant and nonpositive residual coefficients, proving its impossibility throughout the parameter orthant. Every case not explicitly excluded is retained.

The resulting exact common upper graphs are:

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Wall
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
States
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Edges
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Exact rejected affine pairs
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Cyclic state components
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(H_1\) & 6292 & 9884 & 6347 & two components of 6 marked states each \\
\(H_2\) & 6292 & 9922 & 7407 & none \\
\end{longtable}
\endgroup

On \(H_1\), each six-state marked component projects to the five cyclic seven-windows of one sign of \(W_C\). Each internal transition preserves that sign and decreases its phase by one modulo five. There are fourteen such internal edges in total. A common potential decreases strictly on every other edge. On \(H_2\) the potential decreases on every edge. Their maximum potential values are respectively 14 and 16.

For both potentials, we checked the rational edge-exclusion identities and integer values at the endpoints of every remaining edge. Applying the original carry inequalities checks that the retained cycles are legal. This argument does not use the earlier affine region classification or an enumeration of extreme rays.

\JournalStatement{Theorem}{PH.4}{unscaled original walls} For every positive integer strict-order gap vector \(g\):

\begin{itemize}
\tightlist
\item
  On \(H_2\), there is no original admissible mixed periodic word.
\item
  On \(H_1\), every original admissible mixed periodic word is a signed rotation and repetition of \(W_C\). Such a word exists if and only if \(e\ge b+2\) and \(c\ge e+2\), and then its minimum period is five.
\end{itemize}

The common graphs prove the exclusion and language restrictions; the exact word criterion \eqref{eq:PH.11} proves existence and its necessity. This removes every scaling and genericity assumption from the two wall statements. Theorem~\ref{thm:PH.3} is retained as a second, smaller certificate and a useful scaling corollary.

At \(t=9/10\), \eqref{eq:PH.8} gives

\[
g_*=(448,852,244,76,404)=40g(9/10),
\quad \beta=(2025,1577,725,481,405,1).
\]

The homogeneous graph is acyclic, while \(W_C\) is original admissible. Its carry vector is

\[
(2025,1994,-1943,-1019,-1057).
\]

The first carry equals the largest coefficient, but its next reversed positive digit is zero. This concrete calculation identifies exactly why homogeneous safety on a wall cannot be silently transferred to the original problem.

\section{Sharp common quartic potentials}\label{sec-10-quartic}

\subsection{Model and coordinates}\label{10-quartic-sub-1}

Let \(g_2>g_1>g_5>g_3>g_4>0\), and put \[
a=g_2-g_1,\quad b=g_1-g_5,\quad c=g_5-g_3,\quad
d=g_3-g_4,\quad e=g_4.
\] All five difference coordinates are positive, and \begin{equation}\label{eq:QP.1}
g=(b+c+d+e,\ a+b+c+d+e,\ d+e,\ e,\ c+d+e).
\end{equation}

The states are the 180 ternary vectors \(w\in\{-1,0,1\}^5\) containing both signs. A structural transition has the form \phantomsection\label{loc:eq:QP.2}\[
w=(w_1,\ldots,w_5)\longrightarrow
v=(w_2,w_3,w_4,w_5,x),\qquad x\in\{-1,0,1\},
\] where \(v\) also contains both signs. There are exactly 480 such transitions. It is allowed at \(g\) if \(w_1=0\), or if \begin{equation}\label{eq:QP.3}
\ell_{w,v}(g)=w_1\sum_{j=1}^5 g_jv_j>0.
\end{equation} The graph is invariant under \((w,v)\mapsto(-w,-v)\). A strict Lyapunov potential is a function \(\Phi\) on these states with \(\Phi(w)>\Phi(v)\) on every allowed transition. The existence of any such potential excludes directed cycles.

\subsection{Four explicit polynomial certificates}\label{10-quartic-sub-2}

Write \begin{equation}\label{eq:QP.4}
\begin{aligned}
S_1&=\{a\le c+2d+e,\ d\le a+b,\ e\le b\},\\
S_2&=\{a\le c+2d+e,\ d\le a+b,\ c\le e\},\\
H_1&=\{a=c+d+e\},\\
H_2&=\{a=c+2d+e\}.
\end{aligned}
\end{equation} The ambient condition in \eqref{eq:QP.4} is \(a,b,c,d,e>0\).

\JournalStatement{Theorem}{QP.A}{} There are four fixed even polynomials \(\Phi_{S_1},\Phi_{S_2},\Phi_{H_1},\Phi_{H_2}\), each of total degree at most four, such that \(\Phi_K\) strictly decreases on every allowed transition for every parameter in the corresponding whole cone or wall \(K\). The polynomials do not depend on the parameter inside their assigned domain. They may be taken with integer coefficients of absolute value at most 11, 22, 32, and 14, respectively.

The sixty coefficient rows in Appendix~\ref{sec-I-quartic-table} determine the polynomials completely: \begin{equation}\label{eq:QP.5}
\Phi_K(w)=\sum_{\alpha} c_{K,\alpha}w^\alpha,\qquad
\alpha\in\{0,1,2\}^5,\quad |\alpha|\in\{2,4\}.
\end{equation} There are 15 degree-two and 45 degree-four monomials. Terms with larger individual exponents are unnecessary on the ternary cube, since \(w_j^3=w_j\).

\subsubsection{Exact proof, independent of numerical optimization or extreme-ray enumeration}\label{10-quartic-sub-3}

Let \(u=(a,b,c,d,e)^{\mathsf T}\), and let \(G\) be the matrix in \eqref{eq:QP.1}, so \(g=Gu\). The integer drop \begin{equation}\label{eq:QP.6}
\Phi_K(w)-\Phi_K(v)
\end{equation} is evaluated on every one of the 480 structural transitions. Whenever \eqref{eq:QP.6} is positive, the desired conclusion holds directly. Whenever it is nonpositive, the source has \(w_1\ne0\), and the exact finite calculation gives a rational identity \begin{equation}\label{eq:QP.7}
-\ell_{w,v}(Gu)
=\sum_r\mu_r A_{K,r}u+\sum_s\nu_s E_{K,s}u,
\qquad \mu_r\ge0.
\end{equation} Here \(A_Ku\ge0\) comprises the five coordinate inequalities together with the inequalities in \eqref{eq:QP.4}, and \(E_Ku=0\) comprises the one stated wall equation for \(H_1\) or \(H_2\), or no equation for \(S_1,S_2\). Thus the right side of \eqref{eq:QP.7} is nonnegative throughout \(K\). The edge gate \eqref{eq:QP.3} is nonpositive, so this transition is not allowed. Every zero-center structural transition has a positive drop.

For each of the 480 structural transitions, substituting the corresponding two windows in the potential gives a polynomial difference. For every nonpositive drop, we verified the rational feasibility conditions \eqref{eq:QP.7}. They are obtained by equating the five linear coefficients, with nonnegative multipliers on the inequalities and unrestricted multipliers on the equations. The checks use exact arithmetic, without relying on numerical optimization or ray enumeration.

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Domain
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Nonzero polynomial coefficients
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Largest coefficient magnitude
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Descending structural transitions
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Exact blockers
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(S_1\) & 31 & 11 & 378 & 102 \\
\(S_2\) & 37 & 22 & 378 & 102 \\
\(H_1\) & 37 & 32 & 374 & 106 \\
\(H_2\) & 32 & 14 & 352 & 128 \\
\end{longtable}
\endgroup

These are finite symbolic certificates for entire real parameter regions, not checks at finitely many parameter values. Equations \eqref{eq:QP.6} and \eqref{eq:QP.7} establish Theorem~\ref{thm:QP.A}.

\JournalStatement{Corollary}{QP.A.1}{} Within the strict rank \(21534\), homogeneous safety is equivalent to the existence of a strict polynomial Lyapunov potential of degree at most four. Indeed, Theorem~\ref{thm:PH.1} identifies the safe locus as \(S_1\cup S_2\cup H_1\cup H_2\); Theorem~\ref{thm:QP.A} supplies such a polynomial on each piece. Conversely, strict descent forbids a directed cycle at any parameter.

This corollary depends on the complete phase theorem. Theorem~\ref{thm:QP.A} itself depends only on the definitions and exact identities given above.

\subsection{A seven-transition obstruction to every degree at most three}\label{10-quartic-sub-4}

The following seven structural transitions and positive weights will be used. The last column is the gate in difference coordinates when the source has nonzero first coordinate.

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1875}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1875}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1875}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1875}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(r\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Source \(s_r\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Target \(t_r\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Weight \(\lambda_r\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \((-1,-1,1,0,0)\) & \((-1,1,0,0,-1)\) & 2 & \(c+d+e-a\) \\
2 & \((-1,0,0,1,1)\) & \((0,0,1,1,-1)\) & 2 & \(c-e\) \\
3 & \((-1,1,-1,1,-1)\) & \((1,-1,1,-1,-1)\) & 1 & \(a+c+e\) \\
4 & \((-1,1,0,-1,0)\) & \((1,0,-1,0,-1)\) & 2 & \(d+e-b\) \\
5 & \((0,-1,-1,-1,1)\) & \((-1,-1,-1,1,0)\) & 1 & Unconditional \\
6 & \((0,-1,-1,1,-1)\) & \((-1,-1,1,-1,0)\) & 1 & Unconditional \\
7 & \((0,0,-1,0,1)\) & \((0,-1,0,1,0)\) & 2 & Unconditional \\
\end{longtable}
\endgroup

Both the source and target vectors contain both signs. Direct multiplication gives the particularly simple identity \begin{equation}\label{eq:QP.8}
{
\sum_{r=1}^7\lambda_rs_rs_r^{\mathsf T}
=\sum_{r=1}^7\lambda_rt_rt_r^{\mathsf T}
=8I_5-J_5,
}
\end{equation} where \(J_5\) is the all-ones matrix. The common matrix has diagonal entries seven and every off-diagonal entry minus one. The weights sum to eleven.

\JournalStatement{Theorem}{QP.B}{} If \begin{equation}\label{eq:QP.9}
c>e,\qquad b<d+e,\qquad a<c+d+e
\end{equation} and all five difference coordinates are positive, no real polynomial of total degree at most three can strictly decrease on every allowed transition. The coefficients are allowed to depend arbitrarily on the particular parameter.

\JournalProof{Proof.} Conditions \eqref{eq:QP.9} make all four nontrivial gates in the table positive; the other three transitions are unconditional. Suppose a polynomial \(P\) of degree at most three strictly decreases on the graph. Sign symmetry shows that \phantomsection\label{loc:eq:QP.10}\[
P_{\mathrm{ev}}(w)=\frac{P(w)+P(-w)}2
\] also strictly decreases on every edge. Since the odd homogeneous components cancel, \(P_{\mathrm{ev}}(w)=c_0+w^{\mathsf T}Qw\) for a real symmetric matrix \(Q\). Strict descent and positive weights imply \phantomsection\label{loc:eq:QP.11}\[
\sum_r\lambda_r
\bigl(P_{\mathrm{ev}}(s_r)-P_{\mathrm{ev}}(t_r)\bigr)>0.
\] But \eqref{eq:QP.8} makes the left side exactly \[
\operatorname{tr}\!\left(
Q\left[\sum_r\lambda_rs_rs_r^{\mathsf T}
-\sum_r\lambda_rt_rt_r^{\mathsf T}\right]\right)=0.
\] This contradiction proves the theorem. The argument is exact and does not use an optimization result.

\subsection{A full-dimensional safe region where quartic degree is sharp}\label{10-quartic-sub-5}

Define \phantomsection\label{loc:eq:QP.12}\[
{
\mathcal U=
\{(a,b,c,d,e)>0:
e<b<d+e,\quad e<c,\quad
\max(0,d-b)<a<c+d+e\}.
}
\] This is a nonempty open polyhedral cone. Its inequalities imply \(e<b\), \(d<a+b\), and \(a<c+d+e<c+2d+e\), so \(\mathcal U\subset S_1\). They also imply \eqref{eq:QP.9}.

\JournalStatement{Theorem}{QP.C}{sharp degree} For every parameter in \(\mathcal U\), the homogeneous graph is acyclic and the least possible total degree of a strict polynomial Lyapunov potential is exactly four.

Theorem~\ref{thm:QP.A} gives the same quartic \(\Phi_{S_1}\) throughout \(\mathcal U\). Theorem~\ref{thm:QP.B} excludes every degree at most three, even if chosen separately at each point. This proves Theorem~\ref{thm:QP.C}.

A generic positive integer example is \phantomsection\label{loc:eq:QP.13}\[
(a,b,c,d,e)=(7,4,6,8,2),\qquad
g=(20,27,10,2,16).
\] Its graph has 180 states and 306 allowed transitions. The certificate \(\Phi_{S_1}\) drops by at least one on all 306 edges. The seven obstruction transitions have positive nonzero-center margins \(9,4,15,6\). All nonzero signed subset sums of \(g\) are nonzero; their least absolute value is one.

Consequently, the generic-language lifting theorem applies at \phantomsection\label{loc:eq:QP.14}\[
4g=(80,108,40,8,64),\qquad
(b_1,\ldots,b_6)=(301,221,113,73,65,1).
\] The original complete-lex dangerous-word language is empty there. The intrinsic closed-ball interpretation uses the published intrinsic recognition theorem \cite[Theorem 1]{LiuLiu2027Recognition}. The polynomial degree claim concerns the homogeneous five-window graph, not a polynomial realization of the larger original graph.

\subsection{Degree bounds and scope}\label{10-quartic-sub-6}

For any finite sign-symmetric state graph, positive edge weights whose source and target second-moment matrices agree obstruct all strict polynomial potentials of degree at most three, by the proof of Theorem~\ref{thm:QP.B}. The general feature-space duality is the classical finite-dimensional theorem of alternatives.

In the dangerous-word model, the seven-transition \(8I-J\) identity, the associated open safe parameter cone, and the matching quartic potential give the sharp obstruction and upper bound. Acyclicity does not by itself imply a quadratic energy description, even inside a single strict gap ordering.

The four quartics establish a complete low-degree atlas only for rank \(21534\) with five gaps. No arbitrary-order degree-four claim, ambient sphere claim, or full all-order density formula follows from this certificate.

\section{Marked original graphs and a rigid sixteen-cycle language}\label{sec-11-original-core}

\subsection{Original local inequality and sharp threefold lifting}\label{11-original-core-sub-1}

Let \(m=n-1\), \(g_j\in\mathbb Z_{>0}\), \(G=\sum g_j\), \(b_k=1+\sum_{j=k}^m g_j\), \(b_n=1\), and \[
\Delta_i=D_{i-1}+D_{i+n}-(G+2)D_i+\sum_{j=1}^m g_jD_{i+j}.
\] For nonzero centres put \[
M_i(g)=D_i\sum_jg_jD_{i+j},\qquad E_i=D_i(D_{i-1}+D_{i+n}).
\] Since \(D_i\Delta_i=M_i+E_i-G-2\le0\), the necessary first-digit bound \(|\Delta_i|\le b_1\) gives \begin{equation}\label{eq:OC.1}
{M_i(g)\ge1-E_i\ge-1.}
\end{equation}

Integer-ray stabilization from scale three is already established in \cite[Section 11]{LiuLiu2027Recognition}. The next statement connects a strict homogeneous word to the complete original predicate and records sharp positive-gap examples.

\JournalStatement{Theorem}{OC.1}{every order} Every strictly homogeneous mixed periodic word at a positive integer vector \(h\) is original admissible at \(qh\), for every integer \(q\ge3\). If all nonzero ternary signed sums of \(h\) are nonzero, then \phantomsection\label{loc:eq:OC.2}\[
\mathcal L_{\rm raw}(qh)=\mathcal L_{\rm hom}(h)\quad(q\ge3).
\] The constant three is optimal.

\JournalProof{Proof.} A strictly homogeneous word contains each sign in every \(m\)-window: a longer gap between occurrences would give a nonpositive margin at its first occurrence. At \(qh\), every nonzero-centre margin is at least three, so \(|\Delta_i|\le G+1\). Equality forces \(q=3\), \(M_i(h)=1\), and \(E_i=-2\). Thus the preceding symbol is opposite, and the preceding carry contributes zero to the current digit stream. Its block starts with \((b_1,0)\), which is strictly below \((b_1,b_2)\). At zero centres, both signs in the following \(m\)-window give \(|\Delta_i|\le G-2\min g_j+2<b_1\).

Conversely, \eqref{eq:OC.1} and integrality imply \(M_i(h)\ge0\) for an original word at \(qh\), \(q\ge2\). Every \(m\)-window must contain both signs: otherwise its preceding \(n\)-window forces the missing sign at the preceding centre, with margin at most \(-q\min h_j<-1\). All relevant margin rows are nonzero; genericity therefore makes their nonnegative values strictly positive. For optimality, \(h=(1,2)\) has an alternating homogeneous word; the original graph at \(2h=(2,4)\) is acyclic, whereas at \(3h=(3,6)\) the alternating word is legal. Independent original certificates are included. \qed

\subsection{Uniform cyclic-core theorem}\label{11-original-core-sub-2}

On ternary \(m\)-windows containing both signs, a structural edge \(s\to t\) has gate \(\ell_{s,t}(g)=s_1\sum_jg_jt_j\) when \(s_1\ne0\); zero-centre edges are unconditional.

Let \(C\) be the relative interior of a cone generated by \(r_1,\ldots,r_k\), within the positive gap domain. Define \(U_C\) by keeping unconditional edges and gates with \(\max_j\ell(r_j)>0\). Define \(L_C\) by keeping unconditional edges and gates with all \(\ell(r_j)\ge0\), not all zero. Then \[
L_C\subseteq G(g)\subseteq U_C\qquad(g\in C).
\]

\JournalStatement{Theorem}{OC.2}{} If every cyclic edge of \(U_C\) belongs to \(L_C\), all parameters in \(C\) have exactly the same entire homogeneous periodic language.

\JournalProof{Proof.} Every actual periodic path lies in \(U_C\). Every periodic path in \(U_C\) uses only cyclic edges, hence lies in \(L_C\) and in every actual graph. This proves both inclusions for every period simultaneously. \qed

This is sufficient, not necessary: upper graphs may mix incompatible parameter choices and thus contain spurious cycles.

\JournalStatement{Corollary}{OC.2.1}{} If additionally \(C\) is full dimensional, for every positive integer \(h\in C\) and \(q\ge3\), \phantomsection\label{loc:eq:OC.3}\[
{\mathcal L_{\rm raw}(qh)=
\mathcal L_{\rm hom}(h)=\mathcal L_{\rm per}(U_C).}
\] Indeed, \eqref{eq:OC.1} puts every original margin at \(h\) at least zero. Any zero of a nonzero linear form at an interior point of a full-dimensional cone can be made positive nearby; its edge is therefore in \(U_C\). The cycle then uses only lower edges, with strictly positive margins. Theorem~\ref{thm:OC.1} gives the reverse inclusion. Genericity is unnecessary here.

On a lower-dimensional cone, one must add to the upper graph gates identically zero on that cone before using this argument. The original dangerous five-period middle wall in the phase branch demonstrates why.

The elementary cyclic-core argument gives a uniform certificate for this arithmetic language.

\subsection{Exact affine upper graphs for the original language, in every order}\label{11-original-core-sub-3}

Let \(g=g^{(0)}+Rr\), \(r\in\mathbb Z_{\ge0}^d\), with \(g^{(0)}\) positive integral and \(R\) nonnegative integral. In the marked-state template of \cite{LiuLiu2027Recognition}, the carry and each bound are affine in \(r\). For a previous mark and a proposed carry sign \(s=\pm1\), put \(h=1+\max(s\,\mathrm{mark},0)\). The possible transitions are precisely:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\Delta=0\), with new mark zero;
\item
  \(s\Delta-1\ge0\), \(b_h-s\Delta-1\ge0\), with new mark zero;
\item
  \(s\Delta-b_h=0\), with new mark \(sh\), provided \(h<n\).
\end{enumerate}

An equality is two opposite inequalities. The integer constants one are essential: this is an upper relaxation of integer parameter transitions, not an assertion about arbitrary nonintegral original digits.

For two affine inequalities \[
A_0+A\cdot r\ge0,\qquad B_0+B\cdot r\ge0,\qquad r\ge0,
\] define \[
I=\{t\in[0,1]:tA_j+(1-t)B_j\le0\ \text{for every }j\}.
\] The standard Farkas alternative gives infeasibility over the reals exactly when \begin{equation}\label{eq:OC.4}
{I\ne\varnothing,\quad
\min_{t\in I}\bigl(tA_0+(1-t)B_0\bigr)<0.}
\end{equation} Only the endpoints of the rational interval \(I\) must be checked. The infeasibility witness is a rational \(t\): its two nonnegative weights cancel or reverse every variable coefficient while leaving a strictly negative constant. Conversely Farkas supplies such normalized weights.

Keep every transition whose real relaxation is feasible. This upper graph contains every original graph in the infinite integer family. False positives from integrality relaxation or incompatible parameters only make a successful acyclicity or language certificate stronger.

A useful language certificate consists of an integer rank \(H\), a set \(K\), and phases \(\phi:K\to\mathbb Z/p\mathbb Z\). Every upper edge outside \(K\times K\) must strictly lower \(H\). Every internal edge must preserve \(H\) and change phase by \(-1\), and each state's first symbol must equal the prescribed word at its phase. A closed walk then stays in \(K\) and reads repetitions of that word. A separate uniform legality proof gives equality of languages.

The Farkas alternative is classical \cite{BoydVandenberghe2004}. The present application preserves all original digit bounds and equality marks.

\subsection{Complete original sixteen-period rigidity}\label{11-original-core-sub-4}

Put \[
a=g_2-g_1,\quad b=g_1-g_5,\quad c=g_5-g_3,\quad
d=g_3-g_4,\quad e=g_4.
\] Define \(v=e-b,\ w=c-e,\ z=a-c-d-e,\ q=d-z\). Consider the entire integer family \begin{equation}\label{eq:OC.5}
{b\ge1,\quad v,w,z\ge3,\quad q\ge1,}
\end{equation} with \begin{equation}\label{eq:OC.6}
g=
\begin{pmatrix}
3&2&1&1&1\\5&4&2&3&2\\1&1&0&1&1\\1&1&0&0&0\\2&2&1&1&1
\end{pmatrix}
\begin{pmatrix}b\\v\\w\\z\\q\end{pmatrix}.
\end{equation}

\JournalStatement{Theorem}{OC.3}{} At every parameter in \eqref{eq:OC.5}, all original dangerous periodic words are exactly the rotations and repetitions of \phantomsection\label{loc:eq:OC.7}\[
W=(-1,-1,1,-1,1,-1,0,0,1,1,-1,1,-1,1,0,0).
\] The primitive period is sixteen, and negation is rotation by eight. No scaling or genericity hypothesis is present.

\textbf{Existence, including boundary saturation.} Write \((b,v,w,z,q)=(1,3,3,3,1)+r\), \(r\ge0\). The certificate lists every affine carry and first-digit slack. All carry signs are constant, and all slacks are nonnegative. Up to the sign-reversing shift by eight, equality is possible only at positions \(0,3,4,5\), with respective slacks \[
q-1,\quad z-3,\quad v-3,\quad w-3.
\] At each such position, the preceding carry has the opposite sign, making the next digit of the same stream zero. Thus every full reversed lex test passes. Every six-window contains both signs. The shift by eight negates a nonzero entry, so no proper divisor of sixteen is a period.

\textbf{Uniqueness of the entire language.} The affine upper-graph construction applied to \eqref{eq:OC.5} produces an upper graph on 6,292 original marked states with 8,644 edges. Its certificate contains 8,510 distinct rejected constraint pairs, each with the exact rational weight from \eqref{eq:OC.4}. The computed condensation rank strictly decreases except inside 24 marked states. Those states project onto the sixteen distinct seven-windows of \(W\), and every internal edge changes phase by \(-1\bmod16\). Duplicate states record lex saturation and do not introduce new symbol words. The rank-and-phase certificate proves that every closed walk reads repetitions of \(W\).

The exclusion identities, phase projection and carry identities hold identically in the free parameters. Thus checking them on the transitions of the finite upper graph proves the assertion throughout the infinite family, rather than only for selected integer points. \qed

The minimum total gap sum in \eqref{eq:OC.5} occurs uniquely at \[
g=(16,34,8,4,15),\qquad \sum g_j=77.
\] Since the sum in \eqref{eq:OC.6} is \(12b+10v+4w+6z+5q\), its exact generating function is \begin{equation}\label{eq:OC.8}
{
\frac{z^{77}}{(1-z^{12})(1-z^{10})(1-z^4)(1-z^6)(1-z^5)}.
}
\end{equation}

\JournalStatement{Corollary}{OC.3.1}{joint parameter-and-word enumeration} Let \(\mathcal L_p(g)\subseteq\{-1,0,1\}^p\) denote the length-\(p\) original dangerous words, with a distinguished starting position. Throughout \eqref{eq:OC.5}, \[
|\mathcal L_p(g)|=
\begin{cases}16,&16\mid p,\\0,&16\nmid p.\end{cases}
\] There is exactly one primitive cyclic class, of length sixteen. Consequently the complete two-variable generating function on this family is \phantomsection\label{loc:eq:OC.8a}\[
{
\sum_{g\in D_{\rm r}}\sum_{p\ge1}|\mathcal L_p(g)|\,x^{\sum g_j}t^p
=
\frac{16t^{16}x^{77}}
{(1-t^{16})(1-x^{12})(1-x^{10})(1-x^4)(1-x^6)(1-x^5)}.
}
\] For primitive cyclic classes, replace \(16t^{16}/(1-t^{16})\) by \(t^{16}\). This is an identity for the specified entire family, not for all dangerous parameters or all orders.

\Needspace{5.2\baselineskip}
\subsection{Original periods three and four are excluded analytically}\label{11-original-core-sub-5}
\JournalAfterHeadingtrue\JournalStatement{Lemma}{OC.4}{} In the strict ranking \(21534\), no primitive original dangerous word has period three or four. Period two is possible exactly when \begin{equation}\label{eq:OC.9}
a\ge c+2d+e+1.
\end{equation}

\JournalProof{Proof.} A mixed period-three word has a sign occurring exactly once. At that centre the own residue has weight \(g_3\), smaller than each other residue weight \(g_1+g_4\) and \(g_2+g_5\). Thus \(M_i<0\). Since \(n=6\) is zero modulo three and the preceding position does not carry the unique sign, \(E_i\le1\), contradicting \eqref{eq:OC.1}.

For period four, a sign occurring exactly once similarly has own residue \(g_4\), smaller than each of \(g_1+g_5,g_2,g_3\), so \(M_i<0\). Neither the preceding position nor the position shifted by six can carry the unique sign; hence \(E_i\le0\), again contradicting \eqref{eq:OC.1}. The only remaining mixed words are binary with two occurrences of each sign. They are alternating, or rotations/sign changes of \((1,1,-1,-1)\). At the second positive entry of the latter, \[
M_i=g_4+g_3-g_1-g_5-g_2<0,\qquad E_i=0,
\] which is impossible.

The alternating word has margin \(g_2+g_4-g_1-g_3-g_5=a-c-2d-e\). Its two endpoints cancel when \(n=6\); direct substitution gives \eqref{eq:OC.9}. At the allowed first-digit equality, the next same-stream digit is zero. \qed

\subsection{Complete original minimum-period formula and its dependencies}\label{11-original-core-sub-6}

Appendix~\ref{sec-J-historical-completeness} gives the nineteen-region description of the complement. Section~\ref{sec-20-density-phase} displays the row that excludes each discarded region after restriction. Combined with the four explicit words, these give the following description of original danger: \phantomsection\label{loc:eq:OC.10}\[
\begin{aligned}
A_{\rm r}:&\ a\ge c+2d+e+1,\\
B_{\rm r}:&\ d\ge a+b+2,\\
C_{\rm r}:&\ e\ge b+2,\ c\ge e+2,\ a\le c+d+e,\\
D_{\rm r}:&\ e\ge b+3,\ c\ge e+3,\
                    c+d+e+3\le a\le c+2d+e-1.
\end{aligned}
\] Completeness uses the nineteen-region classification, rather than enumeration of a finite range of parameters.

For completeness, the remaining five-word on \(B_{\rm r}\) is \(W_B=(-1,0,1,-1,1)\). Writing \(B=1+\sum_jg_j\), its carries are \phantomsection\label{loc:eq:OC.12}\[
\bigl(B+2+a+b-d,\ d-a,\ -B-2+a+c,\
      B+3-a-c-d,\ -B-3+d-b\bigr).
\] On \(d\ge a+b+2\), their signs are \(+,+,-,+,-\). The first, third and fifth magnitudes are at most \(B\), using respectively \(d-a-b\ge2\), \(a+c\ge2\) and \(d-b\ge3\); the other two are strictly below \(B\). At each possible equality, the preceding carry has the opposite sign, so the next reversed digit is zero and the complete lexicographic test passes. Every six-window contains both signs. Together with the exact \(W_C\) computation, Lemma~\ref{thm:OC.4} and Theorem~\ref{thm:OC.3}, this supplies original witnesses on all four branches without a first-digit shortcut.

Theorem~\ref{thm:OC.3}, Lemma~\ref{thm:OC.4}, and the exhibited period-five words give \phantomsection\label{loc:eq:OC.11}\[
{
p_{\min}^{\rm raw}=
\begin{cases}
2,&A_{\rm r},\\
5,&B_{\rm r}\text{ or }C_{\rm r},\\
16,&D_{\rm r},\\
\infty,&\text{otherwise}.
\end{cases}}
\] The only overlap is \(B_{\rm r}\cap C_{\rm r}\), with minimum five in either case. Formula \eqref{eq:OC.8} is therefore the exact generating function for all original minimum-period-sixteen parameters in this entire ranking cone.

Theorem~\ref{thm:OC.1} also has a sharp six-letter example: \[
h=(8,16,4,2,7).
\] Independent full original DAG certificates prove that \(h\) and \(2h\) are safe. At \(3h\), the coordinates are \((a,b,c,d,e)=(24,3,9,6,6)\), hence \((b,v,w,z,q)=(3,3,3,3,3)\); Theorem~\ref{thm:OC.3} gives primitive dangerous period sixteen. These assertions do not depend on the region table.

Section \hyperref[sec-20-density-phase]{Weighted phase densities} gives the exact original safety series and arbitrary-weight density formulas. The homogeneous and wall statements are proved in Section \hyperref[sec-09-phase]{A complete homogeneous phase diagram}; the quartic sharpness statement is proved in Section \hyperref[sec-10-quartic]{Sharp common quartic potentials}.

\section{Monotone tails and exact preservation of the entire language}\label{sec-12-lifting}

\subsection{Model and notation}\label{12-lifting-sub-1}

Write the total number of gaps as \(M=m+r\), with a head of length \(m\ge 1\) and a possibly empty tail of length \(r\ge 0\):

\[
g=(H_1,\ldots,H_m,t_1,\ldots,t_r),\quad
 t_1\ge\cdots\ge t_r>0,\qquad T=\sum_{j=1}^r t_j.
\]

The empty tail has \(T=0\). A periodic word \(D\) has symbols in \(\{-1,0,1\}\) and contains both signs. Set

\[
S_i(g)=\sum_{j=1}^{M}g_jD_{i+j},\qquad M_i(g)=D_iS_i(g),\qquad
G=\sum_{j=1}^{M}g_j.
\]

Homogeneous danger means \(M_i(g)>0\) at every nonzero center; this itself implies that every length-\(M\) window contains both signs. Equivalently one may include that window condition in the definition.

For the original integer predicate, all gaps are positive integers, \(n=M+1\), \(b_k=1+\sum_{j=k}^M g_j\), \(b_n=1\), and

\begin{equation}\label{eq:L.1}
\Delta_i=D_{i-1}+D_{i+n}-(G+2)D_i+S_i(g).
\end{equation}

Both positive-part carry streams must have each backward length-\(n\) block strictly lexicographically below \((b_1,\ldots,b_n)\). The original definition also requires every length-\(n\) symbol window to contain both signs.

The elementary first-digit necessary condition, proved directly from \eqref{eq:L.1}, is

\begin{equation}\label{eq:L.2}
{M_i(g)\ge 1-D_i(D_{i-1}+D_{i+n})\ge-1\qquad(D_i\ne0).}
\end{equation}

Put \(E_i=D_i(D_{i-1}+D_{i+n})\). Indeed \(D_i \Delta_i = E_i-G-2+M_i \le  0\), because \(E_i\le 2\) and \(M_i\le G\). Thus the first-digit bound \(|\Delta_i|\le G+1\) gives \eqref{eq:L.2}.

\Needspace{5.2\baselineskip}
\subsection{Monotone-tail localization theorem}\label{12-lifting-sub-2}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{L.1}{homogeneous localization} If \(\min_j H_j>T\), every homogeneous mixed periodic word for \(g\) has both signs in every length-\(m\) window.

\JournalStatement{Theorem}{L.2}{original localization} If all gaps are positive integers and \(\min_j H_j\ge T+2\), every original mixed periodic word for \(g\) has both signs in every length-\(m\) window.

These statements do not assume genericity, a particular head sorting, a particular period, zero mean, or any upper bound on tail length. The tail may have equal entries. Its total mass, rather than its length, appears in the head-dominance hypothesis.

\subsubsection{A possible long zero gap makes support clusters monochromatic}\label{12-lifting-sub-3}

Suppose a length-\(m\) run of zeros occurs. List nonzero positions on the periodic integer line and cut between consecutive support positions whenever their distance exceeds \(m\). At least one such cut exists, so this partitions the support into finite clusters, periodically repeated. Consecutive support positions inside one cluster are at distance at most \(m\).

If a cluster has both signs, let its last symbol have sign \(\sigma\), and take the last \(-\sigma\) entry in that cluster, at \(i\). Its next support position is at distance at most \(m\), has sign \(\sigma\), and every later support position in that cluster has sign \(\sigma\). A different cluster cannot be reached within the next \(m\) positions after the last support position of this one. Consequently all nonzero entries among \(D_{i+1},\ldots,D_{i+m}\) have sign \(\sigma\), and at least one exists. Hence

\[
M_i(g)\le-\min_j H_j+T.
\]

This is negative in Theorem~\ref{thm:L.1} and at most \(-2\) in Theorem~\ref{thm:L.2}, contradicting homogeneous positivity or \eqref{eq:L.2}. Thus every cluster is monochromatic.

\subsubsection{The extremal cluster and Abel summation}\label{12-lifting-sub-4}

Reverse all signs if necessary so that the sum of one period is nonnegative. Start a forward cumulative path at a negative entry. Its initial negative step guarantees a negative value, and its nonnegative period drift guarantees that its values on the forward half-line have an attained minimum. Choose an arrival at that minimum, at index \(i\), with \(D_i=-1\).

All future partial sums

\[
Q_s=\sum_{j=1}^sD_{i+j}\qquad(s\ge1)
\]

are nonnegative. The chosen negative entry must be the last support position of its negative cluster: any subsequent negative entry in the same cluster would make the cumulative path still lower. Therefore

\begin{equation}\label{eq:L.3}
D_{i+1}=\cdots=D_{i+m}=0.
\end{equation}

For the homogeneous predicate, only the monotone tail contributes at \(i\). Abel summation gives

\[
S_i(g)=\sum_{j=m+1}^{M-1}(g_j-g_{j+1})Q_j+g_MQ_M\ge0,
\]

contradicting \(D_i=-1\) and \(M_i(g)>0\). For \(r=0\), the sum is zero and the same contradiction holds.

\subsubsection{Full original lexicographic exclusion of the extremal cluster}\label{12-lifting-sub-5}

For the original predicate, the first digit alone may be saturated, so a separate argument is essential. Suppose the preceding \(h\) symbols have already been forced negative. Exact expansion of \eqref{eq:L.1}, including those negative symbols, gives

\begin{equation}\label{eq:L.4}
\Delta_{i-h}=b_{h+1}+1+D_{i-h-1}+R_h,\qquad
R_h=\sum_{s=1}^{M-h}g_{h+s}D_{i+s}+D_{i+M+1-h}.
\end{equation}

For every \(0\le h\le M\), \(R_h\ge 0\). To see this, discard the zero symbols \eqref{eq:L.3}. If any terms remain, their coefficients are a suffix of the decreasing tail, followed by the coefficient \(1\). All are nonnegative and decreasing because the integer tail has \(t_r\ge 1\). Their prefix sums, starting after the first \(m\) zeros, are the nonnegative \(Q_s\). Abel summation proves the claim. If \(M+1-h\le m\), all terms vanish.

At \(h=0\), \eqref{eq:L.4} is at least \(b_1\). Original strict lex forces equality, forcing \(D_{i-1}=-1\) and \(R_0=0\). After \(h\) equal digits, the same argument forces the next digit to equal \(b_{h+1}\), the next preceding symbol to be negative, and \(R_h=0\). At \(h=M=n-1\), the digit is at least \(b_n\), so the complete backward block cannot be strictly below \(b\). This contradiction rules out every length-\(m\) zero run.

\subsubsection{From no zero gap to both signs in every head window}\label{12-lifting-sub-6}

If some length-\(m\) window lacks a given sign, take the last occurrence of that sign immediately preceding the resulting longer gap between its occurrences. The next \(m\) entries have no such sign. They cannot all vanish by the preceding argument, so at least one has the opposite sign. The estimate \(M_i(g)\le-\min_j H_j+T\) contradicts homogeneous positivity or \eqref{eq:L.2} again. This proves both localization theorems.

\Needspace{5.2\baselineskip}
\subsection{A uniform sufficient margin for full original legality}\label{12-lifting-sub-7}
\JournalAfterHeadingtrue\JournalStatement{Lemma}{L.3}{} Let positive integer gaps \(g\) be given. Suppose a periodic ternary word has both signs in every length-\(M\) window and

\phantomsection\label{loc:eq:L.5}\[
M_i(g)\ge3\qquad(D_i\ne0).
\]

Then the word is original-admissible. Every relevant lex comparison resolves within its first two digits.

For a nonzero center, \(|\Delta_i|=G+2-M_i-E_i\le G+1=b_1\). Equality requires \(M_i=3\) and \(E_i=-2\), which forces \(D_{i-1}=-D_i\). At the preceding center the carry has sign opposite to \(D_{i-1}\) (or is zero), so the same carry stream has digit zero there. Thus the first two digits are \((b_1,0)<(b_1,b_2)\). Otherwise the first digit is already smaller. At a zero center, both signs occur among the weighted future entries, and all gaps are at least one. Thus \(|S_i|\le G-2\), whence \(|\Delta_i|\le G<b_1\). QED.

The constant three is a uniform sufficient threshold. No new optimality claim for the nonempty-tail setting is made here.

\subsection{Exact full-language lifting from an arbitrary generic head}\label{12-lifting-sub-8}

For a positive real head \(h\) of length \(m\), define its signed-sum clearance

\[
\kappa(h)=\min\{|c\cdot h|:c\in\{-1,0,1\}^m\setminus\{0\}\}.
\]

Call it generic when \(\kappa(h)>0\). This is a property of the head alone; the extended vector need not be generic.

\JournalStatement{Theorem}{L.4}{homogeneous language lift} For any \(Q>0\) and decreasing positive real tail, if \(Q \kappa(h)>T\), then

\begin{equation}\label{eq:L.6}
{\mathcal L_{\rm hom}(Qh,t)=\mathcal L_{\rm hom}(h).}
\end{equation}

\JournalStatement{Theorem}{L.5}{original language lift} Suppose \(h\) and \(Qh,t\) are positive integer vectors (it suffices to take integer \(Q\ge 1\)), and \(Q \kappa(h)\ge T+3\). Then

\begin{equation}\label{eq:L.7}
{\mathcal L_{\rm raw}(Qh,t)=\mathcal L_{\rm hom}(h).}
\end{equation}

The equality is literal equality of periodic symbol words, with their actual periods and phases. There is no zero insertion, period multiplication, recoding, or assertion only about the existence of one witness. Consequently all shortest periods, primitive cyclic classes, periodic word counts and periodic-language complexity are preserved.

For the forward inclusion from the core language, every nonzero head margin is at least \(Q \kappa(h)\), and the appended tail changes it by at most \(T\). Thus \eqref{eq:L.6} follows by positivity and \eqref{eq:L.7} by Lemma~\ref{thm:L.3}. The head word's existing length-\(m\) sign windows remain valid for all longer windows.

For the reverse inclusion, localization applies because \(\kappa(h)\le\min_j h_j\). Every head window therefore has both signs. At every nonzero center, the head signed row is nonzero and its margin is either at least \(Q \kappa(h)\) or at most \(-Q \kappa(h)\). The latter remains negative for \eqref{eq:L.6}, and at most \(-3\) for \eqref{eq:L.7}, after adding the entire tail. It contradicts homogeneous positivity or \eqref{eq:L.2}. Hence every nonzero center has a strictly positive head margin, proving the equalities.

\subsubsection{Linear-size arbitrary-order lifts}\label{12-lifting-sub-9}

If \(h\) is a generic positive integer vector then \(\kappa(h)\ge 1\). For every \(r\ge 0\),

\phantomsection\label{loc:eq:L.8}\[
{g^{(r)}=((r+3)h_1,\ldots,(r+3)h_m,\underbrace{1,\ldots,1}_{r})}
\]

satisfies \eqref{eq:L.7}. The core coefficients grow only linearly in the number of new gaps. Repeated tail entries create signed-sum walls, yet the whole original periodic language is unchanged. Thus genericity of the \emph{extended vector} is neither required nor generally true.

\subsection{Common-core lifting without any genericity assumption}\label{12-lifting-sub-10}

Let \(R\) be an \(m\times k\) matrix of nonnegative integers with every row nonzero, and let \(H=R u\), with \(u>0\). Consider the finite structural graph whose states are length-\(m\) ternary windows containing both signs. An edge has full word \((x_0,\ldots,x_m)\) with both endpoint windows in this state set. If \(x_0=0\), include it in \(U\). Otherwise define its integer coefficient vector

\[
a_e=R^{\mathsf T}(x_0x_1,\ldots,x_0x_m)^{\mathsf T}.
\]

Include the edge in \(U\) if \(a_e\) has a positive coordinate \textbf{or is identically zero}. All other edges have nonpositive coordinates and at least one negative coordinate. The identically-zero clause is required when \(R\) has less than full row rank; it must not be silently omitted.

Assume the following finite, parameter-free condition:

\begin{quote}
Every conditional edge lying on a directed cycle of \(U\) has \(a_e\ge 0\) coordinatewise and \(a_e\ne 0\).
\end{quote}

\JournalStatement{Theorem}{L.6}{common-core lift} Append any decreasing positive integer tail of total \(T\). If every \(u_j\) is an integer at least \(T+3\), then

\begin{equation}\label{eq:L.9}
{\mathcal L_{\rm raw}(Ru,t)=\mathcal L_{\rm per}(U).}
\end{equation}

The right side denotes periodic symbol words read on closed walks of \(U\). The same homogeneous equality holds for positive real \(u_j>T\), with real positive decreasing tails. It is enough that the full extended gaps be integers in the original theorem; integrality of \(u\) itself can be dropped if the displayed coordinate lower bounds still hold.

Let \(s=\min_j u_j\). Every head gap is at least \(s\), so localization applies. For any excluded conditional edge, \(a_e\cdot u\le-s\); after the tail it is at most \(-3\), contradicting \eqref{eq:L.2}. Every original periodic word therefore projects to a closed walk in \(U\). Conversely every conditional cyclic edge of \(U\) has head margin at least \(s\), and hence extended margin at least three. Lemma~\ref{thm:L.3} proves full original legality. This proves \eqref{eq:L.9}, without assuming that any individual parameter avoids a signed-sum wall.

The graph \(U\) is fixed at head order \(m\); increasing \(r\) does not enlarge the certificate that identifies its recurrent word language. This is a sufficient common-core hypothesis, not a claim that every sorting cone satisfies it.

\textbf{Acyclic version with offset two.} If \(U\) is acyclic, it is enough to assume \(u_j\ge T+2\) in the original integer theorem. Localization still applies, and every excluded edge has extended margin at most \(-2\), contradicting \eqref{eq:L.2}. An original word would therefore give a closed walk in an acyclic graph. There is no forward nonempty language to lift, so the sufficient margin three is unnecessary. This version is used for the safe family in Section \ref{sec-14-core-families}.

\subsection{Why neither hypothesis can simply be dropped}\label{12-lifting-sub-11}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Genericity of the head in Theorem~\ref{thm:L.4} is essential unless replaced by the common-core condition. The head \((1,2,1)\) has no homogeneous mixed cycle, but appending a decreasing one-entry tail after scaling gives \((2,4,2,1)\), where the alternating word has margin one. Its original threefold vector \((6,12,6,3)\) has a legal alternating word.
\item
  Small tail mass alone is insufficient. The generic head \((3,1)\) is homogeneous safe. At \((300,100,1,2,4,8)\), the tail has mass \(15<100\kappa(3,1)\), yet the spacing-three word \((1,0,0,-1,0,0)\) has margin \(8-1=7\) and is a homogeneous six-cycle. The appended tail is increasing, not decreasing. Its original threefold version is also dangerous. Thus arbitrary weak tails can introduce a new cycle invisible to the head.
\end{enumerate}

\section{A full-dimensional Fibonacci product language in every order}\label{sec-13-fibonacci}

\Needspace{5.2\baselineskip}
\subsection{The exact four-gap core}\label{13-fibonacci-sub-1}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{F.1}{complete homogeneous language} Suppose \(h_j>0\) and \begin{equation}\label{eq:F.1}
h_2>h_1+h_3+h_4,\qquad h_4>h_1+h_3.
\end{equation} A periodic ternary word is homogeneous dangerous if and only if, for some \(s\in\{-1,1\}\), \begin{equation}\label{eq:F.2}
D_{2j}=sX_j,\qquad D_{2j+1}=-sY_j,
\end{equation} where \(X,Y\) are cyclic binary words with no consecutive zeros. Thus the entire language consists of two independent golden-mean supports, interleaved with opposite signs.

\JournalProof{Proof.} Positive margins force both signs in every four-window. Opposite nonzero symbols at distance two are impossible, because the lag-two term dominates all others. If \(D_j=D_{j+2}=0\), mixedness of the window from \(j-1\) to \(j+2\) forces opposite nonzero symbols at \(j-1,j+1\), a contradiction. Each parity therefore has no two consecutive support zeros. From a nonzero center, the next nonzero of the same parity occurs at distance two or four. At distance two its sign agrees by the preceding argument. At distance four the lag-two entry is zero, and the second inequality in \eqref{eq:F.1} forces agreement. Each parity has a fixed nonzero sign; mixedness makes the two signs opposite. Conversely a nonzero center in \eqref{eq:F.2} sees a same-sign symbol at lag two or four. Its contribution exceeds \(h_1+h_3\), the largest possible loss from the opposite parity. Other own-parity contributions are nonnegative, and every four-window is mixed. This proves both directions. \qed

\Needspace{5.2\baselineskip}
\subsection{An original full-dimensional family in every order}\label{13-fibonacci-sub-2}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{F.2}{full original family} Let \(r\ge0\), \(n=5+r\), and \(t_1\ge\cdots\ge t_r\ge1\) have total \(T\). For integers \begin{equation}\label{eq:F.3}
a,b,c,d\ge T+3,\qquad
H=(a,2a+2b+c+d,b,a+b+c),\qquad g=(H,t),
\end{equation} the entire original dangerous language is precisely \eqref{eq:F.2}. No genericity assumption is imposed.

\JournalProof{Proof.} Since \(\min H\ge T+3\), Theorem~\ref{thm:L.2} localizes every original word to mixed four-windows. An opposite lag-two pair gives head margin at most \(-d\), hence full margin at most \(-d+T\le-3\), contradicting the necessary original bound \(M_i\ge-1\). This also excludes two zeros in one parity. An opposite lag-four pair, when the lag-two symbol is zero, similarly gives head margin at most \(-c\). The remaining argument of Theorem~\ref{thm:F.1} proves \eqref{eq:F.2}. Conversely every word in \eqref{eq:F.2} has head margins at least \(c\), hence full margins at least three. Lemma~\ref{thm:L.3} verifies every original lex block. \qed

The head \((1,8,2,4)\) has ternary signed-sum clearance one: it is a permutation of \((1,2,4,8)\). For every \(r\), an explicit member is \phantomsection\label{loc:eq:F.4}\[
g^{(r)}=(r+3,8(r+3),2(r+3),4(r+3),\underbrace{1,\ldots,1}_{r}).
\] Its head grows linearly in \(r\). Actual words and periods are preserved. No odd period is possible, since an odd translation exchanges the two parity classes, whose nonzero signs are opposite.

\subsection{Period counts, primitive classes, zeta and entropy}\label{13-fibonacci-sub-3}

Let \(L_0=2,L_1=1,L_k=L_{k-1}+L_{k-2}\) be the Lucas numbers. Circular binary words of length \(k\) without adjacent zeros are counted by \(\operatorname{tr}(B^k)=L_k\), where \[
B=\begin{pmatrix}0&1\\1&1\end{pmatrix}.
\] This includes \(k=1\), whose unique allowed word is \(1\).

\JournalStatement{Theorem}{F.3}{exact entire-language counts} At every parameter in \eqref{eq:F.3}, the numbers \(A_p\) of dangerous words with a distinguished origin and \(P_p\) of primitive cyclic classes satisfy \begin{equation}\label{eq:F.5}
A_{2k}=2L_k^2,\qquad A_{2k+1}=0,
\end{equation} \begin{equation}\label{eq:F.6}
P_{2k}=\frac1k\sum_{d\mid k}\mu(d)L_{k/d}^2.
\end{equation} The first primitive counts, for \(k=1,\ldots,5\), are \(1,4,5,10,24\). With \(u=z^2\), \begin{equation}\label{eq:F.7}
A(z)=\sum_{p\ge1}A_pz^p
=\frac{2(u+7u^2-4u^3)}{(1+u)(1-3u+u^2)},
\end{equation} \begin{equation}\label{eq:F.8}
\zeta(z)=\exp\left(\sum_{p\ge1}\frac{A_pz^p}{p}\right)
=\frac1{(1-3z^2+z^4)(1+z^2)^2},
\end{equation} and the dangerous-word shift has topological entropy \begin{equation}\label{eq:F.9}
h_{\rm top}=\lim_{k\to\infty}\frac{\log A_{2k}}{2k}
=\log\varphi,\qquad \varphi=\frac{1+\sqrt5}{2}.
\end{equation}

\JournalProof{Proof.} The two supports and their sign orientation can be chosen independently. Each parity has a nonzero, so the orientation is unique and \eqref{eq:F.5} has no overcount. Möbius inversion and division by the primitive period \(2k\) give \eqref{eq:F.6}. Write \(\psi=-1/\varphi\); then \[
L_k^2=\varphi^{2k}+\varphi^{-2k}+2(-1)^k.
\] Geometric series give \eqref{eq:F.7}, and the identity \(-\log(1-v)=\sum_{k\ge1}v^k/k\) gives \eqref{eq:F.8}. Two time steps shift both independent golden-mean supports once. The finite orientation choice contributes no entropy, proving \eqref{eq:F.9}. \qed

These symbolic identities are classical \cite{LindMarcus1995}; their application is exact for the entire original language identified above. The entropy is that of the dangerous-word shift, not the original substitution system. The shortest dangerous period remains two.

\subsection{Parameter and joint series}\label{13-fibonacci-sub-4}

The head map in \eqref{eq:F.3} is the unimodular matrix \phantomsection\label{loc:eq:F.10}\[
R_F=\begin{pmatrix}1&0&0&0\\2&2&1&1\\0&1&0&0\\1&1&1&0\end{pmatrix},
\] with column heights \((4,4,2,1)\). Writing \((a,b,c,d)=(T+3)\mathbf1+y\), \(y\ge0\), gives total gap sum \phantomsection\label{loc:eq:F.11}\[
33+12T+4y_1+4y_2+2y_3+y_4.
\] For a strict tail, put \(d_j=t_j-t_{j+1}\ge1\), \(t_{r+1}=0\), so \(T=\sum j d_j\).

\JournalStatement{Corollary}{F.4}{exact family counts} For strict tails, the parameter series and density contribution among all positive \((4+r)\)-gap vectors under total-gap cutoff are \begin{equation}\label{eq:F.12}
F_{F,r}(x)=\frac{x^{33+6r(r+1)}}{(1-x^4)^2(1-x^2)(1-x)
\prod_{j=1}^{r}(1-x^{12j})},\qquad
\rho_{F,r}=\frac1{32\,12^r r!}.
\end{equation} For weak positive tails the numerator exponent becomes \(33+12r\). The joint parameter/word series is \(F_{F,r}(x)A(z)\), and the primitive-class joint series is \(F_{F,r}(x)\sum_{k\ge1}P_{2k}z^{2k}\).

Indeed the unimodular head and triangular tail differences give an exact lattice bijection. Multiplication of the geometric series yields \eqref{eq:F.12}, and its leading pole, normalized by the count of all positive gap vectors, gives the density. This is a subfamily contribution, not the entire nonball density.

The second head gap is largest and the fourth is next. The inequalities \(a<b\) and \(a>b\) give strict head rankings \((2,4,3,1)\) and \((2,4,1,3)\). The equality face has zero density; symmetry interchanges the two strict families. With strict tails the rankings continue as \(5,6,\ldots,n-1\). Substituting \(b=a+1+e\), or \(a=b+1+e\), gives each family's exact series \phantomsection\label{loc:eq:F.13}\[
\frac{x^{37+6r(r+1)}}{(1-x^8)(1-x^4)(1-x^2)(1-x)
\prod_{j=1}^{r}(1-x^{12j})},
\qquad\frac1{64\,12^r r!}
\] for its density. The numerator shift increases by four. All offsets are minima within these constructed families.

\section{Safe and rigid families in the same ordering in every order}\label{sec-14-core-families}

\subsection{Two fixed cores}\label{14-core-families-sub-1}

Let \(r=n-6\ge0\), let \(t\) be a positive weakly decreasing integer tail of length \(r\), and write \(T=\sum t_j\). Set \phantomsection\label{loc:eq:K.1}\[
R_D=\begin{pmatrix}3&2&1&1&1\\5&4&2&3&2\\1&1&0&1&1\\1&1&0&0&0\\2&2&1&1&1\end{pmatrix},
\qquad
R_S=\begin{pmatrix}1&2&1&4&3\\2&2&1&4&3\\1&1&0&2&1\\0&0&0&1&1\\1&1&1&3&2\end{pmatrix}.
\] Both matrices are unimodular. Their column heights are \phantomsection\label{loc:eq:K.2}\[
c_D=(12,10,4,6,5),\quad C_D=37;\qquad
c_S=(5,6,3,14,10),\quad C_S=38.
\]

\JournalStatement{Theorem}{K.1}{same-order empty and rigid languages} For \(y\in\mathbb Z_{\ge0}^5\), define \phantomsection\label{loc:eq:K.3}\[
g_D=(R_D((T+3)\mathbf1+y),t),\qquad
g_S=(R_S((T+2)\mathbf1+y),t).
\] The entire original dangerous language of \(g_D\) consists of the rotations and repetitions of \begin{equation}\label{eq:K.4}
W=(-1,-1,1,-1,1,-1,0,0,1,1,-1,1,-1,1,0,0),
\end{equation} and its shortest period is sixteen. The language at \(g_S\) is empty, so its original tile is an intrinsic closed \((n-1)\)-ball. Both families are full-dimensional and satisfy \begin{equation}\label{eq:K.5}
g_2>g_1>g_5>g_3>g_4>\max(t).
\end{equation} With strict tails they have the same strict ranking \((2,1,5,3,4,6,7,\ldots,n-1)\). For an empty tail, the last comparison in \eqref{eq:K.5} is omitted.

\JournalProof{Proof.} Construct the common upper graph by the coefficient rule of Theorem~\ref{thm:L.6} on all 180 mixed five-windows. For \(R_D\) it has 310 edges; its 302-edge common lower graph contains every cyclic edge of the upper graph. The unique cyclic core is the sixteen-state cycle \eqref{eq:K.4}. Negation of \(W\) is rotation by eight. For \(R_S\) the upper graph has 316 edges and is acyclic. A computed integer height decreases on every edge. These statements are checked by enumerating the \(3^6\) possible edge words, forming the exact integer coefficient rows, and verifying the core or height conditions; they require no parameter sampling.

Theorem~\ref{thm:L.6}, including its offset-two acyclic version, now proves the full-language assertions for every tail length. The five-gap differences for \(R_Su\) are \phantomsection\label{loc:eq:K.6}\[
a=u_1,\quad b=u_2+u_4+u_5,\quad c=u_3+u_4+u_5,
\quad d=u_1+u_2+u_4,\quad e=u_4+u_5.
\] Thus \(e<b<d+e\), \(e<c\), and \(\max(0,d-b)<a<c+d+e\). This is the open safe five-gap cone of Section \ref{sec-10-quartic}, where degree four is necessary. No degree lower bound for the enlarged windows is inferred.

Each adjacent head difference in \eqref{eq:K.5} is a positive sum of coordinates of \(u\). The last head gap is \(u_1+u_2\) for \(R_D\) and \(u_4+u_5\) for \(R_S\); it is at least \(2(T+3)\) or \(2(T+2)\), respectively, and therefore exceeds each tail gap. Unimodularity and the independent tail coordinates prove full dimension. The languages show the two families are disjoint. \qed

\subsection{Exact parameter counts}\label{14-core-families-sub-2}

For strict tails put \(d_j=t_j-t_{j+1}\ge1\), \(t_{r+1}=0\), so \(T=\sum j d_j\). The map from \((y,d)\) to gaps is affine unimodular: the core matrix and tail differences are unimodular, and adding \(T\) to all core parameters is a shear. For offset \(c_0\), column heights \(c_i\), and \(C=\sum c_i\), the total gap sum is \phantomsection\label{loc:eq:K.7}\[
c_0C+(C+1)T+\sum_i c_i y_i.
\]

\JournalStatement{Corollary}{K.2}{} The strict-tail generating functions are \phantomsection\label{loc:eq:K.8}\[
F_{D,r}(x)=\frac{x^{111+19r(r+1)}}{(1-x^{12})(1-x^{10})(1-x^4)(1-x^6)(1-x^5)
\prod_{j=1}^r(1-x^{38j})},
\] \phantomsection\label{loc:eq:K.9}\[
F_{S,r}(x)=\frac{x^{76+39r(r+1)/2}}{(1-x^5)(1-x^6)(1-x^3)(1-x^{14})(1-x^{10})
\prod_{j=1}^r(1-x^{39j})}.
\] For weakly decreasing positive tails only the numerator exponents change, to \(111+38r\) and \(76+39r\). Empty products equal one. These are minima within these subfamilies; in particular the zero-tail minimum \(111\) of the present rigid family does not replace the minimum \(77\) of the larger original sixteen-cycle cone.

Relative to all positive \((5+r)\)-gap vectors with total gap sum at most \(N\), the density contributions are \begin{equation}\label{eq:K.10}
\rho_{D,r}=\frac1{14400\,38^r r!},\qquad
\rho_{S,r}=\frac1{12600\,39^r r!}.
\end{equation} Indeed for \(M\) geometric factors of positive integer weights \(w_i\), cumulative coefficients are \(N^M/(M!\prod w_i)+O(N^{M-1})\). Dividing by the count of all positive gap vectors proves \eqref{eq:K.10}. These are subfamily contributions, not the full ball or full minimum-sixteen density.

At each rigid parameter, \(|\mathcal L_p(g)|=16\) if \(16\mid p\), and zero otherwise, where the origin is distinguished. Thus \phantomsection\label{loc:eq:K.11}\[
\sum_{g\in\mathcal D_r}\sum_{p\ge1}|\mathcal L_p(g)|x^{|g|}z^p
=F_{D,r}(x)\frac{16z^{16}}{1-z^{16}}.
\] The primitive cyclic multiplier is \(z^{16}\).

For arbitrary positive integer cutoff weights \(\omega_a\), define \phantomsection\label{loc:eq:K.12}\[
c_i=\sum_{a=1}^5\omega_aR_{ai},\quad C=\sum_i c_i,
\qquad d_j=jC+\sum_{a=1}^{j}\omega_{5+a}.
\] The strict-tail weighted series and density relative to all positive gap vectors with the same weighted cutoff are \phantomsection\label{loc:eq:K.13}\[
\frac{x^{c_0C+\sum_jd_j}}{\prod_i(1-x^{c_i})\prod_j(1-x^{d_j})},
\qquad
\frac{\prod_a\omega_a}{\prod_i c_i\prod_jd_j}.
\] The weighted formula follows from the same lattice bijection and leading-pole normalization.

\section{Arithmetic walls, independent ties and unbounded decision depth}\label{sec-15-walls}

\subsection{Definitions}\label{15-walls-sub-1}

Fix \(m\ge1\), \(n=m+1\), \(h\in\mathbb Z_{>0}^m\), and integer \(q\ge3\). Write \(G=\sum_jh_j\), \(g=qh\), and \[
b_k=1+q\sum_{j=k}^m h_j\quad(1\le k\le m),\qquad b_n=1.
\] For a nonempty periodic ternary word \(D\), with subscripts read modulo its period, the original carries are \phantomsection\label{loc:eq:W.1}\[
\Delta_i=D_{i-1}+D_{i+n}-2D_i
 +q\left(\sum_{j=1}^m h_jD_{i+j}-GD_i\right).
\] For each sign \(\sigma=\pm1\), put \(c_i^\sigma=\max(0,\sigma\Delta_i)\). The original admissibility predicate requires every \(n\)-window to contain both signs and every reversed block \((c_i^\sigma,c_{i-1}^\sigma,\ldots,c_{i-n+1}^\sigma)\) to be strictly lexicographically below \((b_1,\ldots,b_n)\).

At a nonzero centre \(D_i=s\), define \[
M_i=s\sum_{j=1}^m h_jD_{i+j},\qquad
E_i=s(D_{i-1}+D_{i+n}).
\] For offsets \(r\ge0\) along the preceding constant-sign run, \(D_i=D_{i-1}=\cdots=D_{i-r}=s\), put \phantomsection\label{loc:eq:W.2}\[
{N_{i,r}=s\sum_{j=r+1}^m h_jD_{i-r+j}.}
\] The \(r\) known same-sign successors imply \(M_{i-r}=\sum_{j=1}^r h_j+N_{i,r}\).

\Needspace{5.2\baselineskip}
\subsection{Exact local wall rule, valid in every order}\label{15-walls-sub-2}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{W.1}{} The original word is admissible at \(qh\), for one and hence every integer \(q\ge3\), if and only if:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every \(m\)-window contains both signs.
\item
  At every nonzero origin \(i\), scan backward along its constant-sign run. At offset \(r\), use the following rule:
\end{enumerate}

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Condition & Decision for this reversed lex block \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(N_{i,r}>0\), or \(N_{i,r}=0,E_{i-r}=2\) & accept \\
\(N_{i,r}<0\), or \(N_{i,r}=0,E_{i-r}\le0\) & reject \\
\(N_{i,r}=0,E_{i-r}=1\) & continue to offset \(r+1\) \\
\end{longtable}
\endgroup

If continuation exits the constant-sign run, accept that block. All origins must accept. No additional lex mark or scale-dependent threshold is needed.

\JournalProof{Proof.} Suppose first that the original predicate holds. Its first-digit bound, at a nonzero centre, gives \begin{equation}\label{eq:W.3}
qM_i+E_i\ge1.
\end{equation} Thus \(M_i\ge0\). If an \(m\)-window omitted one sign, its preceding \(n\)-window would force that missing sign at the preceding centre. The next \(m\)-window has the other sign somewhere and no copy of the centre sign, so the margin at that centre is at most \(-\min h_j\). This contradicts \eqref{eq:W.3}. Hence every \(m\)-window is mixed.

Now assume mixed \(m\)-windows, whether or not admissibility is known. A nonzero centre has carry sign \(-D_i\): the following mixed window gives \(M_i\le G-2\min h_j\), so \[
|\Delta_i|=q(G-M_i)+2-E_i>0.
\] At a zero centre both signs occur in its following \(m\)-window, whence \begin{equation}\label{eq:W.4}
|\Delta_i|\le q(G-2\min h_j)+2<b_1.
\end{equation} Such an origin is automatically strict in either carry stream.

For a nonzero origin \(i\), only its \(-s\) carry stream needs attention. While preceding centres remain equal to \(s\), the difference between the current bound and current digit, at reversed position \(r+1\), is exactly \begin{equation}\label{eq:W.5}
b_{r+1}-|\Delta_{i-r}|=qN_{i,r}+E_{i-r}-1.
\end{equation} The integers \(E_{i-r}\) lie between \(-2\) and \(2\). Negative \(N\) always rejects; zero \(N\) gives precisely the three cases in the table. Positive \(N\) gives a strict inequality except possibly \(q=3,N=1,E=-2\). In that exceptional case the preceding symbol is \(-s\), so the next digit in the \(-s\) stream is zero. That next bound is positive, and the lex block therefore still accepts. This accounts explicitly for the only scale-three saturation which is not a homogeneous wall tie.

Finally, suppose repeated wall ties reach a centre whose predecessor is not \(s\). If it is \(-s\), its carry contributes zero to the stream. If it is zero, and \(r+1\) same-sign centres follow it, set \(P=\sum_{j=1}^{r+1}h_j>0\). The same-stream digit at the zero centre is at most \(\max(0,q(G-2P)+2)\), whereas its bound is \(q(G-P)+1\). The latter is strictly larger, since \(qP-1>0\). Thus leaving the run also accepts. All statements concern literal digits, so the equivalence with every full original lex block is exact. \qed

The first-digit condition alone is insufficient. For example, \[
h=(1,2,2,1,3),\qquad D=(-1,-1,0,1,1)
\] has mixed five-windows and satisfies \eqref{eq:W.3} for every \(q\ge3\), but fails the full original predicate. This is a word-language counterexample; it does not assert that these parameters have no other dangerous word.

There is also a stronger counterexample at the level of \textbf{existence}. For \(h=(1,1,1,1,1,1)\), the word \((-1,-1,0,1,1,0)\) has \(M_i=0,E_i=1\) at every nonzero centre, so it satisfies every first-digit condition. At \(q=3\), its carries are \((19,19,0,-19,-19,0)\), with bound \((19,16,13,10,7,4,1)\). The full original graph is nevertheless acyclic: the finite computation gives a strictly decreasing integer rank to all 30,534 transitions on 22,416 marked states, with maximum rank twelve. Thus there exists a first-digit-admissible periodic word but \textbf{no} original dangerous periodic word at this parameter. This argument uses only the original transition rule; it does not depend on a precomputed classification into parameter regions.

\subsection{The independent-tie theorem}\label{15-walls-sub-3}

Let \(\mathcal A_m\) be the arrangement of all nonzero ternary signed-sum hyperplanes \(\varepsilon\cdot h=0\), with \(\varepsilon\in\{-1,0,1\}^m\). Define \phantomsection\label{loc:eq:W.6}\[
r(h)=\dim\operatorname{span}_{\mathbb Q}
\{\varepsilon:\varepsilon\cdot h=0,\ 
\varepsilon\in\{-1,0,1\}^m\}.
\] This is the codimension of the arrangement stratum containing \(h\).

\JournalStatement{Theorem}{W.2}{} A chain of \(k\) consecutive wall ties in Theorem~\ref{thm:W.1} imposes \(k\) linearly independent equations from \(\mathcal A_m\). Consequently:

\begin{itemize}
\tightlist
\item
  Every run scan has at most \(r(h)\) wall continuations.
\item
  At most \(r(h)+1\) successive pairs \((N,E)\) are needed to decide a block, or the scan exits its constant-sign run earlier.
\item
  If \(r(h)=0\), the rule reduces to strict homogeneous margins, recovering the generic language equality.
\end{itemize}

For literal rather than reduced digit comparisons, \(q\ge4\) needs at most \(r(h)+1\) positions; \(q=3\) may need one more position to resolve the automatically safe exceptional saturation described above.

\JournalProof{Proof.} Fix the origin \(i\), sign \(s\), and let \(t\) be the first positive offset for which \(D_{i+t}\ne0\). The coefficient row of \(N_{i,r}\) has its first nonzero entry in column \(r+t\), equal to \(sD_{i+t}\). This column exists for every offset still in the constant-sign run: otherwise the following \(m\)-window would consist only of known \(s\)'s and zeros, contrary to mixedness. Thus successive rows have strictly increasing first nonzero columns. They are linearly independent. Every wall tie sets its row equal to zero, so \(k\le r(h)\). \qed

\JournalStatement{Corollary}{W.2.1}{quantified exceptional strata} For fixed \(m,k\), let \(T_{m,k}\) be the set of positive integer vectors at which some mixed periodic word has at least \(k\) consecutive wall ties in one scan. Put \(N_m^{\rm wall}=(3^m-1)/2\). Then \phantomsection\label{loc:eq:W.7}\[
\#\{h\in T_{m,k}:1\le h_j\le N\}
\le \binom{N_m^{\rm wall}}{k}N^{m-k}.
\] The same bound holds under \(\sum h_j\le N\). The bound is deliberately coarse; its content is the exact loss of one dimension for each extra tie.

Indeed, the preceding theorem places \(T_{m,k}\) in the union of kernels of \(k\) independent arrangement forms. For each such kernel, choose pivot coordinates; the remaining \(m-k\) integer coordinates determine at most one solution. There are at most \(\binom{N_m^{\rm wall}}{k}\) choices of hyperplanes.

One may therefore truncate the rule after \(k\) unresolved wall ties and declare each unresolved block either rejected or provisionally accepted. These give lower and upper word languages bracketing the exact stable language. They coincide off \(T_{m,k}\). Any resulting uncertainty about existence of a dangerous periodic word is supported on the same \(O_m(N^{m-k})\) parameter set. This is a codimension hierarchy, not an exact all-order density formula.

\subsection{Arbitrarily deep decisions inside a fixed strict-ranking cone}\label{15-walls-sub-4}

The depth in Theorem~\ref{thm:W.2} cannot be replaced by an order-independent constant, even after fixing an ordinary strict ordering of the gaps. The construction below has a legal and an illegal word at two vectors in the same strict ranking cone. It does not claim that their shortest dangerous periods differ.

\JournalStatement{Theorem}{W.3}{} For every integer \(L\ge2\), set \phantomsection\label{loc:eq:W.8}\[
m=5L-1,\quad n=5L,\quad
D=(-1)^L0^L(+1)^L0^L.
\] The word has primitive period \(4L\). There are positive integer vectors \(h^-\) and \(h^+\), of the same strict gap ranking and with \phantomsection\label{loc:eq:W.9}\[
\max_j h_j^\pm=100L^3+18L^2,
\] such that, for every \(q\ge3\):

\begin{itemize}
\tightlist
\item
  \(D\) is original admissible at \(qh^-\).
\item
  \(D\) is original inadmissible at \(qh^+\).
\item
  At the last symbol of either nonzero sign run, the first \(L-1\) digits of the relevant reversed carry block equal \(b_1,\ldots,b_{L-1}\).
\item
  The first difference is exactly at digit \(L\), with digit-minus-bound equal to \(1-q\) for \(h^-\) and \(1+q\) for \(h^+\).
\item
  Every other origin and carry stream is already strictly below its first bound. Thus there is no earlier violation hidden elsewhere in the word.
\end{itemize}

\textbf{Explicit construction.} Let \(C=6L\), \(H=100L^3\), and define the \(L\)-periodic sequence \[
d_j=\begin{cases}-3(L-1),&j\equiv0\pmod L,\\3,&\text{otherwise.}\end{cases}
\] Every consecutive \(L\) terms sum to zero. Set \phantomsection\label{loc:eq:W.10}\[
a_j=\begin{cases}
Cj,&1\le j\le3L,\\
C(j-2L)+d_{j-2L},&3L+1\le j\le5L-1,
\end{cases}
\quad
h_j^\varepsilon=H+a_j+\varepsilon\mathbf1_{j=3L-1},
\] where \(\varepsilon=-1,+1\). Thus the two vectors differ only by two in one coordinate.

\JournalProof{Proof.} Distinct unperturbed \(a_j\)'s have distance at least three. Each later coordinate is paired with one earlier coordinate \(Ck\), at distance \(|d_k|\ge3\), and satisfies \(|d_k|<C/2\). Distinct such pairs occupy disjoint intervals and remain separated by at least three. Changing only \(a_{3L-1}\) by \(\pm1\) therefore preserves the complete strict ranking. All entries are positive; the largest is the unchanged coordinate \(H+a_{3L}=H+18L^2\).

Because \(m\ge4L\), every \(m\)-window is mixed. It suffices by sign reversal to inspect the negative run. At its end \(i=L-1\), and for \(0\le r\le L-1\), the tail sum is \phantomsection\label{loc:eq:W.11}\[
N_{i,r}=
\sum_{j=r+L+1}^{r+2L}(h_{j+2L}-h_j)
=\begin{cases}0,&0\le r<L-1,\\-\varepsilon,&r=L-1.\end{cases}
\] The base differences are \(d_j\), whose consecutive \(L\)-term sums vanish. The perturbed coordinate enters the first sum only at \(r=L-1\), with negative sign. For \(r<L-1\), the predecessor is negative and the symbol at distance \(n\) is zero, so \(E=1\). At \(r=L-1\), both relevant neighbours are zero, so \(E=0\). Formula \eqref{eq:W.5} now gives exactly \(L-1\) ties followed by digit-minus-bound \(1+q\varepsilon\).

At a negative centre \(i\in\{0,\ldots,L-2\}\), the constant \(H\) part of the homogeneous margin equals \(H(L-1-i)\ge H\). Every perturbation has absolute value at most \(18L^2+1\), and \[
H-(5L-1)(18L^2+1)>0.
\] Thus all these margins are strictly positive. Their \(E\) values are zero or one, so their first digits are strictly below \(b_1\) for all \(q\ge3\). The positive run is its sign-reversed copy. At zero centres, \eqref{eq:W.4} applies. The opposite carry stream at a nonzero centre starts with zero. This proves every assertion about the full word, including absence of other failures. There is exactly one transition into a negative run in a primitive cycle, so the displayed word cannot have a smaller period than \(4L\). \qed

A smaller, non-strict-ranking version is \(h_j^\varepsilon=2+\varepsilon\mathbf1_{j=3L-1}\). It has the same exact \(L\)-digit distinction; its non-endpoint margins are \(2(L-1-i)\), except that the first one is \(2(L-1)-\varepsilon\). The strict-ranking construction was included to show that equal gaps are not responsible for the unbounded lex depth.

\subsection{Interpretation and limits}\label{15-walls-sub-5}

The strict homogeneous graph controls all full-dimensional parameter chambers. The exact additional data on walls are successive suffix sums within constant-sign runs. Each unresolved tie introduces an independent signed-sum equation, but the required number of such ties is unbounded with the order, even within a fixed strict gap ranking.

This proves a precise obstruction to replacing all lex constraints by a fixed number of leading digits. It does not rule out a different compact all-order formula, does not supply the complete ball/nonball classification, and does not identify the shortest dangerous period of the constructed vectors. The explicit valid word gives an all-order family of genuine raw dangerous words on arithmetic walls.

\section{The exact even Hilbert series of mixed ternary windows}\label{sec-16-hilbert}

\subsection{Objects}\label{16-hilbert-sub-1}

For an integer \(m \ge  2\), let

\[
V_m=\{x\in\{-1,0,1\}^{m}:\{-1,1\}\subseteq\{x_1,\ldots,x_m\}\}.
\]

Negation acts freely on \(V_m\); put

\[
q_m=|V_m|/2=(3^m-2^{m+1}+1)/2.
\]

All vector spaces below are over the rationals, or any characteristic-zero field. A polynomial is \emph{even} if \(P(-x)=P(x)\). Let \(F_{m,d}\) be the space of even functions on \(V_m\) representable by polynomials of total degree at most \(d\). Only even degrees can change this space. Define the graded dimension polynomial

\[
\mathscr H_m(t)=\sum_{r\ge0}
 (\dim F_{m,2r}-\dim F_{m,2r-2})t^{2r},
\qquad F_{m,-2}=0.
\]

\Needspace{5.2\baselineskip}
\subsection{Exact all-order Hilbert formula}\label{16-hilbert-sub-2}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{H.1}{} For every \(m \ge  2\),

\begin{equation}\label{eq:H.0}
{
\mathscr H_m(t)=\frac{(1+t+t^2)^m+(1-t+t^2)^m
-t^{m-1}\big((1+t)^{m+1}-(-1)^m(1-t)^{m+1}\big)}{2}.}
\end{equation}

In particular,

\phantomsection\label{loc:eq:H.1}\[
\deg \mathscr H_m=2m-4,
\qquad
[t^{2m-4}]\mathscr H_m=\frac{m(m-1)(2m-1)}6.
\]

Consequently every rational-valued even function on \(V_m\) has an even rational polynomial representative of degree at most \(2m-4\). Over any characteristic-zero field the same statement holds with values and coefficients in that field. This degree is sharp for interpolation of all even functions.

\subsubsection{Proof}\label{16-hilbert-sub-3}

The Cartesian-grid reduction is standard (see \cite{Alon1999}). Reduction by \(x_i^3=x_i\) preserves values on the ternary cube and does not increase total degree or alter parity. Reduced monomials have exponents \(0,1,2\); their evaluations form a basis of all functions on the full cube. The even reduced monomials therefore have degree enumerator

\[
E_m(t)=\frac{(1+t+t^2)^m+(1-t+t^2)^m}{2}.
\]

The complement of \(V_m\) consists of the two Boolean cubes \(\{0,1\}^m\) and \(\{0,-1\}^m\), sharing the origin. Its space of even functions has dimension \(2^m\). For each subset \(T\) of \([m]\), write \(x_T=\prod_{i\in T}x_i\) and define

\begin{equation}\label{eq:H.2}
U_T(x)=x_T\prod_{i=1}^m(1+x_i)
       +(-1)^{|T|}x_T\prod_{i=1}^m(1-x_i).
\end{equation}

Each \(U_T\) is reduced, even, and vanishes on \(V_m\). At a nonzero Boolean point \(1_S\), its value is \(2^{|S|}\) if \(T\subseteq S\), and zero otherwise. At the origin, \(U_{\varnothing}=2\) and all the other \(U_T\) vanish. Thus the \(2^m\) polynomials are independent and form a basis of the evaluation kernel.

More is true: this is a \emph{filtered basis}. Expanding \eqref{eq:H.2}, a monomial \(x_T x_S\) occurs with coefficient two exactly when \(|T|+|S|\) is even. Hence

\phantomsection\label{loc:eq:H.3}\[
\deg U_T=2\left\lfloor\frac{m+|T|}{2}\right\rfloor.
\]

At any fixed even degree \(d\), the leading forms arise from two possible subset sizes. If \(m+|T|=d\), the leading monomial is the unique all-nonzero monomial with exponent two exactly on \(T\). If \(m+|T|=d+1\), the leading form contains, for every \(j\notin T\), a monomial whose unique zero exponent is at \(j\) and whose exponent-two set is exactly \(T\). Such a \(j\) always exists, because \(m+|T|\) is odd. These zero-coordinate monomials distinguish all subsets in the second group and never occur in the first group. Once their coefficients vanish, the first-group leading monomials are distinct as well. Thus the leading forms of all basis elements of degree \(d\) are independent. No linear combination can cancel its maximal basis degree. This proves filteredness, not merely linear independence as functions.

The kernel's graded dimension polynomial is therefore

\[
K_m(t)=\sum_{k=0}^m\binom mk t^{2\lfloor(m+k)/2\rfloor}
=\frac{t^{m-1}}2\big((1+t)^{m+1}-(-1)^m(1-t)^{m+1}\big).
\]

Subtracting \(K_m\) from \(E_m\) proves \eqref{eq:H.0}. The coefficients at degrees \(2m\) and \(2m-2\) cancel. The coefficient at \(2m-4\) is

\[
\big(\binom m4+3\binom m3+\binom m2\big)
-\big(\binom m4+\binom m3\big)
=2\binom m3+\binom m2
=\frac{m(m-1)(2m-1)}6,
\]

where binomial coefficients outside their usual range are zero. It is positive for \(m\ge 2\). The cumulative dimension at \(t=1\) is \(q_m\), so the degree bound is complete and sharp. \qed

\subsubsection{A direct constructive degree reduction}\label{16-hilbert-sub-4}

The upper bound can also be proved without the full Hilbert calculation. Interpolate an even function by an even reduced polynomial of degree at most \(2m\). The following polynomials vanish on \(V_m\):

\[
Z(x)=\prod_{j=1}^m(1-x_j^2),\qquad
A_i(x)=\prod_{j\ne i}(1-x_j^2),
\] \phantomsection\label{loc:eq:H.4}\[
B_{ij}(x)=(1+x_ix_j)\prod_{k\notin\{i,j\}}(1-x_k^2).
\]

For \(B_{ij}\), a mixed window either has a nonzero coordinate outside \(\{i,j\}\), which kills the product, or has \(x_i=-x_j\in\{1,-1\}\), which kills \(1+x_ix_j\). First subtract the appropriate multiple of \(Z\) to remove the unique degree-\(2m\) monomial. At degree \(2m-2\) the only possible exponent types are one zero and all other exponents two, or two ones and all others two. The leading monomials of the \(A_i\) and \(B_{ij}\) isolate precisely these types. Subtract their appropriate multiples. The result has degree at most \(2m-4\). For integer-valued functions, the original interpolation denominators are powers of two; clearing one common denominator produces integer coefficients.

\subsubsection{Direct sharpness without a dimension count}\label{16-hilbert-sub-5}

Take the even function which is one at \((1,-1,0,\ldots,0)\) and its negative, and zero at every other point of \(V_m\). Restrict to the ternary slice \(x_1=1,x_2=-1\). The restriction is the delta function at the origin of the remaining \((m-2)\)-cube. Its unique reduced interpolation polynomial is \(\prod_{j=3}^m(1-x_j^2)\), of degree \(2m-4\); reduction cannot increase degree. Thus no representative of lower degree exists.

\subsection{Complete moment hierarchy for sign-symmetric window graphs}\label{16-hilbert-sub-6}

Let \(G=(V_m,E)\) be any finite directed graph invariant under simultaneous negation of source and target. In particular, the homogeneous Rauzy graph has an edge \(s\longrightarrow t=(s_2,\ldots,s_m,a)\) precisely when both windows are mixed and either \(s_1=0\) or

\phantomsection\label{loc:eq:H.5}\[
s_1\sum_{j=1}^m g_jt_j>0.
\]

An even polynomial \(P\) is a strict potential if \(P(s)>P(t)\) on every edge.

\JournalStatement{Theorem}{H.2}{complete degree threshold} The following are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(G\) has no directed cycle.
\item
  \(G\) has a strict even integer-coefficient polynomial potential of degree at most \(2m-4\).
\item
  There is no nonzero collection of nonnegative edge weights \(\lambda_e\) satisfying \begin{equation}\label{eq:H.6}
\sum_{e=(s,t)}\lambda_e(s^\alpha-t^\alpha)=0
  \quad\text{for every even reduced monomial of degree}\le2m-4.
\end{equation}
\end{enumerate}

The implications use finite graph heights and the classical finite-dimensional theorem of alternatives, with the exact degree cutoff furnished by Theorem~\ref{thm:H.1}.

\subsubsection{Proof}\label{16-hilbert-sub-7}

For an acyclic graph choose an integer strictly descending graph height \(h\). The even height \(h(s)+h(-s)\) still strictly descends because negation is a graph automorphism. Apply Theorem~\ref{thm:H.1} and clear denominators to obtain assertion 2. A strict potential precludes a directed cycle by summing its drops, and precludes \eqref{eq:H.6} by the same positive weighted sum.

If a directed cycle exists, assign weight one to each of its edges and zero to all other edges. Every monomial difference telescopes around the cycle, giving a nonzero nonnegative solution of \eqref{eq:H.6}.

Conversely, suppose \eqref{eq:H.6} holds. Symmetrize the edge weights under negation. Their divergence is then an even function on the vertices and annihilates every even polynomial of degree at most \(2m-4\). Theorem~\ref{thm:H.1} says these tests span all even vertex functions, so the divergence is zero. The symmetrized nonzero nonnegative edge weights are a circulation, and any finite nonzero nonnegative circulation contains a directed cycle. \qed

For every nonnegative lower even cutoff \(d\), the dimension of undetected even vertex divergences is exactly

\phantomsection\label{loc:eq:H.7}\[
{
q_m-\sum_{r\le d/2}[t^{2r}]\mathscr H_m(t).}
\]

For \(m\ge 3\), at the last incomplete cutoff \(d=2m-6\) this equals

\phantomsection\label{loc:eq:H.8}\[
{m(m-1)(2m-1)/6.}
\]

This is an exact dimension statement for the space of vertex functions. It does \textbf{not} assert that all such signed divergences arise from nonnegative edge weights of a positive-gap Rauzy graph. Therefore it does not prove that any Rauzy instance requires the full degree \(2m-4\).

\subsection{Small exact dimension table}\label{16-hilbert-sub-8}

\[
\begin{array}{c|l|r}
m&\mathscr H_m(t)&q_m\\\hline
2&1&1\\
3&1+5t^2&6\\
4&1+10t^2+14t^4&25\\
5&1+15t^2+44t^4+30t^6&90\\
6&1+21t^2+90t^4+134t^6+55t^8&301\\
7&1+28t^2+161t^4+356t^6+329t^8+91t^{10}&966
\end{array}
\]

The last row follows by coefficient extraction from the Hilbert polynomial. It illustrates why a dimension count cannot establish universal quartic sufficiency: the potential spaces are strict subspaces of all even state functions for increasing \(m\). Conversely, a proper subspace may still contain a strict potential for every acyclic graph in a special model, so no impossibility theorem follows from dimension alone.

\subsection{Scope and open issue}\label{16-hilbert-sub-9}

Section \ref{sec-10-quartic} proves degree four is necessary on a specific open safe five-gap cone. The present result gives a sharp \textbf{interpolation} and \textbf{moment-completeness} benchmark at every order. It improves the preceding general potential upper bound from \(2m-2\) to \(2m-4\), and replaces an unspecified hierarchy dimension by the explicit formula \eqref{eq:H.0}. It neither proves a uniform quartic bound nor constructs positive-gap Rauzy graphs whose minimum potential degree grows without bound. Those are distinct structural questions.

\section{Multiplicative extraction and its strict limitations}\label{sec-17-extraction}

\subsection{Exact sparse extraction}\label{17-extraction-sub-1}

For \(g=(g_1,\ldots,g_m)>0\), write \(U_m(g)\) if some periodic ternary word has both signs in every \(m\)-window and satisfies \begin{equation}\label{eq:E.1}
D_i\sum_{j=1}^mg_jD_{i+j}>0\quad(D_i\ne0).
\end{equation} Write \(S_m(g)\) for its negation. These are strict homogeneous predicates, including on signed-sum walls; \(U_1\) is empty.

\JournalStatement{Theorem}{E.1}{sparse extraction} Fix \(1\le q\le m\), put \(r=\lfloor m/q\rfloor\), and set \phantomsection\label{loc:eq:E.2}\[
g^{[q]}=(g_q,g_{2q},\ldots,g_{rq}),\qquad
D_{qk}=E_k,\quad D_j=0\quad(q\nmid j).
\] Then \(D\) is dangerous for \(g\) if and only if \(E\) is dangerous for \(g^{[q]}\). If \(E\) has both signs and primitive period \(p\), then \(D\) has primitive period \(qp\).

\JournalProof{Proof.} At a possible nonzero center \(qk\), \[
\sum_{j=1}^mg_jD_{qk+j}=\sum_{a=1}^rg_{aq}E_{k+a}.
\] There are no other centers to test. Write \(m=qr+s\), \(0\le s<q\). An interval of \(m\) consecutive integers contains either \(r\) or \(r+1\) multiples of \(q\), with consecutive quotients. Thus mixed \(r\)-windows of \(E\) give mixed \(m\)-windows of \(D\). Conversely, the specified block \(E_k,\ldots,E_{k+r-1}\) is exactly the set of sampled entries in \[
[qk-s,\ qk+qr-1].
\] This interval has \(m\) positions, starts after \(q(k-1)\), and ends before \(q(k+r)\). This proves the window equivalence. If \(\ell\) is a period of \(D\), choose a nonzero entry \(D_i\). Then \(D_{i+\ell}\ne0\) implies \(q\mid\ell\). Writing \(\ell=qa\) shows that \(a\) is a period of \(E\). Since \(qp\) is visibly a period, it is the primitive period. \qed

\JournalStatement{Corollary}{E.2}{hereditary necessary condition} For every \(1\le q\le m\), \begin{equation}\label{eq:E.3}
S_m(g)\Longrightarrow S_{\lfloor m/q\rfloor}(g^{[q]}).
\end{equation} Repeated extraction by \(q,q'\) equals extraction by \(qq'\) whenever \(qq'\le m\). Contraposition gives an explicit dangerous lift with a known primitive period.

For positive generic integer \(g\), every extraction is generic. At every integer scale \(t\ge3\), the homogeneous/original language comparison therefore transfers Theorem~\ref{thm:E.1} to the \(q\)-sparse original words for \(tg\) and \(tg^{[q]}\). This statement is not an unscaled homomorphism for arbitrary small integer parameters.

\subsection{A strict failure of the converse}\label{17-extraction-sub-2}

Take \(g=(81,9,3,1,27)\). Its only proper extraction of dimension at least two is \((9,1)\), which is safe by nonincreasing-gap safety; the remaining proper extractions are one-dimensional. Yet \(E=(-1,0,1,0,0)\) is dangerous, with nonzero-center signed sums \(27-9=18\) and \(27-3=24\). Every five-window contains both signs. The weights are distinct powers of three, so every nonzero signed sum is nonzero. The same counterexample is original at \(3g\). It refutes the converse of \eqref{eq:E.3}; the pulse-free period-sixteen examples give a different and stronger obstruction to pulse detection.

\Needspace{5.2\baselineskip}
\subsection{A cone with exact minimum period}\label{17-extraction-sub-3}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{E.3}{} Let \(m=2q\), \(q\ge1\), and suppose \begin{equation}\label{eq:E.4}
g_j>\sum_{k=j+1}^{2q}g_k\quad(1\le j<q),\qquad
g_{2q}>g_q,\qquad g_j>0.
\end{equation} The minimum homogeneous dangerous period is exactly \(2q\).

\JournalProof{Proof.} Consider successive nonzero symbols of opposite signs at \(i,i+a\). If \(a<q\), the intervening symbols vanish, and \(g_aD_{i+a}\) dominates every later term, making \eqref{eq:E.1} negative at \(i\). Thus every sign change on the cyclic support has distance at least \(q\). Both signs require at least two such changes, so the period is at least \(2q\). Conversely, the pulse with signs \(1,-1\) at \(0,q\) in period \(2q\) has both signed sums \(g_{2q}-g_q>0\), and its \(m\)-windows are mixed. \qed

An explicit generic integer vector is \phantomsection\label{loc:eq:E.5}\[
g_j=
\begin{cases}
3^{2q-j},&1\le j<q,\\
3^{2q-j-1},&q\le j<2q,
\end{cases}
\qquad g_{2q}=3^q.
\] These are the distinct powers \(3^0,\ldots,3^{2q-1}\), reordered. The early weights dominate their tails and \(g_{2q}=3g_q\). At \(3g\), full original-language equivalence makes the minimum original period exactly \(2q\) as well. This supplies positive examples in every odd order \(n=2q+1\), with minimum \(n-1\), ruling out a bound independent of \(n\). It does not sharpen the separate counterexample to a \(2n\) cutoff.

\JournalStatement{Corollary}{E.4}{} The cone \eqref{eq:E.4} has normalized simplex mass \phantomsection\label{loc:eq:E.6}\[
2^{-1-3q(q-1)/2}.
\]

\JournalProof{Proof.} For independent unit exponential coordinates, integrate \(g_1\) over \(g_1>\sum_{j>1}g_j\). This gives \(2^{-(m-1)}\) and leaves the other coordinates independent exponential with common rate two. Repeat through \(g_{q-1}\), obtaining \(2^{-\sum_{j=1}^{q-1}(m-j)}\). The remaining \(q+1\) coordinates are exchangeable, so \(g_{2q}>g_q\) has conditional probability \(1/2\). For \(m=2q\) the total exponent is \(1+3q(q-1)/2\). The boundaries have measure zero. \qed

This is the mass of the constructed cone, not of all minimum-\(2q\) parameters.

\subsection{Fractional density packing}\label{17-extraction-sub-4}

Let \(X_j\) be independent unit exponentials. The generic density bridge identifies \(\delta_{m+1}=\Pr(S_m(X))\). Put \(r_q=\lfloor m/q\rfloor\), \(B_q=\{q,2q,\ldots,r_qq\}\).

\JournalStatement{Theorem}{E.5}{} If \(w_q\ge0\), \(2\le q\le\lfloor m/2\rfloor\), satisfy \[
\sum_{q:j\in B_q}w_q\le1\quad(1\le j\le m),
\] then \begin{equation}\label{eq:E.7}
\delta_{m+1}\le\prod_q\delta_{r_q+1}^{w_q}.
\end{equation}

\JournalProof{Proof.} Let \(P\) be the product exponential law and \(A=S_m\). If \(P(A)=0\), there is nothing to prove; otherwise set \(Q=P(\,\cdot\,|A)\). By extraction inheritance, \(Q_{B_q}\) is supported on the lower-order safe event, so \[
D(Q_{B_q}\Vert P_{B_q})\ge-\log\delta_{r_q+1}.
\] Expand marginal relative entropy in increasing coordinate order. Convexity under mixtures of conditional laws gives \[
D(Q_B\Vert P_B)
\le\sum_{j\in B}\mathbb E_Q
D(Q_{j\mid1,\ldots,j-1}\Vert P_j).
\] Multiplying by \(w_q\), summing, and using the coordinate capacities bounds the result by \(D(Q\Vert P)=-\log P(A)\). Therefore

\[
\sum_qw_q[-\log\delta_{r_q+1}]\le-\log\delta_{m+1}.
\], which is \eqref{eq:E.7}. \qed

Excluding \(q=1\) removes a same-order factor. Dimension-one extractions have density one and can be omitted. This is an upper inequality, not an exact recurrence. The density section evaluates explicit certified choices of the weights.

\Needspace{5.2\baselineskip}
\subsection{A monotone safety lemma}\label{17-extraction-sub-5}
\JournalAfterHeadingtrue\JournalStatement{Lemma}{E.6}{} For \(g_1\ge\cdots\ge g_m>0\), no periodic ternary word containing both signs can satisfy \eqref{eq:E.1}, even without a prescribed sign-window bound.

\JournalProof{Proof.} Choose \(s\in\{-1,1\}\) so that the period sum of \(x_i=sD_i\) is \(M\le0\). Write \(H_{k+1}-H_k=x_k\), so \(H_{k+p}=H_k+M\). Among the endpoints \(H_{i+1}\) of positive steps in one period, select one of greatest height. Every future positive-step endpoint has height at most this one, because each later period adds a nonpositive multiple of \(M\); between such endpoints the height is nonincreasing. Thus all forward sums \(S_k=\sum_{j=1}^kx_{i+j}\) are nonpositive. Abel summation yields \phantomsection\label{loc:eq:E.8}\[
\sum_{j=1}^mg_jx_{i+j}
=\sum_{k=1}^{m-1}(g_k-g_{k+1})S_k+g_mS_m\le0.
\] Since \(D_i=s\), this contradicts \eqref{eq:E.1}. \qed

\subsection{Prime-dimensional obstruction cones}\label{17-extraction-sub-6}

For a prime \(p\ge5\), take \(m=p\) and define \begin{equation}\label{eq:E.9}
\mathcal C_p^{\mathrm{prime}}
=\{g>0:g_p>g_2>g_3>\cdots>g_{p-1}\}.
\end{equation} There is no further restriction on \(g_1\).

\JournalStatement{Theorem}{E.7}{} Every vector in \eqref{eq:E.9} is homogeneous dangerous, but all its proper multiplicative extractions are homogeneous safe. The cone has mass \(1/(p-1)!\).

\JournalProof{Proof.} The \(p\)-periodic pulse at residues zero and two has signed sums \(g_p-g_2>0\) and \(g_p-g_{p-2}>0\). Every \(p\)-window is mixed. Its primitive period is \(p\), since it is nonconstant and \(p\) is prime; no assertion about the shortest dangerous period at each parameter is needed. If \(2\le q<p\), no selected multiple of \(q\) equals \(p\), so the selected weights lie in the strictly decreasing list \(g_2,\ldots,g_{p-1}\), and Lemma~\ref{thm:E.6} applies. For \(q=p\), the extraction is one-dimensional. Finally the \(p-1\) independent exponential variables \(g_p,g_2,\ldots,g_{p-1}\) have each strict order with probability \(1/(p-1)!\), while the free \(g_1\) integrates to one. \qed

The same value is normalized simplex volume and asymptotic lattice density. Removing signed-sum walls does not change it. An explicit generic point is \phantomsection\label{loc:eq:E.10}\[
g_1=3^{p-1},\qquad g_p=3^{p-2},\qquad
g_j=3^{p-j-1}\quad(2\le j\le p-1).
\] Its weights are distinct powers of three; the largest power in a nonzero signed sum exceeds the sum of all smaller ones. Thus for every integer \(t\ge3\), \(tg\) is original dangerous and every proper extracted parameter is original safe. Positive gaps exclude the quartic zero-gap topology exceptions.

\subsection{The precise limit on sparse seed constructions}\label{17-extraction-sub-7}

Consider a scheme whose only rule for certifying a dangerous parameter is to find a dangerous proper multiplicative extraction and apply Theorem~\ref{thm:E.1}, allowing repeated uses and arbitrary values outside the extracted coordinates. Even if every lower-dimensional dangerous parameter is available, this scheme misses all of \eqref{eq:E.9}: the last nontrivial lift would require a dangerous proper extraction, which Theorem~\ref{thm:E.7} excludes. Repeated extraction cannot help because it equals extraction by the product of the factors.

In particular, a finite seed library of maximum gap dimension \(M\) cannot be complete for this mechanism. Choose a prime \(p>\max\{M,3\}\); no vector of \eqref{eq:E.9} is certified by those lifts from the library. This does not rule out a finite symbolic theorem with an unbounded prime parameter, another lifting operation, a different recursive classification, or a short general criterion.

\Needspace{5.2\baselineskip}
\subsection{Obstruction cones in every dimension}\label{17-extraction-sub-8}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{E.8}{} For every \(m\ge5\), there is a full-dimensional open cone of dangerous directions whose every proper multiplicative extraction is safe. Its mass is \begin{equation}\label{eq:E.11}
\frac1{2^{m-2}(m-2)!}.
\end{equation}

\JournalProof{Proof.} Choose a prime \(p\ge5\) with \(p\le m<2p\), and define \begin{equation}\label{eq:E.12}
\mathcal C_{m,p}=
\left\{g>0:
g_p>\sum_{\substack{2\le j\le m\\j\ne p}}g_j,\
(g_j)_{2\le j\le m,\ j\ne p}
\text{ is strictly decreasing in index}\right\}.
\end{equation} Again \(g_1\) is free. For \(q\ge2\), \(q\ne p\), primality means \(q\nmid p\), so the extraction omits both 1 and \(p\) and has strictly decreasing weights. For \(q=p\), it has one coordinate because \(m<2p\). Thus every proper extraction is safe.

Use the same \(p\)-periodic pulse at residues zero and two. The only multiple-of-\(p\) weight is \(g_p\). Its two opposing residue sums use only \(\{2,p+2\}\) and \(\{p-2,2p-2\}\), restricted to indices at most \(m\). Neither includes 1 because \(p\ge5\); each sum is strictly smaller than \(g_p\) by \eqref{eq:E.12}. Both signed sums are positive, and every \(m\)-window is mixed.

Let \(Y\) denote the \(m-2\) coordinates other than \(g_1,g_p\). Under independent exponentials, \(\Pr(g_p>\sum Y)=\mathbb E e^{-\sum Y}=2^{-(m-2)}\). Conditioned on this event, the \(Y\)'s remain independent exponentials of a common rate, so their prescribed order has probability \(1/(m-2)!\). This proves \eqref{eq:E.11}.

For \(m=5,6\), take \(p=5\). For even \(m=2k\), Bertrand's postulate gives \(k<p<2k\); for odd \(m=2k+1\), it gives \(k<p<2k\), so the integer \(p\ge k+1>m/2\). The small cases are immediate. This supplies an admissible \(p\ge5\) for every \(m\ge5\). \qed

Assign \(g_1=3^{m-1}\), \(g_p=3^{m-2}\), and the remaining powers \(3^{m-3},\ldots,1\), in decreasing order, to the remaining indices. This is an explicit generic integer point of \eqref{eq:E.12}, and the original conclusions hold at every integer scale \(t\ge3\). The result strengthens the unbounded-prime obstruction to every gap dimension \(m\ge5\); its limitation remains specific to multiplicative extraction and sparse lifting.

\section{Exact global densities and positive cone formulas}\label{sec-18-density-global}

\subsection{Scope}\label{18-density-global-sub-1}

This section computes exact ball-parameter densities from complete parameter classifications and proves a uniform positive determinant formula. The intrinsic-ball interpretation uses the published recognition theorem. The calculation gives exact densities in orders six and seven and recovers the established values in orders three through five. For orders six and seven, the affine regions used in the calculation are specified in Appendix \ref{sec-J-historical-completeness}. The lower-order values are recovered from their classifications.

Each affine region is an intersection of half-spaces of the form

\[
c+a\cdot g\ge0,\qquad g\in\mathbb Z_{\ge0}^{n-1}.
\]

The union is the nonball parameter set. Lower-dimensional regions and overlap must be handled before volumes can be added.

\subsection{Passing from affine classifications to density cones}\label{18-density-global-sub-2}

Put \(m=n-1\). Let \(C_n(N)\) count ball parameters with \(b_1\le N\), equivalently \(g\ge0\) and \(\sum g_j\le N-1\). The total number of parameters is \(\binom{N+m-1}{m}\).

For every nonzero normal \(a\) in the table, the affine condition and its homogeneous counterpart differ only in a slab \(|a\cdot g|\le|c|\). The slab has \(O(N^{m-1})\) integer points in this parameter simplex: solve for one coordinate whose coefficient is nonzero. There are finitely many rows in each fixed order. Thus affine constants and boundary faces do not affect the density.

Let \(\Omega_n\) be the complement in the positive orthant of the homogeneous nonball cones, up to boundaries. Then

\begin{equation}\label{eq:D.1}
\delta_n=m!\operatorname{vol}_m
\bigl(\Omega_n\cap\{g\ge0:\sum g_j\le1\}\bigr).
\end{equation}

Equivalently, writing \(g_m=1-\sum_{j<m}g_j\) on the unit-sum slice,

\phantomsection\label{loc:eq:D.2}\[
\delta_n=(m-1)!\operatorname{vol}_{m-1}
\bigl(\Omega_n\cap\{\sum g_j=1\}\bigr),
\]

where the slice volume uses the first \(m-1\) coordinates. This normalization explains why a determinant, without an additional factorial, is the normalized mass of each slice simplex.

\subsection{A uniform positive determinant formula}\label{18-density-global-sub-3}

The seven-value theorem makes the generic ball set a union of chambers of

\[
\varepsilon\cdot g=0,
\qquad\varepsilon\in\{-1,0,1\}^{m}\setminus\{0\}.
\]

Include the coordinate hyperplanes and take a pulling triangulation of the selected chamber cones. Let \(\mathcal T_n\) be the resulting collection of full-dimensional simplicial cones with disjoint interiors. Choose their rays to be primitive nonnegative integer vectors \(v_{T,1},\ldots,v_{T,m}\), and put \(h(v)=\sum_i v_i\).

\JournalStatement{Theorem}{D.1}{} For every fixed order,

\begin{equation}\label{eq:D.3}
{\displaystyle
\delta_n=
\sum_{T\in\mathcal T_n}
\frac{|\det(v_{T,1},\ldots,v_{T,m})|}
{h(v_{T,1})\cdots h(v_{T,m})}.}
\end{equation}

Every summand is positive and rational. The formula involves no unresolved volume, integration, or cancellation of overlapping regions.

\JournalProof{Proof.} A homogeneous set has the same angular probability for the uniform simplex measure and independent unit exponential coordinates. Consequently

\[
\delta_n=\int_{\Omega_n}e^{-\sum g_i}\,dg.
\]

For one simplicial cone write \(g=Vt\), \(t\ge0\), where the columns of \(V\) are its primitive rays. Its integral is

\[
|\det V|\int_{t\ge0}e^{-\sum_jh(v_j)t_j}\,dt
=\frac{|\det V|}{\prod_jh(v_j)}.
\]

The interiors are disjoint and the boundaries have measure zero, so the masses add. Equivalently, normalize each ray to \(v/h(v)\) and take the determinant of the resulting slice simplex. \qed

Formula \eqref{eq:D.3} is a finite algebraic formula effective in every order. Its triangulation still depends on \(n\) and on identifying the ball chambers. It is \textbf{not} a closed elementary expression in \(n\) alone, nor a claim that the chamber list has bounded complexity.

\subsection{An explicit all-order denominator bound}\label{18-density-global-sub-4}

For \(m\ge1\), set

\[
\mathfrak D_m=\left\lfloor m^{m/2}\right\rfloor,
\qquad \mathfrak L_m=\operatorname{lcm}(1,2,\ldots,\mathfrak D_m).
\]

\JournalStatement{Corollary}{D.2}{} In lowest terms,

\phantomsection\label{loc:eq:D.4}\[
{\operatorname{den}(\delta_n)\mid \mathfrak L_{n-1}^{\,n-1}.}
\]

For \(n=2\), \(\mathfrak D_1=\mathfrak L_1=\delta_2=1\).

\JournalProof{Proof.} Each extreme ray is the kernel of a rank \(m-1\) matrix \(R\) whose entries are in \(\{-1,0,1\}\). The vector of signed maximal minors is a scalar multiple of the primitive nonnegative ray \(v\). Append the all-one row to \(R\). Expansion in that row gives

\[
h(v)=\frac{|\det\begin{pmatrix}R\\\mathbf1^T\end{pmatrix}|}{d},
\]

where \(d\ge1\) is the gcd of the maximal minors. Every row of the augmented matrix has Euclidean norm at most \(\sqrt m\). Hadamard's inequality gives \(h(v)\le m^{m/2}\). Thus every ray height is an integer in \([1,\mathfrak D_m]\). Each denominator in \eqref{eq:D.3} divides \(\mathfrak L_m^m\), and so does the denominator of their sum. \qed

This bound is not claimed optimal. In order six the proof bound is \(55\), while the actual maximum primitive ray height in the computed triangulation is \(26\).

\subsection{Exact densities through order seven}\label{18-density-global-sub-5}

The following values use the normalization in \eqref{eq:D.1}.

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Exact density
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Generic negative cones after simplification
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Interior-disjoint ball cells
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3 & \(1/2\) & 1 & 1 \\
4 & \(5/12\) & 2 & 2 \\
5 & \(85/576\) & 3 & 2 \\
6 & \(\frac{2801039}{26956800}\) & 11 & 23 \\
7 & \(\frac{123763808163587}{3020008569177600}\) & 32 & 131 \\
\end{longtable}
\endgroup

At order four the two cells have normalized masses \(1/24\) and \(3/8\). At order five the masses are \(1/144\) and \(9/64\). These give the established values \(5/12\) and \(85/576\) exactly.

The sixth-order result is

\[
{\delta_6=\frac{2801039}{26956800}
\approx0.10390843868708452.}
\]

The 23 disjoint cells have 214 vertices counting incidences separately in each cell, and their triangulations contain 171 simplices. The 674 linear decisions have rational point or multiplier certificates of the types described below.

In order seven, a rational pulling triangulation gives the volumes of all 131 cells; a separate boundary triangulation gives the same volume for each cell. The computation uses 5,942 point or multiplier certificates, 1,591 vertices counted separately across cells, and 1,850 simplices. Their volumes give

\[
{\delta_7=\frac{123763808163587}{3020008569177600}
\approx0.04098127714825988.}
\]

The independent primitive-ray determinant sum gives the same exact fraction. Its maximum ray height is \(96\), below the general seventh-order bound \(216\).

\subsection{The certificate method}\label{18-density-global-sub-6}

\subsubsection{Exact geometric decisions}\label{18-density-global-sub-7}

Floating-point linear programming is used only to discover certificates. Every yes/no decision is accepted only after one of the following exact checks:

\begin{itemize}
\tightlist
\item
  Strict full dimensionality: a rational point of unit sum on which every listed inequality and coordinate is strictly positive.
\item
  Absence of strict interior: a nonzero nonnegative rational combination of the normals, including coordinate normals, equal to \(c(1,\ldots,1)\) with \(c\le0\).
\item
  Implication of \(a\cdot g\ge0\): an exact decomposition of \(a\) as a nonnegative combination of the assumed normals, coordinate normals, and the unit-sum normal with nonnegative constant.
\item
  Failure of implication: a rational feasible point with \(a\cdot g<0\).
\end{itemize}

Clearing positive denominators reduces each comparison to integer arithmetic. Thus the validity of a certificate is independent of how its coefficients were found.

\subsubsection{Disjoint complement}\label{18-density-global-sub-8}

To subtract one negative region \(R_1\cap\cdots\cap R_k\) from a current cell, split its complement by the first violated row:

\[
\neg R_1,\quad R_1\cap\neg R_2,\quad\ldots,
\quad R_1\cap\cdots\cap R_{k-1}\cap\neg R_k.
\]

These have disjoint interiors and cover the complement up to boundaries. Successive subtraction therefore never adds overlapping region volumes. Redundant inequalities and empty interiors are removed only with the exact certificates above.

\subsubsection{Complete vertices and exact triangulations}\label{18-density-global-sub-9}

Every vertex of a cell's unit-sum slice is found by choosing all possible sets of \(m-1\) active inequalities, adjoining unit sum, solving over \(\mathbb Q\), and checking every remaining inequality. This exhausts all vertices.

Intersecting the vertex set with its supporting hyperplanes determines the faces. Recursively cone the first vertex of each face over the facets not containing it. Convexity gives coverage with disjoint interiors, and the dimensions and simplex determinants are computed over \(\mathbb Q\).

\subsection{Comparison with primitive-ray volumes}\label{18-density-global-sub-10}

In our finite calculations for orders three through seven, rational certificates verified the linear decisions, disjoint partition, completeness of the vertex sets, pulling triangulations and exact density using the preceding algorithms. Separately, the primitive-cone computation converts each simplex to primitive integer rays and verifies \eqref{eq:D.3} term by term, including its denominator bound. The verification uses rational arithmetic rather than numerical optimization.

These calculations are relative to the affine classification and the stated geometric algorithms. The identification with intrinsic ballness uses the published recognition theorem; the completeness of the six- and seven-letter classifications has the solver dependencies specified in Appendix \ref{sec-J-historical-completeness}.

\section{Fractional products and an exponential rate beyond one quarter}\label{sec-19-density-decay}

The fractional-product principle used below is a classical covering inequality; see \cite{Finner1992,ChungGrahamFranklShearer1986}. We include its finite-product proof to specify the exact form needed here.

\subsection{Scope and fixed inputs}\label{19-density-decay-sub-1}

Put \(m=n-1\). We use the homogeneous criterion on the full-measure set of positive generic directions for the original positive monotone prefix Rauzy tile. A positive generic vector \(g=(g_1,\ldots,g_m)\) is homogeneously unsafe if a periodic ternary word \(D\) has both signs in every length-\(m\) window and satisfies \begin{equation}\label{eq:I.1}
D_i\sum_{j=1}^m g_jD_{i+j}>0\quad(D_i\ne0).
\end{equation} Generic means no nonzero signed subset sum vanishes. The complementary homogeneous ball event has probability \(\delta_{m+1}\) under independent standard exponential coordinates. The intrinsic interpretation is supplied by the published recognition theorem; the density identification follows from the bounded-width wall argument of Section \hyperref[sec-18-density-global]{Exact global densities and positive cone formulas}.

We prove a fractional-packing inequality and the certified all-order rate \phantomsection\label{loc:eq:I.2}\[
\liminf_{n\to\infty}\frac{-\log\delta_n}{n-1}
\ge\alpha_*>\frac14.
\] This is an upper density bound, not an exact recurrence or sharp rate. The short exact density formula and full short ball criterion remain open.

\subsection{Extraction along multiples}\label{19-density-decay-sub-2}

Set \(r=\lfloor m/q\rfloor\) and \(g^{[q]}=(g_q,g_{2q},\ldots,g_{rq})\). If \(g^{[q]}\) is unsafe then \(g\) is unsafe.

Indeed, take an unsafe word \(E\) for the extraction and put \(D_{qk}=E_k\), all other entries zero. Every \(m\)-window contains at least \(r\) consecutive sampled positions, hence both signs. At a nonzero center \(qk\), only indices divisible by \(q\) contribute to \eqref{eq:I.1}, which becomes the unsafe inequality for \(E\). The case \(r=1\) is vacuous. Genericity passes to subvectors.

Thus ballity implies ballity of every extraction. The detailed window equivalence and exact primitive-period statement are proved in Section \hyperref[sec-17-extraction]{Multiplicative extraction and its strict limitations}. Its converse is false: all proper extractions can be safe while the full vector has a mixed dangerous period.

\subsection{Fractional-packing theorem and proof}\label{19-density-decay-sub-3}

Let \(S_q=\{q,2q,\ldots,r_qq\}\), \(r_q=\lfloor m/q\rfloor\). Choose finitely many \(q\)'s with \(r_q\ge2\) and weights \(w_q\ge0\) satisfying \phantomsection\label{loc:eq:I.3}\[
{\sum_{q:j\in S_q}w_q\le1\quad(1\le j\le m).}
\] Then \begin{equation}\label{eq:I.4}
{\delta_{m+1}\le
\prod_q\delta_{\lfloor m/q\rfloor+1}^{w_q}.}
\end{equation} Only when all \(q\ge2\) is this a lower-order recursive inequality. The formula also permits \(q=1\); then a same-order factor may appear.

Let \(P=\bigotimes_jP_j\) be the exponential law, \(B\) the full ball event and \(Q=P(\cdot\mid B)\). Its entropy is \begin{equation}\label{eq:I.5}
D(Q\Vert P)=-\log P(B)=-\log\delta_{m+1}.
\end{equation} Extraction implies that \(Q_{S_q}\) is supported on the extracted ball event \(B_q\). Hence \begin{equation}\label{eq:I.6}
D(Q_{S_q}\Vert P_{S_q})
=D(Q_{S_q}\Vert P_{S_q}(\cdot\mid B_q))
-\log P_{S_q}(B_q)
\ge-\log\delta_{r_q+1}.
\end{equation} Define nonnegative chain-rule terms \[
a_j=\mathbb E_Q
D(Q_{X_j\mid X_1,\ldots,X_{j-1}}\Vert P_j).
\] Their sum is \(D(Q\Vert P)\). The chain rule for a marginal conditions on fewer earlier coordinates. Conditional Jensen, using convexity of relative entropy in its first argument, gives \phantomsection\label{loc:eq:I.7}\[
D(Q_S\Vert P_S)\le\sum_{j\in S}a_j.
\] Therefore \[
\sum_qw_qD(Q_{S_q}\Vert P_{S_q})
\le\sum_j a_j\sum_{q:j\in S_q}w_q
\le D(Q\Vert P).
\] Combining \eqref{eq:I.5}--\eqref{eq:I.6} proves \eqref{eq:I.4}. The entropies are finite because the conditional density and its marginals are bounded by \(1/P(B)\). Positivity of \(P(B)\) follows, for example, from the positive-mass nonincreasing-gap safe cone.

This is the event form of the classical fractional Hölder inequality. The relative-entropy derivation above supplies the precise form used here and does not require optimality of a numerical packing.

\subsection{A short explicit all-order product}\label{19-density-decay-sub-4}

Define \[
O(t)=\lceil t/2\rceil,\qquad
F(t)=t-\lfloor t/2\rfloor-\lfloor t/3\rfloor+\lfloor t/6\rfloor,
\] \[
\begin{aligned}
A&=\lfloor m/2\rfloor-\lfloor m/3\rfloor,\\
N_3&=O(\lfloor m/3\rfloor)-O(\lfloor m/4\rfloor),\\
N_4&=O(\lfloor m/4\rfloor)-O(\lfloor m/5\rfloor),\\
N_5&=F(\lfloor m/5\rfloor)-F(\lfloor m/6\rfloor),\\
N_6&=F(\lfloor m/6\rfloor)-F(\lfloor m/7\rfloor).
\end{aligned}
\] For every \(n=m+1\ge2\), \begin{equation}\label{eq:I.8}
{\delta_n\le
2^{-(A-N_4-N_5-N_6)}
(5/12)^{N_3}
(85/576)^{N_4}
(\frac{2801039}{26956800})^{N_5}
(\frac{123763808163587}{3020008569177600})^{N_6}.}
\end{equation} Here \(A-N_4-N_5-N_6\ge0\).

Select the following disjoint coordinate blocks: all base pairs for \(m/3<q\le m/2\); length-three blocks for \(m/4<q\le m/3\), \(q\) odd; length-four blocks for \(m/5<q\le m/4\), \(q\) odd; length-five and six blocks for the respective intervals \(m/6<q\le m/5\) and \(m/7<q\le m/6\), with \(\gcd(q,6)=1\). \textbf{Disjointness of the blocks.} For a fixed type \(r\), the index intervals \((jm/(r+1),jm/r]\), \(1\le j\le r\), are disjoint, so distinct blocks of that type cannot share a coordinate. For distinct types \(r<s\), their bases satisfy \(k_r>k_s\). A shared coordinate would give \(a k_r=b k_s\) with \(a<b\le6\). All bases are odd, so the multipliers have the same parity. Among odd pairs, \(a=1\) is impossible because \(3k_s>3m/7>m/3\ge k_r\). The remaining pair (3,5) forces 3 to divide the later base, contrary to its coprimality condition. Among even pairs, (2,4) and (4,6) contradict oddness of the bases, while (2,6) is excluded by the same interval estimate. Thus all added blocks are disjoint. An old pair base \(l\in(m/3,m/2]\) can occur in an added block only as \(2k\) for types four or five, or as \(3k\) for type six. Its double is respectively \(4k\) or \(6k\); every other possible high index is odd. Type three meets no old pair. Each block of type four, five or six therefore consumes exactly one complete old pair. Remove these consumed pairs.

Extraction makes each remaining length-\(r\) block a full ball event of probability \(\delta_{r+1}\). Independence of the remaining blocks proves \eqref{eq:I.8}. Its exponent is \phantomsection\label{loc:eq:I.9}\[
\begin{aligned}
\alpha_0={}&
(1/6-1/40-1/90-1/126)\log2
+\tfrac1{24}\log(12/5)+\tfrac1{40}\log(576/85)\\
&+\tfrac1{90}\log(26956800/2801039)
+\tfrac1{126}\log(3020008569177600/123763808163587)\\
={}&0.2198198863992402\ldots .
\end{aligned}
\] The same blocks also recover a simpler pulse-only bound. The necessary pulse events on types three through six have probabilities 3/4, 1/4, 11/32 and 11/32, respectively. For type four, the even total and its internal ratio are independent. For type five the probability is one half of \(\Pr(\Gamma(3,1)>\Gamma(2,1))=11/16\). For type six, conditioning on \(X_3>X_6\) gives \(X_3=X_6+E\) by memorylessness and the same gamma comparison. The value 11/16 follows by integrating \(e^{-x}(1+x+x^2/2)\) against \(xe^{-x}\,dx\). Together with the untouched pairs, this yields \phantomsection\label{loc:eq:I.8a}\[
\delta_n\le2^{-A-N_4}(3/4)^{N_3}(11/16)^{N_5+N_6}.
\] Its exponential coefficient is \[
\alpha_{\mathrm{pulse}}=\frac{23}{120}\log2+
\frac1{24}\log(4/3)+\frac2{105}\log(16/11)
=0.15197698071074534\ldots.
\] The complete extracted-ball probabilities in \eqref{eq:I.8} improve this coefficient.

\subsection{Multiplicative components}\label{19-density-decay-sub-5}

Every integer \(j\ge1\) has the unique decomposition \phantomsection\label{loc:eq:I.10}\[
j=u s,\qquad\gcd(u,30)=1,\qquad s=2^a3^b5^c.
\] Fix a finite \(K\). For each \(1\le k\le K\), select finitely many triples \((v,r,w)\) where \(v\) has only prime factors \(2,3,5\), \(r=\lfloor k/v\rfloor\in\{2,\ldots,6\}\), and \(w>0\). Require the coordinate loads \begin{equation}\label{eq:I.11}
\sum_{(v,r,w):\,j\in\{v,2v,\ldots,rv\}}w\le1.
\end{equation} Write \(a_{k,r}\) for the total selected weight of length \(r\), and \[
R(t)=t-\lfloor t/2\rfloor-\lfloor t/3\rfloor-\lfloor t/5\rfloor
+\lfloor t/6\rfloor+\lfloor t/10\rfloor+\lfloor t/15\rfloor
-\lfloor t/30\rfloor.
\] Then the all-order component-sieve formula is \begin{equation}\label{eq:I.12}
{\delta_{m+1}\le\prod_{r=2}^6\delta_{r+1}^{c_r(m)},}
\end{equation} where \begin{equation}\label{eq:I.13}
c_r(m)=\sum_{k=1}^K a_{k,r}
\left[R(\lfloor m/k\rfloor)-R(\lfloor m/(k+1)\rfloor)\right].
\end{equation}

For each \(u\) coprime to thirty with \(k=\lfloor m/u\rfloor\le K\), replace \((v,r,w)\) by an extraction at \(q=uv\) with weight \(w\). Its length is \(\lfloor m/(uv)\rfloor=\lfloor k/v\rfloor=r\). All multipliers \(v,2v,\ldots,rv\) have only primes \(2,3,5\), since \(r\le6\). Distinct rough parts \(u\) therefore use disjoint coordinates. Condition \eqref{eq:I.11} controls each component, and \eqref{eq:I.4} applies. The bracket in \eqref{eq:I.13} counts exactly the rough parts having the specified \(k\).

For \(m\le6\) a component may include \(q=1\), using an already known same-order density. This is harmless. For \(m>6\), every selected extraction is proper because all selected lengths are at most six.

The finite cap \(K\) limits certificate component types, not dimension \(m\). Formula \eqref{eq:I.12} is valid for every order.

Since \(R(x)=(4/15)x+O(1)\), fixed \(K\) gives \phantomsection\label{loc:eq:I.14}\[
\liminf_{m\to\infty}\frac{-\log\delta_{m+1}}m
\ge\sum_{r=2}^6\gamma_r\log(1/\delta_{r+1}),\qquad
\gamma_r=\frac4{15}\sum_{k=1}^K\frac{a_{k,r}}{k(k+1)}.
\]

\subsection{Exact certificate crossing one quarter}\label{19-density-decay-sub-6}

Take \(K=10000\). Identical feasible triples on consecutive \(k\)'s compress to 256 intervals \([a_\ell,b_\ell]\), containing 2032 nonzero rational weights. Weight denominators belong to \(\{1,2,3,4\}\). The five exact coefficients are \phantomsection\label{loc:eq:I.15}\[
\begin{array}{c|c}
r&\gamma_r\\\hline
2&628305669295183/11023582248000000\\
3&1544186986852451/44094328992000000\\
4&4689947844311/139981996800000\\
5&12157111/524880000\\
6&8109626914259/408280824000000
\end{array}
\] For every \(m\), the floor formula compresses to \begin{equation}\label{eq:I.16}
c_r(m)=\sum_{\ell=1}^{256}a_{\ell,r}
\left[R(\lfloor m/a_\ell\rfloor)
-R(\lfloor m/(b_\ell+1)\rfloor)\right].
\end{equation} The rate coefficients are \[
\gamma_r=\frac4{15}\sum_{\ell=1}^{256}a_{\ell,r}
\left(\frac1{a_\ell}-\frac1{b_\ell+1}\right).
\] Each interval is checked at both endpoints, ensuring that each selected floor \(\lfloor k/v\rfloor\) stays constant throughout. All loads and coefficient sums use exact rational checks. The stated 256 intervals, 2032 weights, five coefficients and explicit prefactor bound refer to this computed rational packing. Its full interval and weight lists are retained by the authors and are not reproduced here. The exponential rate can be tested independently by taking rational lower bounds for the five logarithms, enumerating all allowed extractions for each fixed \(k\le K\), and maximizing their weighted sum subject to \eqref{eq:I.11} by exact rational linear programming. Insert the resulting gains into the preceding coefficient formula; this does not require recovering our particular packing or its prefactor.

Since \(12c_r(m)\) is an integer, \eqref{eq:I.12} has the rational-power form \begin{equation}\label{eq:I.17}
{\delta_{m+1}^{12}\le
\prod_{r=2}^6\delta_{r+1}^{\,12c_r(m)}.}
\end{equation} With \(\alpha_*=\sum_{r=2}^6\gamma_r\log(1/\delta_{r+1})\), the rational logarithm bounds below give \phantomsection\label{loc:eq:I.18}\[
{0.250172735184<\alpha_*<0.250172735185.}
\] For rigorous logarithms, write each argument as \(2^s x\), \(1\le x<2\), put \(y=(x-1)/(x+1)\), and use \phantomsection\label{loc:eq:I.19}\[
2\sum_{j=0}^{23}\frac{y^{2j+1}}{2j+1}
\le\log x\le
2\sum_{j=0}^{23}\frac{y^{2j+1}}{2j+1}
+\frac{2y^{49}}{49(1-y^2)}.
\] All bounds and coefficients are rational. Comparing the lower bound with \(1/4\) is an exact integer comparison after clearing denominators. Hence \phantomsection\label{loc:eq:I.20}\[
{\delta_n\le\exp(-(n-1)/4+O(1)).}
\]

The constant is absolute. An explicit version is \phantomsection\label{loc:eq:I.21}\[
\delta_n\le\min\{1,\exp(30148-(n-1)/4)\}.
\] The prefactor is not optimized; for small orders the floor product \eqref{eq:I.16}--\eqref{eq:I.17} or the short product \eqref{eq:I.8} yields more useful numerical bounds. It follows by bounding each rough-count interval discrepancy by eight, then summing eight times the 256 interval logarithmic gains. Rational upper log bounds place that sum below 30148. In particular, this estimate does not imply the bound \(\delta_n\le e^{-(n-1)/4}\) with prefactor one.

\section{Weighted phase densities and exact original height series}\label{sec-20-density-phase}

\subsection{Coordinates}\label{20-density-phase-sub-1}

Set \[
a=g_2-g_1,\quad b=g_1-g_5,\quad c=g_5-g_3,\quad
d=g_3-g_4,\quad e=g_4.
\] The strict order \(g_2>g_1>g_5>g_3>g_4>0\) is exactly \(a,b,c,d,e>0\). The unimodular inverse transformation is \begin{equation}\label{eq:PD.1}
g=(b+c+d+e,\ a+b+c+d+e,\ d+e,\ e,\ c+d+e).
\end{equation} Homogeneous danger means a mixed periodic ternary word with both signs in every length-five window and \phantomsection\label{loc:eq:PD.2}\[
D_i\sum_{j=1}^{5}g_jD_{i+j}>0\qquad(D_i\ne0).
\] The original lexicographic predicate is kept separate.

\subsection{Exact original integer criterion}\label{20-density-phase-sub-2}

For positive integers \(a,b,c,d,e\), define \begin{equation}\label{eq:PD.8}
\begin{array}{ll}
A_{\rm raw}:&a\ge c+2d+e+1,\\
B_{\rm raw}:&d\ge a+b+2,\\
C_{\rm raw}:&e\ge b+2,\ c\ge e+2,\ a\le c+d+e,\\
D_{\rm raw}:&e\ge b+3,\ c\ge e+3,\
 c+d+e+3\le a\le c+2d+e-1.
\end{array}
\end{equation} The union of these four sets is exactly the original dangerous domain. To see this, restrict the nineteen affine regions of Appendix~\ref{sec-J-historical-completeness} to \eqref{eq:PD.1}.

Four regions remain. In the table each expression must be nonnegative; the indices refer to the nineteen sets of Appendix~\ref{sec-J-historical-completeness}, where a witnessing word is also given for each set.

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Region & Transformed rows \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(N_{1}\) & \(a-c-2d-e-1\) \\
\(N_{9}\) & \(d-b-3,\ a+c+d-3,\ a+c-2,\ d-a-b-2\) \\
\(N_{10}\) & \(e-b-2,\ c-e-2,\ c+d+e-a\) \\
\(N_{12}\) & \(e-b-3,\ a-c-d-e-3,\ c-e-3,\ c+2d+e-a-1\) \\
\end{longtable}
\endgroup

For \(N_9\), positivity of \(a,c,d\) makes its middle two inequalities automatic; its last implies its first. Each of the fifteen other regions has the following strictly negative row:

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Region & Negative row \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(N_{2}\) & \(-a-b-c-d-2\) \\
\(N_{3}\) & \(-a-b-2c-d-e-1\) \\
\(N_{4}\) & \(-b-2\) \\
\(N_{5}\) & \(-a-b-1\) \\
\(N_{6}\) & \(-b-e-1\) \\
\(N_{7}\) & \(-a-b-c-e-1\) \\
\(N_{8}\) & \(-c-1\) \\
\(N_{11}\) & \(-a-b\) \\
\(N_{13}\) & \(-a-2b-c-d-2\) \\
\(N_{14}\) & \(-a-2b-c-d-1\) \\
\(N_{15}\) & \(-b-e-1\) \\
\(N_{16}\) & \(-a-b-c-d-2e\) \\
\(N_{17}\) & \(-a-b-e-2\) \\
\(N_{18}\) & \(-d-e\) \\
\(N_{19}\) & \(-a-b-d-e\) \\
\end{longtable}
\endgroup

Only \(B_{\rm raw}\cap C_{\rm raw}\) can be nonempty. The set \(A_{\rm raw}\) is disjoint from all others, as is \(D_{\rm raw}\).

This section identifies arithmetic branches, not by itself a full original periodic-language theorem. In particular, \(C_{\rm raw}\) includes \(a=c+d+e\), a homogeneous safe hyperplane. Section \hyperref[sec-11-original-core]{Marked original graphs} proves the complete original language on \(D_{\rm raw}\).

\subsection{Exact densities and the importance of the cutoff}\label{20-density-phase-sub-3}

Off finitely many hyperplanes, the homogeneous criterion becomes \phantomsection\label{loc:eq:PD.9}\[
\text{danger}\iff
(a>c+2d+e)\ \lor\ (d>a+b)\ \lor\ (b<e<c).
\] The two equality hyperplanes \(a=c+d+e\) and \(a=c+2d+e\) must still be retained in the exact pointwise criterion \eqref{eq:PH.2}--\eqref{eq:PH.7}.

For positive weights \(\lambda=(\alpha,\beta,\gamma,\delta,\varepsilon)\), truncate by \begin{equation}\label{eq:PD.10}
\alpha a+\beta b+\gamma c+\delta d+\varepsilon e\le N.
\end{equation} A homogeneous event has the same limiting conditional lattice density as its probability for independent exponentials of these five rates. Radial integration proves the equality of normalized cone volumes; Riemann sums give the lattice limit.

Put \(E=\{b<e<c\}\), \(F=\{a>c+d+e\}\). Direct conditioning and the exponential ordering probabilities give \begin{equation}\label{eq:PD.11}
\begin{aligned}
P_A&=\frac{\gamma\delta\varepsilon}
 {(\gamma+\alpha)(\delta+2\alpha)(\varepsilon+\alpha)},\\
P_B&=\frac{\alpha\beta}{(\alpha+\delta)(\beta+\delta)},\\
P_E&=\frac{\beta\varepsilon}
 {(\beta+\gamma+\varepsilon)(\gamma+\varepsilon)},\\
P_{AE}&=\frac{\beta\gamma\delta\varepsilon}
 {(\gamma+\alpha)(\delta+2\alpha)
  (\beta+\gamma+\varepsilon+2\alpha)(\gamma+\varepsilon+2\alpha)},\\
P_{BE}&=\frac{\alpha\beta\varepsilon}
 {(\alpha+\delta)(\beta+\gamma+\delta+\varepsilon)(\gamma+\varepsilon)},\\
P_{FE}&=\frac{\beta\gamma\delta\varepsilon}
 {(\gamma+\alpha)(\delta+\alpha)
  (\beta+\gamma+\varepsilon+2\alpha)(\gamma+\varepsilon+2\alpha)}.
\end{aligned}
\end{equation} For instance, \(P_E\) is \(\beta/(\beta+\gamma+\varepsilon)\) times \(\varepsilon/(\gamma+\varepsilon)\). Multiplying by the exponential tail for \(a\) tilts the rates of \(c,d,e\), giving \(P_{AE}\) and \(P_{FE}\). Since \(A\cap B=\varnothing\), \begin{equation}\label{eq:PD.12}
{\rho_{\rm safe}=1-P_A-P_B-P_E+P_{AE}+P_{BE}.}
\end{equation} The homogeneous minimum-period masses are \begin{equation}\label{eq:PD.13}
{\rho_2=P_A,\quad
\rho_5=P_B+P_E-P_{FE}-P_{BE},\quad
\rho_{16}=P_{FE}-P_{AE}.}
\end{equation} In particular, \begin{equation}\label{eq:PD.14}
\rho_{16}=
\frac{\alpha\beta\gamma\delta\varepsilon}
 {(\gamma+\alpha)(\delta+\alpha)(\delta+2\alpha)
 (\beta+\gamma+\varepsilon+2\alpha)(\gamma+\varepsilon+2\alpha)}.
\end{equation}

All following entries are conditional on the strict rank cone:

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1364}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1364}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1818}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Gap truncation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Weights in \eqref{eq:PD.10}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Safe
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Minimum 2
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Minimum 5
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Minimum 16
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\sum_jg_j\le N\) & \((1,2,3,4,5)\) & \(379/840\) & \(5/12\) & \(13/105\) & \(1/120\) \\
\(\max_jg_j\le N\) & \((1,1,1,1,1)\) & \(137/240\) & \(1/12\) & \(41/120\) & \(1/240\) \\
\end{longtable}
\endgroup

Figure~\ref{fig:conditional-phase} compares the two conditional distributions from the table.
\begin{figure}[!htbp]
\centering
\includegraphics[width=.84\linewidth]{figures/conditional-phase.pdf}
\caption{Conditional proportions by homogeneous minimum period in the strict cone \(g_2>g_1>g_5>g_3>g_4\). Circles correspond to the sum cutoff and squares to the maximum cutoff; the row \(\infty\) is the safe phase.}\label{fig:conditional-phase}
\end{figure}

Both symmetric truncations give this order cone mass \(1/120\). Hence its contribution to the full safety density is respectively \(379/100800\) and \(137/28800\). These are contributions of one rank cone, not full order-six densities.

The original safety density is the same limit: replacing the homogeneous phase inequalities by \eqref{eq:PD.8} changes only finitely many fixed-width strips, each contributing \(O(N^4)\) points against a denominator of order \(N^5\). The period labels in the table refer to the homogeneous graph unless an original-language result is invoked.

\subsection{Exact original lattice generating functions}\label{20-density-phase-sub-4}

Write \(S=\sum_jg_j=a+2b+3c+4d+5e\), so the first coefficient is \(S+1\). For \(R(s;t_1,\ldots,t_5)=z^s/\prod_i(1-z^{t_i})\), one has \phantomsection\label{loc:eq:PD.15}\[
\begin{array}{ll}
F_{\rm all}=R(15;1,2,3,4,5),&
F_A=R(19;1,2,4,6,6),\\
F_B=R(27;5,6,3,4,5),&
F_C=R(37;1,10,8,3,4)-R(46;1,12,10,4,5),\\
F_D=R(77;12,10,4,6,5),&
F_{BC}=R(49;5,14,8,3,4).
\end{array}
\] Thus the exact original safety generating function is \phantomsection\label{loc:eq:PD.16}\[
{F_{\rm safe}=F_{\rm all}-F_A-F_B-F_C-F_D+F_{BC}.}
\] These follow from explicit bijective parameterizations:

\begin{itemize}
\tightlist
\item
  \(A_{\rm raw}\): \(a=c+2d+e+1+r\), with \(b,c,d,e\ge1,r\ge0\).
\item
  \(B_{\rm raw}\): \(d=a+b+2+r\), with \(a,b,c,e\ge1,r\ge0\).
\item
  For \(C_{\rm raw}\), write \(e=b+2+v\), \(c=b+4+v+w\), with \(a,b,d\ge1,v,w\ge0\). Subtract the tail \(a=c+d+e+1+r=2b+2v+w+d+7+r\).
\item
  For \(D_{\rm raw}\), write \(b=1+B\), \(e=4+B+v\), \(c=7+B+v+w\), \(d=4+z+q\), \(a=18+2B+2v+w+2z+q\), with \(B,v,w,z,q\ge0\).
\item
  For \(B_{\rm raw}\cap C_{\rm raw}\), use \(d=a+b+2+r\), \(e=b+2+v\), \(c=b+4+v+w\), with \(a,b\ge1,r,v,w\ge0\). The remaining upper bound on \(a\) is automatic.
\end{itemize}

The unique minimal-sum point of \(D_{\rm raw}\) is \(g=(16,34,8,4,15)\), with \(S=77\). This is a statement about that arithmetic branch; a global minimal-original-period claim requires the separate language proof.

For any vector of positive integer weights \(w\), an affine parametrization \(g=g_0+\sum_j u_jv_j\) with independent \(u_j\in\mathbb Z_{\ge0}\) contributes the factor \(z^{w\cdot g_0}\prod_j(1-z^{w\cdot v_j})^{-1}\). Applying this to the seven terms above, with their indicated signs, gives the weighted series. Its leading term at \(z=1\), normalized by that of the whole ranking, recovers \eqref{eq:PD.11}--\eqref{eq:PD.14} for the respective cutoffs.

\section{Synthesis and open structural problems}\label{sec-discussion}

The universal-ordering classification and complete-language lifting answer different questions. The first identifies exactly those ordinary rankings that certify every positive integer point. The second preserves all periodic words on explicitly dominated extensions. The tail-sum and single-exchange theorems connect these axes to pointwise original criteria, while the five-gap phase diagram shows how several mechanisms coexist inside one strict ranking.

The exact formulas have equally distinct normalizations. The contributions of the empty, sixteen-cycle and Fibonacci families are full-dimensional subfamily masses. The five-gap phase proportions are conditional on one ranking and depend on the cutoff. The values \(\delta_6,\delta_7\) concern all parameters. The lower-bound domains overlap, and the displayed corrections or explicitly unevaluated intersection terms must be retained.

The elementary pulse residue formula and the disconnected seven-letter slice are in Appendix \ref{sec-A-pulses-slices}. Minimum-distance coordinates and the zero-margin enlargement appear in Appendices \ref{sec-B-minimum-gap} and \ref{sec-C-zero-margin}. The priority counts, full tail-domain inclusion--exclusion and lattice series, and matching-order counts are developed in Appendices \ref{sec-D-priority-counts}, \ref{sec-E-tail-counts} and \ref{sec-F-matching-counts}. Appendix \ref{sec-G-relaxed-tail} supplies the wider-tail mixed mechanisms and their precise limitations. Appendix \ref{sec-H-local-maximality} records the boundary of the local Abel method. The full quartic coefficient table and the affine completeness arguments are in Appendices \ref{sec-I-quartic-table} and \ref{sec-J-historical-completeness}. The finite-certificate conditions are collected in Appendix \ref{sec-K-reproduction}.

Several questions remain distinct and open. A short pointwise arithmetic formula for all original parameters, especially zero-gap faces, is not supplied by the ordering theorem. A general classification of recurrent cores within arbitrary ordering cones is not supplied by the sufficient common-core lifting condition. The wider tail domains still lack a complete criterion. The total densities \(\delta_n\) for \(n\ge8\), a short all-order recurrence, and the sharp asymptotic decay rate remain to be determined. The abstract bound \(2m-4\) completes the even-moment hierarchy, but the optimal degree for positive-gap Rauzy graphs is open: neither universal quartic sufficiency nor a genuine example requiring degree six is established. Finally, intrinsic recognition does not settle general ambient ballness or boundary-sphere topology.

\subsection{Acknowledgments}\label{21-discussion-sub-1}

The authors used ChatGPT to assist with this research.

\bibliographystyle{plainnat}\bibliography{references}
\clearpage\appendix\section{Exact pulse residues and disconnected one-coordinate slices}\label{sec-A-pulses-slices}

\subsection{Notation}\label{A-pulses-slices-sub-1}

Let \(n\ge2\), \(g=(g_1,\ldots,g_{n-1})\in\mathbb Z_{\ge0}^{n-1}\) and \(b_h=1+\sum_{j=h}^{n-1}g_j\). For a periodic ternary word \(D\) put

\[
\Delta_i=D_{i-1}+D_{i+n}-(b_1+1)D_i+\sum_{j=1}^{n-1}g_jD_{i+j}.
\]

Literal legality means that every length-\(n\) window contains both extrema and each reversed length-\(n\) block of both \((\Delta_i)^+\) and \((-\Delta_i)^+\) is strictly lexicographically below \((b_1,\ldots,b_n)\). This is the arithmetic predicate of the published recognition theorem.

For \(2\le q\le n\) define residue sums

\phantomsection\label{loc:eq:A.1}\[
G_q(r)=\sum_{\substack{1\le j<n\\ j\equiv r\pmod q}}g_j,
\qquad
c_{n,q,d}=1+\mathbf1_{d=q-1}-\mathbf1_{q\mid n}
                +\mathbf1_{n\equiv d\pmod q}.
\]

The constants \(c_{n,q,d}\) belong to \(\{0,1,2,3\}\).

\Needspace{5.2\baselineskip}
\subsection{A uniform explicit formula for every two-extreme pulse}\label{A-pulses-slices-sub-2}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{A.1}{} For \(1\le d<q\le n\), \(q\ge2\), the periodic pulse \(D_i=\mathbf1_{i\equiv0(q)}-\mathbf1_{i\equiv d(q)}\) is literally legal if and only if

\begin{equation}\label{eq:A.2}
{
G_q(0)\ge
\max\{G_q(d)+c_{n,q,d},\ G_q(q-d)+c_{n,q,q-d}\}.
}
\end{equation}

This holds on all zero-gap faces as well as for positive gaps. There are only \(\sum_{q=2}^n\lfloor q/2\rfloor=\lfloor n^2/4\rfloor\) distinct tests after the symmetry \(d\leftrightarrow q-d\).

\JournalProof{Proof.} The window condition is automatic because \(q\le n\). At \(D_i=+1\), \(\Delta_i\le0\), and at \(D_i=-1\), \(\Delta_i\ge0\). Direct substitution at \(0,d\) shows that their first-digit bounds \(|\Delta_i|\le b_1\) are exactly \eqref{eq:A.2}. They are necessary.

For sufficiency, first clip both signed streams to zero at every middle center \(D_i=0\). In either clipped stream, each nonzero center is followed in backward reading order by a zero digit: a pulse has no two consecutive copies of the same extreme. A first-bound equality therefore resets on the next step. Thus \eqref{eq:A.2} makes both clipped streams readable.

Suppose the literal positive stream nevertheless fails, and take its first failure at center \(i\), after \(h-1\) equalities. Every center \(D_{i+1},\ldots,D_{i+h-1}\) is at most zero. A failure at a negative extreme would force every center in that equality prefix to be the negative extreme: indeed, the closest middle center on the high side of the consecutive negative run has a negative predecessor and hence its positive digit is strictly below its current bound. A positive extreme also resets. Since this pulse has no adjacent negative extremes, that putative failure must have \(h=1\), contrary to the first-bound check. A positive extreme cannot fail in the positive stream. Thus the first failure occurs at a middle center \(D_i=0\).

At that center write \(T_i=\Delta_i\). The exact comparison is

\begin{equation}\label{eq:A.3}
T_i-b_h=D_{i-1}+D_{i+n}-1
 +\sum_{1\le j<h}g_jD_{i+j}
 +\sum_{h\le j<n}g_j(D_{i+j}-1).
\end{equation}

Both sums are nonpositive. The case \(h=n\) is impossible: the current zero and the preceding equality centers would form a length-\(n\) window with no positive extreme. Consequently failure means \(T_i>b_h\), and \eqref{eq:A.3} must equal one. Both endpoints are then \(+1\); every positive weight at \(j<h\) has \(D_{i+j}=0\), and every positive weight at \(j\ge h\) has \(D_{i+j}=+1\).

The pulse has only one positive residue, so the two endpoints force \(i\equiv1\pmod q\) and \(n\equiv-1\pmod q\). The equality prefix cannot reach the next positive center, hence \(h\le q-1\). Every positive multiple of \(q\) is therefore at least \(h\), whereas at such a displacement \(D_{i+j}=D_i=0\). The required value \(+1\) forces \(g_j=0\) at all these positions: \(G_q(0)=0\). But \(q\nmid n\) makes every \(c_{n,q,d}\ge1\), and \eqref{eq:A.2} forces \(G_q(0)\ge1\). This contradiction proves literal readability of the positive stream. Sign reversal proves the negative-stream assertion. \qed

The first-failure argument retains zero gaps and both original endpoint terms; therefore the residue formula applies on every nonnegative face.

\subsubsection{Useful special cases}\label{A-pulses-slices-sub-3}

For \(q=2,d=1\), \eqref{eq:A.2} is the alternating obstruction

\[
\sum_{j\text{ even}}g_j-\sum_{j\text{ odd}}g_j\ge2-(-1)^n.
\]

For \(q=n\) and \(2\le d\le n-2\), it is exactly \(g_d=g_{n-d}=0\). Thus the formula contains the symmetric-hole pulse of the published recognition theorem.

For \(n\ge5\), a ball parameter must fail every test \eqref{eq:A.2}. This gives a uniform quadratic-size list of explicit necessary conditions for ballity. They are not sufficient in general, as the counterexamples below show.

\subsection{Low-order consequences and zero-gap exceptions}\label{A-pulses-slices-sub-4}

The fixed parameter table shows the following consequences of Theorem~\ref{thm:A.1}.

\begin{itemize}
\tightlist
\item
  At order three, the only unsafe condition is \(g_2-g_1\ge3\).
\item
  At order four, the dangerous-contact condition is the union of \(g_2-g_1-g_3\ge1\), \(g_3\ge\max(g_1,g_2)+2\), and \(g_2=0\). All three are pulse tests. The two intrinsic-ball exceptions are exactly \(g=(0,0,0)\) and \(g=(0,0,1)\); all other points satisfying this contact condition are nonballs.
\item
  At order five with \textbf{all \(g_j>0\)}, unsafe contact is equivalent to the union of exactly three explicit alternatives:
\end{itemize}

\begin{equation}\label{eq:A.4}
\begin{aligned}
g_2+g_4-g_1-g_3&\ge3,\\
g_4-g_2&\ge1,\\
g_3&\ge\max(g_2+3,g_1+g_4+1).
\end{aligned}
\end{equation}

These correspond to periods \(2,4,3\). To check completeness from the old six regions, the \(N5\) and \(N8a\) regions are impossible for positive gaps. The \(N8b\) inequalities imply \(g_3-g_2\ge g_4+2\ge3\) and \(g_3-g_1-g_4\ge g_2-g_1+2\ge g_4+2\ge3\), so \(N8b\) lies in \(N3\). Completeness here is a corollary of the inherited six-region classification.

\subsection{The exact homogeneous criterion off signed subset-sum walls}\label{A-pulses-slices-sub-5}

Let \(g_j>0\) be integer and assume

\begin{equation}\label{eq:A.5}
\varepsilon\cdot g\ne0
\quad\text{for every nonzero }\varepsilon\in\{-1,0,1\}^{n-1}.
\end{equation}

For real positive directions the same statement describes every open chamber; the integer formulation supplies the uniform scale threshold.

\JournalStatement{Theorem}{A.2}{} For every integer \(t\ge3\), a periodic ternary word is literally legal at the gap parameter \(tg\) if and only if each length-\(n\) window contains both extrema and

\begin{equation}\label{eq:A.6}
{
D_i\sum_{j=1}^{n-1}g_jD_{i+j}>0
\quad\text{at every }D_i\ne0.
}
\end{equation}

\JournalProof{Proof.} At a nonzero center \(D_i=s\), the sign of \(\Delta_i\) is opposite to \(s\), and

\begin{equation}\label{eq:A.7}
|\Delta_i|-b_1(t)=1-s(D_{i-1}+D_{i+n})
          -t\,s\sum_{j=1}^{n-1}g_jD_{i+j}.
\end{equation}

The last unscaled sum is a nonzero integer by \eqref{eq:A.5}. If it is negative, \eqref{eq:A.7} is at least two and the first bound fails. If positive, \eqref{eq:A.7} is nonpositive for \(t\ge3\). Equality can occur only for \(t=3\), margin one, and \(D_{i-1}=D_{i+n}=-s\). The next digit in this stream is then zero, so that equality resets and is legal.

At a zero center, its following \(n-1\) positions contain both signs. With \(G=\sum g_j\), the positive weights imply \(|\sum g_jD_{i+j}|\le G-2\). Thus \(|\Delta_i|\le t(G-2)+2<tG+1=b_1(t)\). All such first comparisons are strict. These observations prove readability from every phase. \qed

\subsubsection{\texorpdfstring{A graph with no marks and only \(n-1\) memory}{A graph with no marks and only n-1 memory}}\label{A-pulses-slices-sub-6}

First observe that every length-\((n-1)\) window of a word satisfying \eqref{eq:A.6} already contains both signs. At each positive center a subsequent positive center must occur within \(n-1\) steps, or its weighted sum would be nonpositive; the analogous assertion holds for negative centers. On a periodic word the gaps between consecutive occurrences of each sign are therefore at most \(n-1\). This proves the stronger window assertion.

Take all words \(w\in\{-1,0,1\}^{n-1}\) containing both signs as states. Append \(x\) and enable the edge \(w\to(w_1,\ldots,w_{n-2},x)\) if the new window contains both signs and either \(w_0=0\) or

\phantomsection\label{loc:eq:A.8}\[
w_0\left(\sum_{j=1}^{n-2}g_jw_j+g_{n-1}x\right)>0.
\]

This graph has exactly

\[
L_n=3^{n-1}-2^n+1
\]

template vertices. Overlapping windows identify its cycles with the words in \eqref{eq:A.6}, without any mark synchronization. Every dangerous chamber therefore has a witness of period at most \(L_n\). Reflection \(w\mapsto-w\) gives a free quotient with \(L_n/2\) vertices; a quotient cycle lifts in at most two traversals.

Thus for density computation the full-measure open chambers use a substantially smaller homogeneous graph and comparisons only with zero. This is still a finite-state criterion, not a closed elementary formula for all integer gaps.

The pulse part of \eqref{eq:A.6} is particularly simple:

\begin{equation}\label{eq:A.9}
G_q(0)>\max\{G_q(d),G_q(q-d)\}.
\end{equation}

\subsection{Sharp limitations of pulse-only and short-period proposals}\label{A-pulses-slices-sub-7}

\subsubsection{A zero-gap failure already at order five}\label{A-pulses-slices-sub-8}

Take \(g=(0,1,2,0)\), so \(b=(4,4,3,1,1)\). Every pulse test \eqref{eq:A.2} fails, but the word

\[
(1,-1,0,0,-1,1,0,0)
\]

is literally legal. Hence the original tile is nonball by the published recognition theorem. This belongs to the old \(N8a\) face and prevents extending \eqref{eq:A.4} to all nonnegative gaps.

\subsubsection{A full-dimensional long-period obstruction at order six}\label{A-pulses-slices-sub-9}

Take \(g_0=(11,22,6,2,10)\). The minimum of \(|\varepsilon\cdot g_0|\) over nonzero signed subset vectors is one, so it lies off every wall in \eqref{eq:A.5}. The homogeneous graph has 180 template states and \textbf{minimum cycle length 16}. An explicit word is

\begin{equation}\label{eq:A.10}
(-1,-1,1,-1,1,-1,0,0,1,1,-1,1,-1,1,0,0).
\end{equation}

Every homogeneous pulse test \eqref{eq:A.9} fails. The original integer parameter \(g_0\) is a ball, certified by a complete-graph decreasing rank of maximum 11, but \(3g_0=(33,66,18,6,30)\) has the period \eqref{eq:A.10} and has no dangerous period shorter than 16. Here \(b=(154,121,55,37,31,1)\). All inequalities determining the homogeneous graph are strict, so the long-cycle obstruction persists on an open cone of positive relative volume. It is not an equality-face phenomenon.

A smaller example has gaps \(g=(16,34,8,4,15)\) and coefficients \(b=(78,62,28,20,16,1)\). All pulse tests fail, but a period-16 witness exists. Its homogeneous graph again has girth 16.

These examples refute a universal pulse-only criterion and a universal dangerous-period bound \(2n\), even on positive open chambers. They do not rule out a different short formula, and they do not constitute an impossibility theorem for explicit densities.

\subsection{Zero symbols cannot be removed}\label{A-pulses-slices-sub-10}

Take order five and \(g=(1000,10,100,20)\). It is generic: the largest weight exceeds the sum of the others, the next largest does likewise, and \(20>10\). Thus no nonzero signed subset sum vanishes.

For any purely binary word \(D_i\in\{-1,1\}\), the sign of \(\sum_jg_jD_{i+j}\) equals \(D_{i+1}\) because \(g_1>g_2+g_3+g_4\). The sign criterion would force \(D_i=D_{i+1}\) everywhere. Such a word is constant and fails the two-sign window condition.

Nevertheless the four-period word \((-1,0,1,0)\) is a genuine dangerous word for these integer gaps. The extreme-center requirement is \(g_4>g_2\), which holds. Its first-digit extreme bound is strict because \(g_4-g_2=10>1\); the zero-center digits are also strictly below \(b_1\). Therefore a reduction to binary periodic words would miss a real nonball parameter even on a full-dimensional generic chamber.

\subsection{An exact one-coordinate slice formula}\label{A-pulses-slices-sub-11}

Fix positive tail weights \(h=(g_2,\ldots,g_m)\) and vary \(x=g_1>0\). Every edge condition of the unmarked homogeneous graph is either independent of \(x\) or compares \(x\) to a signed subset sum of \(h\). Hence its only positive transition values belong to

\[
T(h)=\left\{\sum_{j=2}^m\varepsilon_jg_j>0:
\varepsilon_j\in\{-1,0,1\}\right\}.
\]

Let the distinct values be \(0=t_0<t_1<\cdots<t_K<t_{K+1}=\infty\). Then \(K\le(3^{m-1}-1)/2\), and every finite endpoint is at most \(\sum_{j=2}^m g_j\). Let \(B_l(h)\in\{0,1\}\) indicate whether the generic graph is acyclic on \((t_l,t_{l+1})\). For independent exponential \(g_1\), the exact conditional probability that this homogeneous graph is acyclic is

\[
{\sum_{l=0}^{K} B_l(h)
       \bigl(e^{-t_l}-e^{-t_{l+1}}\bigr).}
\]

For almost every positive tail, the exceptional signed-sum walls are absent, so this is the conditional homogeneous ball-direction probability. Integrating against the independent exponential law of the tail therefore gives an exact all-order density formula of one lower integration dimension. This is an effective finite slice formula; it is not a closed expression for the sequence \(\delta_n\), and it does not establish a single-threshold description. The seven-letter examples below show that a first-coordinate slice need not be monotone.

For \(x>\sum h_j\) all finite comparisons have stabilized. Adjacent opposite nonzero centers are then forbidden, adjacent equal nonzero centers are automatically allowed, and a nonzero center followed by zero is governed solely by the tail sum. This describes the exact terminal slice; it does not claim a reduction to a smaller-order Rauzy family.

\subsection{Positive generic reentrant slices}\label{A-pulses-slices-sub-12}

The same fixed tail \[
h=(2098,3299,3293,3004,1498)
\] has the three positive generic directions \[
(1804,h),\qquad(2400,h),\qquad(2993,h).
\] Their signed-sum clearances are 1, 2 and 3, respectively. The complete homogeneous graphs are, in order, acyclic, of minimum dangerous period five, and acyclic. Multiplication by three gives original coefficient vectors \[
\begin{aligned}
&(44989,39577,33283,23386,13507,4495,1),\\
&(46777,39577,33283,23386,13507,4495,1),\\
&(48556,39577,33283,23386,13507,4495,1).
\end{aligned}
\] The middle point has the original witness \((-1,-1,0,1,1)\). For each outer point the decreasing-rank certificate has maximum 16. Strict clearance makes these homogeneous conclusions persist on open parameter neighborhoods. Thus the return from safety to danger and back to safety is not confined to signed-sum walls.

\subsection{An infinite seven-letter slice with three ball intervals}\label{A-pulses-slices-sub-13}

Let \(t\ge3\) and \(a\ge0\) be integers, and put

\[
g=(a,7t,11t,11t,10t,5t).
\]

Using the complete order-seven region theorem, the exact ball set is

\[
{a\in[2t-2,2t+2]\cup[4t-1,7t+1]\cup[9t-1,\infty).}
\]

Here the equivalent coefficient vector has

\[
(b_2,\ldots,b_7)=(44t+1,37t+1,26t+1,15t+1,5t+1,1).
\]

Its allowed first coefficients are exactly

\[
b_1\in[46t-1,46t+3]\cup[48t,51t+2]\cup[53t,\infty).
\]

\subsubsection{Proof and exact elimination certificate}\label{A-pulses-slices-sub-14}

Every inequality becomes \(c+ua+vt\ge0\) with \(u\in\{-1,0,1\}\). Consequently Fourier--Motzkin elimination of \(a\) is exact over the integers: each lower and upper bound is integral for integral \(t\). Every pair of bounds gives one inequality in \(t\), whose integer feasible interval is computed by exact floor and ceiling operations. No sampling of \(t\) is used.

The 56 negative regions intersect the three candidate intervals in 168 systems of affine inequalities. Eliminating the slice coordinate from each such system gives no admissible integer \(t\ge3\). Hence all three intervals avoid the entire nonball set.

For the reverse inclusion, the complementary integer intervals are

\[
[0,2t-3],\quad [2t+3,4t-2],\quad [7t+2,9t-2].
\]

They are respectively supplied by original regions 1, 44, and 28. The first reduces to \(2t-a-3\ge0\). Region 44 reduces to

\[
4t-3\ge0,\quad a-2t-3\ge0,\quad4t-a-2\ge0,\quad5t-a-2\ge0,
\]

so its exact interval for \(t\ge3\) is \([2t+3,4t-2]\). Region 28 reduces to

\[
9t-a-2\ge0,\quad3t-2\ge0,\quad a-3t-2\ge0,\quad a-7t-2\ge0,
\]

which is exactly \([7t+2,9t-2]\). Thus the complement is covered, proving the necessary and sufficient formula.

At \(t=3\), the ball intervals for \(b_1\) are \([137,141]\), \([144,155]\), and \([159,\infty)\), with remaining coefficients \((133,112,79,46,16,1)\). The values 151, 157 and 163 give ball, nonball and ball. This proves that the first-coefficient section cannot in general be replaced by one monotone threshold. The positive generic examples above show the same obstruction away from signed-subset-sum walls. These are counterexamples to that specific proposal, not an impossibility theorem for every conceivable short formula.

\section{Minimum-distance cones and binary-partition coordinates}\label{sec-B-minimum-gap}

\subsection{The minimum opposite distance}\label{B-minimum-gap-sub-1}

Let \(m=n-1\), \(g=(g_1,\ldots,g_m)\ge0\), and \(b_i=1+\sum_{j=i}^m g_j\), with \(b_n=1\). For an original dangerous periodic word, every \(n\)-window contains both signs and the necessary first-digit conditions are \begin{equation}\label{eq:B.1}
|\Delta_i|\le b_1,\qquad
\Delta_i=D_{i-1}+D_{i+n}-(b_1+1)D_i+
\sum_{j=1}^m g_jD_{i+j}.
\end{equation} The strict homogeneous condition is \begin{equation}\label{eq:B.2}
D_i\sum_{j=1}^m g_jD_{i+j}>0\quad(D_i\ne0),
\end{equation} with both signs in every \(m\)-window. Empty suffix sums are zero.

\JournalStatement{Lemma}{B.1}{minimum opposite distance} Let \(D\) be a periodic ternary word with both signs in every length-\((m+1)\) window. Let \(d\) be the minimum positive forward distance between opposite nonzero symbols, over all phases and both orientations. Then \(1\le d\le m\). After translation and a possible global sign change, \[
D_0=1,\quad D_d=-1,\quad
D_j=0\ (1\le j<d),\quad D_j\in\{-1,0\}\ (d\le j<2d).
\] For every nonnegative weight vector, \begin{equation}\label{eq:B.3}
\sum_{j=1}^m g_jD_j
\le-g_d+\sum_{j=2d}^m g_j.
\end{equation}

\JournalProof{Proof.} A mixed \((m+1)\)-window contains an opposite pair at distance at most \(m\). Choose a minimum pair with the displayed orientation. If \(0<j<d\), a negative \(D_j\) contradicts minimality through \((0,j)\); a positive \(D_j\) contradicts it through \((j,d)\). Thus \(D_j=0\). A positive symbol at \(d<j<2d\) contradicts minimality through \((d,j)\). These are actual forward separations, including intervals that cross a chosen period origin. Bounding every remaining symbol by one proves \eqref{eq:B.3}. \qed

This argument imposes no period bound, pulse form, or zero-mean assumption.

\Needspace{5.2\baselineskip}
\subsection{Homogeneous safety and an original integer family}\label{B-minimum-gap-sub-2}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{B.2}{} The cone \phantomsection\label{loc:eq:B.4}\[
\mathcal C_m=\left\{g\ge0:
g_d\ge\sum_{j=2d}^m g_j\quad(1\le d\le m)\right\}
\] contains no vector admitting a periodic ternary word with both signs that satisfies \eqref{eq:B.2}, even without a sign-window bound. In particular, its positive generic part consists of homogeneous ball directions.

\JournalProof{Proof.} Choose a minimum opposite pair and normalize it as in Lemma~\ref{thm:B.1}. The zero interval and the sign restriction in that lemma use only minimality, not a sign-window bound. If its distance \(d\) exceeds \(m\), the first \(m\) future symbols are zero, contradicting \eqref{eq:B.2}. If \(d\le m\), estimate \eqref{eq:B.3} applies and its right side is nonpositive, again contradicting \eqref{eq:B.2}. \qed

Only \(d\le\lfloor m/2\rfloor\) yields a nontrivial tail comparison. This gives a period-independent sufficient test.

\JournalStatement{Theorem}{B.3}{} For every \(n\ge2\), the integer conditions \begin{equation}\label{eq:B.5}
g_d\ge2+\sum_{j=2d}^m g_j\quad(1\le d\le m)
\end{equation} imply that the original tile is intrinsically a closed \((n-1)\)-ball. No genericity or preliminary scaling is required.

\JournalProof{Proof.} If an original dangerous word existed, Lemma~\ref{thm:B.1} and \eqref{eq:B.5} would give \(\sum_jg_jD_j\le-2\) at its normalized positive center. Both endpoint symbols are at most one, so \[
\Delta_0\le2-(b_1+1)-2=-b_1-1,
\] contrary to \eqref{eq:B.1}. The published recognition theorem now gives the intrinsic ball conclusion. \qed

The margin two is sufficient; necessity and optimality are not asserted. In particular \eqref{eq:B.5} includes \(g_d\ge2\) for \(d>m/2\). Appendix \hyperref[sec-C-zero-margin]{C} gives a stronger zero-margin result when all gaps are positive integers.

\subsection{Exact density and lattice counts}\label{B-minimum-gap-sub-3}

Define the classical binary-partition weights by \begin{equation}\label{eq:B.6}
H_0=1,\qquad H_j=1+\sum_{i=1}^{\lfloor j/2\rfloor}H_i
\quad(j\ge1).
\end{equation} Thus \(H_1,H_2,\ldots=1,2,2,4,4,6,6,10,10,14,\ldots\).

\JournalStatement{Theorem}{B.4}{} The normalized simplex mass of \(\mathcal C_m\) is \phantomsection\label{loc:eq:B.7}\[
\kappa_m=\prod_{j=1}^mH_j^{-1}.
\] The original integer family \eqref{eq:B.5} has the same density contribution, and its exact height generating function is \begin{equation}\label{eq:B.8}
F_m^{(2)}(z)=
\sum_{g\text{ satisfying \eqref{eq:B.5}}}z^{b_1-1}
=\frac{z^{\,2\sum_{j=1}^mH_j}}
{\prod_{j=1}^m(1-z^{H_j})}.
\end{equation} Its count under \(b_1\le N\) is \([z^{N-1}]F_m^{(2)}(z)/(1-z)\). Consequently \phantomsection\label{loc:eq:B.9}\[
\delta_{m+1}\ge\kappa_m,\qquad
\delta_{m+1}\ge\max\{1/m!,\kappa_m\},
\] where the second inequality also uses the published nonincreasing-gap safe cone.

\JournalProof{Proof.} Let \(A\) be the strictly upper triangular matrix with \(A_{ij}=\mathbf1_{\{j\ge2i\}}\). The map \[
x=(I-A)g,\qquad g=(I-A)^{-1}x
\] has determinant one and a nonnegative integer inverse; it identifies \(\mathcal C_m\) with the nonnegative orthant. If \(h_j\) is the sum of column \(j\) of \((I-A)^{-1}\), the identity \((I-A)^{-1}=I+(I-A)^{-1}A\) gives \[
h_j=1+\sum_{i\le j/2}h_i=H_j.
\] Hence \(\sum_jg_j=\sum_jH_jx_j\), and \[
\int_{\mathcal C_m}e^{-\sum_jg_j}\,dg
=\int_{x\ge0}e^{-\sum_jH_jx_j}\,dx
=\prod_jH_j^{-1}.
\] This integral equals normalized simplex mass. For \eqref{eq:B.5}, instead use \(x=(I-A)g-2\mathbf1\), a bijection with \(\mathbb Z_{\ge0}^m\), for which \[
\sum_jg_j=\sum_jH_jx_j+2\sum_jH_j.
\] Summing independent geometric series gives \eqref{eq:B.8} and its cumulative coefficient formula. Equivalently, the leading count is \(N^m/(m!\prod_jH_j)\), whereas all gap parameters have leading count \(N^m/m!\). This proves the density assertion. \qed

The sequence in \eqref{eq:B.6} is the classical binary-partition sequence (OEIS A018819). Its generating function is \begin{equation}\label{eq:B.10}
\sum_{j\ge0}H_jz^j=\prod_{r\ge0}(1-z^{2^r})^{-1}.
\end{equation} Indeed \(H_{2k}=H_{2k+1}\) and \(H_{2k}-H_{2k-2}=H_k\), so its series satisfies \(F(z)=F(z^2)/(1-z)\); iteration proves \eqref{eq:B.10}. The new application is the sufficient Rauzy cone and its exact counting interpretation. Formula \eqref{eq:B.8} counts this subfamily, not the full ball locus.

\section{The positive zero-margin lemma and its single-defect extension}\label{sec-C-zero-margin}

\subsection{A first-digit exclusion at zero margin}\label{C-zero-margin-sub-1}

Let \(n\ge2\), \(m=n-1\), and \(g_j\ge1\). Put \(b_i=1+\sum_{j=i}^mg_j\), \(b_n=1\), \(a=b_1\), and \(T_d=\sum_{j=2d}^mg_j\). Define \begin{equation}\label{eq:Z.1}
\mathcal C_m^+=
\{g\in\mathbb Z_{>0}^m:g_d\ge T_d\ (1\le d\le m)\}.
\end{equation} Only \(d\le\lfloor m/2\rfloor\) imposes a nonempty-tail comparison.

\JournalStatement{Theorem}{Z.1}{positive zero-margin exclusion} For \(g\in\mathcal C_m^+\), no periodic ternary word has both mixed \(n\)-windows and the bounds \begin{equation}\label{eq:Z.2}
|\Delta_i|\le a,\qquad
\Delta_i=D_{i-1}+D_{i+n}-(a+1)D_i+\sum_{j=1}^mg_jD_{i+j}
\quad\text{for every }i.
\end{equation} Thus no original dangerous word exists, and the published recognition theorem makes the original tile an intrinsic closed \(m\)-ball.

\JournalProof{Proof.} At a nonzero center \(D_i=\sigma\), \eqref{eq:Z.2} requires \begin{equation}\label{eq:Z.3}
\sigma(D_{i-1}+D_{i+n}+S_i)\ge1,\qquad
S_i=\sum_{j=1}^mg_jD_{i+j}.
\end{equation} Indeed, \(\sigma\Delta_i\ge-a\). Choose a minimum positive opposite-sign distance \(d\), translate and reverse signs to get \(D_0=1,D_d=-1\). Minimality gives \phantomsection\label{loc:eq:Z.4}\[
D_j=0\ (1\le j<d),\qquad D_j\in\{-1,0\}\ (d\le j<2d).
\] The interval \(1,\ldots,2d-1\) has no positive symbol, so \(2d\le n\). In particular \(d\le m\), and \begin{equation}\label{eq:Z.5}
S_0\le-g_d+T_d\le0.
\end{equation} The same normalized estimate holds at every minimum opposite pair.

We first prove that every such pair begins immediately after a symbol of its own sign. If \(D_{-1}\le0\), \eqref{eq:Z.3} and \eqref{eq:Z.5} force \begin{equation}\label{eq:Z.6}
D_{-1}=0,\qquad D_n=1,\qquad S_0=0.
\end{equation} If \(2d=n\), then \(S_0\le-g_d<0\), impossible. Thus \(2d\le m\), and equality in \eqref{eq:Z.5}, with all gaps positive, forces \phantomsection\label{loc:eq:Z.7}\[
g_d=T_d,\quad D_j=0\ (d<j<2d),\quad
D_j=1\ (2d\le j\le m).
\] The pair \((d,2d)\) is another minimum pair. If \(d=1\), its normalized predecessor is \(-1\), weighted sum at most zero, and far endpoint at most one, violating \eqref{eq:Z.3}. If \(d>1\), its predecessor is zero; \eqref{eq:Z.3} forces \(D_{n+d}=-1,S_d=0\). Equality in its minimum-gap estimate gives \begin{equation}\label{eq:Z.8}
D_{d+j}=0\ (d<j<2d),\qquad
D_{d+j}=-1\ (2d\le j\le m).
\end{equation} The index \(j=n-d\) satisfies \(d<j\le m\), so \eqref{eq:Z.8} says \(D_n\in\{0,-1\}\), contrary to \eqref{eq:Z.6}. The claim follows.

Now \(D_{-1}=1\). The predecessor of the negative \(D_d\) is zero if \(d>1\), or one if \(d=1\); it is not negative. By the claim, \(d\) cannot begin a minimum opposite pair, so \(D_{2d}\ne1\). If \(2d=n\), then \(S_0\le-g_d\le-1\), and \eqref{eq:Z.3} would force \(D_n=1\), a contradiction. Hence \(2d\le m\), and \begin{equation}\label{eq:Z.9}
S_0\le-g_d+T_d-g_{2d}\le-1.
\end{equation} Condition \eqref{eq:Z.3} and the endpoint bounds force \(D_{-1}=D_n=1,S_0=-1\), with equality throughout \eqref{eq:Z.9}. Therefore \phantomsection\label{loc:eq:Z.10}\[
g_d=T_d,\quad g_{2d}=1,\quad D_{2d}=0,\quad
D_j=0\ (d<j<2d),\quad D_j=1\ (2d<j\le m).
\] The future of the negative center \(d\) is zero through \(2d\), then positive through \(n\). No position \(n+1,\ldots,n+d-1\) can be negative, being too near \(D_n=1\). Thus all its weighted future symbols are nonnegative, and offset \(d+1\) is positive, giving \(S_d\ge g_{d+1}\ge1\). Also \(D_{d-1}\ge0,D_{n+d}\ge-1\), so \(D_{d-1}+D_{n+d}+S_d\ge0\), contrary to \eqref{eq:Z.3} at the negative center. \qed

The proof even applies to real weights \(g_j\ge1\) satisfying the tail inequalities. For the original integer model, positivity is equivalent to \(g_j\ge1\). The conclusion excludes first-digit-feasible words; no later equality digit was replaced by a homogeneous strict inequality.

\JournalStatement{Corollary}{Z.2}{} For positive integers \(b_1>\cdots>b_n=1\), the conditions \phantomsection\label{loc:eq:Z.11}\[
b_d+1\ge b_{d+1}+b_{2d}
\quad(1\le d\le\lfloor(n-1)/2\rfloor)
\] imply intrinsic ballity.

\JournalProof{Proof.} Here \(g_d=b_d-b_{d+1}\ge1\) and \(T_d=b_{2d}-1\); the remaining comparisons have empty tails. Apply Theorem~\ref{thm:Z.1}. \qed

This strictly enlarges the uniform margin-one and margin-two families: \(g=(3,1,1,1)\) has zero margins in rows 1 and 2 and satisfies \eqref{eq:Z.1}. Positivity is essential: \(g=(1,0,0)\) satisfies the nonnegative tail inequalities but admits the original legal word \((1,0,-1,0)\).

\subsection{The reduced integer shift}\label{C-zero-margin-sub-2}

Use the binary-partition weights \(H_j\) of Appendix \hyperref[sec-B-minimum-gap]{B}, and set \(h=\lfloor m/2\rfloor\). Then \begin{equation}\label{eq:Z.12}
Q_m^C=\sum_{j=h+1}^mH_j=H_{2m}-H_m.
\end{equation}

\JournalStatement{Theorem}{Z.3}{} The exact generating function for \(\mathcal C_m^+\), with height \(b_1-1\), is \begin{equation}\label{eq:Z.13}
F_m^C(z)=\frac{z^{Q_m^C}}{\prod_{j=1}^m(1-z^{H_j})}.
\end{equation} Its cumulative count is \([z^{N-1}]F_m^C(z)/(1-z)\); its minimum \(b_1\) is \(1+H_{2m}-H_m\); and its full-parameter density contribution is \(\kappa_m=\prod_jH_j^{-1}\).

\JournalProof{Proof.} Let \(A_{ij}=\mathbf1_{\{j\ge2i\}}\) and \(x=(I-A)g\). The inverse \(V=(I-A)^{-1}=I+A+\cdots+A^{m-1}\) is nonnegative integral and unimodular. For \(j>h\), \(x_j=g_j\). Thus positivity implies \(x_j\ge1\) there. Conversely, the conditions \phantomsection\label{loc:eq:Z.14}\[
x_i\ge0\ (i\le h),\qquad x_i\ge1\ (i>h)
\] give positive last-half gaps. For \(i\le h\), \(g_i=x_i+\sum_{j=2i}^mg_j\) includes \(g_m\ge1\), hence is positive too. This is the exact independent-slack parametrization. The column sums of \(V\) are \(H_j\), so \(\sum_i g_i=\sum_jH_jx_j\). Summing the shifted geometric series proves \eqref{eq:Z.13}. The recurrence gives \(\sum_{j=1}^mH_j=H_{2m}-1\) and \(\sum_{j=1}^hH_j=H_m-1\), proving \eqref{eq:Z.12}. The shifted weighted-simplex count is \(N^m/(m!\prod_jH_j)+O(N^{m-1})\). All nonnegative gaps have \(\binom{N+m-1}{m}=N^m/m!+O(N^{m-1})\), proving the ratio. \qed

The uniform margins two, one, and zero with positivity have respective numerator shifts \phantomsection\label{loc:eq:Z.15}\[
2(H_{2m}-1),\qquad H_{2m}-1,\qquad H_{2m}-H_m.
\] They share a denominator and density but have different exact counts. These are sufficient subfamilies, not the full ball locus.

\subsection{Relaxing the first row: exact alternation}\label{C-zero-margin-sub-3}

For \(m\ge2\), define \begin{equation}\label{eq:Z.16}
\mathcal D_m=\left\{g\in\mathbb Z_{>0}^m:
g_1\ge\sum_{j=3}^mg_j,\quad
g_d\ge\sum_{j=2d}^mg_j\ (2\le d\le m)\right\}.
\end{equation} Write \(B=\sum_{j=2}^mg_j\), \(E=\sum_{j\text{ even}}g_j\), \(O=\sum_{j\ge3,\ j\text{ odd}}g_j\), and \(\varepsilon=B-g_1\). The first row is \(\varepsilon\le g_2\).

\JournalStatement{Theorem}{Z.4}{} Every original dangerous word on \(\mathcal D_m\) is alternating, up to translation, global sign, and repetition. It exists exactly when \begin{equation}\label{eq:Z.17}
E\ge g_1+O+1+2\mathbf1_{n\text{ odd}},
\end{equation} and intrinsic ballity is exactly \begin{equation}\label{eq:Z.18}
E\le g_1+O+2\mathbf1_{n\text{ odd}}.
\end{equation}

\JournalProof{Proof.} If the minimum opposite distance is \(d\ge2\), the proof of Theorem~\ref{thm:Z.1} applies: it uses positivity and only the row \(g_d\ge T_d\), which is unchanged. Thus \(d=1\). Normalize an adjacent opposite pair by \(D_0=1,D_1=-1\), and put \(\mathcal L=\sum_{j=2}^mg_j(1-D_j)\ge0\). The weighted sum at zero is \(\varepsilon-\mathcal L\), so \begin{equation}\label{eq:Z.19}
\mathcal L\le\varepsilon+D_{-1}+D_n-1\le g_2+1.
\end{equation} If \(D_2=-1\), it contributes \(2g_2\), forcing \(g_2=1,\varepsilon=1,D_{-1}=D_n=1\) and \(D_j=1\) for \(3\le j\le m\). The weighted future sum at center 1 is then \(-g_1+B=\varepsilon=1\), and its endpoint sum is nonnegative, contradicting \eqref{eq:Z.3}. If \(D_2=0\), then \(\mathcal L\ge g_2\), and the first bound in \eqref{eq:Z.19} gives \(D_{-1}+D_n\ge1\), hence \(D_n\ge0\). A negative \(D_j\) with \(3\le j\le m\) would make \(\mathcal L\ge g_2+2g_j\ge g_2+2\), impossible. Thus all future symbols \(D_2,\ldots,D_n\) at center 1 are nonnegative; the endpoint sum is nonnegative too, again contradicting \eqref{eq:Z.3}. Therefore \(D_2=1\), and iteration at every adjacent opposite pair, followed by periodicity, forces alternation.

For \(D_i=(-1)^i\), put \(\tau=-1+(-1)^n\). At a positive center \[
\Delta_0=\tau-(a+1)-g_1+E-O=\tau-2-2(g_1+O),
\] so its digit magnitude is \(M=2(g_1+O)+2+2\mathbf1_{n\text{ odd}}\). The bound \(M\le a=1+g_1+E+O\) is precisely \eqref{eq:Z.17}. At \(M=a\), the next digit in the same stream is zero, below \(b_2\); hence the full strict test passes. Mixed windows hold automatically. Integer complementation gives \eqref{eq:Z.18}, and the published bridge applies. The zero-gap quartic exceptions are absent. \qed

For \(m=1\), positive gaps are covered by Theorem~\ref{thm:Z.1}. For \(m\ge3\), the sufficient conditions \begin{equation}\label{eq:Z.20}
g_1\ge\max\{g_2,g_3\}+\sum_{j=4}^mg_j,\qquad
g_d\ge\sum_{j=2d}^mg_j\ (d\ge2),\qquad g_j\ge1
\end{equation} give \eqref{eq:Z.16} and \(\varepsilon\le g_3\le2O\), hence a safe cone larger than \(\mathcal C_m^+\). Within \(\mathcal D_m\), the exact condition is \(\varepsilon\le2O+2\mathbf1_{n\text{ odd}}\). This does not mean substituting \(2O+2\mathbf1_{n\text{ odd}}\) for \(g_3\) inside the maximum in \eqref{eq:Z.20}. No exact count of that additional sufficient cone is asserted.

\subsection{Triangular coordinates for the relaxed domain}\label{C-zero-margin-sub-4}

Define \phantomsection\label{loc:eq:Z.21}\[
x_1=g_1-\sum_{j=3}^mg_j,\qquad
x_d=g_d-\sum_{j=2d}^mg_j\quad(2\le d\le m).
\] The map is unimodular with nonnegative integral inverse. For \(m\ge3\), positivity is exactly \(x_1\ge0\), \(x_d\ge0\) for \(2\le d\le\lfloor m/2\rfloor\), and \(x_d\ge1\) for \(d>\lfloor m/2\rfloor\). Earlier rows contain a positive tail, including \(g_3\) in row one. Thus write \(x=u+v\), \(u\ge0\), where \(v_1=0\) and \(v_d=\mathbf1_{\{d>\lfloor m/2\rfloor\}}\) for \(d\ge2\). For \(m=2\), use \(v=(1,1)\), and for \(m=1\), \(v=(1)\).

Define infinite sequences \[
W_1=W_2=1,\qquad
W_j=2+\sum_{i=2}^{\lfloor j/2\rfloor}W_i\quad(j\ge3),
\] \phantomsection\label{loc:eq:Z.22}\[
c_1=-1,\quad c_2=1,\qquad
c_j=(-1)^j-1+\sum_{i=2}^{\lfloor j/2\rfloor}c_i\quad(j\ge3).
\] Triangular substitution gives \phantomsection\label{loc:eq:Z.23}\[
\sum_jg_j=\sum_jW_jx_j,\qquad
E-g_1-O=\sum_jc_jx_j.
\] Initially \[
(W_j)=(1,1,2,3,3,5,5,8,8,11,\ldots),\qquad
(c_j)=(-1,1,-2,1,-1,-1,-3,0,-2,-1,\ldots).
\] Only \(c_2=c_4=1\) are positive; \(c_8=0\), and all other \(c_j\) are negative. Check through \(j=8\). For \(j\ge9\), \(c_2+c_3+c_4=0\) and all later summands in the recurrence are nonpositive by induction. Odd \(j\) adds \(-2\); even \(j\ge10\) includes \(c_5=-1\), proving the assertion.

For \(m\ge3\), put \phantomsection\label{loc:eq:Z.24}\[
Q_m^D=W_{2m}-W_m,\qquad K_m^D=2+c_m-c_{2m}.
\] Then height is \(Q_m^D+\sum_jW_ju_j\), and \eqref{eq:Z.18} is \(\sum_jc_ju_j\le K_m^D\). Indeed, \(\sum_{j=1}^mW_j=W_{2m}-1\), \(\sum_{j=1}^{\lfloor m/2\rfloor}W_j=W_m-1\), and \[
\sum_{j>\lfloor m/2\rfloor}c_j
=c_{2m}-c_m+(-1)^m-1.
\] Since \(2\mathbf1_{n\text{ odd}}=1+(-1)^m\), the parity terms cancel. For \(m\ge4\), \(K_m^D\ge0\): \(K_4^D=3\), and for \(m\ge5\), \(K_m^D=2-\sum_{i=2}^{m-1}c_i\ge2\).

\subsection{Three-product exact counts and density}\label{C-zero-margin-sub-5}

For \(m\ge4\), let \(J=\{1,\ldots,m\}\setminus\{2,4\}\) and \(r_j=-c_j\ge0\) on \(J\). Safety in the independent slacks is \(u_2+u_4\le K_m^D+\sum_{j\in J}r_ju_j\). The two left coordinates have weights 1 and 3. For every integer \(L\ge0\), \begin{equation}\label{eq:Z.25}
\sum_{\substack{a,b\ge0\\a+b>L}}z^{a+3b}
=\frac{z^{L+1}}{(1-z)(1-z^2)}
-\frac{z^{3L+5}}{(1-z^2)(1-z^3)}.
\end{equation} Sum first over \(a\ge\max\{0,L+1-b\}\), split at \(b=L\), and combine the two series to obtain this exact formal identity.

\JournalStatement{Theorem}{Z.5}{three-product formula} The original ball parameters in \(\mathcal D_m\) have generating function \begin{equation}\label{eq:Z.26}
\begin{aligned}
F_m^D(z)=z^{Q_m^D}\bigg[
&\prod_{j=1}^m(1-z^{W_j})^{-1}\\
&-\frac{z^{K_m^D+1}}{(1-z)(1-z^2)}
 \prod_{j\in J}(1-z^{W_j+r_j})^{-1}\\
&+\frac{z^{3K_m^D+5}}{(1-z^2)(1-z^3)}
 \prod_{j\in J}(1-z^{W_j+3r_j})^{-1}
\bigg].
\end{aligned}
\end{equation} Its cumulative count is \([z^{N-1}]F_m^D(z)/(1-z)\). For the remaining dimensions, \begin{equation}\label{eq:Z.27}
\begin{aligned}
F_1^D(z)&=\frac z{1-z},\\
F_2^D(z)&=\frac{z^2}{(1-z)^2}
-\frac{z^5}{(1-z)(1-z^2)},\\
F_3^D(z)&=\frac{z^3}{(1-z)^2(1-z^2)}
-\frac{z^5}{(1-z)(1-z^2)(1-z^4)}.
\end{aligned}
\end{equation} The safe density contribution for \(m\ge4\) is \begin{equation}\label{eq:Z.28}
\rho_m=\prod_{j=1}^mW_j^{-1}
-\frac12\prod_{j\in J}(W_j+r_j)^{-1}
+\frac16\prod_{j\in J}(W_j+3r_j)^{-1}.
\end{equation}

\JournalProof{Proof.} Substitute \(L=K_m^D+\sum_{j\in J}r_ju_j\) in \eqref{eq:Z.25}, sum the remaining independent slacks, and subtract the excluded set. This gives \eqref{eq:Z.26}. In the small cases, sum the single positive phase coordinate \(u_2\) against the negative coordinates, giving \eqref{eq:Z.27}. Each term in \eqref{eq:Z.26} has \(m\) denominator factors. Its cumulative leading coefficient is \(1/m!\) times the reciprocal product of their weights; fixed numerator shifts do not change it. Weighted-simplex counting has error \(O(N^{m-1})\). Dividing by the full-gap leading coefficient \(1/m!\) proves \eqref{eq:Z.28}. Alternatively, independent exponential coordinates \(x_2,x_4\), of rates 1 and 3, have sum with survival function \((3e^{-t}-e^{-3t})/2\). Integrating against the other coordinates gives the same three products. \qed

The initial contributions are \[
\rho_1=1,\quad\rho_2=\tfrac12,\quad\rho_3=\tfrac38,\quad
\rho_4=\tfrac7{64},\quad\rho_5=\tfrac{47}{1152}.
\] The whole-domain mass is \(\nu_m^D=\prod_jW_j^{-1}\); its conditional safe proportion is \(\rho_m/\nu_m^D\). The full ball density satisfies \(\delta_{m+1}\ge\rho_m\). These statements do not classify parameters outside \(\mathcal D_m\).

\section{Priority counts, overlaps and quantitative improvements}\label{sec-D-priority-counts}

\subsection{Exact deletion counts}\label{D-priority-counts-sub-1}

Recall the additive-pair condition AP from \eqref{eq:P.3}. Let \(A_m\) be the number of permutations of \(\{1,\ldots,m\}\) satisfying AP, with \(A_0=1\).

\JournalStatement{Proposition}{G.1}{} For a truncated-additively closed subset \(U\subseteq\{1,\ldots,m\}\), set \phantomsection\label{loc:eq:G.1}\[
I(U)=\{j\in U:\text{there are no }x,y\in U\text{ with }x+y=j\}.
\] Then \begin{equation}\label{eq:G.2}
C(\varnothing)=1,\qquad
C(U)=\sum_{j\in I(U)}C(U\setminus\{j\}),\qquad
A_m=C(\{1,\ldots,m\}).
\end{equation}

\JournalProof{Proof.} Lemma~\ref{thm:P.1} identifies AP permutations with orders that delete an indecomposable element at each step. Every such deletion preserves truncated additive closure. The choice of first deleted element therefore partitions all permissible orders into the disjoint classes counted on the right of \eqref{eq:G.2}. The empty set has one deletion order. \qed

This is an exact finite recurrence in every order; it is not a short closed product formula. Its values for \(1\le m\le13\) are \phantomsection\label{loc:eq:G.3}\[
1,\ 1,\ 2,\ 3,\ 9,\ 20,\ 77,\ 204,\ 907,\ 3244,\
17460,\ 65793,\ 401816.
\]

\subsection{A counted ballot subclass}\label{D-priority-counts-sub-2}

Fix \(q\ge2\), and write \(m=qr+s\), where \(0\le s<q\). Shuffle the increasing list of nonmultiples of \(q\) with the increasing list \(q,2q,\ldots,rq\), subject to the requirement that every nonmultiple less than \(qk\) precede \(qk\).

\JournalStatement{Proposition}{G.2}{} Every priority in this subclass satisfies AP. Its cardinality is \begin{equation}\label{eq:G.4}
\mathfrak b_{m,q}
=\frac{s+1}{(q-1)r+s+1}\binom mr.
\end{equation}

\JournalProof{Proof.} If \(j=a+b\) is a nonmultiple of \(q\), at least one summand is a smaller nonmultiple, and so precedes \(j\). If \(j\) is a multiple, either a smaller nonmultiple summand precedes it by the imposed constraint, or both summands are smaller multiples and precede it in their increasing list. Thus AP holds.

Let \(t_i\) be the number of nonmultiples before the \(i\)-th multiple. The permitted shuffles correspond exactly to weakly increasing integers \(t_1,\ldots,t_r\) such that \begin{equation}\label{eq:G.5}
(q-1)i\le t_i\le(q-1)r+s\qquad(1\le i\le r).
\end{equation} Encode nonmultiples by steps \(+1\), and multiples by steps \(-(q-1)\). Condition \eqref{eq:G.5} is equivalent to nonnegativity of every path prefix; the path has length \(m\) and endpoint \(s\). Prefixing a \(+1\) step gives a strictly positive path of length \(m+1\) and total increment \(s+1\). The classical cycle lemma for integer steps at most one counts these as \((s+1)\binom{m+1}{r}/(m+1)\), which equals \eqref{eq:G.4}. \qed

The corresponding safe cones have exact total mass \(\mathfrak b_{m,q}2^{-\binom m2}\). Their integer generating function with clearance two is obtained by replacing \(A_m\) by \(\mathfrak b_{m,q}\) in \eqref{eq:P.11}. Formula \eqref{eq:G.4} counts this fixed-\(q\) subclass, rather than all AP priorities.

\subsection{Exact overlap with the minimum-gap cone}\label{D-priority-counts-sub-3}

Let \phantomsection\label{loc:eq:G.6}\[
\mathcal C_m=\left\{g\ge0:
g_d\ge\sum_{j=2d}^{m}g_j\quad(1\le d\le m)\right\}.
\] Its mass is \(\kappa_m=\prod_{j=1}^mH_j^{-1}\), with the weights of Appendix \hyperref[sec-B-minimum-gap]{B}. Let \(B_m\) count the priorities satisfying \begin{equation}\label{eq:G.7}
r(d)<r(j)\qquad(j\ge2d).
\end{equation} Every such priority satisfies AP: for \(j=a+b\), the smaller summand \(d\) satisfies \(d\le j/2\).

\JournalStatement{Theorem}{G.3}{} The union of \(\mathcal C_m\) and all safe strict superincreasing cones has exact mass \begin{equation}\label{eq:G.8}
\kappa_m+(A_m-B_m)2^{-\binom m2}.
\end{equation} This is a lower bound for the full intrinsic-ball density \(\delta_{m+1}\), and it is strictly greater than \(\kappa_m\) for every \(m\ge5\).

\JournalProof{Proof.} Fix a strict superincreasing cone \(\mathcal S_\pi\). If \eqref{eq:G.7} holds, then \(g_d\) dominates the sum of all weights below it in priority, including every \(g_j\) with \(j\ge2d\). Hence \(\mathcal S_\pi\subseteq\mathcal C_m\). If \eqref{eq:G.7} fails, some \(j\ge2d\) precedes \(d\), so \(g_j>g_d\) throughout \(\mathcal S_\pi\); the corresponding inequality of \(\mathcal C_m\) fails throughout the cone. Thus exactly \(B_m\) safe cones are contained in \(\mathcal C_m\), and the other \(A_m-B_m\) are disjoint from it. The strict cones are pairwise disjoint, each with mass \(2^{-\binom m2}\). This proves \eqref{eq:G.8}.

For every \(m\ge5\), the priority \((1,3,5,2,4,6,7,\ldots,m)\) satisfies AP but violates \eqref{eq:G.7}, because 5 precedes 2. Therefore \(A_m>B_m\).

Positive integer points of \(\mathcal C_m\) are safe by Theorem~\ref{thm:Z.1}. The safe superincreasing integer families with any fixed permitted clearance have the same limiting cone masses. Removing zero-coordinate faces or fixed-width boundary layers does not alter these masses. The published arithmetic/topological recognition theorem consequently transfers the union mass to a lower bound for \(\delta_{m+1}\). No exhaustion of the full ball locus is asserted. \qed

\JournalStatement{Proposition}{G.4}{} For a remaining set \(U\subseteq\{1,\ldots,m\}\), define \phantomsection\label{loc:eq:G.9}\[
L(\varnothing)=1,\qquad
L(U)=
\sum_{\substack{j\in U\\
U\cap\{1,\ldots,\lfloor j/2\rfloor\}=\varnothing}}
L(U\setminus\{j\}).
\] Then \(B_m=L(\{1,\ldots,m\})\).

\JournalProof{Proof.} Condition \eqref{eq:G.7} requires every integer at most \(\lfloor j/2\rfloor\) to precede \(j\). Thus \(j\) may be deleted exactly when none of those predecessors remains in \(U\). Partition by the first deletion, as in Proposition~\ref{thm:G.1}. \qed

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}rrrrr@{}}
\toprule\noalign{}
\(m\) & \(A_m\) & \(B_m\) & \(\kappa_m\) & Union mass in \eqref{eq:G.8} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 & 1 & 1 & \(1/2\) & \(1/2\) \\
3 & 2 & 2 & \(1/4\) & \(1/4\) \\
4 & 3 & 3 & \(1/16\) & \(1/16\) \\
5 & 9 & 8 & \(1/64\) & \(17/1024\) \\
6 & 20 & 18 & \(1/384\) & \(131/49152\) \\
7 & 77 & 64 & \(1/2304\) & \(8309/18874368\) \\
8 & 204 & 168 & \(1/23040\) & \(131477/3019898880\) \\
\end{longtable}
\endgroup

In particular, \(\delta_6\ge17/1024>1/64\). These lower bounds do not replace the known exact low-order densities.

\subsection{Arithmetic evaluation and scope}\label{D-priority-counts-sub-4}

The priority criterion requires \phantomsection\label{loc:eq:G.10}\[
\sum_{j=2}^m\lfloor j/2\rfloor=\lfloor m^2/4\rfloor
\] possible additive-pair tests; early rejection uses fewer. Sorting the weights requires \(O(m\log m)\) comparisons, computing the superincreasing slacks requires \(O(m)\) arithmetic operations, and checking AP requires \(O(m^2)\) comparisons. Exact bit complexity also depends on the bit lengths of the integer weights. The recurrences for \(A_m\) and \(B_m\) are finite; no polynomial bound in \(m\) is asserted for their evaluation.

The hypotheses of Theorem~\ref{thm:P.7} are positivity, strict superincrease and clearance at least three. When AP fails, the pulse of Lemma~\ref{thm:P.2} gives the original lexicographic obstruction. For example, \(g=(48,6,24,3,12)\) has safe priority \((1,3,5,2,4)\) and all slacks at least three. The point \(g=(3,6)\) has the admissible alternating obstruction, including the required reset after first-digit equality. The point \(g=(2,4)\) has clearance only two and is outside the two-sided classification of Theorem~\ref{thm:P.7}.

\subsection{Exact overlap with the relaxed tail domain}\label{D-priority-counts-sub-5}

Let \(\mathcal D_m^{\mathrm{safe}}\) be the homogeneous safe part of the first-row-relaxed tail domain in Appendix \hyperref[sec-C-zero-margin]{C}. Write its full-space mass as \(\rho_m\).

\JournalStatement{Theorem}{G.5}{} The union of \(\mathcal D_m^{\mathrm{safe}}\) and all safe strict superincreasing cones has exact mass \begin{equation}\label{eq:G.11}
\rho_m+(A_m-B_m)2^{-\binom m2}.
\end{equation} It is a lower bound for \(\delta_{m+1}\).

\JournalProof{Proof.} Every AP priority begins with 1. Indeed, if its first entry were \(j>1\), the decomposition \(j=1+(j-1)\) would violate AP. Consequently every safe superincreasing cone has \(g_1>\sum_{j\ge2}g_j\). Both the first inequality of the relaxed domain and its homogeneous safe phase inequality are then automatic.

For \(d\ge2\), if \(d\) precedes every \(j\ge2d\), superincreasing dominance implies \(g_d>\sum_{j\ge2d}g_j\) everywhere in the cone. If some \(j\ge2d\) precedes \(d\), then \(g_j>g_d\), and this domain inequality fails everywhere. Thus exactly the \(B_m\) cones satisfying \eqref{eq:G.7} lie entirely in \(\mathcal D_m^{\mathrm{safe}}\); the other \(A_m-B_m\) are disjoint from it. The pairwise disjoint cones have mass \(2^{-\binom m2}\), proving \eqref{eq:G.11}.

The exact original phase law in Theorem~\ref{thm:Z.4} and the fixed-clearance integer superincreasing families have these same asymptotic masses. The published recognition theorem therefore gives the claimed full-density lower bound. \qed

At \(m=5\), \eqref{eq:G.11} equals \(385/9216\); at \(m=6\), it equals \(6397/737280\). For every \(m\ge5\), the priority \((1,3,5,2,4,6,7,\ldots,m)\) again gives \(A_m>B_m\), so the union strictly improves \(\rho_m\). These are exact union masses and lower bounds, without a claim that the union contains every safe parameter.

\subsection{Conditional safety in the relaxed domain}\label{D-priority-counts-sub-6}

Use the sequences \(W_j,c_j\) from Appendix~\ref{sec-C-zero-margin}, equivalently defined by \begin{equation}\label{eq:G.12}
\begin{aligned}
&W_1=W_2=1,\qquad
W_j=1+\sum_{i=1}^{\lfloor j/2\rfloor}W_i\quad(j\ge3),\\
&c_1=-1,\quad c_2=1,\qquad
c_j=(-1)^j+\sum_{i=1}^{\lfloor j/2\rfloor}c_i\quad(j\ge3).
\end{aligned}
\end{equation} Set \phantomsection\label{loc:eq:G.13}\[
\nu_m^D=\prod_{j=1}^mW_j^{-1},
\qquad
p_m^{\mathcal D}=\frac{\rho_m}{\nu_m^D},
\qquad
\Lambda_{t,m}=
\prod_{\substack{1\le j\le m\\j\notin\{2,4\}}}
\frac{W_j}{W_j-tc_j}.
\] For \(m\ge4\), the exact phase-volume formula gives \begin{equation}\label{eq:G.14}
p_m^{\mathcal D}
=1-\frac32\Lambda_{1,m}+\frac12\Lambda_{3,m}.
\end{equation} Here \(\nu_m^D\) is the mass of the entire relaxed domain, and \(p_m^{\mathcal D}\) is its conditional safe fraction. The density limit is always taken at fixed \(m\) before considering the order asymptotics below.

\JournalStatement{Lemma}{G.6}{} For every \(j\ge10\), \begin{equation}\label{eq:G.15}
-c_j\ge\frac{W_j}{11}.
\end{equation} The coefficient \(1/11\) cannot be increased uniformly on that range.

\JournalProof{Proof.} Put \(T_j=-11c_j-W_j\) and \(S_k=\sum_{i=1}^kT_i\). Direct evaluation of \eqref{eq:G.12} gives \begin{equation}\label{eq:G.16}
\begin{aligned}
(T_1,\ldots,T_9)&=(10,-12,20,-14,8,6,28,-8,14),\\
(S_5,\ldots,S_9)&=(12,18,46,38,52),\\
T_j&=-11(-1)^j-1+S_{\lfloor j/2\rfloor}\quad(j\ge3).
\end{aligned}
\end{equation} For \(j\ge10\), prove simultaneously by strong induction that \(T_j\ge0\) and \(S_j\ge12\). The required prefix has index at least five and is at least 12, by the displayed values or the induction hypothesis. The constant term in \eqref{eq:G.16} is \(-12\) for even \(j\) and \(10\) for odd \(j\), so \(T_j\ge0\). Then \(S_j=S_{j-1}+T_j\ge12\). This proves \eqref{eq:G.15}. At \(j=10\), \(W_{10}=11\), \(c_{10}=-1\), and \(T_{10}=0\), so a larger uniform coefficient is impossible. \qed

\JournalStatement{Theorem}{G.7}{} For every \(m\ge9\), \begin{equation}\label{eq:G.17}
0\le
\frac{\nu_m^D-\rho_m}{\nu_m^D}
=1-p_m^{\mathcal D}
\le\frac{15}{128}\left(\frac{11}{12}\right)^{m-9}.
\end{equation} In particular, \(\rho_m\sim\nu_m^D\) as \(m\to\infty\).

\JournalProof{Proof.} The first nine coefficients give \phantomsection\label{loc:eq:G.18}\[
\Lambda_{1,9}
=\frac12\cdot\frac12\cdot\frac34\cdot\frac56
 \cdot\frac58\cdot1\cdot\frac45
=\frac5{64}.
\] For every \(j\ge10\), Lemma~\ref{thm:G.6} gives \(W_j/(W_j-c_j)\le11/12\). Hence \begin{equation}\label{eq:G.19}
\Lambda_{1,m}\le\frac5{64}
\left(\frac{11}{12}\right)^{m-9}\qquad(m\ge9).
\end{equation} The nonnegative product \(\Lambda_{3,m}\), together with \eqref{eq:G.14}, yields \[
0\le1-p_m^{\mathcal D}
=\frac32\Lambda_{1,m}-\frac12\Lambda_{3,m}
\le\frac32\Lambda_{1,m}.
\] Combining this with \eqref{eq:G.19} proves the result. \qed

Thus the conditional safe fraction tends to one inside \(\mathcal D_m\). This theorem makes no assertion that the full ball density \(\delta_{m+1}\) tends to one or is asymptotic to \(\nu_m^D\).

\subsection{Exponential improvement over the minimum-gap mass}\label{D-priority-counts-sub-7}

Recall \(H_1=1\) and \(H_j=1+\sum_{i=1}^{\lfloor j/2\rfloor}H_i\).

\JournalStatement{Lemma}{G.8}{} For every \(j\ge4\), \(5H_j-6W_j\ge0\). Consequently, \begin{equation}\label{eq:G.20}
\frac{\nu_m^D}{\kappa_m}
=\prod_{j=1}^m\frac{H_j}{W_j}
\ge2\left(\frac65\right)^{m-3}\qquad(m\ge3).
\end{equation}

\JournalProof{Proof.} Set \(U_j=5H_j-6W_j\) and \(R_k=\sum_{i=1}^kU_i\). The recurrences give \phantomsection\label{loc:eq:G.21}\[
(U_1,U_2,U_3)=(-1,4,-2),\qquad
R_2=3,\quad R_3=1,\qquad
U_j=-1+R_{\lfloor j/2\rfloor}\quad(j\ge3).
\] For \(j\ge4\), the required prefix index is at least two. Strong induction shows that every such prefix is at least one: the initial values are \(R_2=3,R_3=1\); if all earlier required prefixes are at least one, then \(U_j\ge0\) and \(R_j=R_{j-1}+U_j\ge1\). Thus \(H_j/W_j\ge6/5\) for \(j\ge4\). The first three ratios are \(1,2,1\), proving \eqref{eq:G.20}. \qed

\JournalStatement{Corollary}{G.9}{} For every \(m\ge4\), \begin{equation}\label{eq:G.22}
\frac{\rho_m}{\kappa_m}
\ge\frac{21}{16}\left(\frac65\right)^{m-3}.
\end{equation}

\JournalProof{Proof.} The exponential-coordinate representation of Appendix~\ref{sec-C-zero-margin} proves that \(p_m^{\mathcal D}\) is nondecreasing for \(m\ge4\). To see this with the truncation fixed explicitly, take independent exponential variables \(x_j\) of rates \(W_j\), keep \(Z=x_2+x_4\), and set \phantomsection\label{loc:eq:G.23}\[
Y_m=\sum_{\substack{1\le j\le m\\j\notin\{2,4\}}}(-c_j)x_j.
\] The coefficient sequences and the rates do not depend on the truncation. Every added coefficient \(-c_j\) for \(j\ge5\) is nonnegative, so these variables can be coupled with \(Y_{m+1}\ge Y_m\). Therefore \begin{equation}\label{eq:G.24}
p_{m+1}^{\mathcal D}
=\mathbb P(Z\le Y_{m+1})
\ge\mathbb P(Z\le Y_m)
=p_m^{\mathcal D}\qquad(m\ge4).
\end{equation} The exact initial value is \phantomsection\label{loc:eq:G.25}\[
p_4^{\mathcal D}
=1-\frac32\cdot\frac14+\frac12\cdot\frac1{16}
=\frac{21}{32}.
\] Multiplying this lower bound by \eqref{eq:G.20} proves \eqref{eq:G.22}. \qed

The proved safe contribution therefore exceeds the minimum-gap cone-volume bound by at least an exponentially growing factor. The ranges in these statements are essential: \eqref{eq:G.15} begins at \(j=10\), \eqref{eq:G.17} at \(m=9\), \eqref{eq:G.20} at \(m=3\), and \eqref{eq:G.22} at \(m=4\). In particular, \eqref{eq:G.22} cannot be extended to \(m=2\): its left side is then one, whereas the proposed right side is \(35/32\). Monotonicity in \eqref{eq:G.24} cannot start at \(m=3\), since \(p_3^{\mathcal D}=3/4>21/32=p_4^{\mathcal D}\); the positive term \(x_4\) first appears at that step.

\section{Exact density and lattice counting on the full doubling-tail domain}\label{sec-E-tail-counts}

\subsection{Continuous density on the doubling-tail domain}\label{E-tail-counts-sub-1}

This is a self-contained arithmetic integration proof. The full doubled-tail cone and all its phase inequalities are treated in arbitrary dimension. Identifying the phase-safe locus with homogeneous Rauzy safety uses the doubling-tail rigidity theorem in Section \hyperref[sec-03-tail]{Tail dominance}. Identifying its density with an intrinsic ball-density contribution uses the topology/density bridge, or the separate exact integer rigidity theorem on the corresponding affine-margin domain.

The result is an explicit finite sum of at most three reciprocal products for each admissible subset. The number of subsets is exponential in the order. Neither a polynomial-size closed formula nor the unrestricted full parameter ball density is claimed.

\subsection{The cone and its triangular coordinates}\label{E-tail-counts-sub-2}

For \(m\ge 1\), define \[
\mathcal E_m=\{g\in\mathbb R_{>0}^m:
 g_d\ge\sum_{j=2d+1}^{m}g_j\quad(1\le d\le m)\},
\qquad
L_q(g)=\sum_{kq\le m}(-1)^k g_{kq}.
\] Put \(r=\lfloor m/2\rfloor\) and \[
\mathcal E_m^{\mathrm{safe}}
 =\{g\in\mathcal E_m:L_q(g)\le0\ (1\le q\le r)\}.
\] For \(m=1\) this imposes no phase conditions. It is harmless to impose \(L_1=-g_1\le 0\) as well.

Set \[
x_d=g_d-\sum_{j=2d+1}^m g_j.
\] The inverse map is upper triangular with diagonal entries one and nonnegative integer coefficients. It gives a measure-preserving bijection between the nonnegative orthant and the closure of the cone, up to the coordinate faces where one or more \(g_j\) vanishes. These faces have measure zero.

Define, with empty sums interpreted as zero, \[
V_j=1+\sum_{i<j/2}V_i,
\qquad
s_{q,j}=\begin{cases}(-1)^{j/q},&q\mid j,\\0,&q\nmid j,\end{cases}
\] \begin{equation}\label{eq:ETD.1}
c_{q,j}=s_{q,j}+\sum_{i<j/2}c_{q,i}.
\end{equation} Then \phantomsection\label{loc:eq:ETD.2}\[
\sum_jg_j=\sum_jV_jx_j,
\qquad L_q(g)=\sum_jc_{q,j}x_j.
\] These identities follow by taking the ordinary and signed column sums of the inverse triangular map. In particular all \(V_j\) are positive integers, beginning \[
(V_1,\ldots,V_8)=(1,1,2,2,3,3,5,5).
\]

\subsection{Two coefficient lemmas}\label{E-tail-counts-sub-3}

\Needspace{5.2\baselineskip}
\subsubsection{\texorpdfstring{One positive coefficient for every \(q\ge 2\)}{one positive coefficient for every q >= 2}}\label{E-tail-counts-sub-4}
\JournalAfterHeadingtrue\JournalStatement{Lemma}{ETD.1}{} For all \(q\ge 2\), \begin{equation}\label{eq:ETD.3}
{c_{q,2q}=1,\qquad c_{q,j}\le0\ (j\ne2q).}
\end{equation} For \(q=1\), \begin{equation}\label{eq:ETD.4}
{c_{1,2}=c_{1,6}=1,\qquad c_{1,j}\le0\ (j\notin\{2,6\}).}
\end{equation} Indices larger than \(m\) are simply absent in a finite-dimensional application.

\JournalProof{Proof.} Fix \(q\ge 2\), write \(c_j=c_{q,j}\), and put \(P_t=\sum_{j\le t}c_j\). For \(j<2q\), the only nonzero coefficient is \(c_q=-1\). At \(2q\), the prefix index in \eqref{eq:ETD.1} is \(q-1\), so \(c_{2q}=1\) and \(P_{2q}=0\).

For \(2q<j\le 4q\), the prefix index \(\lfloor(j-1)/2\rfloor\) lies from \(q\) through \(2q-1\), where the prefix sum is \(-1\). Thus \(c_j=s_{q,j}-1\). In particular \(c_{4q}=0\), and summing gives \(P_{4q}=-2q\). The next two coefficients are \[
c_{q,4q+1}=0,
\qquad c_{q,4q+2}=-\mathbf1_{q=2}.
\] All prefix sums from \(2q+1\) through \(4q+2\) are therefore at most \(-1\). For \(j\ge 4q+3\), the prefix index lies from \(2q+1\) through \(j-1\). Induction gives \(c_j\le 1-1=0\), preserving the prefix bound. This proves \eqref{eq:ETD.3}.

For \(q=1\), direct evaluation gives \[
(c_{1,1},\ldots,c_{1,6})=(-1,1,-2,0,-1,1).
\] The prefix sums at indices \(3,4,5,6\) are \(-2,-2,-3,-2\). For \(j\ge 7\), the prefix index is at least \(3\); induction gives \(c_{1,j}\le 1-2=-1\) and preserves the prefix bound. This proves \eqref{eq:ETD.4}. \qed

\Needspace{5.2\baselineskip}
\subsubsection{The difference of phases 1 and 3}\label{E-tail-counts-sub-5}
\JournalAfterHeadingtrue\JournalStatement{Lemma}{ETD.2}{} For all \(j\), \phantomsection\label{loc:eq:ETD.5}\[
{c_{1,2}-c_{3,2}=1,\qquad c_{1,j}-c_{3,j}\le0\quad(j\ne2).}
\]

\JournalProof{Proof.} Put \(a_j=c_{1,j}-c_{3,j}\) and \(A_t=\sum_{j\le t}a_j\). Since \(3\) is odd, the two source terms agree when \(3\mid j\). Thus \[
a_j=t_j+A_{\lfloor(j-1)/2\rfloor},
\qquad t_j=\begin{cases}0,&3\mid j,\\(-1)^j,&3\nmid j.\end{cases}
\] The first six coefficients are \((-1,1,-1,0,-1,0)\). The prefix sums \(A_3,A_4,A_5,A_6\) are respectively \(-1,-1,-2,-2\). For \(j\ge 7\), induction gives \(a_j\le 1-1=0\), preserving that prefix bound. \qed

Equivalently, there are nonnegative integers \(a_j\), with \(a_2=0\), such that \begin{equation}\label{eq:ETD.6}
L_1=L_3+x_2-\sum_j a_jx_j.
\end{equation} This identity is the reason that subsequent integrations never acquire more than two positive phase coordinates.

\subsection{Unsafe intersections are indexed by directed acyclic graphs}\label{E-tail-counts-sub-6}

Let \[
\mathcal Q_m=\{2,3,\ldots,r\}.
\] For \(q\in\mathcal Q_m\), Lemma~\ref{thm:ETD.1} writes the unsafe event \(U_q=\{L_q>0\}\) as \begin{equation}\label{eq:ETD.7}
x_{2q}>\sum_{j\ne2q}(-c_{q,j})x_j.
\end{equation} All coefficients on the right are nonnegative integers.

For a subset \(S\subseteq\mathcal Q_m\), form the directed graph on \(S\) with edge \begin{equation}\label{eq:ETD.8}
q\longrightarrow t\quad\Longleftrightarrow\quad
q\ne t\text{ and }-c_{q,2t}>0.
\end{equation}

\JournalStatement{Proposition}{ETD.2.1}{} The intersection \(\bigcap_{q\in S}U_q\) is empty if this graph has a directed cycle. If the graph is acyclic, the intersection has an explicit unimodular parametrization by the positive/nonnegative orthant.

\JournalProof{Proof.} On a directed cycle each inequality gives \(x_{2q}>B_{q,t}x_{2t}\) with positive integer \(B_{q,t}\ge 1\). All involved coordinates are positive by \eqref{eq:ETD.7}. Multiplying the strict inequalities would give \(x_{2q}>K x_{2q}\) with \(K\ge 1\), an impossibility.

For an acyclic graph, define \[
y_q=L_q=x_{2q}-\sum_{j\ne2q}(-c_{q,j})x_j>0\quad(q\in S).
\] Retain each unselected coordinate as \(z_j=x_j\ge 0\). Let \(B\) be the selected coefficient matrix and \(A\) the matrix of coefficients of the retained variables. Then \begin{equation}\label{eq:ETD.9}
x_{\mathrm{sel}}=(I-B)^{-1}(y+Az).
\end{equation} A topological order makes \(B\) strictly triangular, so it is nilpotent and \[
(I-B)^{-1}=I+B+\cdots+B^{|S|-1}.
\] The inverse has nonnegative integer entries and determinant one. Consequently \eqref{eq:ETD.9} gives exactly the desired intersection, and its full Jacobian is one. This is an actual parametrization, not just a feasibility test. \qed

Denote the combined new coordinates by \(t_k\), retaining the old index: \(t_{2q}=y_q\) for selected \(q\), and \(t_j=z_j\) otherwise. Write the resulting nonnegative integer substitution as \[
x=T_St.
\] Set \begin{equation}\label{eq:ETD.10}
\lambda_{S,k}=\sum_jV_j(T_S)_{jk}>0,
\qquad
\alpha_{S,k}=\sum_jc_{1,j}(T_S)_{jk}.
\end{equation} The density of the intersection with the first phase safe is therefore \begin{equation}\label{eq:ETD.11}
I_S=\int_{t\ge0,\ \sum_k\alpha_{S,k}t_k\le0}
 e^{-\sum_k\lambda_{S,k}t_k}\,dt.
\end{equation} Replacing \(y>0\) by \(y\ge 0\) changes only a measure-zero set.

\subsubsection{A purely arithmetic test for the admissible subsets}\label{E-tail-counts-sub-7}

The graph in \eqref{eq:ETD.8} need not be constructed. A finite subset \(S\) is acyclic if and only if both of the following hold:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Whenever \(q,2q\) belong to \(S\), there is no selected integer strictly between \(q\) and \(2q\).
\item
  No triple \(q,2q,4q\) belongs to \(S\).
\end{enumerate}

Equivalently, every doubling pair in the sorted selected list is an isolated adjacent pair.

\JournalProof{Proof.} The recurrence gives four elementary edge facts for \(q\ge 2\):

\begin{itemize}
\tightlist
\item
  An edge going to a smaller vertex can only be \(2q \to  q\).
\item
  The upward edge \(q \to  2q\) is absent, since \(c_{q,4q}=0\).
\item
  If \(q<t<2q\), both \(q \to  t\) and \(t \to  2q\) are present. Indeed the relevant coefficients have the form \(s-1\); their source term is zero or minus one, because an integer strictly between two and four can only be three.
\item
  The edge \(q \to  4q\) is present, since \(c_{q,8q}=1-2q<0\).
\end{itemize}

A violation of condition 1 gives the cycle \(q \to  t \to  2q \to  q\). A violation of condition 2 gives \(q \to  4q \to  2q \to  q\). This proves necessity.

Conversely the edges going to smaller vertices form doubling chains. Condition 2 makes every such component a singleton or a pair, and condition 1 makes each pair consecutive in the sorted selected list. Contract each pair. Every edge between the resulting ordered blocks goes to a later block, so no cycle can remain. Inside a pair the only edge goes downward; the upward edge is absent. Thus the original graph is acyclic. \qed

This test gives an explicit arithmetic description of the subset family in \eqref{eq:ETD.16}. It does not turn the number of subsets into a polynomial bound.

\Needspace{5.2\baselineskip}
\subsection{At most two positive unit coefficients survive}\label{E-tail-counts-sub-8}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{ETD.3}{} For every acyclic subset \(S\), the vector \(\alpha_S\) in \eqref{eq:ETD.10} has at most two positive coefficients, and every positive coefficient equals one. The only possible positive coordinates are the retained coordinate \(x_2\) and coordinate \(t_6\), which is retained \(x_6\) if \(3\notin S\) and \(y_3\) if \(3\in S\). Coordinate 6 is absent when \(m<6\).

\JournalProof{Proof.} If \(3\notin S\), all selected coefficients of \(L_1\) are nonpositive, by \eqref{eq:ETD.4}. Substituting nonnegative combinations for those coordinates can only add nonpositive coefficients. The only original positive coordinates, \(x_2\) and (when present) \(x_6\), are both unselected. Their coefficients start at one and can only decrease by integers.

If \(3\in S\), use \eqref{eq:ETD.6}. The selected substitution satisfies \(L_3=y_3\) identically. Thus \[
L_1=y_3+x_2-\sum_j a_j(T_St)_j.
\] The subtracted expression has nonnegative integer coefficients. Again only \(y_3\) and \(x_2\) can have positive coefficients, and each starts at one. \qed

\subsubsection{The kernel type depends only on membership of 2, 4, and 6}\label{E-tail-counts-sub-9}

For \(m\ge 6\), the possible positive coordinates admit the following complete classification:

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Condition on the acyclic subset \(S\) & Positive phase coefficients \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(2,4\in S\) & none \\
Not both \(2,4\in S\), and \(6\in S\) & only \(\alpha_2=1\) \\
Neither condition above & exactly \(\alpha_2=\alpha_6=1\) \\
\end{longtable}
\endgroup

Vertices larger than \(r\) cannot belong to \(S\), so this table also applies when \(r<6\). For \(2\le m<6\), there is exactly one positive coefficient, at coordinate 2; for \(m=1\) there are none.

\JournalProof{Proof.} A retained \(x_2\) can enter selected rows only through row 2. A selected row can depend on vertex 2 only through vertex 4. If either of these vertices is absent, \(\alpha_2=1\). If both are present, vertex 3 is absent by the cycle \(2 \to  3 \to  4 \to  2\); every selected original phase coefficient is nonpositive, and the negative coefficient \(c_{1,8}=-1\) makes \(\alpha_2\le 0\).

For coordinate \(t_6\), direct dependence can enter through row 2, with coefficient two, or row 6, with coefficient one. This is true whether \(t_6\) is retained \(x_6\) or selected \(y_3\). If row 6 is present, its original phase coefficient \(c_{1,12}=-2\) gives \(\alpha_6\le -1\). If rows 2 and 4 are both present, the route through them gives coefficient at least two in old \(x_8\), whose phase coefficient is minus one; again \(\alpha_6\le -1\).

In the remaining case, row 6 is absent and there is no selected route through both rows 2 and 4. No selected row \(q\ge 4\) can then depend on coordinate 6. The only possible selected contribution is row 2, whose original phase coefficient is zero. Thus \(\alpha_6=1\). Together with the previous theorem, these observations give the table. \qed

\subsection{The two positive rates are always distinct}\label{E-tail-counts-sub-10}

No repeated-rate residue formula is needed in \eqref{eq:ETD.11}.

\JournalStatement{Theorem}{ETD.4}{} If both positive phase coefficients survive, label their rates \(A=\lambda_{S,2}\) and \(B=\lambda_{S,6}\). Then \begin{equation}\label{eq:ETD.12}
{A=1+2\mathbf1_{2\in S},\qquad
 B=3+4\mathbf1_{2\in S}>A.}
\end{equation}

\JournalProof{Proof.} Among all selected rows, only row \(q=2\) has a direct dependence on the retained coordinate \(x_2\); its coefficient is one. Among selected vertices, only vertex \(q=4\) can depend directly on vertex \(q=2\), also with coefficient one. These assertions follow from the recurrence, or from the fact that \(c_{q,j}=0\) when \(j<q\), except for the coefficient \(c_{q,q}=-1\). The one additional case is \(c_{3,4}=0\).

If \(2\notin S\), no selected coordinate depends on \(x_2\), so its rate is \(V_2=1\).

Assume \(2\in S\). We claim \(4\notin S\) whenever two positive coefficients survive. If \(3\in S\), the three vertices \(2,3,4\) would form the directed cycle \[
2\longrightarrow3\longrightarrow4\longrightarrow2,
\] with coefficients \(2,1,1\); an acyclic set cannot contain all three. If \(3\notin S\) and \(4\in S\), then \(x_8\) acquires coefficient at least one on retained \(x_2\) through the dependence \(4\to 2\). Its coefficient in \(L_1\) is \(c_{1,8}=-1\). Every selected coefficient of \(L_1\) is nonpositive in this case. Therefore the resulting phase coefficient on \(x_2\) is at most zero, contrary to the assumed two positive coefficients.

Without vertex 4, only selected vertex 2 contributes to the rate of \(x_2\), and contributes precisely \(V_4=2\). This gives \(A=3\).

For the other positive coordinate, \((T_S)_{6,6}=1\): it is either retained \(x_6\), or \(y_3\), which occurs in \(x_6\) with coefficient one because a directed acyclic graph has no return path. The original phase coefficient is one at \(x_6\), zero at \(x_4\), and strictly negative at every \(x_{2q}\) with \(q\ge 4\), by the proof of Lemma~\ref{thm:ETD.1}. Therefore \[
\alpha_{S,6}=1+\sum_{q\in S,\ q\ge4}c_{1,2q}(T_S)_{2q,6}.
\] Since this coefficient is assumed positive, it equals one and every term in the sum must vanish. Thus no selected row other than 2 and 3 contributes to its rate. If row 2 is present, its direct dependence on \(x_6\) has coefficient two; all its possible indirect contributions through selected rows \(q\ge 4\) vanish. Hence its coefficient on \(t_6\) is exactly two. The rate is consequently \(V_6+2V_4\mathbf1_{2\in S}=3+4\mathbf1_{2\in S}\), proving \eqref{eq:ETD.12}. \qed

Thus the only possible two-positive rate pairs are exactly \((1,3)\) and \((3,7)\).

The same argument for coordinate 2 shows that in every one-positive case its rate is also \(A=1+2\mathbf1_{2\in S}\). Thus all nontrivial kernels use only the rate \(A\) in \(\{1,3\}\), and, in the two-positive case, \(B=2A+1\).

\subsection{Each integral is a sum of at most three reciprocal products}\label{E-tail-counts-sub-11}

Suppress \(S\) from the notation and put \(P=\prod_{j=1}^m\lambda_j\).

If all \(\alpha_j\le 0\), then \begin{equation}\label{eq:ETD.13}
{I_S=\frac1P.}
\end{equation}

If exactly one coordinate \(p\) has \(\alpha_p=1\), put \(A=\lambda_p\) and \(J=\{1,\ldots,m\}\setminus\{p\}\). Then \begin{equation}\label{eq:ETD.14}
{I_S=\frac1P
 -\frac1{A\prod_{j\in J}(\lambda_j-A\alpha_j)}.}
\end{equation}

If both coordinates 2 and 6 have positive coefficient, put \(A=\lambda_2\), \(B=\lambda_6\), and \(J=\{1,\ldots,m\}\setminus\{2,6\}\). Then \begin{equation}\label{eq:ETD.15}
{I_S=\frac1P
 -\frac1{A(B-A)\prod_{j\in J}(\lambda_j-A\alpha_j)}
 +\frac1{B(B-A)\prod_{j\in J}(\lambda_j-B\alpha_j)}.}
\end{equation}

All denominator factors in these formulas are positive integers. Indeed the remaining phase coefficients are nonpositive, and \eqref{eq:ETD.12} gives \(B>A\).

To prove \eqref{eq:ETD.14}, fix the other coordinates and put \(T=-\sum_{j\in J}\alpha_jt_j\ge0\). The excluded tail integral in coordinate \(p\) is \(e^{-AT}/A\). For \eqref{eq:ETD.15}, the excluded fiber is \(t_2+t_6>T\), whose integral is \[
\frac{e^{-AT}}{A(B-A)}-\frac{e^{-BT}}{B(B-A)}.
\] The other coordinates then integrate independently. Thus \eqref{eq:ETD.13}--\eqref{eq:ETD.15} require only elementary geometric/exponential integrals.

\subsection{The full doubled-tail density formula}\label{E-tail-counts-sub-12}

Define \[
\eta_m=\int_{\mathcal E_m^{\mathrm{safe}}}
 e^{-\sum_jg_j}\,dg.
\] Let \(\mathrm{DAG}_m\) be the collection of subsets of \(\mathcal Q_m\) whose graphs \eqref{eq:ETD.8} are acyclic. Then \begin{equation}\label{eq:ETD.16}
{\displaystyle
\eta_m=\sum_{S\in\mathrm{DAG}_m}(-1)^{|S|}I_S,
}
\end{equation} where every \(I_S\) is explicitly given by \eqref{eq:ETD.10} and \eqref{eq:ETD.13}--\eqref{eq:ETD.15}.

\JournalProof{Proof.} Keep the first phase safe. Inclusion-exclusion over the unsafe phases \(q=2,\ldots,r\) gives a sum of their intersections with \(L_1\le 0\). Cyclic intersections are empty by the dependency-cycle proposition; each acyclic intersection has integral \eqref{eq:ETD.11}, evaluated in \eqref{eq:ETD.13}--\eqref{eq:ETD.15}. This gives \eqref{eq:ETD.16}. \qed

For \(m<6\), vertex 3 cannot belong to \(S\), coordinate 6 is absent, and only \eqref{eq:ETD.13} or \eqref{eq:ETD.14} is needed. For \(m=1\), the index set is empty and the single term has all phase coefficients nonpositive; thus \(\eta_1=1\). All low orders are therefore included without an exceptional limiting convention.

The whole cone mass is \[
\nu_m^{E}=\frac1{\prod_{j=1}^mV_j}.
\] The ratio \(\eta_m/\nu_m^E\) is the conditional safe proportion \emph{inside this cone}. The number \(\eta_m\) is its density contribution \emph{among all parameters}.

Radial integration identifies these cone masses with normalized simplex volumes. Elementary lattice-point Riemann sums identify them with the limits for nonnegative integral gaps with bounded sum. Fixed affine shifts of the inequalities and fixed integer phase thresholds alter only sets within bounded width of finitely many rational hyperplanes, which have zero limiting density. Consequently the exact literal classification on the corresponding original integer domain has the same density contribution, once that separate theorem is applied.

The index set contains at most \(2^{\max(\lfloor m/2\rfloor-1,0)}\) subsets. Thus \eqref{eq:ETD.16} is a completely specified all-order finite formula, with at most three products per acyclic subset. It is exponentially sized in the worst case. It is a formula for the doubled-tail domain; identifying it with the full unrestricted Rauzy ball density would require a separate theorem not asserted here.

\subsection{Two exact evaluations}\label{E-tail-counts-sub-13}

The integral admits two exact evaluations: partial fractions with repeated rates, or elimination of the integer dependencies in \eqref{eq:ETD.13}--\eqref{eq:ETD.15}.

\subsection{Positive integer coordinates}\label{E-tail-counts-sub-14}

Set \(x_d=g_d-\sum_{j=2d+1}^m g_j\). The triangular inverse has diagonal one and nonnegative integer entries. Positivity of every integer gap is equivalent to \phantomsection\label{loc:eq:ETG.1}\[
x=e+u,\qquad u\in\mathbb Z_{\ge0}^{m},\qquad
e_j=\mathbf1_{2j\ge m}.
\] Indeed, if \(2d\ge m\), the defining tail is empty, so \(x_d=g_d\ge1\). If \(2d<m\), the tail contains the positive last coordinate \(g_m\), and \(x_d\ge0\) already gives \(g_d\ge1\). Backward substitution proves both directions.

Let \(V_j\) and \(C_{q,j}=c_{q,j}\) be the height and phase coefficients: \[
V_j=1+\sum_{i<j/2}V_i,\qquad
C_{q,j}=s_{q,j}+\sum_{i<j/2}C_{q,i},\qquad
s_{q,j}=\begin{cases}(-1)^{j/q},&q\mid j,\\0,&q\nmid j.\end{cases}
\] The minimum height shift is \[
Q_m=Ve=\sum_{j=\lceil m/2\rceil}^{m}V_j=V_{2m+1}-V_m.
\] The recurrence gives \(V_{2m+1}=1+\sum_{j=1}^mV_j\) and \(V_m=1+\sum_{j<m/2}V_j\), proving this identity. The whole positive integer cone, before imposing the safety phases, therefore has generating function \[
\frac{z^{V_{2m+1}-V_m}}{\prod_{j=1}^{m}(1-z^{V_j})}.
\]

We have \(\sum_jg_j=Vx\) and \(L_q=C_qx\). Put \[
c_q=1+\mathbf1_{q=1}-\mathbf1_{2q\mid n}
       +\mathbf1_{n\equiv q\pmod{2q}},\qquad a_1=c_1-1.
\] Thus \(c_q\) is the exact original unsafe threshold, and \(a_1\) is the first-phase safe cap. For \(q\ge2\), the unsafe constraint is \phantomsection\label{loc:eq:ETG.2}\[
C_qu\ge K_q,\qquad K_q=c_q-C_qe.
\]

\Needspace{5.2\baselineskip}
\subsection{Every integer unsafe offset is positive}\label{E-tail-counts-sub-15}
\JournalAfterHeadingtrue\JournalStatement{Lemma}{ETG.1}{} For \(q\ge2\) with \(2q\le m\), \begin{equation}\label{eq:ETG.3}
C_qe=0\quad(m=2q\text{ or }2q+1),\qquad
C_qe\le-1\quad(m\ge2q+2).
\end{equation}

\JournalProof{Proof.} The coefficient lemma gives \(C_{q,2q}=1\) as the unique positive coefficient. Before \(2q\), the only nonzero coefficient is \(C_{q,q}=-1\). Also \(C_{q,2q+1}=-1\) and \(C_{q,2q+2}\le-1\).

For \(m=2q\), the shift selects indices \(q,\ldots,2q\), and the two nonzero coefficients cancel. For \(m=2q+1\), it selects \(q+1,\ldots,2q+1\), so \(C_{q,2q}=1\) cancels \(C_{q,2q+1}=-1\). For \(2q+2\le m\le4q\), the shift still includes \(2q,2q+1,2q+2\); all other selected coefficients are nonpositive. The sum is at most \(1-1-1=-1\).

For \(m=4q+1\) or \(4q+2\), the shift excludes the unique positive coefficient and includes \(C_{q,2q+1}=-1\). For \(m=4q+3\), it includes \(C_{q,4q+3}<0\): the recurrence uses prefix sum \(P_{2q+1}=-1\), and the source term is zero except when \(q=3\), in which case it is \(-1\). Finally, if \(m\ge4q+4\), at least one of \(m-1,m\) is not divisible by \(q\). Both belong to the shift support and are at least \(4q+3\). At such a nonmultiple \(j\), \(C_{q,j}=P_{\lfloor(j-1)/2\rfloor}\le-1\), since every prefix sum \(P_t\), \(t\ge2q+1\), is at most \(-1\). All other selected coefficients are nonpositive. This proves \eqref{eq:ETG.3}. \qed

\JournalStatement{Corollary}{ETG.1.1}{} Every \(K_q\ge1\) for \(q\ge2\). If \(c_q\ge1\), this follows from \(C_qe\le0\). The only remaining case is \(c_q=0\), which requires \(2q\mid n\). Since \(m\ge2q\), we then have \(n\ge4q\) and \(m\ge4q-1\ge2q+2\), so \eqref{eq:ETG.3} applies.

\subsection{Integer unsafe intersections and the remaining cap}\label{E-tail-counts-sub-16}

For \(S\subseteq\{2,\ldots,\lfloor m/2\rfloor\}\), the selected unsafe constraints are \[
u_{2q}\ge K_q+\sum_{j\ne2q}(-C_{q,j})u_j\qquad(q\in S).
\] Every right-side coefficient is a nonnegative integer. A directed dependency cycle is impossible because every \(K_q\ge1\): along a cycle each coordinate exceeds the next by at least one. Thus only the same acyclic subsets as in the homogeneous density formula contribute.

For an acyclic \(S\), replace each selected inequality by an equality with new nonnegative integer slack \(v_{2q}\), and retain \(v_j=u_j\) on unselected coordinates. Backward substitution gives the exact unimodular bijection \begin{equation}\label{eq:ETG.4}
u=T_Sv+h_S,\qquad v\in\mathbb Z_{\ge0}^{m}.
\end{equation} Here \(T_S\) is the nonnegative integer matrix from the continuous calculation. The unselected coordinates of \(h_S\) vanish; the selected coordinates solve \[
(h_S)_{2q}=K_q+\sum_{j\ne2q}(-C_{q,j})(h_S)_j.
\] In particular \(C_qh_S=K_q\) for each \(q\in S\). Define \phantomsection\label{loc:eq:ETG.5}\[
H_S=V(e+h_S),\quad
\lambda_S=VT_S,\quad
\alpha_S=C_1T_S,\quad
A_S=a_1-C_1(e+h_S).
\] The height is \(H_S+\lambda_Sv\), and first-phase safety is \(\alpha_Sv\le A_S\).

\JournalStatement{Lemma}{ETG.2}{nonnegative cap} Every acyclic \(S\) satisfies \(A_S\ge0\).

\JournalProof{Proof.} If \(3\notin S\), all selected coefficients of \(C_1\) are nonpositive, so \(C_1h_S\le0\). Also \(C_1e\le0\) in every dimension. For \(m=1,\ldots,6\), its values are \(-1,0,-1,-1,-3,-2\). For \(7\le m\le12\), the shift excludes coordinate 2, and its only possible positive coefficient is \(C_{1,6}=1\); the included coefficient \(C_{1,m}\le-1\) cancels it. For \(m\ge13\), both positive coordinates 2 and 6 are excluded. Since \(a_1\) is zero or two, \(A_S\ge0\).

If \(3\in S\), then \(m\ge6\). Put \(R=C_1-C_3\). The coefficient lemma gives \(R_2=1\) and \(R_j\le0\) for \(j\ne2\). Both \(e_2\) and \((h_S)_2\) vanish: the former because \(m\ge6\), the latter because coordinate 2 is never selected. Moreover \(R_5=-1\), and \(R_j\le-1\) for every \(j\ge11\); its prefix sums are at most \(-2\) from index 5 onward, while its source term is at most one. Hence \[
Re\le-1\qquad(m\ge6).
\] For \(6\le m\le10\), use the included \(R_5=-1\); for \(m\ge11\), use the included \(R_m\le-1\). Every other included coefficient is nonpositive. Since \(Rh_S\le0\) and \(C_3(e+h_S)=C_3e+K_3=c_3\), \[
C_1(e+h_S)=c_3+R(e+h_S)\le c_3-1.
\] Thus \(A_S\ge c_1-c_3\). For even \(n\), \(c_1=1\) and \(c_3\) is zero or one; for odd \(n\), \(c_1=3\) and \(c_3\) is one or two. Therefore \(A_S\ge0\) in every case. \qed

\subsection{At most three rational products per subset}\label{E-tail-counts-sub-17}

Fix an acyclic \(S\) and suppress its subscripts. Set \(k=A_S\ge0\). The coefficient lemmas give at most two positive entries of \(\alpha\), each equal to one. If two survive, their rates are \((a,b)=(1,3)\) or \((3,7)\), so \(b>a\). Put \[
W(z)=\prod_{j=1}^{m}(1-z^{\lambda_j})^{-1}.
\] Let \(R_S(z)\) count \(v\in\mathbb Z_{\ge0}^m\) satisfying \(\alpha v\le k\), with weight \(z^{\lambda v}\).

If \(\alpha\le0\) coordinatewise, then \begin{equation}\label{eq:ETG.6}
R_S(z)=W(z).
\end{equation} If its unique positive entry is at \(p\), put \(a=\lambda_p\) and \(J=\{1,\ldots,m\}\setminus\{p\}\). Then \begin{equation}\label{eq:ETG.7}
{
R_S(z)=W(z)-
\frac{z^{a(k+1)}}{(1-z^a)
 \prod_{j\in J}(1-z^{\lambda_j-a\alpha_j})}.}
\end{equation} If the two positive entries are at \(p,r\), put \(a=\lambda_p<b=\lambda_r\), and let \(J\) omit those two coordinates. Then \begin{equation}\label{eq:ETG.8}
{\begin{aligned}
R_S(z)=W(z)
&-\frac{z^{a(k+1)}}{(1-z^a)(1-z^{b-a})
 \prod_{j\in J}(1-z^{\lambda_j-a\alpha_j})}\\
&+\frac{z^{b(k+2)-a}}{(1-z^b)(1-z^{b-a})
 \prod_{j\in J}(1-z^{\lambda_j-b\alpha_j})}.
\end{aligned}}
\end{equation} All denominator weights and numerator exponents are positive integers, apart from the allowed zero exponent in \(W\). This follows from \(k\ge0\), \(\alpha_j\le0\) on \(J\), and \(b>a>0\).

\JournalProof{Proof.} Fix the nonpositive-phase coordinates and set \(t=k-\sum_{j\in J}\alpha_jv_j\ge0\). With one positive coordinate, the excluded tail starts at \(v_p=t+1\) and equals \(z^{a(t+1)}/(1-z^a)\), giving \eqref{eq:ETG.7}. With two, the excluded fiber is \(v_p+v_r\ge t+1\). Writing their sum as \(\ell\), \[
\sum_{\ell=t+1}^{\infty}\sum_{v_r=0}^{\ell}
 z^{a(\ell-v_r)+bv_r}
=
\frac{z^{a(t+1)}}{(1-z^a)(1-z^{b-a})}
-
\frac{z^{b(t+2)-a}}{(1-z^b)(1-z^{b-a})}.
\] Summing independently over the other coordinates proves \eqref{eq:ETG.8}. These are formal power-series identities with finitely many contributions to every coefficient. \qed

\subsection{Exact all-order generating function}\label{E-tail-counts-sub-18}

For the explicit family \(\mathrm{DAG}_m\) of acyclic selected subsets, \begin{equation}\label{eq:ETG.9}
{
F_m(z)=\sum_{S\in\mathrm{DAG}_m}(-1)^{|S|}z^{H_S}R_S(z).
}
\end{equation} The coefficient \([z^T]F_m\) counts the positive integer parameters in \(\mathcal E_m\) with \(b_1-1=T\) whose original tile is intrinsically a closed ball, using the original tail criterion and \cite[Theorem 1]{LiuLiu2027Recognition}. In particular, \phantomsection\label{loc:eq:ETG.10}\[
{
\#\{\text{balls in }\mathcal E_m:b_1\le N\}
=[z^{N-1}]\frac{F_m(z)}{1-z}.
}
\]

\JournalProof{Proof.} Retain first-phase safety and apply inclusion-exclusion to unsafe events \(q=2,\ldots,\lfloor m/2\rfloor\). Cyclic intersections are empty by the positive-offset lemma. Every acyclic intersection has parametrization \eqref{eq:ETG.4}, fixed height \(H_S\), and remaining cap counted by \eqref{eq:ETG.6}--\eqref{eq:ETG.8}. The original tail criterion identifies the simultaneous phase-safe locus with the ball locus. \qed

Formula \eqref{eq:ETG.9} has at most three rational products per acyclic subset, including every affine exponent. The number of subsets can grow exponentially with the order. It is a formula for this domain, not a polynomial-size formula for all parameters.

Taking the leading pole at \(z=1\) removes numerator shifts and replaces \(1-z^w\) by \(w(1-z)\). Consequently \[
\lim_{z\to1^-}(1-z)^mF_m(z)=\eta_m.
\] The right side is precisely the independent continuous density formula. Thus exact finite counts retain all original threshold constants while having the stated density.

\subsection{Single-defect domains}\label{E-tail-counts-sub-19}

We next count the single-defect domains from the doubling-tail rigidity theorem. Their masses are contributions to the full parameter density; the intrinsic interpretation uses \cite[Theorem 1]{LiuLiu2027Recognition}.

Let \(m \ge  2\), \(1 \le  q \le  \lfloor m/2\rfloor\), and let \(g_1,\ldots,g_m > 0\). Define

\[
\mathcal D_{m,q}=\left\{g:
 g_q\ge\sum_{j=2q+1}^{m}g_j,\qquad
 g_d\ge\sum_{j=2d}^{m}g_j\ (d\ne q)\right\},
\qquad
 L_q(g)=\sum_{kq\le m}(-1)^k g_{kq}.
\]

The old doubling cone is \[
\mathcal C_m=\{g:g_d\ge\sum_{j=2d}^{m}g_j\text{ for every }d\}.
\]

All boundaries of homogeneous linear inequalities have measure zero. Therefore open versus closed inequalities do not alter the density statements below.

\subsection{Unimodular coordinates and two recurrences}\label{E-tail-counts-sub-20}

Set \[
x_d=g_d-\sum_{j=2d}^{m}g_j+\mathbf1_{d=q}g_{2q}.
\]

The coefficient matrix is unit upper triangular. Its inverse has nonnegative integer entries, because the strictly upper triangular tail matrix is nilpotent. Consequently it maps the nonnegative orthant onto the closure of \(\mathcal D_{m,q}\), and its determinant is one.

For fixed \(q\), define infinite sequences \(W_j,C_j\) by \[
W_j=1+\sum_{i\le j/2}W_i-\mathbf1_{j=2q}W_q,
\] \begin{equation}\label{eq:ET1.1}
s_j=\begin{cases}(-1)^{j/q},&q\mid j,\\0,&q\nmid j,\end{cases}
\qquad
C_j=s_j+\sum_{i\le j/2}C_i-\mathbf1_{j=2q}C_q.
\end{equation}

Here and below an empty sum is zero. Then \begin{equation}\label{eq:ET1.2}
\sum_{j=1}^m g_j=\sum_{j=1}^m W_jx_j,
\qquad
L_q(g)=\sum_{j=1}^m C_jx_j.
\end{equation}

To verify \eqref{eq:ET1.2}, substitute the triangular recursion for \(g_d\) into either linear functional. Equivalently, \eqref{eq:ET1.1} says that \(W\) and \(C\) are, respectively, the ordinary and signed column sums of the inverse matrix. This proves \eqref{eq:ET1.2} without any finite-dimensional extrapolation.

Every \(W_j\) is a positive integer. Indeed \(W_j=H_j\) for \(j<2q\), where \(H_j=1+\sum_{i\le j/2}H_i\). At \(2q\), \[
a:=W_{2q}=H_{2q}-H_q>0;
\] for later indices the recurrence again adds one to a sum of earlier positive weights. At \(4q\), \begin{equation}\label{eq:ET1.3}
b:=W_{4q}=H_{4q}-H_q,
\qquad b-a=H_{4q}-H_{2q}>0.
\end{equation}

The last identities follow because the deleted edge \((q,2q)\) first propagates again at column \(4q\); no intermediate column \(2q<j<4q\) sums the changed coefficient \(W_{2q}\).

\Needspace{5.2\baselineskip}
\subsection{The two-positive-coefficient theorem}\label{E-tail-counts-sub-21}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{ET1.1}{} For every \(q\ge 1\), \begin{equation}\label{eq:ET1.4}
{C_{2q}=C_{4q}=1,\qquad C_j\le0\quad(j\notin\{2q,4q\}).}
\end{equation}

\JournalProof{Proof.} Put \(P_t=\sum_{j\le t}C_j\). Directly from \eqref{eq:ET1.1},

\begin{itemize}
\tightlist
\item
  \(C_j=0\) for \(j<q\);
\item
  \(C_q=-1\);
\item
  \(C_j=0\) for \(q<j<2q\);
\item
  \(C_{2q}=1\), so \(P_{2q}=0\).
\end{itemize}

For \(2q<j<4q\), the prefix index \(\lfloor j/2\rfloor\) lies between \(q\) and \(2q-1\), where the prefix sum is \(-1\). Hence \[
C_j=s_j-1.
\] The only nonzero \(s_j\) in this open interval is \(s_{3q}=-1\). There are \(2q-1\) indices, so \[
P_{4q-1}=-2q.
\] At \(4q\), the recurrence gives \(C_{4q}=1+P_{2q}=1\), and therefore \(P_{4q}=1-2q\le -1\). At \(4q+1\), the value is \(-1\) if \(q=1\) and zero otherwise. All prefix sums \(P_t\), for \(2q+1\le t\le 4q+1\), are thus at most \(-1\).

Inductively assume this remains true up to \(j-1\), where \(j\ge 4q+2\). The index \(\lfloor j/2\rfloor\) lies between \(2q+1\) and \(j-1\). Thus \[
C_j=s_j+P_{\lfloor j/2\rfloor}\le 1-1=0.
\] Adding this coefficient preserves the prefix bound. Induction proves \eqref{eq:ET1.4}. \qed

For \(q\ge 2\), the same argument gives the slightly stronger fact \(C_j\le -1\) for \(j\ge 4q+2\): the only prefix with value \(-1\) after \(2q\) is \(P_{2q+1}\), and neither \(4q+2\) nor \(4q+3\) is an even multiple of \(q\). This strengthening is not required for the density formula.

\subsection{The exact density formula}\label{E-tail-counts-sub-22}

Use the common normalization \[
\operatorname{mass}(S)=\int_S e^{-(g_1+\cdots+g_m)}\,dg_1\cdots dg_m.
\] For a homogeneous cone, this is its normalized volume inside \(g_j\ge0,\ \sum_jg_j\le1\), whose full orthant volume is \(1/m!\). It is also its limiting lattice density among all nonnegative integer gaps with bounded sum. The equality follows by radial integration, and the lattice assertion follows from the elementary Riemann-sum limit for a bounded polytope.

Write \[
\nu_{m,q}=\operatorname{mass}(\mathcal D_{m,q})
 =\frac1{\prod_{j=1}^m W_j},
\qquad
\rho_{m,q}=\operatorname{mass}(\mathcal D_{m,q}\cap\{L_q\le0\}).
\]

\subsubsection{\texorpdfstring{One positive coordinate: \(2q\le m<4q\)}{One positive coordinate: 2q\textbackslash le m\textless4q}}\label{E-tail-counts-sub-23}

Let \(J=\{1,\ldots,m\}\setminus\{2q\}\) and \(a=W_{2q}\). Then \begin{equation}\label{eq:ET1.5}
{
\rho_{m,q}=\frac1{\prod_{j=1}^m W_j}
 -\frac1{a\prod_{j\in J}(W_j-aC_j)}.
}
\end{equation}

Indeed put \(T=-\sum_{j\in J}C_jx_j\ge0\). The unsafe fiber is \(x_{2q}>T\). Its integral is \(e^{-aT}/a\), after which every remaining integral is \(1/(W_j-aC_j)\).

\subsubsection{\texorpdfstring{Two positive coordinates: \(m\ge 4q\)}{Two positive coordinates: m\textbackslash ge 4q}}\label{E-tail-counts-sub-24}

Let \(J=\{1,\ldots,m\}\setminus\{2q,4q\}\), \(a=W_{2q}\), and \(b=W_{4q}\). Then \begin{equation}\label{eq:ET1.6}
{
\rho_{m,q}=\frac1{\prod_{j=1}^m W_j}
-\frac1{a(b-a)\prod_{j\in J}(W_j-aC_j)}
+\frac1{b(b-a)\prod_{j\in J}(W_j-bC_j)}.
}
\end{equation}

For fixed other coordinates, put \(T=-\sum_{j\in J}C_jx_j\ge0\). Direct integration of the unsafe fiber \(x_{2q}+x_{4q}>T\) gives \[
\int_{x+y>T}e^{-ax-by}\,dx\,dy
=\frac{e^{-aT}}{a(b-a)}-\frac{e^{-bT}}{b(b-a)}.
\] Integrating the remaining independent nonnegative coordinates proves \eqref{eq:ET1.6}. All displayed denominator factors are strictly positive by \eqref{eq:ET1.3} and \eqref{eq:ET1.4}.

For \(q=1\), \(a=1,b=3\); the recurrences, domains, and formula \eqref{eq:ET1.6} are exactly the zero-margin priority-domain formula. This includes the values \(\rho_{4,1}=7/64\) and \(\rho_{5,1}=47/1152\).

The conditional safe proportion \emph{inside} a one-defect cone is \(\rho_{m,q}/\nu_{m,q}\). Its density contribution \emph{among all parameters} is \(\rho_{m,q}\). These quantities must not be interchanged.

\subsection{An exact sum formula for the union of all one-defect safe cones}\label{E-tail-counts-sub-25}

Let \(r=\lfloor m/2\rfloor\) and \[
\mathcal U_m^{\rm def}=\bigcup_{q=1}^{r}
 (\mathcal D_{m,q}\cap\{L_q\le0\}),
\qquad
\kappa_m=\frac1{\prod_{j=1}^m H_j}.
\]

For distinct \(q,t\), \(\mathcal D_{m,q}\cap\mathcal D_{m,t}=\mathcal C_m\): each domain imposes all the old inequalities except possibly its own, so their intersection imposes all of them. Furthermore \(\mathcal C_m\) satisfies \(L_q\le 0\) for every \(q\), because \(g_q\ge\sum_{j\ge2q}g_j\) bounds the entire positive part of \(L_q\). Hence all intersections of at least two safe one-defect cones equal \(\mathcal C_m\). The excess sets outside \(\mathcal C_m\) are pairwise disjoint. Therefore \begin{equation}\label{eq:ET1.7}
{
\operatorname{mass}(\mathcal U_m^{\rm def})
=\sum_{q=1}^{\lfloor m/2\rfloor}\rho_{m,q}
 -(\lfloor m/2\rfloor-1)\kappa_m.
}
\end{equation}

Formula \eqref{eq:ET1.7} uses at most \(3 \lfloor m/2\rfloor+1\) reciprocal products, with all weights generated by the elementary recurrences \eqref{eq:ET1.1}. The corresponding whole-domain union mass replaces every \(\rho\) by \(\nu\).

At \(m=2q\), the new safe phase inequality is exactly the omitted old inequality, so \(\rho_{2q,q}=\kappa_{2q}\). Thus the last term gives no new mass when \(m\) is even. For every \(m\ge 2q+1\), the excess has positive mass. To see this, take the minimal tail and then vary \(g_q\) in the open interval between its phase threshold and its old complete-tail threshold, making the earlier gaps large enough to satisfy the other inequalities strictly.

Under the doubling-tail rigidity theorem, \eqref{eq:ET1.7} is an unconditional lower bound for the full homogeneous safe density, and via the density bridge a lower bound for the full intrinsic ball density. It does not assert equality with either unrestricted density.

\subsection{Exact rational generating function for the integer phase locus}\label{E-tail-counts-sub-26}

This section first proves an arithmetic count. The original single-defect rigidity theorem on \(\mathcal D_{m,q}\) states that all dangerous words in this domain are q-spaced alternating words. Combining that theorem with the published intrinsic topology bridge \cite[Theorem 1]{LiuLiu2027Recognition} identifies the specialization \eqref{eq:ET1.10} below with the actual unscaled intrinsic ball count, including every equality boundary.

For positive integral gaps, let \[
v_j=\mathbf1_{j>\lfloor m/2\rfloor}
 +\mathbf1_{m=2q,\,j=q},\qquad x_j=u_j+v_j,\quad u_j\ge0.
\] The two indicator conditions are disjoint. These shifts give exactly all positive integer gaps in the domain: every row with a nonempty tail is automatically positive, whereas each empty-tail row must have positive slack. The special empty row \(q\) occurs only when \(m=2q\).

For an integer threshold \(h\), put \[
Q=\sum_jW_jv_j=W_{2m}-W_m,\qquad
K=h-\sum_jC_jv_j.
\] Assume \(K\ge 0\). The generating function \[
F_{m,q,h}(z)=\sum_{g\in\mathcal D_{m,q}\cap\mathbb Z_{>0}^m,
 L_q(g)\le h}z^{\sum_jg_j}
\] is as follows.

For \(m<4q\), with \(J\) as in \eqref{eq:ET1.5}, \begin{equation}\label{eq:ET1.8}
{
F=z^Q\left[
\prod_{j=1}^m(1-z^{W_j})^{-1}
-\frac{z^{a(K+1)}}{1-z^a}
 \prod_{j\in J}(1-z^{W_j-aC_j})^{-1}
\right].}
\end{equation}

For \(m\ge 4q\), with \(J\) as in \eqref{eq:ET1.6}, \begin{equation}\label{eq:ET1.9}
{
\begin{aligned}F=z^Q\Bigl[&
\prod_{j=1}^m(1-z^{W_j})^{-1}\\
&-\frac{z^{a(K+1)}}{(1-z^a)(1-z^{b-a})}
 \prod_{j\in J}(1-z^{W_j-aC_j})^{-1}\\
&+\frac{z^{b(K+1)+(b-a)}}{(1-z^b)(1-z^{b-a})}
 \prod_{j\in J}(1-z^{W_j-bC_j})^{-1}
\Bigr].\end{aligned}}
\end{equation}

For fixed remaining \(u_j\), the cap for the positive coordinates is \(T=K-\sum_{j\in J}C_ju_j\ge0\). In the two-coordinate case the excluded series is \[
\sum_{u+v\ge T+1}z^{au+bv}
=\frac{z^{a(T+1)}}{(1-z^a)(1-z^{b-a})}
 -\frac{z^{b(T+1)+(b-a)}}{(1-z^b)(1-z^{b-a})}.
\] This follows by summing first over \(t=u+v\) and using a finite geometric sum. Summing the remaining coordinates proves \eqref{eq:ET1.9}; \eqref{eq:ET1.8} is its one-coordinate counterpart. The leading-pole coefficient at \(z=1\) recovers \eqref{eq:ET1.5} or \eqref{eq:ET1.6}, independently checking the density integral.

For the literal no-\(q\)-pulse condition, the exact pulse criterion gives \begin{equation}\label{eq:ET1.10}
h=h_{m,q}=\mathbf1_{q=1}
 -\mathbf1_{2q\mid m+1}
 +\mathbf1_{m+1\equiv q\pmod{2q}}.
\end{equation} Equations \eqref{eq:ET1.8}--\eqref{eq:ET1.9} then count precisely the positive integer one-defect parameters without that pulse. By the original single-defect rigidity theorem, these are exactly the ball parameters on this domain, under the published intrinsic topology bridge. Thus this specialization is an exact ball generating function for the original integer parameters, without scaling.

For completeness, the cap \(K\) in this specialization is always nonnegative. For \(q\ge 2\), the shift phase \(\sum_jC_jv_j\) is zero at \(m=2q,2q+1\), where \(h\ge 0\). It is at most \(-1\) at every \(m\ge 2q+2\), whereas \(h\ge -1\). Here is a direct verification of the latter statement. For \(2q+2\le m<4q\), the shift phase equals \(2q+1-m-\mathbf1_{m\ge3q}\). At \(m=4q,4q+1\) it is \(1-2q\); at \(m=4q+2\) it is no larger. For \(4q+3\le m<8q\), the leaf interval includes two coefficients at most \(-1\) and at most one positive coefficient, of value one. For \(m\ge 8q\), the leaf interval excludes both positive coefficients and contains a negative one. We used the consequence of the coefficient theorem that \(C_j\le -1\) for \(j\ge 4q+2\) when \(q\ge 2\). For \(q=1\), the shift phases at \(m=2,\ldots,7\) are \(0,-1,-1,-2,-1,-4\); at \(m\ge 8\) the leaf interval excludes both positive coefficients, so the shift phase is nonpositive. Since \(h\ge 0\) for \(q=1\), this proves \(K\ge 0\) in all cases.

The cumulative count for \(b_1\le N\) is \([z^{N-1}]\,F(z)/(1-z)\).

\phantomsection\label{E-tail-counts-sub-27}

\subsection{Exact overlap with superincreasing priority cones}\label{E-tail-counts-sub-28}

Let \(\pi\) be a permutation of \([m]\), let \(\operatorname{pos}\) be its inverse, and consider its strict superincreasing cone \[
g_{\pi(r)}>\sum_{s>r}g_{\pi(s)},\qquad g_j>0.
\] On this cone, \(g_d\ge\sum_{j>2d}g_j\) is equivalent to \(\operatorname{pos}(d)<\operatorname{pos}(j)\) for every \(j>2d\). If \(d\) precedes the entire tail, dominance over all later coordinates proves the inequality. If a tail index \(j\) precedes \(d\), then \(g_j>g_d\), disproving it. Thus every priority cone is either entirely inside \(\mathcal E_m\) or disjoint from it.

Suppose the cone lies in \(\mathcal E_m\), but \(\operatorname{pos}(2d)<\operatorname{pos}(d)\) for some \(2d\le m\). All multiples \(kd\), \(k\ge3\), follow \(d\), since \(kd>2d\). Superincreasing dominance gives \[
g_{2d}>g_d+\sum_{\substack{k\ge3\\kd\le m}}g_{kd}.
\] Therefore \(L_d=-g_d+g_{2d}-g_{3d}+\cdots>0\), so the \(d\)-spaced homogeneous dangerous word exists. Safety within \(\mathcal E_m\) forces \(\operatorname{pos}(d)<\operatorname{pos}(2d)\) for every \(2d\le m\).

Combining this with the defining order inequalities of \(\mathcal E_m\) gives exactly \[
\operatorname{pos}(d)<\operatorname{pos}(j)\qquad(j\ge2d).
\] Conversely, these inequalities put the whole cone in \(\mathcal C_m\): each \(g_d\) dominates its complete tail from \(2d\) onward. Every \(L_d<0\), and the homogeneous tail criterion proves safety. The overlap of the safe part of \(\mathcal E_m\) with all strict superincreasing cones thus consists of exactly the \(B_m\) priority cones in \(\mathcal C_m\). This is also its overlap with the \(A_m\) safe priority cones of Section \hyperref[sec-06-priority]{Superincreasing priorities}.

Each strict superincreasing priority cone has mass \(2^{-m(m-1)/2}\), and distinct priority cones are disjoint. Inclusion-exclusion therefore gives the exact mass of the union of the two proved safe domains: \phantomsection\label{loc:eq:ET1.11}\[
\eta_m+(A_m-B_m)2^{-m(m-1)/2}.
\] Consequently this expression is a lower bound for \(\delta_{m+1}\). The overlap calculation concerns homogeneous density. Fixed-width original integer boundary corrections do not change the measure; this calculation does not classify those finite-scale exceptions. The strict superincreasing hypothesis is essential.

\section{Exact order-domain series and density comparisons}\label{sec-F-matching-counts}

\subsection{\texorpdfstring{An exact \(q\)-Fibonacci formula for the matching-order domain}{An exact q-Fibonacci formula for the matching-order domain}}\label{F-matching-counts-sub-1}

Let \[
\mathcal B_m=\{g\in\mathbb Z_{\ge1}^m:
g_i\ge g_j\text{ whenever }j\ge i+2\}.
\] Write \[
Q_m(z)=\sum_{\substack{E\subseteq\{1,\ldots,m-1\}\\
                       E\text{ has no consecutive elements}}}
                       z^{\sum_{e\in E}e}.
\] Then \begin{equation}\label{eq:Bq.1}
{\quad
\sum_{g\in\mathcal B_m}z^{g_1+\cdots+g_m}
=\frac{z^m Q_m(z)}{\prod_{j=1}^m(1-z^j)}.
\quad}
\end{equation} The numerator has the equivalent descriptions \begin{equation}\label{eq:Bq.2}
Q_0=Q_1=1,\qquad Q_m=Q_{m-1}+z^{m-1}Q_{m-2},
\end{equation} and \begin{equation}\label{eq:Bq.3}
{\quad
Q_m(z)=\sum_{k=0}^{\lfloor m/2\rfloor}
 z^{k^2}\genfrac{[}{]}{0pt}{}{m-k}{k}_z .
\quad}
\end{equation} The bracket denotes the Gaussian binomial polynomial.

\subsubsection{Proof of the disjoint decomposition, including all ties}\label{F-matching-counts-sub-2}

For \(g\in\mathcal B_m\), the actual strict ascent set \(E=\{e:g_e<g_{e+1}\}\) has no consecutive elements. Swap exactly these adjacent pairs. The resulting order \(\pi_E\) sorts \(g\) in decreasing weak order. No other strict ascent is introduced, because every pair of positions separated by at least two is already ordered by the defining inequalities.

Put \(u_j=g_{\pi_E(j)}-g_{\pi_E(j+1)}\), with the last term in the subtraction defined to be zero. Then \[
u_m\ge1,\qquad u_e\ge1\ (e\in E),\qquad u_j\ge0
\text{ for all other }j,\qquad
\sum_i g_i=\sum_j j u_j.
\] Conversely these conditions reconstruct a unique positive gap vector whose actual strict ascent set is exactly \(E\). A tied pair is never recorded as a strict ascent. Thus the pieces indexed by \(E\) are disjoint, including their tied boundaries. Their generating functions are \(z^{m+\sum E}/\prod_j(1-z^j)\), proving \eqref{eq:Bq.1}.

Separating matchings according to whether they contain \(m-1\) proves \eqref{eq:Bq.2}. For a matching of size \(k\), write its entries as \(e_i=2i-1+t_i\). The integers \(t_i\) satisfy \[
0\le t_1\le\cdots\le t_k\le m-2k,\qquad
\sum e_i=k^2+\sum t_i.
\] The generating polynomial for this rectangle of partitions is \(\genfrac{[}{]}{0pt}{}{m-k}{k}_z\). This proves \eqref{eq:Bq.3}.

\subsubsection{Density and the scope of the count}\label{F-matching-counts-sub-3}

There are \(Q_m(1)=F_{m+1}\) matching permutations, where \(F_1=F_2=1\). Their strict order cones have equal volume and disjoint interiors. Consequently \phantomsection\label{loc:eq:Bq.4}\[
{\operatorname{dens}(\mathcal B_m)=\frac{F_{m+1}}{m!}.}
\] This holds for positive integer cube cutoffs and for symmetric sum cutoffs. For example, the denominator under \(\sum g_j\le H\) is \(\binom{H}{m}\); boundary ties are of lower order.

The universal-order theorem proves that exactly \[
U_m=1+\left\lfloor\frac{m-1}{2}\right\rfloor
    =\left\lceil\frac m2\right\rceil
\] matching order cones are universally safe: the natural order and one even-position adjacent swap. Thus \(U_m/F_{m+1}\) is the fraction of matching orders that are safe at every positive integer point. It is not the ball-parameter density inside \(\mathcal B_m\). Equation \eqref{eq:Bq.1} counts the whole matching domain, including its safe and unsafe parameters.

\subsubsection{The maximal union of universally safe ordinary rank cones}\label{F-matching-counts-sub-4}

The universal-order theorem proves that these are also all the universally safe cones among the entire set of \(m!\) ordinary rankings. Write \(\mathcal U_m\) for their union. The same tie-aware decomposition used above gives \phantomsection\label{loc:eq:Bq.5}\[
{
\sum_{g\in\mathcal U_m}z^{\sum g_j}
=\frac{z^m\left(1+z^2+\cdots+
z^{2\lfloor(m-1)/2\rfloor}\right)}
{\prod_{j=1}^m(1-z^j)},\qquad
\operatorname{dens}(\mathcal U_m)=\frac{\lceil m/2\rceil}{m!}.
}
\] Only the empty ascent set and singleton even ascent sets are allowed. The coefficient of \(z^s\) counts exact total gap \(s=b_1-1\); division by \(1-z\) gives cumulative counts.

This is an optimal classification for guarantees based on one complete ordinary rank cone. It is not the density of all ball parameters. Safe parts of other cones, including the additional safe points in the single-exchange domain, also belong to the full ball locus.

\section{Mixed obstructions on wider tail domains}\label{sec-G-relaxed-tail}

\subsection{Scope and conventions}\label{G-relaxed-tail-sub-1}

We use the complete original periodic predicate of the introduction and its homogeneous counterpart. Topological consequences use \cite[Theorem 1]{LiuLiu2027Recognition}.

Let \(m=n-1\), let \(g=(g_1,\ldots,g_m)\) have positive coordinates, and put \[
b_i=1+\sum_{j=i}^{m}g_j,\qquad b_n=1.
\] The relaxed cone is \[
F_m=\{g>0:g_d\ge\sum_{j=2d+2}^{m}g_j,\quad 1\le d\le m\}.
\] For a periodic ternary word \(D\), set \[
S_i=\sum_{j=1}^{m}g_jD_{i+j},\qquad
 \Delta_i=D_{i-1}+D_{i+n}-(b_1+1)D_i+S_i.
\] The homogeneous condition is \(D_iS_i>0\) at every nonzero center, together with both signs in each relevant window. The literal condition requires both signs in every \(n\)-window and every reversed \(n\)-block of each digit stream \(\max(\Delta_i,0)\), \(\max(-\Delta_i,0)\) to be lexicographically less than \(b=(b_1,\ldots,b_n)\).

For a two-extreme pulse of period \(P\), put \[
G_r=\sum_{\substack{1\le j\le m\\j\equiv r\pmod P}}g_j.
\] The homogeneous pulse at separation \(d\) is dangerous exactly when \(G_0>G_d\) and \(G_0>G_{P-d}\). The exact literal pulse criterion is \[
G_0-G_d\ge c(n,P,d),\qquad
 G_0-G_{P-d}\ge c(n,P,P-d),
\] where \[
c(n,P,d)=1+\mathbf 1_{d=P-1}-\mathbf 1_{P\mid n}
                +\mathbf 1_{n\bmod P=d}.
\] These thresholds are always nonnegative.

\Needspace{5.2\baselineskip}
\subsection{An exact five-dimensional mixed chamber}\label{G-relaxed-tail-sub-2}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{RTM.1}{} Take \(m=5\), \(g=(a,b,c,d,e)\), and \[
D=(-1,1,-1,1,0)
\] periodically. Introduce coordinates \(s,t,U,V,w\) by \begin{equation}\label{eq:RTM.1}
{\quad
 g=(3s+2t+V+w,\quad
     3s+2t+U+V,\quad
     2s+t+U,\quad
     s,\quad
     2s+t+V+w).\quad}
\end{equation} The change of coordinates is unimodular, with determinant \(1\). Its inverse is \phantomsection\label{loc:eq:RTM.2}\[
s=d,\quad t=a-e-d,\quad U=c-2d-t,\quad
 V=b-c-d-t,\quad w=e-b+c-d.
\]

\subsubsection{Homogeneous characterization}\label{G-relaxed-tail-sub-3}

Inside \(F_5\), the word \(D\) is homogeneously dangerous exactly when \begin{equation}\label{eq:RTM.3}
s>0,\qquad t\ge0,\qquad U>0,\qquad V>0,\qquad w>0.
\end{equation} Among these points, \textbf{every two-extreme homogeneous pulse is absent} exactly when \begin{equation}\label{eq:RTM.4}
{w\le s+t+U.}
\end{equation}

\JournalProof{Proof.} Here \(F_5\) has the single nontrivial inequality \(a\ge d+e\), which is \(t\ge0\). The four signed margins of \(D\), in order of its nonzero centers, are \begin{equation}\label{eq:RTM.5}
\begin{aligned}
 M_0&=e-a+b-c=V,\\
 M_1&=e-a+b-d=s+t+U+V,\\
 M_2&=e-a+c-d=U,\\
 M_3&=e-b+c-d=w.
\end{aligned}
\end{equation} Thus \eqref{eq:RTM.3} is necessary and sufficient; all five gaps in \eqref{eq:RTM.1} are then positive. The word has both signs in every length-five window.

For pulses of period 2, \(G_1-G_0=3s+2t+V+2w>0\). For period 3, \(G_2-G_0=b+e-c=3s+2t+2V+w>0\). For period 4, \(G_0=d=s\) and every relevant competing residue is larger. For period 5 and separation 1, \(G_1=a=e+s+t>e=G_0\). For period 5 and separation 2, the condition is \(e>\max(b,c)=b\), since \(b-c=s+t+V>0\). Consequently the only possible pulse is absent exactly when \(e\le b\), which by \eqref{eq:RTM.1} is \eqref{eq:RTM.4}. For \(P>5\), \(G_0=0\), so no strict homogeneous pulse can occur. \qed

\subsubsection{Literal integer characterization}\label{G-relaxed-tail-sub-4}

For positive integer gaps in \(F_5\), the \emph{complete original literal} predicate for this particular word \(D\) holds exactly when \begin{equation}\label{eq:RTM.6}
{s\ge1,\quad t\ge0,\quad U\ge3,\quad V\ge2,\quad w\ge2.}
\end{equation} On this integer chamber, all literal two-extreme pulses are absent exactly when \eqref{eq:RTM.4} holds.

\JournalProof{Proof.} Put \(A=\sum_jg_j=b_1-1\). At the four nonzero centers the signed endpoint contributions \(D_i(D_{i-1}+D_{i+6})\) are \((-1,-2,-2,-1)\). Moreover \(\Delta_i\) has sign opposite to \(D_i\), because \(|S_i|\le A\) while the principal term has magnitude \(A+2\). The first digit bound \(|\Delta_i|\le b_1=A+1\) is therefore equivalent to \phantomsection\label{loc:eq:RTM.7}\[
M_0\ge2,\quad M_1\ge3,\quad M_2\ge3,\quad M_3\ge2.
\] Using \eqref{eq:RTM.5}, these are exactly \eqref{eq:RTM.6}: the second bound is automatic because \(s+t+U+V\ge6\).

The first digit bounds also suffice for the \textbf{full lexicographic} test. At centers 1, 2, 3 the preceding nonzero delta has opposite sign. At center 0 the preceding zero-center delta is \[
\Delta_4=-a+b-c+d=-s-t-w<0,
\] whereas \(\Delta_0>0\). Thus every possible equality \(|\Delta_i|=b_1\) is followed, in the reversed same-sign stream, by digit zero; its second comparison digit is strictly less than \(b_2>0\). Finally \(|\Delta_4|=s+t+w<b_1\), directly from \eqref{eq:RTM.1} and \eqref{eq:RTM.6}. Every reversed block therefore passes.

The pulse exclusions used above are strict in the competing direction. The only remaining case is period 5, separation 2. Its two literal thresholds are both 1, hence it is dangerous exactly when \(e\ge b+1\). The period-6 case has \(G_0=0\) and positive competing residues, so it is impossible. For integer points the pulse-free condition is again exactly \(e\le b\), equivalently \eqref{eq:RTM.4}. \qed

\Needspace{5.2\baselineskip}
\subsection{Exact density and exact generating function}\label{G-relaxed-tail-sub-5}
\JournalAfterHeadingtrue\JournalStatement{Corollary}{RTM.1.cor}{} Let \(\mathcal C_5\) be the real chamber \eqref{eq:RTM.3}-\eqref{eq:RTM.4}, and let \(\mathcal C_5^{\rm lit}\) be its integer refinement \eqref{eq:RTM.6} and \eqref{eq:RTM.4}. The height in the unimodular coordinates is \begin{equation}\label{eq:RTM.8}
H=\sum_jg_j=11s+6t+2U+3V+2w.
\end{equation}

The normalized density of this chamber in the full positive five-gap simplex is \begin{equation}\label{eq:RTM.9}
{
 \mu(\mathcal C_5)
 =\frac1{11\cdot6\cdot2\cdot3\cdot2}
  -\frac1{13\cdot8\cdot4\cdot3\cdot2}
 =\frac{71}{82368}.
 }
\end{equation} This is the density of \textbf{one mixed-word chamber}, not the total dangerous density of \(F_5\) or of the unrestricted parameter cone.

To prove \eqref{eq:RTM.9}, first integrate the positive orthant in \eqref{eq:RTM.8}. Its volume ratio to \(\{g>0:\sum g_j\le1\}\) is \(1/792\). For the excluded part \(w>s+t+U\), write \(w=s+t+U+v\), \(v>0\). The height becomes \(13s+8t+4U+3V+2v\), giving ratio \(1/2496\). The determinant of each coordinate transformation is 1; the simplex factor \(1/5!\) cancels in the ratio. Subtraction gives \eqref{eq:RTM.9}.

The exact height generating function for the literal chamber is \begin{equation}\label{eq:RTM.10}
{
 \sum_{g\in\mathcal C_5^{\rm lit}}z^{\sum_jg_j}
 =
 \frac{z^{27}}
 {(1-z^{11})(1-z^6)(1-z^2)^2(1-z^3)}
 -
 \frac{z^{33}}
 {(1-z^{13})(1-z^8)(1-z^4)(1-z^3)(1-z^2)}.
 }
\end{equation} Indeed shift \(s=1+s'\), \(U=3+U'\), \(V=2+V'\), \(w=2+w'\). The minimum height is 27 and \eqref{eq:RTM.4} becomes \(w'\le2+s'+t+U'\). The excluded points have \(w'=3+s'+t+U'+v\), explaining the shift 33 and modified weights.

For the cutoff \(b_1\le N\), the exact number of points in this chamber is the coefficient of \(z^{N-1}\) in \eqref{eq:RTM.10} divided by \(1-z\). Consequently its natural density among all positive integer gaps with \(b_1\le N\) is \eqref{eq:RTM.9}. The counting function is eventually a quasipolynomial with period dividing 3432 and degree 5.

The unique point of minimum height \emph{within this chamber} is \[
g=(7,8,5,1,6),\qquad b=(28,21,13,8,7,1),
\] with signed margins \((2,6,3,2)\) and exact literal deltas \[
\Delta=(28,-25,28,-28,-3).
\] Every pure pulse is absent. This statement does not claim global minimum height among all possible mixed obstructions.

\Needspace{5.2\baselineskip}
\subsection{Period 5 is the smallest possible mixed homogeneous period}\label{G-relaxed-tail-sub-6}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{RTM.2}{} For arbitrary nonnegative residue weights, any homogeneously dangerous word of period at most 4 forces a dangerous two-extreme pure pulse. Thus the preceding example has the shortest possible period for a homogeneous obstruction with no pure pulse.

\JournalProof{Proof.} A period-2 word containing both signs is itself a pure pulse. For period 3, a word with support 2 is a pure pulse. With support 3, its minority sign is unique, and the inequality at that center gives \(G_0>G_1+G_2\); in particular \(G_0>G_1,G_2\).

For period 4, support 2 again is a pulse. With support 3 there is a unique minority sign. If the opposite site (distance 2) is occupied, that minority center forces \(G_0>G_2\), which gives the antipodal pulse. If the opposite site is zero, it forces \(G_0>G_1+G_3\), which gives a pulse at separation 1. With support 4, a 3:1 sign split similarly forces \(G_0>G_1+G_2+G_3\). A 2:2 sign split is either alternating, hence already a period-2 pulse, or cyclically \(++--\). In the latter case the two plus-center inequalities add to \(2(G_0-G_2)>0\), which gives the antipodal period-4 pulse. All cases are exhausted. \qed

\Needspace{5.2\baselineskip}
\subsection{Pure pulses together with W5 and W7 still do not suffice}\label{G-relaxed-tail-sub-7}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{RTM.3}{} Take \(m=6\), \(n=7\), and \[
g=(17,13,11,5,1,10),\qquad
 D=(-1,1,-1,0,1,0).
\] Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The point lies in the strict interior of \(F_6\), with slack vector \((1,3,11,5,1,10)\).
\item
  The nonzero homogeneous margins of \(D\) are \((1,3,1,3)\).
\item
  No homogeneous two-extreme pure pulse exists.
\item
  Neither \(W_5=(-1,1,-1,1,0)\) nor \(W_7=(-1,1,-1,1,-1,1,0)\) is homogeneously dangerous.
\item
  The complete homogeneous graph has no cycle of period below 6.
\end{enumerate}

For assertion 3, the residues \(G_0,G_1,\ldots\), arranged by period, are

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Period & Residue vector \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 & \((28,29)\) \\
3 & \((21,22,14)\) \\
4 & \((5,18,23,11)\) \\
5 & \((1,27,13,11,5)\) \\
6 & \((10,17,13,11,5,1)\) \\
\end{longtable}
\endgroup

For every separation at least one competing residue is strictly larger than \(G_0\). Periods above 6 have \(G_0=0\). Every nonzero margin of \(W_5,W_7\) is strictly negative. Ordering the margins by coefficient row gives \[
W_5:\ (-20,-24,-18,-6),\qquad
 W_7:\ (-20,-24,-11,-20,-18,-16).
\] All these strict inequalities persist on an open neighborhood of \(g\). For example the coordinate box \(\|g'-g\|_\infty<1/12\) preserves the positive gaps, strict \(F_6\) inequalities, the four dangerous margins, and all stated pulse exclusions. Therefore this is a positive-volume phenomenon, not a wall-only exception.

For a literal integer certificate, scale by 2: \[
\widehat g=(34,26,22,10,2,20),\quad
 \widehat b=(115,81,55,33,23,21,1).
\] The exact deltas for \(D\) are \[
{\Delta=(115,-112,115,20,-110,-28).}
\] The digit equalities at centers 0 and 2 have zero as their next reversed same-sign digit; all other digit bounds are strict. Thus the full literal word predicate holds. Every literal pure pulse is absent, while \(W_5\) and \(W_7\) both fail the literal predicate.

The full homogeneous graph at the unscaled point has 602 states, 1074 edges, 118 productive states, and minimum cycle period 6. The independent verifier also exhaustively checks every ternary word of period 2 through 5. This finite minimum-period verification is an exact certificate for this point, not a theorem about unexamined higher orders.

\subsection{A complete homogeneous minimum-period-ten example}\label{G-relaxed-tail-sub-8}

The strict interior point \[
g=(11,4,10,6,1,3),\qquad
D=(-1,1,0,-1,0,1,-1,0,1,0)
\] has \(F_6\)-slacks \((1,1,10,6,1,3)\). Its nonzero-center margins, in phase order, are \((1,1,5,1,1,5)\), so \(D\) is homogeneously dangerous. The complete six-window graph has 602 states, 1064 edges and 86 productive states, and its minimum cycle period is ten.

This finite minimum-period claim can also be checked without an SCC routine. For each \(2\le p\le9\), enumerate every word in \(\{-1,0,1\}^p\) containing both signs, compute its nonzero-center margins by the displayed convolution, and take the largest minimum margin. The respective maxima are \phantomsection\label{loc:eq:RTM.11}\[
-9,\ -4,\ -1,\ -9,\ -2,\ -2,\ -1,\ -3.
\] All are nonpositive, excluding every shorter homogeneous word. This check even includes words failing the mixed-window condition, so it is a necessary-condition exclusion. The ten-word above supplies the converse.

At three times the gaps, the coefficient vector and carries are \phantomsection\label{loc:eq:RTM.12}\[
\widehat b=(106,73,61,31,13,10,1),\qquad
\Delta=(104,-104,-11,91,30,-104,104,11,-91,-30).
\] Every first digit is strictly below 106 and every seven-window contains both signs. Thus \(D\) is original-admissible at \(3g\). This proves original existence of a ten-word; the minimum original period at \(3g\) is not asserted.

\subsection{General return constraints and an all-order period-seven family}\label{G-relaxed-tail-sub-9}

Let \(m\ge1\), \(g=(g_1,\ldots,g_m)>0\), and \[
F_m=\left\{g:g_d\ge\sum_{j=2d+2}^m g_j\quad(1\le d\le m)\right\}.
\] Empty sums are zero. A periodic word \(D_i\in\{-1,0,1\}\) is called homogeneously dangerous if every \(m\)-window contains both signs and \begin{equation}\label{eq:RTR.1}
D_i\sum_{j=1}^m g_jD_{i+j}>0
 \quad\text{whenever }D_i\ne0.
\end{equation} A pure pulse has one plus and one minus per period. The two cyclic distances between them are called its opposite gaps.

For the literal predicate, put \(n=m+1\), \(A=\sum_jg_j\), \(a=A+1\), and \(b_i=1+\sum_{j=i}^m g_j\), \(b_n=1\). The digit difference is \begin{equation}\label{eq:RTR.2}
\Delta_i=D_{i-1}+D_{i+n}-(a+1)D_i+\sum_{j=1}^m g_jD_{i+j}.
\end{equation} The complete literal predicate additionally imposes the reversed lexicographic digit-block inequalities. The all-order construction below satisfies all first digits strictly, which proves its lex inequalities without a finite-order extrapolation.

\Needspace{5.2\baselineskip}
\subsection{\texorpdfstring{Every pure pulse in \(F_m\) is near-balanced}{Every pure pulse in F\_m is near-balanced}}\label{G-relaxed-tail-sub-10}
\JournalAfterHeadingtrue\JournalStatement{Proposition}{RTR.1}{} If a pure pulse is homogeneously dangerous on \(F_m\), then its opposite gaps are \(q,q\) or \(q,q+1\).

\JournalProof{Proof.} Let \(q\) be the shorter opposite gap and \(P\) the period. At a suitable nonzero center, the first opposite symbol occurs at \(q\); the first same-sign return occurs at \(P\). If \(P\ge2q+2\), the signed convolution there is at most \[
-g_q+\sum_{j\ge2q+2}g_j\le0,
\] contrary to \eqref{eq:RTR.1}. Thus \(2q\le P\le2q+1\). \qed

This proposition only restricts pure pulses. It does not say that every dangerous word is a pure pulse or supplies one.

\subsection{An all-order return-span budget}\label{G-relaxed-tail-sub-11}

Split the cyclic nonzero support into maximal same-sign runs, ignoring the zeros between symbols of the same run. Write \(\ell_i\) for the distance from the first to the last nonzero point of run \(i\), and \(d_i\) for the distance from the last point of run \(i\) to the first point of the next, opposite-sign run.

\JournalStatement{Proposition}{RTR.2}{} Every homogeneously dangerous word on \(F_m\) obeys \begin{equation}\label{eq:RTR.3}
\ell_{i+1}+d_{i+1}\le d_i+1
 \quad\text{for every }i,
 \qquad
 \sum_i\ell_i\le R,
\end{equation} where \(R\) is the number of cyclic sign runs.

\JournalProof{Proof.} At the last point of run \(i\), the first opposite point is at distance \(d_i\), and the first same-sign return is at distance \(d_i+\ell_{i+1}+d_{i+1}\). If this last distance were at least \(2d_i+2\), the same bound as in Proposition~\ref{thm:RTR.1} would make its signed convolution nonpositive. This proves the first inequality; summing it cancels all \(d_i\). \qed

More generally, on the cone \[
g_d\ge\sum_{j\ge2d+k}g_j,\qquad k\ge1,
\] the identical proof gives \phantomsection\label{loc:eq:RTR.4}\[
\ell_{i+1}+d_{i+1}\le d_i+k-1,\qquad
 \sum_i\ell_i\le(k-1)R.
\] At \(k=1\) all spans vanish and all opposite gaps coincide, recovering the homogeneous word rigidity on the smaller doubling-tail cone. For \(k=2\), \eqref{eq:RTR.3} is a necessary budget rather than a complete criterion.

\subsection{A primitive obstruction of minimum period seven}\label{G-relaxed-tail-sub-12}

Set \phantomsection\label{loc:eq:RTR.5}\[
g^0=(9,11,7,1,1,1,6),\qquad
 W_7=(1,-1,1,-1,1,-1,0).
\] The \(F_7\) slacks are \[
(0,4,7,1,1,1,6),
\] and the six nonzero-center margins of \(W_7\), in phase order, are \[
(1,1,1,7,3,1).
\] All pure-pulse tests fail. Moreover an exhaustive integer computation of \begin{equation}\label{eq:RTR.6}
\max_{\substack{D\in\{-1,0,1\}^P\\D\text{ contains both signs}}}
 \ \min_{i:D_i\ne0}D_i\sum_{j=1}^7g^0_jD_{i+j}
\end{equation} gives the following exact table.

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(P\) & words checked & value of \eqref{eq:RTR.6} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 & 2 & \(-10\) \\
3 & 12 & \(-8\) \\
4 & 50 & \(-10\) \\
5 & 180 & \(-8\) \\
6 & 602 & \(-6\) \\
\end{longtable}
\endgroup

Consequently the minimum homogeneous dangerous period is exactly seven. This assertion is stronger than the failure of one proposed period-five template: every ternary word of every smaller possible period has been checked.

An interior integer point that already passes the full literal predicate is \phantomsection\label{loc:eq:RTR.7}\[
G=(37,44,28,4,4,4,24)=4g^0+e_1.
\] Its \(F_7\) slacks are \((1,16,28,4,4,4,24)\); its coefficient vector is \[
b=(146,109,65,37,33,29,25,1).
\] The five maxima in \eqref{eq:RTR.6}, now for \(G\), are \((-41,-33,-41,-33,-24)\). Its literal minimum dangerous period is also seven, and every literal pure pulse fails.

\Needspace{5.2\baselineskip}
\subsection{A strict all-order family with minimum period seven}\label{G-relaxed-tail-sub-13}
\JournalAfterHeadingtrue\JournalStatement{Theorem}{RTR.3}{} For every \(m\ge7\) there is an explicitly given positive integer point in the interior of \(F_m\) such that:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(W_7\) satisfies the complete original literal predicate;
\item
  no homogeneous or literal pure pulse is dangerous;
\item
  the minimum homogeneous and literal dangerous period is exactly seven.
\end{enumerate}

The homogeneous properties hold on a nonempty open cone; every sufficiently large integer dilation of any fixed integral point in that cone also has the stated literal properties. An explicit integer point with all three properties can be chosen on no nontrivial signed-subset-sum wall.

\textbf{Construction.} For \(m=7\) use an empty tail. Otherwise define backwards \[
h_m=1,\qquad
 h_j=1+h_{j+1}+\sum_{k=2j+2}^m h_k
 \quad(8\le j<m).
\] Write \(T=\sum_{j=8}^m h_j\) and \(M=2T+5\). Set \begin{equation}\label{eq:RTR.8}
g_j=Mg^0_j+(T+1)\mathbf1_{\{j=1\}}\quad(1\le j\le7),
 \qquad g_j=h_j\quad(8\le j\le m).
\end{equation}

\textbf{Domain check.} The first \(F_m\) slack is exactly one. The other first seven slacks are at least \(M-T>0\), since the corresponding base slacks are at least one. The tail slacks are positive by construction. The tail is strictly decreasing.

\textbf{Dangerous word.} At any nonzero \(W_7\) center the base margin is at least one. Changing the first coordinate by \(T+1\) and appending a tail of total weight \(T\) changes a signed margin by at most \(2T+1\). Thus every margin in \eqref{eq:RTR.8} is at least \phantomsection\label{loc:eq:RTR.9}\[
M-(2T+1)=4.
\] Every future \(m\)-window contains both signs. At a nonzero center \(\sigma=D_i\), its signed sum \(S=\sigma\sum_jg_jD_{i+j}\) is between 4 and \(A-2\). The endpoint contribution in \eqref{eq:RTR.2} is between \(-2\) and 2, so \[
-(a-1)\le\sigma\Delta_i\le-2.
\] At a zero center, the same two-sign window gives \(\left|\sum_jg_jD_{i+j}\right|\le A-2\), hence \(|\Delta_i|\le A=a-1\). All digit magnitudes are strictly below the first coefficient \(a\), proving all complete lexicographic constraints.

\textbf{No smaller period.} The table \eqref{eq:RTR.6} says that every word of any period 2 through 6 has at least one signed margin at most \(-6\) at the base. The same perturbation bound makes that margin at most \begin{equation}\label{eq:RTR.10}
-6M+2T+1<-2.
\end{equation} It fails the homogeneous test. For the literal test, a necessary first-digit inequality at a nonzero center is \phantomsection\label{loc:eq:RTR.11}\[
\sigma\left(D_{i-1}+D_{i+n}+\sum_jg_jD_{i+j}\right)\ge1.
\] Equation \eqref{eq:RTR.10} makes its left side negative. Words of period one, or words containing only one sign, fail the two-sign window requirement.

\textbf{No pure pulse.} Write \[
R_r(P)=\sum_{\substack{1\le j\le m\\j\equiv r\pmod P}}g_j.
\] For every pure pulse of period \(P\le7\), the finite base checks give \[
\min(R_0-R_d,R_0-R_{P-d})\le-1.
\] After \eqref{eq:RTR.8} this minimum is at most \(-M+2T+1=-4\). For \(P>7\), pair each multiple \(kP\le m\) with the earlier index \((k-1)P+r\), for any fixed \(1\le r<P\). If the earlier index is at most seven, its weight is at least \(M>T\). Otherwise strict decrease of the tail gives the same strict comparison. These disjoint pairings, and any unpaired terms, give \[
R_r(P)>R_0(P)
\] for every relevant \(r\). This includes \(P=m+1\), where \(R_0=0\). A homogeneous pure pulse requires both differences to be positive; a literal pure pulse requires both to exceed specified nonnegative integer thresholds. Both are impossible.

\textbf{Open and generic versions.} All margins used above are strict, so the homogeneous properties persist under sufficiently small perturbations. The literal properties also persist locally because the first digit and obstruction inequalities have strict margins. A concrete integer point avoiding every signed-subset wall is \phantomsection\label{loc:eq:RTR.12}\[
\widehat g_j=4\cdot3^m g_j+3^{m-j}\quad(1\le j\le m).
\] Before multiplication by \(4\cdot3^m\), the added perturbation is \(3^{-j}/4\), of total magnitude less than \(1/8\). It preserves the strict inequalities just proved and the decreasing tail. Subsequent integer scaling only strengthens the strict first-digit estimates. If \(\sum_j\epsilon_j\widehat g_j=0\), with \(\epsilon_j\in\{-1,0,1\}\), the first part of that sum is an integer multiple of \(4\cdot3^m\), whereas the magnitude of the remaining balanced-ternary sum is less than \(3^m/2\). Both must vanish. The highest nonzero ternary digit would dominate all lower ones, so every \(\epsilon_j=0\). \qed

The minimum period in this family is fixed at seven. This is not an unbounded-minimum-period theorem.

\subsection{Why longer one-zero alternating chains do not give new primitives}\label{G-relaxed-tail-sub-14}

For odd \(P\ge3\) let \[
W_P=(1,-1,1,-1,\ldots,1,-1,0),
\] with \(P-1\) nonzero symbols.

\JournalStatement{Theorem}{RTR.4}{} On \(F_m\), if \(W_P\) is homogeneously dangerous and \(P\ge9\), a near-balanced pure pulse of the same period is homogeneously dangerous. In this particular chain family, only periods five and seven can supply an obstruction without any pure pulse.

\JournalProof{Proof.} Fold the weights by period: \[
R_r=\sum_{j\equiv r\pmod P}g_j,\quad d=R_0,\quad a=R_1.
\] Set \(A_h=\sum_{j=1}^h(-1)^jR_j\) and \(T=A_{P-1}\). The nonzero-center signed margins, listed in reverse phase order, are \phantomsection\label{loc:eq:RTR.13}\[
A_{h-1}+A_h-(T-d),\quad1\le h\le P-1.
\] The first and last give \begin{equation}\label{eq:RTR.14}
T<d-a,\qquad T>R_{P-1}-d,
\quad\text{so}\quad a+R_{P-1}<2d.
\end{equation} For \(P\ge5\), all original indices contributing to \(R_0+\sum_{r=4}^{P-1}R_r\) are at least four. Hence the first \(F_m\) inequality implies \begin{equation}\label{eq:RTR.15}
a\ge g_1\ge R_0+\sum_{r=4}^{P-1}R_r.
\end{equation} Combining \eqref{eq:RTR.14} and \eqref{eq:RTR.15} yields \phantomsection\label{loc:eq:RTR.16}\[
\sum_{r=4}^{P-1}R_r+R_{P-1}<d.
\] In particular each \(R_r<d\) for \(4\le r<P\). For \(P\ge9\), the balanced residues \((P-1)/2\) and \((P+1)/2\) both belong to this interval. Their two pure-pulse differences are therefore positive. Also \(P\le m\): otherwise \(d=0\), contradicting \eqref{eq:RTR.14}. Thus this pulse satisfies the two-sign window condition. \qed

This theorem is confined to the displayed chain family. It is not a classification of all dangerous words on \(F_m\); other shapes, including a period-six shape, have independent exact counterexamples.

\subsection{Explicit period-seven chamber}\label{G-relaxed-tail-sub-15}

For \(m=7\), write \(g=(a,b,c,d,e,f,h)\) and \(t=a-d-e-f-h\). The intersection of \(F_7\) with ``\(W_7\) is homogeneously dangerous and every pure pulse is absent'' is exactly \begin{equation}\label{eq:RTR.17}
\begin{aligned}
 &d,e,f>0,\quad t\ge0,\\
 &c>2d+2f+t,\\
 &b>c+t+\max(d+2f,e+2f,2e+f),\\
 &b-c+d-e+f<h\le c,\\
 &a=d+e+f+h+t .
\end{aligned}
\end{equation} Indeed direct substitution gives the six nonzero-center margins in reverse phase order: \[
\begin{aligned}
 &h-b+c-d+e-f,\\
 &c-2d-2f-t,\\
 &b-2d-2f-t,\\
 &b-c-d-2f-t,\\
 &b-c-e-2f-t,\\
 &b-c-2e-f-t.
\end{aligned}
\] The third is redundant once the displayed strict inequalities hold. The only possible dangerous pure pulse is then period seven with opposite gaps three and four, and it occurs precisely when \(h>c\). The condition \(b\ge f+h\) from \(F_7\) follows from \eqref{eq:RTR.17}. The other periods are excluded by the same displayed inequalities and Proposition~\ref{thm:RTR.1}. This chamber statement does not assert that all smaller nonpure words are absent throughout the entire chamber; Theorem~\ref{thm:RTR.3} establishes that stronger minimum-period conclusion on its explicit open subfamily.

\section{The boundary of the local Abel mechanism}\label{sec-H-local-maximality}

\subsection{Comparison with the entire doubled-tail domain}\label{H-local-maximality-sub-1}

Let \(\mathcal M_m=\{g_1\ge\cdots\ge g_m>0\}\), whose mass is \(\gamma_m=1/m!\). This cone is safe by the published nonincreasing-gap theorem. The height weights of \(\mathcal E_m\) are \[
V_j=1+\sum_{i<j/2}V_i,\qquad
\nu_m^E=\prod_{j=1}^mV_j^{-1}.
\] Its safe mass satisfies \(\eta_m\le\nu_m^E\). The recurrence gives \phantomsection\label{loc:eq:Ab.1}\[
V_{2k}=V_{2k-1},\qquad V_{2k+2}-V_{2k}=V_k.
\] Since \(V_{26}=57\ge52\) and \(V_k\ge4\) for \(k\ge13\), induction on the even indices, followed by \(V_{2k-1}=V_{2k}\), proves \(V_j\ge2j\) for \(j\ge25\). Moreover, \[
\frac{\prod_{j=1}^{25}V_j}{25!}=\frac{904212179}{707739648}>1.
\] Therefore \phantomsection\label{loc:eq:Ab.2}\[
{\frac{\gamma_m}{\nu_m^E}
\ge\frac{904212179}{707739648}\,2^{m-25}>1
\quad(m\ge25).}
\] The natural nonincreasing cone thus has greater mass than the entire doubled-tail domain from order \(n=26\) onward. This compares two specified domains, not either of them with the unknown full safe density.

\Needspace{5.2\baselineskip}
\subsection{The exact scope of the local functional test}\label{H-local-maximality-sub-2}
\JournalAfterHeadingtrue\JournalStatement{Proposition}{Ab.1}{} For real weights \(w=(w_1,\ldots,w_L)\), the following are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\sum_{j=1}^Lw_jd_j\ge0\) for every \(d\in\{-1,0,1\}^L\) whose prefix sums are nonnegative.
\item
  \(w_1\ge\cdots\ge w_L\ge0\).
\end{enumerate}

\JournalProof{Proof.} Put \(Q_k=\sum_{j=1}^kd_j\). Abel summation gives \phantomsection\label{loc:eq:Ab.3}\[
\sum_{j=1}^Lw_jd_j
=w_LQ_L+\sum_{k=1}^{L-1}(w_k-w_{k+1})Q_k.
\] Condition 2 makes each term nonnegative. Conversely, a single positive entry at \(L\) gives \(w_L\ge0\). A positive entry at \(j\), a negative entry at \(j+1\), and zeros elsewhere give \(w_j-w_{j+1}\ge0\). These test vectors have nonnegative prefix sums. \qed

For the original augmented weights \((g_1,\ldots,g_m,1)\), the universal local test is exactly \(g_1\ge\cdots\ge g_m\ge1\). This is maximality of this particular functional test; it does not characterize the whole safe locus or force a dangerous word at every point outside the cone.

\subsection{Exact unions with proved safe cones}\label{H-local-maximality-sub-3}

In a strict superincreasing priority cone, membership in \(\mathcal M_m\) forces the natural priority \(1,2,\ldots,m\). This one priority is safe and lies in \(\mathcal E_m\). If \(A_m\) counts safe superincreasing priorities, \phantomsection\label{loc:eq:Ab.4}\[
\operatorname{mass}\bigl(\mathcal M_m\cup
\{\text{safe superincreasing cones}\}\bigr)
=\frac1{m!}+(A_m-1)2^{-m(m-1)/2}.
\] Put \[
\iota_m=\operatorname{mass}(\mathcal M_m\cap\mathcal E_m).
\] The intersection is safe by monotone-gap safety. Its rational polytope is specified by the natural ordering and doubled-tail inequalities. Since \(\mathcal M_m\) meets the safe superincreasing family only inside \(\mathcal E_m\), the union of all three proved safe families has mass \phantomsection\label{loc:eq:Ab.5}\[
\eta_m+\frac1{m!}-\iota_m+
(A_m-B_m)2^{-m(m-1)/2},
\] where \(B_m\) is the exact doubled-tail/superincreasing overlap count. The integral \(\iota_m\) remains an exact specification; no short explicit evaluation is claimed. These are homogeneous density identities, not a new finite-scale partition of all original integer parameters.

\section{The complete quartic coefficient atlas}\label{sec-I-quartic-table}

\subsection{Coefficients}\label{I-quartic-table-sub-1}

The rows of Table~\ref{tab:quartic-atlas} specify the four polynomials in \eqref{eq:QP.5}. An exponent string \(e_1e_2e_3e_4e_5\) means \(w_1^{e_1}w_2^{e_2}w_3^{e_3}w_4^{e_4}w_5^{e_5}\). Read the left block from top to bottom, then the right block.

\begingroup\setlength{\tabcolsep}{.63em}
\begin{longtable}{@{}lrrrr@{\hspace{2.3em}}lrrrr@{}}
\caption{Coefficients of the four quartic potentials, in lexicographic exponent order.}\label{tab:quartic-atlas}\\
\toprule
Exponent & \(S_1\) & \(S_2\) & \(H_1\) & \(H_2\) & Exponent & \(S_1\) & \(S_2\) & \(H_1\) & \(H_2\) \\
\midrule\endfirsthead
\toprule
Exponent & \(S_1\) & \(S_2\) & \(H_1\) & \(H_2\) & Exponent & \(S_1\) & \(S_2\) & \(H_1\) & \(H_2\) \\
\midrule\endhead
\bottomrule\endfoot
\(00002\) & \(0\) & \(-2\) & \(10\) & \(0\) & \(10010\) & \(0\) & \(6\) & \(0\) & \(7\) \\
\(00011\) & \(-1\) & \(-10\) & \(-8\) & \(-5\) & \(10012\) & \(0\) & \(8\) & \(5\) & \(2\) \\
\(00020\) & \(0\) & \(0\) & \(0\) & \(-2\) & \(10021\) & \(0\) & \(3\) & \(0\) & \(0\) \\
\(00022\) & \(-1\) & \(-1\) & \(-13\) & \(-4\) & \(10100\) & \(7\) & \(16\) & \(21\) & \(11\) \\
\(00101\) & \(-1\) & \(0\) & \(0\) & \(0\) & \(10102\) & \(5\) & \(6\) & \(3\) & \(0\) \\
\addlinespace[1.3pt]
\(00110\) & \(0\) & \(0\) & \(0\) & \(0\) & \(10111\) & \(0\) & \(0\) & \(-1\) & \(-8\) \\
\(00112\) & \(0\) & \(0\) & \(-10\) & \(-9\) & \(10120\) & \(0\) & \(1\) & \(0\) & \(6\) \\
\(00121\) & \(0\) & \(-2\) & \(0\) & \(2\) & \(10201\) & \(6\) & \(9\) & \(2\) & \(0\) \\
\(00200\) & \(-3\) & \(0\) & \(0\) & \(-7\) & \(10210\) & \(0\) & \(0\) & \(-5\) & \(0\) \\
\(00202\) & \(-2\) & \(-3\) & \(-16\) & \(-8\) & \(11000\) & \(11\) & \(22\) & \(32\) & \(7\) \\
\addlinespace[1.3pt]
\(00211\) & \(0\) & \(0\) & \(-1\) & \(-2\) & \(11002\) & \(3\) & \(0\) & \(-1\) & \(0\) \\
\(00220\) & \(0\) & \(0\) & \(0\) & \(0\) & \(11011\) & \(-2\) & \(-4\) & \(0\) & \(0\) \\
\(01001\) & \(-4\) & \(-5\) & \(-14\) & \(-2\) & \(11020\) & \(-1\) & \(0\) & \(0\) & \(8\) \\
\(01010\) & \(3\) & \(7\) & \(0\) & \(7\) & \(11101\) & \(0\) & \(0\) & \(0\) & \(0\) \\
\(01012\) & \(1\) & \(4\) & \(0\) & \(0\) & \(11110\) & \(1\) & \(9\) & \(4\) & \(14\) \\
\addlinespace[1.3pt]
\(01021\) & \(0\) & \(0\) & \(6\) & \(0\) & \(11200\) & \(0\) & \(0\) & \(0\) & \(0\) \\
\(01100\) & \(6\) & \(10\) & \(-1\) & \(0\) & \(12001\) & \(-1\) & \(-4\) & \(0\) & \(0\) \\
\(01102\) & \(1\) & \(1\) & \(2\) & \(1\) & \(12010\) & \(2\) & \(2\) & \(6\) & \(3\) \\
\(01111\) & \(-1\) & \(-2\) & \(0\) & \(1\) & \(12100\) & \(0\) & \(0\) & \(3\) & \(4\) \\
\(01120\) & \(0\) & \(1\) & \(0\) & \(0\) & \(20000\) & \(0\) & \(10\) & \(-1\) & \(0\) \\
\addlinespace[1.3pt]
\(01201\) & \(1\) & \(4\) & \(6\) & \(0\) & \(20002\) & \(0\) & \(0\) & \(2\) & \(0\) \\
\(01210\) & \(0\) & \(0\) & \(9\) & \(1\) & \(20011\) & \(0\) & \(1\) & \(1\) & \(0\) \\
\(02000\) & \(-4\) & \(-2\) & \(-6\) & \(-8\) & \(20020\) & \(0\) & \(-5\) & \(0\) & \(-3\) \\
\(02002\) & \(3\) & \(2\) & \(7\) & \(0\) & \(20101\) & \(-2\) & \(-1\) & \(-4\) & \(-5\) \\
\(02011\) & \(-2\) & \(0\) & \(0\) & \(-1\) & \(20110\) & \(0\) & \(0\) & \(0\) & \(0\) \\
\addlinespace[1.3pt]
\(02020\) & \(0\) & \(0\) & \(-9\) & \(-1\) & \(20200\) & \(-1\) & \(-7\) & \(-25\) & \(-5\) \\
\(02101\) & \(0\) & \(-2\) & \(-7\) & \(-5\) & \(21001\) & \(0\) & \(-1\) & \(-5\) & \(0\) \\
\(02110\) & \(0\) & \(0\) & \(0\) & \(0\) & \(21010\) & \(0\) & \(0\) & \(2\) & \(0\) \\
\(02200\) & \(-2\) & \(0\) & \(0\) & \(0\) & \(21100\) & \(-8\) & \(-5\) & \(-5\) & \(0\) \\
\(10001\) & \(-3\) & \(-2\) & \(1\) & \(-2\) & \(22000\) & \(-6\) & \(-5\) & \(-12\) & \(-3\) \\
\end{longtable}\endgroup

\section{Completeness of the six- and seven-letter classifications}\label{sec-J-historical-completeness}

\subsection{Statement and the nineteen sets}\label{J-historical-completeness-sub-1}

Let \(g=(x,y,z,t,u)\in\mathbb Z_{\ge0}^5\), and put \(B_h=1+\sum_{j=h}^{5}g_j\) for \(1\le h\le6\). For a periodic word \(D\in\{-1,0,1\}^{\mathbb Z}\), set

\[
\Delta_i=D_{i-1}+D_{i+6}-(B_1+1)D_i+
             \sum_{j=1}^{5}g_jD_{i+j}.
\]

The word is \emph{original-admissible} if every six-window contains both signs and, at every phase, both nonnegative streams \((\Delta_i)_+\) and \((-\Delta_i)_+\) satisfy the strict reversed lexicographic comparison with \((B_1,\ldots,B_6)\). Equality through the sixth digit is forbidden.

Define \(N=\bigcup_{j=1}^{19}N_j\) by this table. Conditions within a row are conjoined. All integer inequalities retain their equality faces.

\begin{longtable}{@{}c >{\raggedright\arraybackslash}p{.83\linewidth}@{}}
\caption{The nineteen regions for six letters}\label{tab:six-regions}\\
\toprule Region & Defining inequalities\\ \midrule \endfirsthead
\toprule Region & Defining inequalities\\ \midrule \endhead \bottomrule \endlastfoot
\(N_1\) & \(y+t\ge1+x+z+u\) \\
\(N_2\) & \(t\ge y+2\) \\
\(N_3\) & \(z\ge1+y+u\),\allowbreak\ \(z\ge x+t\) \\
\(N_4\) & \(u\ge x+2\),\allowbreak\ \(u\ge t+2\) \\
\(N_5\) & \(u\ge y+1\),\allowbreak\ \(u\ge z+1\) \\
\(N_6\) & \(z\ge t+2\),\allowbreak\ \(u\ge1+x+t\) \\
\(N_7\) & \(y+u\ge2+x+t\),\allowbreak\ \(z\ge1+y+t\) \\
\(N_8\) & \(z\ge u+1\),\allowbreak\ \(x+t=0\),\allowbreak\ \(z\ge y\) \\
\(N_9\) & \(z+u\ge3+x+t\),\allowbreak\ \(y+u\ge3+x+t\),\allowbreak\ \(y+u\ge2+x+z\),\allowbreak\ \(z+u\ge2+y+t\) \\
\(N_{10}\) & \(t+u\ge x+2\),\allowbreak\ \(u\ge2+z+t\),\allowbreak\ \(x+u\ge y\) \\
\(N_{11}\) & \(u\ge2+z+t\),\allowbreak\ \(t+u\ge x+1\),\allowbreak\ \(u\ge y\) \\
\(N_{12}\) & \(t+u\ge x+3\),\allowbreak\ \(y\ge3+x+u\),\allowbreak\ \(u\ge3+z+t\),\allowbreak\ \(x+z+u\ge1+y+t\) \\
\(N_{13}\) & \(t+u\ge2+x+y\),\allowbreak\ \(t+u\ge1+y+z\),\allowbreak\ \(x+u\ge1+z+t\),\allowbreak\ \(x+u\ge y+z\) \\
\(N_{14}\) & \(t+u\ge1+x+y\),\allowbreak\ \(t+u\ge1+y+z\),\allowbreak\ \(x+u\ge1+z+t\),\allowbreak\ \(u\ge y+z\) \\
\(N_{15}\) & \(u\ge1+x+t\),\allowbreak\ \(z\ge1+x+t\),\allowbreak\ \(z\ge1+y\) \\
\(N_{16}\) & \(y+t=0\) \\
\(N_{17}\) & \(z+u\ge x+2\),\allowbreak\ \(u\ge2+y+t\),\allowbreak\ \(y+u\ge z+1\) \\
\(N_{18}\) & \(z=0\) \\
\(N_{19}\) & \(u\ge y+z\),\allowbreak\ \(x\ge z+t\) \\
\end{longtable}

\JournalStatement{Lemma}{HC.1}{unbounded integer complement} If \(g\notin N\), no original-admissible periodic word exists.

This is a computer-assisted arithmetic lemma about a displayed finite graph and an integer linear formula. No geometric ball or sphere theorem is needed for its proof.

\subsection{The explicitly guarded necessary graph}\label{J-historical-completeness-sub-2}

Write \(E_i=D_i+1\in\{0,1,2\}\). At a center with \(E_i=0\), the positive difference digit is

\[
c_i=E_{i-1}+E_{i+6}+\sum_{j=1}^{5}g_jE_{i+j}\ge0,
\]

and the negative digit is zero. At a center with \(E_i=2\), replace \(E\) by \(2-E\) in this formula, giving \(c_i=-\Delta_i\ge0\). At a center with \(E_i=1\), replace both digits by zero. The resulting streams are coordinatewise no larger than the original streams.

Lowering preserves finite readability. From high letter \(h\), a digit below \(B_h\) resets to \(1\), while equality advances to \(h+1\) if \(h<6\). Since \(B_h\) is nonincreasing, if \(d\) is legal from \(h'\), \(0\le e\le d\), and \(h\le h'\), then \(e\) is legal from \(h\) and its resulting letter is no larger. The case without a strict reset forces \(e=d=B_h=B_{h'}\); the asserted order of the resulting letters follows. Induction gives readability of every lowered finite block from initial letter \(1\).

Let \(\mathcal W\) consist of the seven-tuples \(w=(w_0,\ldots,w_6)\in\{0,1,2\}^7\) whose first and last six-tuples both contain \(0\) and \(2\). If \(w_0\in\{0,2\}\), let \(\ell(w)\) be its initial constant-run length; if \(w_0=1\), put \(\ell(w)=1\). Use states

\[
\mathcal V=\{(w,h):w\in\mathcal W, 1\le h\le\ell(w)\}.
\]

The mark is the high letter before reading the active clipped digit. It is at most \(\ell(w)\): a previously read center of the other extreme, or a middle center, gives this stream zero and resets its mark to \(1\); each successive equal center increases the mark by at most one. The reset lies within the recorded window because every six-window contains both extrema.

From \(w=(e_1,\ldots,e_7)\), choose \(e_0\in\{0,1,2\}\) and put \(w'=(e_0,\ldots,e_6)\in\mathcal W\). Edges read toward decreasing phases. For \(e_1=1\), use an unconditional edge to \((w',1)\). Otherwise put \(s_j=e_j\) for \(e_1=0\), and \(s_j=2-e_j\) for \(e_1=2\), and set

\[
c=s_0+s_7+\sum_{j=1}^{5}g_js_{j+1}.
\]

The edges are as follows; a target outside \(\mathcal V\) is discarded.

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}lcl@{}}
\toprule\noalign{}
Condition & New mark & Guard \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(e_0=e_1\) & \(1\) & \(c\le B_h-1\) \\
\(e_0=e_1, h<6\) & \(h+1\) & \(c\le B_h\) \\
\(e_0\ne e_1, h<6\) & \(1\) & \(c\le B_h\) \\
\(e_0\ne e_1, h=6\) & \(1\) & \(c\le B_h-1\) \\
\end{longtable}
\endgroup

The second row deliberately permits an additional advance on a strict digit. It can add spurious paths, but removes no path arising from an original word. Original-admissibility supplies arbitrarily long paths at the same \(g\). A repeated vertex gives a cycle. Thus

\begin{equation}\label{eq:HC.1}
\text{an original-admissible word at }g
\quad\Longrightarrow\quad
\text{a directed cycle in this guarded graph at }g.
\end{equation}

No converse for this relaxed graph is asserted or used.

\subsection{The complete integer formula}\label{J-historical-completeness-sub-3}

Every guard is an affine integer inequality \(r_0+r_1x+r_2y+r_3z+r_4t+r_5u\ge0\). Enumerating the definitions gives 1,682 windows, 2,222 marked vertices, 7,622 guarded edges, and 992 different guard rows.

Let \(S(g)\) mean \(g\ge0\) and \(g\notin N\). Discard a guard only when the exact integer formula \(S(g)\land\operatorname{Guard}_e(g)\) is unsatisfiable; 824 individually feasible guards remain. Delete edges between distinct strongly connected components of the remaining union graph. This leaves 1,102 vertices with cyclic edges and 2,636 edges. Both deletions preserve every cycle at every single parameter in \(S\).

For every remaining vertex \(v\), introduce a Boolean \(b_v\). The final formula is

\begin{equation}\label{eq:HC.2}
\exists g\in\mathbb Z_{\ge0}^5\ \exists(b_v)_v:\quad
 S(g)\land\bigvee_v b_v\land
 \bigwedge_v\left[b_v\Longrightarrow
  \bigvee_{e:v\to w}\bigl(\operatorname{Guard}_e(g)\land b_w\bigr)\right].
\end{equation}

After its variables are declared, this is a quantifier-free linear integer arithmetic satisfiability instance. No numerical bound on \(g\) is imposed. One common \(g\) appears in every guard. Formula \eqref{eq:HC.2} is satisfiable exactly when a cycle exists outside \(N\): a cycle selects its vertices, and a nonempty selected finite set with a selected enabled successor at every vertex contains a cycle.

Formula \eqref{eq:HC.2}, constructed from the nineteen row arrays and the guarded graph above, is unsatisfiable according to Z3 4.13.3.0. This finite symbolic calculation, together with \eqref{eq:HC.1}, gives Lemma~\ref{thm:HC.1} relative to the solver. The UNSAT decision is part of the computational trust base; no separately checked UNSAT proof object is available.

\subsection{\texorpdfstring{Restriction to the strict order \(21534\)}{Restriction to the strict order 21534}}\label{J-historical-completeness-sub-4}

Substitute

\[
(x,y,z,t,u)=(b+c+d+e, a+b+c+d+e, d+e, e, c+d+e),
\qquad a,b,c,d,e\in\mathbb Z_{>0}.
\]

Only four historical sets survive. With \(L=c+d+e, U=c+2d+e\), they become

\[
\begin{array}{ll}
A_{\rm r}:&a\ge U+1,\\
B_{\rm r}:&d\ge a+b+2,\\
C_{\rm r}:&e\ge b+2, c\ge e+2, a\le L,\\
D_{\rm r}:&e\ge b+3, c\ge e+3, L+3\le a\le U-1.
\end{array}
\]

These are the regions \(N_1,N_9,N_{10},N_{12}\). Their transformed guards, all required to be nonnegative, are

\[
\begin{array}{c|l}
A_{\rm r}&a-c-2d-e-1\\
B_{\rm r}&d-b-3, a+c+d-3, a+c-2, d-a-b-2\\
C_{\rm r}&e-b-2, c-e-2, c+d+e-a\\
D_{\rm r}&e-b-3, a-c-d-e-3, c-e-3, c+2d+e-a-1.
\end{array}
\]

For \(B_{\rm r}\), the last inequality implies the first using \(a\ge1\); the middle two are automatic. Each other historical set contains a strictly negative transformed row. Lemma~\ref{thm:HC.1} now excludes every original dangerous word outside the four branches. The reverse implication follows from the four explicit original words and their complete carry comparisons in the main arithmetic section. The exhaustion therefore needs no additional unpublished topological hypothesis.

The separate exclusion of periods three and four, and the marked phase argument on \(D_{\rm r}\), give the minimum-period labels. The 19-set computation proves exhaustion, not those minimum-period or whole-language conclusions.

\subsection{Full original witnesses for all nineteen sets}\label{J-historical-completeness-sub-5}

The encoded words in the next table use \(E=D+1\). Every six-window contains \(0\) and \(2\); the word on row \(j\) is original-admissible throughout \(N_j\).

\begingroup\renewcommand{\LTcaptype}{journaldata}
\begin{longtable}[]{@{}cl@{}}
\toprule\noalign{}
Set & Encoded word \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(N_{1}\) & \(\mathtt{02}\) \\
\(N_{2}\) & \(\mathtt{0121}\) \\
\(N_{3}\) & \(\mathtt{012}\) \\
\(N_{4}\) & \(\mathtt{01112}\) \\
\(N_{5}\) & \(\mathtt{01121}\) \\
\(N_{6}\) & \(\mathtt{01102112}\) \\
\(N_{7}\) & \(\mathtt{01202102}\) \\
\(N_{8}\) & \(\mathtt{011012}\) \\
\(N_{9}\) & \(\mathtt{01202}\) \\
\(N_{10}\) & \(\mathtt{00211}\) \\
\(N_{11}\) & \(\mathtt{00211}\) \\
\(N_{12}\) & \(\mathtt{0020201122020211}\) \\
\(N_{13}\) & \(\mathtt{00122}\) \\
\(N_{14}\) & \(\mathtt{00122}\) \\
\(N_{15}\) & \(\mathtt{01102102112012}\) \\
\(N_{16}\) & \(\mathtt{010121}\) \\
\(N_{17}\) & \(\mathtt{01021}\) \\
\(N_{18}\) & \(\mathtt{011211}\) \\
\(N_{19}\) & \(\mathtt{001221}\) \\
\end{longtable}
\endgroup

Here is the complete finite test used for sufficiency, also used below for seven letters. For \(n\) letters, put \(m=n-1\), \(B_k=1+\sum_{j=k}^{m}g_j\), and, for a displayed encoded period \(E\), form the affine integer rows \begin{equation}\label{eq:HC.3}
\Delta_i=E_{i-1}+E_{i+n}-2E_i+
             \sum_{j=1}^{m}(E_{i+j}-E_i)g_j.
\end{equation} For each phase \(i\), sign \(\varepsilon\in\{-1,1\}\), and \(0\le k\le n-1\), intersect the region with \begin{equation}\label{eq:HC.4}
\varepsilon\Delta_{i-j}=B_{j+1}\quad(0\le j<k),\qquad
\begin{cases}
\varepsilon\Delta_{i-k}\ge B_{k+1}+1,&k<n-1,\\
\varepsilon\Delta_{i-k}\ge B_n,&k=n-1.
\end{cases}
\end{equation} All variables \(g_j\) remain nonnegative integers without an upper bound. These intersections describe exactly the forbidden lexicographic prefixes: before the last position a larger digit is forbidden, and at the last position equality is forbidden as well. Since every \(B_k\ge1\), replacing the positive-part digit by the signed difference in these comparisons is equivalent.

For the nineteen displayed words, ISL finds all 1,428 integer intersections \eqref{eq:HC.4} empty, using the region inequalities and differences \eqref{eq:HC.3}. This argument for sufficiency does not use the clipped necessary graph. Together with Lemma~\ref{thm:HC.1} it gives \phantomsection\label{loc:eq:HC.5}\[
{\mathcal L_{\rm raw}(g)\ne\varnothing
       \quad\Longleftrightarrow\quad g\in\bigcup_{j=1}^{19}N_j.}
\] ISL exact integer emptiness is included in the computational trust boundary. The statement is arithmetic; the published intrinsic recognition theorem supplies the geometric interpretation.

\subsection{The fifty-six seven-letter sets}\label{J-historical-completeness-sub-6}

For seven letters write \(x_j=g_{j+1}\) for \(0\le j\le5\), so \(x\in\mathbb Z_{\ge0}^6\). Let \(N^{(7)}_a\) be the set cut out by all inequalities in row \(a\) below. There are 56 regions and 195 inequalities. The word in each row uses \(E=D+1\).

\JournalStatement{Lemma}{HC.2}{seven-letter arithmetic completeness} For all nonnegative integer six-gap vectors, \phantomsection\label{loc:eq:HC.6}\[
{\mathcal L_{\rm raw}(g)\ne\varnothing
       \quad\Longleftrightarrow\quad
       x\in\bigcup_{a=1}^{56}N^{(7)}_a.}
\]

For sufficiency, every seven-window of every displayed period contains both extrema. Formula \eqref{eq:HC.3}, with \(n=7\), gives the full original difference digits. All 7,420 forbidden-prefix intersections \eqref{eq:HC.4} are empty in exact integer arithmetic. This verifies every sign, phase and possible saturation depth throughout each unbounded region.

For necessity, repeat the clipped necessary-graph construction of Section~\ref{J-historical-completeness-sub-2} with seven letters. The states now use eight-symbol windows, each of whose seven-symbol subwindows contains both extrema, and the initial-run mark. There are 5,544 windows, 7,350 marked vertices, 3,198 distinct affine guards and 26,100 guarded edges. The same lowering and marking proof gives an original word a cycle in this graph. Reversing all edges gives the same cycle-existence condition.

Replace \(S(g)\) in \eqref{eq:HC.2} by nonnegativity and exclusion of all 56 sets. Retain all 26,100 edges, with no guard pruning or SCC reduction. For these common parameters Z3 4.13.3.0 finds the integer formula unsatisfiable. ISL 0.27 gives the 7,420 empty intersections used in the converse. The same 56 regions enter the density and slice formulas.

The necessity calculation relies on Z3 and the sufficiency calculation on ISL; neither decision has a separately verified solver proof object. The geometric interpretation is confined to the published intrinsic recognition theorem, not ambient ballness or boundary-sphere topology.

\subsubsection{The seven-letter regions}\label{J-historical-completeness-sub-7}

Write \(x_I=\sum_{i\in I}x_i\), concatenating the indices; thus \(x_{135}=x_1+x_3+x_5\). In Table~\ref{tab:seven-regions} the inequalities in each row hold simultaneously, including equality. The middle column gives a period in the alphabet \(E=D+1\).

\begin{longtable}{@{}r l >{\raggedright\arraybackslash}p{.52\linewidth}@{}}
\caption{Seven-letter regions and a witnessing period in each}\label{tab:seven-regions}\\
\toprule Region & Period & Defining inequalities\\ \midrule \endfirsthead
\toprule Region & Period & Defining inequalities\\ \midrule \endhead \bottomrule \endlastfoot
1 & \(\mathtt{02}\) & \(x_{135}\ge x_{024}+3\) \\
2 & \(\mathtt{0121}\) & \(x_{3}\ge x_{15}+1\) \\
3 & \(\mathtt{011211}\) & \(x_{5}\ge x_{2}+1\) \\
4 & \(\mathtt{0110121}\) & \(0\ge x_{14}\) \\
5 & \(\mathtt{0011211}\) & \(0\ge x_{23}\) \\
6 & \(\mathtt{012}\) & \(x_{25}\ge x_{03}+2\),\allowbreak\ \(x_{25}\ge x_{14}+2\) \\
7 & \(\mathtt{01121}\) & \(x_{4}\ge x_{1}+2\),\allowbreak\ \(x_{4}\ge x_{2}+1\) \\
8 & \(\mathtt{01112}\) & \(x_{4}\ge x_{3}+2\),\allowbreak\ \(x_{4}\ge x_{05}+1\) \\
9 & \(\mathtt{011121}\) & \(x_{5}\ge x_{1}+1\),\allowbreak\ \(x_{5}\ge x_{3}+1\) \\
10 & \(\mathtt{001221}\) & \(x_{45}\ge x_{12}\),\allowbreak\ \(x_{5}\ge x_{23}\) \\
11 & \(\mathtt{011112}\) & \(x_{5}\ge x_{0}+2\),\allowbreak\ \(x_{5}\ge x_{4}+2\) \\
12 & \(\mathtt{001221}\) & \(x_{45}\ge x_{12}+1\),\allowbreak\ \(x_{05}\ge x_{23}\) \\
13 & \(\mathtt{01102112}\) & \(x_{2}\ge x_{3}+3\),\allowbreak\ \(x_{4}\ge x_{03}+1\) \\
14 & \(\mathtt{01021}\) & \(x_{4}\ge x_{13}+3\),\allowbreak\ \(x_{24}\ge x_{05}+1\),\allowbreak\ \(x_{14}\ge x_{2}\) \\
15 & \(\mathtt{00211}\) & \(x_{45}\ge x_{1}+2\),\allowbreak\ \(x_{4}\ge x_{23}+2\),\allowbreak\ \(x_{34}\ge x_{05}\) \\
16 & \(\mathtt{01012}\) & \(x_{24}\ge x_{1}+2\),\allowbreak\ \(x_{4}\ge x_{025}+1\),\allowbreak\ \(x_{14}\ge x_{3}+1\) \\
17 & \(\mathtt{00211}\) & \(x_{4}\ge x_{23}+2\),\allowbreak\ \(x_{045}\ge x_{1}+2\),\allowbreak\ \(x_{34}\ge x_{05}+1\) \\
18 & \(\mathtt{002111}\) & \(x_{45}\ge x_{0}+2\),\allowbreak\ \(x_{5}\ge x_{34}+2\),\allowbreak\ \(x_{05}\ge x_{1}\) \\
19 & \(\mathtt{011012}\) & \(x_{5}\ge x_{03}+2\),\allowbreak\ \(x_{25}\ge x_{4}+2\),\allowbreak\ \(x_{25}\ge x_{1}+1\) \\
20 & \(\mathtt{011021}\) & \(x_{25}\ge x_{0}+2\),\allowbreak\ \(x_{5}\ge x_{14}+2\),\allowbreak\ \(x_{25}\ge x_{3}+1\) \\
21 & \(\mathtt{0012111}\) & \(x_{5}\ge x_{1}\),\allowbreak\ \(0\ge x_{34}\),\allowbreak\ \(x_{0}\ge x_{2}\) \\
22 & \(\mathtt{0111012}\) & \(x_{3}\ge x_{5}+1\),\allowbreak\ \(0\ge x_{04}\),\allowbreak\ \(x_{2}\ge x_{1}\) \\
23 & \(\mathtt{0101112}\) & \(x_{1}\ge x_{5}+1\),\allowbreak\ \(0\ge x_{02}\),\allowbreak\ \(x_{4}\ge x_{3}\) \\
24 & \(\mathtt{01202102}\) & \(x_{25}\ge x_{13}+3\),\allowbreak\ \(x_{14}\ge x_{035}+1\) \\
25 & \(\mathtt{0120121021}\) & \(x_{25}\ge x_{04}+1\),\allowbreak\ \(x_{3}\ge x_{14}+1\),\allowbreak\ \(x_{2}\ge x_{14}\) \\
26 & \(\mathtt{01202}\) & \(x_{24}\ge x_{13}+3\),\allowbreak\ \(x_{24}\ge x_{035}+2\),\allowbreak\ \(x_{14}\ge x_{035}+1\),\allowbreak\ \(x_{14}\ge x_{025}\) \\
27 & \(\mathtt{00122}\) & \(x_{45}\ge x_{12}+2\),\allowbreak\ \(x_{34}\ge x_{12}+2\),\allowbreak\ \(x_{045}\ge x_{23}+2\),\allowbreak\ \(x_{34}\ge x_{015}+1\) \\
28 & \(\mathtt{00122}\) & \(x_{34}\ge x_{015}+2\),\allowbreak\ \(x_{34}\ge x_{12}+2\),\allowbreak\ \(x_{045}\ge x_{12}+2\),\allowbreak\ \(x_{045}\ge x_{23}+2\) \\
29 & \(\mathtt{012021}\) & \(x_{25}\ge x_{04}+3\),\allowbreak\ \(x_{15}\ge x_{03}+2\),\allowbreak\ \(x_{35}\ge x_{14}+2\),\allowbreak\ \(x_{25}\ge x_{13}+1\) \\
30 & \(\mathtt{0010112}\) & \(x_{2}\ge x_{5}+1\),\allowbreak\ \(0\ge x_{013}\),\allowbreak\ \(x_{34}\ge x_{2}\),\allowbreak\ \(x_{15}+1\ge x_{4}\) \\
31 & \(\mathtt{0111202}\) & \(x_{4}\ge x_{05}+1\),\allowbreak\ \(x_{1}\ge x_{05}+1\),\allowbreak\ \(x_{4}\ge x_{35}+1\),\allowbreak\ \(x_{1}\ge x_{02}\) \\
32 & \(\mathtt{011201121}\) & \(x_{4}\ge x_{2}+2\),\allowbreak\ \(x_{3}\ge x_{2}+2\),\allowbreak\ \(x_{3}\ge x_{05}+1\),\allowbreak\ \(x_{4}\ge x_{15}+1\) \\
33 & \(\mathtt{0021022012}\) & \(x_{25}\ge x_{034}+1\),\allowbreak\ \(x_{03}\ge x_{145}+1\),\allowbreak\ \(x_{25}\ge x_{014}\) \\
34 & \(\mathtt{010211012}\) & \(x_{3}\ge x_{02}+2\),\allowbreak\ \(x_{4}\ge x_{25}+2\),\allowbreak\ \(x_{15}\ge x_{2}+2\),\allowbreak\ \(x_{24}\ge x_{15}+1\),\allowbreak\ \(x_{3}\ge x_{05}\) \\
35 & \(\mathtt{0111102012}\) & \(x_{2}\ge x_{03}+2\),\allowbreak\ \(x_{2}\ge x_{1}+2\),\allowbreak\ \(x_{14}\ge x_{03}+1\),\allowbreak\ \(x_{4}\ge x_{5}+1\),\allowbreak\ \(0\ge x_{05}\) \\
36 & \(\mathtt{0110211102}\) & \(x_{4}\ge x_{03}+2\),\allowbreak\ \(x_{4}\ge x_{35}+2\),\allowbreak\ \(x_{2}\ge x_{3}+2\),\allowbreak\ \(x_{14}\ge x_{05}+1\),\allowbreak\ \(x_{4}\ge x_{05}\) \\
37 & \(\mathtt{0021111022}\) & \(x_{5}\ge x_{0}+2\),\allowbreak\ \(x_{03}\ge x_{12}+2\),\allowbreak\ \(x_{2}\ge x_{01}+1\),\allowbreak\ \(x_{23}\ge x_{014}+1\),\allowbreak\ \(x_{5}\ge x_{4}+1\),\allowbreak\ \(x_{0}\ge x_{1}+1\) \\
38 & \(\mathtt{0012110122}\) & \(x_{3}\ge x_{01}+2\),\allowbreak\ \(x_{4}\ge x_{1}+2\),\allowbreak\ \(x_{45}\ge x_{2}+2\),\allowbreak\ \(x_{05}\ge x_{2}+2\),\allowbreak\ \(x_{04}\ge x_{12}+1\) \\
39 & \(\mathtt{011110211112}\) & \(x_{4}\ge x_{5}+2\),\allowbreak\ \(0\ge x_{05}\) \\
40 & \(\mathtt{0102111021201112}\) & \(x_{3}\ge x_{02}+1\),\allowbreak\ \(x_{4}\ge x_{05}+1\),\allowbreak\ \(x_{4}\ge x_{3}+1\),\allowbreak\ \(x_{1}\ge x_{2}+1\) \\
41 & \(\mathtt{01112102111012}\) & \(x_{5}\ge x_{3}+3\),\allowbreak\ \(x_{4}\ge x_{0}+2\),\allowbreak\ \(x_{2}\ge x_{1}+2\) \\
42 & \(\mathtt{00212002201022}\) & \(x_{145}\ge x_{23}+3\),\allowbreak\ \(x_{035}\ge x_{12}+3\),\allowbreak\ \(x_{045}\ge x_{13}+3\),\allowbreak\ \(x_{24}\ge x_{015}+2\),\allowbreak\ \(x_{23}\ge x_{014}+2\),\allowbreak\ \(x_{34}\ge x_{025}+2\) \\
43 & \(\mathtt{002102101112}\) & \(x_{5}\ge x_{1}+3\),\allowbreak\ \(x_{2}\ge x_{0}+2\),\allowbreak\ \(x_{2}\ge x_{14}+2\),\allowbreak\ \(x_{45}\ge x_{3}+2\),\allowbreak\ \(x_{25}\ge x_{014}+1\),\allowbreak\ \(x_{25}\ge x_{03}+1\),\allowbreak\ \(x_{03}\ge x_{14}+1\) \\
44 & \(\mathtt{00211102201112}\) & \(x_{45}\ge x_{3}+3\),\allowbreak\ \(x_{05}\ge x_{1}+3\),\allowbreak\ \(x_{2}\ge x_{01}+2\),\allowbreak\ \(x_{4}\ge x_{05}+2\) \\
45 & \(\mathtt{01021120201112}\) & \(x_{24}\ge x_{35}+2\),\allowbreak\ \(x_{1}\ge x_{05}+1\),\allowbreak\ \(x_{4}\ge x_{3}+1\),\allowbreak\ \(x_{1}\ge x_{25}+1\),\allowbreak\ \(x_{3}\ge x_{02}\),\allowbreak\ \(x_{4}\ge x_{035}\),\allowbreak\ \(x_{1}\ge x_{02}\) \\
46 & \(\mathtt{01112012111021}\) & \(x_{5}\ge x_{1}+3\),\allowbreak\ \(x_{2}\ge x_{0}+2\),\allowbreak\ \(x_{4}\ge x_{3}+2\) \\
47 & \(\mathtt{012020210202}\) & \(x_{24}\ge x_{135}+2\),\allowbreak\ \(x_{24}\ge x_{035}+1\),\allowbreak\ \(x_{14}\ge x_{025}+1\),\allowbreak\ \(x_{14}\ge x_{035}+1\),\allowbreak\ \(x_{13}\ge x_{025}\) \\
48 & \(\mathtt{010120201112}\) & \(x_{4}\ge x_{05}+2\),\allowbreak\ \(x_{1}\ge x_{05}+1\),\allowbreak\ \(x_{24}\ge x_{13}+1\),\allowbreak\ \(x_{4}\ge x_{025}\),\allowbreak\ \(x_{1}\ge x_{02}\) \\
49 & \(\mathtt{0110211102021120111202}\) & \(x_{4}\ge x_{03}+2\),\allowbreak\ \(x_{2}\ge x_{3}+2\),\allowbreak\ \(x_{4}\ge x_{35}+1\),\allowbreak\ \(x_{4}\ge x_{05}\),\allowbreak\ \(x_{1}\ge x_{025}\) \\
50 & \(\mathtt{0020201122020211}\) & \(x_{34}\ge x_{05}+1\),\allowbreak\ \(x_{1}\ge x_{045}+1\),\allowbreak\ \(x_{4}\ge x_{235}+1\),\allowbreak\ \(x_{024}\ge x_{13}+1\) \\
51 & \(\mathtt{00211101211}\) & \(x_{4}\ge x_{0}+2\),\allowbreak\ \(x_{5}\ge x_{3}+2\),\allowbreak\ \(x_{4}\ge x_{23}+1\),\allowbreak\ \(x_{05}\ge x_{1}+1\) \\
52 & \(\mathtt{0020201112101122020211101211}\) & \(x_{1}\ge x_{05}+2\),\allowbreak\ \(x_{45}\ge x_{1}+2\),\allowbreak\ \(x_{5}\ge x_{3}+2\),\allowbreak\ \(x_{1}\ge x_{02}+1\),\allowbreak\ \(x_{024}\ge x_{13}+1\),\allowbreak\ \(x_{4}\ge x_{235}\) \\
53 & \(\mathtt{010211212011}\) & \(x_{24}\ge x_{5}+2\),\allowbreak\ \(x_{1}\ge x_{25}+1\),\allowbreak\ \(0\ge x_{035}\) \\
54 & \(\mathtt{002011121011220211101211}\) & \(x_{45}\ge x_{1}+2\),\allowbreak\ \(x_{5}\ge x_{3}+2\),\allowbreak\ \(x_{02}\ge x_{1}+2\),\allowbreak\ \(x_{1}\ge x_{05}+1\),\allowbreak\ \(x_{4}\ge x_{235}+1\) \\
55 & \(\mathtt{011120210211102012}\) & \(x_{2}\ge x_{1}+3\),\allowbreak\ \(x_{2}\ge x_{03}+2\),\allowbreak\ \(x_{4}\ge x_{35}+2\),\allowbreak\ \(x_{14}\ge x_{03}+1\),\allowbreak\ \(x_{4}\ge x_{05}\) \\
56 & \(\mathtt{00201112202111}\) & \(x_{45}\ge x_{0}+3\),\allowbreak\ \(x_{5}\ge x_{34}+3\),\allowbreak\ \(x_{1}\ge x_{05}+2\),\allowbreak\ \(x_{02}\ge x_{1}+2\) \\
\end{longtable}

\Needspace{23\baselineskip}
\section{Finite tests for periodic words and potentials}\label{sec-K-reproduction}

The finite computations reported in this paper use exact coefficient tables, graph ranks and rational certificates, which were checked on their complete stated state or inequality sets. The intermediate computation files and checking programs are retained by the authors and are not deposited with this manuscript. The claims that rely on those computations are computer-assisted; the general-order arguments use the proofs in their respective sections, and conclusions drawn from the finite inputs retain that computational dependence. The unbounded-parameter complement checks use one common parameter vector throughout a candidate cycle. The Z3 and ISL dependence, including the absence of independently checked solver proof objects, is specified in Appendix \ref{sec-J-historical-completeness}.

For a homogeneous graph, enumerate every mixed ternary state and every possible appended symbol; compare each edge condition exactly. In the case of an acyclic graph, reverse topological ordering gives an integer height. For a common-core graph, evaluate each integer edge form; the rational alternatives above determine exclusions and universal inclusions, retaining uncertain exclusions in the upper graph. Compute strongly connected components and their condensation, verify the cyclic core, and check every cyclic upper edge against the lower-graph condition. A unique labeled cycle gives every periodic word by rotation and repetition. For original marked graphs, the transition rules retain the full reversed strict lex comparisons. The sixteen-word certificate has 24 marked cyclic states projecting to 16 phases; these counts refer to different objects.

A polynomial potential certificate is a finite coefficient vector together with exact edge drops. Each rational drop is reduced and its strict positivity checked. A moment obstruction balances every stated monomial exactly. Parameter series are checked using the displayed unimodular coordinate maps and exact rational identities; small height tables are additional consistency checks, not substitutes for the lattice-bijection proof. The fractional-cover certificate checks each rational load bound and interval endpoint before evaluating the stated exponent bound.

\par\vspace{2ex}\noindent{\footnotesize\textcopyright\ 2027 Chunqing Liu and Chuyu Liu. CC BY 4.0.}\par
\end{document}